\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,xcolor}
\definecolor{Main}{HTML}{182E42}
\definecolor{Accent}{HTML}{006263}
\definecolor{Muted}{HTML}{4B6070}
\definecolor{Rule}{HTML}{BDD0D1}
\usepackage[unicode,colorlinks,linkcolor=Accent,urlcolor=Accent,
  pdftitle={Knuth's conjecture on the gate complexity of MOD 3},
  pdfauthor={Arist Kojevnikov, Nikolai Chukhin, Alexander S. Kulikov, Alexander Golovnev},
  pdfsubject={Boolean circuit complexity over the full binary basis. Preprint DOI 10.5281/zenodo.25577356},
  bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\newcommand{\RunningTitle}{Knuth's conjecture for MOD 3}
\makeatletter
\def\ps@knuth{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\small\color{Muted}\RunningTitle\hfil\hyperref[contents]{Contents}}\vskip3pt{\color{Rule}\hrule height .35pt}}}%
  \def\@oddfoot{\sffamily\footnotesize\color{Muted}Boolean circuits\enspace/\enspace MOD 3\hfil\bfseries\color{Main}\thepage}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\BookTitle}[1]{%
  \par\noindent{\color{Main}\sffamily\bfseries\raggedright\fontsize{23}{26}\selectfont #1\par}\vspace{4pt}}
\newcommand{\Group}[2]{%
  \par\addvspace{6pt}\noindent{\sffamily\bfseries\color{Accent}\makebox[2em][l]{#1}#2}\par\nobreak}
\newcommand{\Entry}[3]{%
  \noindent\hyperref[ch-#1]{\color{Main}\makebox[2em][l]{\color{Muted}#2}#3%
    \nobreak\hspace{.55em}{\color{Rule}\leaders\hbox{.\kern3pt}\hfill}\nobreak
    \makebox[2em][r]{\pageref*{ch-#1}}}\par}
\newcommand{\EndContents}{\par\endgroup\clearpage}
\newcommand{\Chapter}[5]{%
  \clearpage\renewcommand{\RunningTitle}{#2\quad #3}%
  \phantomsection\label{ch-#1}\pdfbookmark[1]{#2. #3}{chapter-#1}%
  \noindent{\sffamily\bfseries\color{Accent}#4\enspace/\enspace #5}\par
  \BookTitle{{\color{Accent}#2}\enspace #3}\nobreak\noindent\ignorespaces}
\newcommand{\Section}[4]{%
  \par\addpenalty{-250}\addvspace{12pt}%
  \pdfbookmark[2]{#2. #4}{section-#1}%
  \noindent{\sffamily\bfseries\color{Main}\raggedright\fontsize{15}{17.5}\selectfont%
    {\color{Accent}§\,#2}\enspace #3\par}\nobreak\smallskip\nobreak\noindent\ignorespaces}
\newcommand{\Subhead}[1]{%
  \par\addpenalty{-125}\addvspace{7pt}%
  \noindent{\raggedright\sffamily\bfseries\large\color{Accent}#1\par}\nobreak\noindent\ignorespaces}
\newcommand{\Point}[1]{\par\hangindent=1.6em\noindent\makebox[1.6em][l]{\sffamily\bfseries\color{Accent}#1}}
\newcommand{\ChapLink}[3]{\hyperref[ch-#1]{#3\textsuperscript{\sffamily\,#2}}}
\newcommand{\Bibliography}{%
  \clearpage\phantomsection\label{ch-sources}%
  \renewcommand{\RunningTitle}{References}%
  \pdfbookmark[0]{References}{bib}%
  \BookTitle{References}
  \noindent D. E. Knuth. \emph{The Art of Computer Programming}, vol.~4, fascicle~6, \emph{Satisfiability}. Addison-Wesley, 2015. Answer to Exercise~480.\par
  \noindent A. S. Kulikov, D. Pechenev, N. Slezkin. \emph{SAT-Based Circuit Local Improvement}. MFCS 2022, LIPIcs 241, article~67. \href{https://doi.org/10.4230/LIPIcs.MFCS.2022.67}{DOI 10.4230/LIPIcs.MFCS.2022.67}. Formula~(1) and Theorem~1.\par}

\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Knuth's conjecture for MOD 3}{title}
\noindent{\sffamily\bfseries\color{Accent}Boolean circuit complexity\enspace/\enspace The full binary basis}
\par\medskip\noindent{\color{Rule}\rule{\linewidth}{.65pt}}\par
\vspace{20mm}
\noindent{\sffamily\bfseries\color{Main}\fontsize{33}{36}\selectfont\raggedright
  Knuth's conjecture on the\\[4pt]gate complexity of MOD 3\par}
\vspace{7mm}
\noindent{\sffamily\large\color{Main}Arist~Kojevnikov\hfill Nikolai~Chukhin\hfill Alexander~S.~Kulikov\hfill Alexander~Golovnev\par}
\vspace{9mm}
\noindent{\sffamily\color{Accent}\Large A proof for all \(n\ge3\)}\par
\vspace{11mm}
\noindent{\large How many arbitrary two-input gates does it take to test whether the number of ones in an \(n\)-bit word is congruent to \(r\) modulo three?\par}
\medskip
{\color{Main}\Large
\[
  L(n,r)=
  \begin{cases}
     3n-6,& n+r\equiv0\pmod3,\\
     3n-5,& n+r\not\equiv0\pmod3 .
  \end{cases}
\]}
\medskip
\noindent The lower bound reduces to a classification of equality cases on affine subspaces. Parallel sections let us compare the signs in the residue test with changes in the internal signals of the circuit. We induct on the dimension of the input space.\par
\vfill
\noindent{\sffamily\color{Muted}Preprint\enspace/\enspace\href{https://doi.org/10.5281/zenodo.25577356}{https://doi.org/10.5281/zenodo.25577356}\hfill\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache-2.0}}\par
\noindent{\sffamily\color{Muted}Lean 4\enspace/\enspace\href{https://github.com/aristk/knuth-conjecture}{https://github.com/aristk/knuth-conjecture}}\par
\smallskip
\noindent{\color{Rule}\rule{\linewidth}{.65pt}}\par
\noindent{\color{Muted}\sffamily\hyperlink{section-all-7.2}{The theorem in Lean}\hfill\hyperref[contents]{Go to contents}}
\clearpage
\thispagestyle{plain}
\phantomsection\label{contents}
\pdfbookmark[0]{Contents}{contents}
\BookTitle{Contents}
\noindent{\sffamily\small\color{Muted}Superscripts give chapter numbers. Section and equation numbers start afresh in each chapter.\par}
\begingroup\sffamily\fontsize{10.5}{13.5}\selectfont\setlength{\parskip}{0pt}
\Group{I}{The proof and its ingredients}
\Entry{all}{1}{Knuth's formula and the proof strategy}
\Entry{spectrum}{2}{Sign sums, acceptance and periods}
\Entry{prices}{3}{Substitutions in the linear system and labels}
\Entry{small}{4}{Elementary tests and the rank-four exception}
\Entry{network}{5}{Assigning signals in a reversible system}
\Group{II}{Base cases and the start of the induction}
\Entry{lower}{6}{Lower bound A in the joint induction}
\Entry{paid}{7}{One arbitrary affine name}
\Entry{rank}{8}{Read rank at equality}
\Entry{intersections}{9}{Intersections of triangles}
\Entry{three}{10}{Index three}
\Entry{bits}{11}{Modifying a majority circuit}
\Entry{fivebits}{12}{Two problems on five signs}
\Entry{cubes}{13}{Independent signs in ranks four and five}
\Group{III}{Triangles and tight restrictions}
\Entry{free}{14}{A free bit and a direct negative quadruple}
\Entry{triangles}{15}{Lifting triangles}
\Entry{six}{16}{One relation on six signs}
\Entry{ports}{17}{Tight restrictions of a primary and four-sign alternatives}
\Entry{base}{18}{Index four}
\Entry{pair}{19}{Excluding a branching pair of primaries}
\Group{IV}{Families of affine sections}
\Entry{parallel}{20}{Parallel sections at equality}
\Entry{lifting}{21}{Lifting a triple from a tight projection}
\Entry{direct}{22}{One equation in both phases}
\Entry{multi}{23}{Assigning several rows at equality}
\Entry{degree}{24}{Degrees of auxiliary names}
\Group{V}{Inputs to the first AND gate}
\Entry{collisions}{25}{Collisions at a linear input}
\Entry{block}{26}{Lifting a triple under blocking}
\Entry{ternary}{27}{A blocking input on three primaries}
\Entry{branch}{28}{A branching input to an AND gate}
\Entry{private}{29}{A private XOR of two primaries at a first AND gate}
\Entry{cycle}{30}{A cycle in the support of a linear input}
\Entry{first}{31}{Choosing the first AND gate}
\Group{VI}{Completing the induction}
\Entry{obstacle}{32}{Even blocking and the appearance of a negative quadruple}
\Entry{two}{33}{Completing R with labels from opposite sides}
\Entry{five}{34}{Completing P from a two-primary AND to five signs}
\Entry{sources}{}{References}
\EndContents
\clearpage\pdfbookmark[0]{I. The proof and its ingredients}{part-I}
\Chapter{all}{1}{Knuth's formula and the proof strategy}{I}{The proof and its ingredients}

We prove Knuth's formula by induction on the dimension of an affine section. For $n\ge3$ independent bits the key consequence is this. If $3n-6$ gates suffice for a residue test, complementing all bits simultaneously preserves its value. Only one of the three residues has this property.

\Section{all-1}{1}{Knuth's formula}{Knuth's formula}

Consider an acyclic single-output circuit over the full binary basis $B_2$. Each gate computes an arbitrary Boolean function of two arguments. Fan-out is unrestricted, and negations and constants are free. The size of a circuit is its number of gates. Write $L(n,r)$ for the minimum size of a circuit computing
\[
      (x_1,\ldots,x_n)\longmapsto
      [x_1+\cdots+x_n\equiv r\pmod3],\qquad r\in\{0,1,2\}.
\]
Square brackets denote an indicator.

\textbf{Theorem.} For every $n\ge3$ and every $r$ we have
\[
             L(n,r)=3n-5-[n+r\equiv0\pmod3].
\]
Every test is constant on the empty word. For $n=1$ the answer is always a constant or a literal, so $L(1,r)=0$. For $n=2$ all three tests depend on both inputs, giving $L(2,r)=1$.

Donald Knuth conjectured this formula in his answer to Exercise~480 in \emph{The Art of Computer Programming}, vol.~4, fascicle~6, \emph{Satisfiability} (2015). See \href{https://doi.org/10.4230/LIPIcs.MFCS.2022.67}{Kulikov, Pechenev and Slezkin}, formula~(1) and Theorem~1, for the statement and a proof of the upper bound. We give both bounds below. We prove all the lemmas needed for the lower bound here and cite earlier work to indicate the origins of the arguments.

\Subhead{Passing to signs}

In $\mathbb F_3$, for $x\in\{0,1\}$ we have $(-1)^x=1+x$. Thus it suffices to test
\[
  \left[c+\sum_{i=1}^n s_i=0\right],
  \qquad s_i=(-1)^{x_i},\quad c=-b,\quad b=n+r\in\mathbb F_3 .
\]
Complementing all the bits reverses every sign. For $c=0$ this preserves the answer. For $c\ne0$ it takes every accepting assignment to a rejecting one. When $n\ge3$ each residue has accepting assignments.

\Subhead{Construction}

Use two bits $u,v$ to store a residue $\sigma$ in $\mathbb F_3$. We require
\[
 u=[\sigma=1],\qquad v=1\ \text{if }\sigma=0,\qquad v=0\ \text{if }\sigma=2 .
\]
When $\sigma=1$ either value of $v$ will do. Three gates process the next bit $y$ by the rule
\[
      u'=(v\oplus y)\land\neg u,\qquad v'=\neg(u\oplus y).
\]
Indeed, $u'=1$ precisely when $\sigma+y=0$. If $\sigma+y=-1$, then $u=y$, and if $\sigma+y=1$, then $u\ne y$. Thus $(u',v')$ stores $\sigma+y+1$. On the last bit we spend just two gates to compute $u'$, testing $\sigma+y=0$.

For $b\ne0$ start with two bits $x,y$ and store $x+y-b$. The initial pair is $(x\land y,x\oplus y)$ for $b=1$ and $(\neg(x\lor y),x\land y)$ for $b=2$. After $n-3$ steps and the final test we accept exactly when
\[
                    \sum x_i-b+(n-3)=0 .
\]
This is the desired residue, at a cost of $2+3(n-3)+2=3n-5$ gates.

For $b=0$ store $x+y+z+1$ on the first three bits. Put $p=[x=y]$ and take
\[
                   (u,v)=\bigl(p\land[y=z],\,p\oplus z\bigr).
\]
The first bit detects weights zero and three. The second is one at weight two and zero at weight one. Reusing $p$ gives four gates. When $n=3$ we need only $u$, which costs three gates. Otherwise the final test is $\sum x_i+1+(n-4)=0$, and the cost is $4+3(n-4)+2=3n-6$. In Lean, \texttt{KnuthUpper.upper\_witness} supplies these circuits for \texttt{KnuthConjecture.construction}.

\Subhead{What remains for the lower bound}

We call addition of bits up to complementation an XOR, and conjunction with possible negations on the inputs and output an AND. To see why these suffice, write any binary operation over $\mathbb F_2$ as
\[
      f(x,y)=a+bx+cy+dxy .
\]
Indeed, $g(t)=g(0)+t(g(0)+g(1))$ for every unary operation, and we may apply this identity to one input at a time. If $d=1$, then $f=(x+c)(y+b)+a+bc$. If $d=0$ and both inputs matter, $b=c=1$. A minimum circuit has no degenerate gates.

The phase of an AND input that makes the output constant is its blocking phase. In the other, enabling phase, the AND passes the second argument through, possibly negated. An XOR does this for either setting of one input. A first AND is any AND with no AND among its ancestors. A bottom gate is a gate fed by two primary inputs. These definitions refer to the wires in the given graph. When blocking makes part of the graph redundant, we count readers before simplification unless otherwise stated.

For $n\ge4$, \ChapLink{lower}{6}{bound A} gives $L(n,r)\ge3n-6$. Assertion P in §3 will show that equality implies $c=0$. We deal with three inputs separately.

\Subhead{Three inputs}

Fix any one bit. Both other bits are still essential, since we are testing one of the three possible weights of a pair. Also, the first two bits can impose three distinct conditions on the last bit $z$. For pair weights congruent to $r$, $r-1$ and $r+1$ they require $z=0$, require $z=1$ and reject both values, respectively. Thus we cannot summarize the pair by one bit before reading $z$. In particular two gates never suffice.

Suppose three gates suffice. We claim that at least two of them are XORs. The two intermediate results must each be read, leaving at most four of the six ports for the three primaries. At any bottom AND at least one primary would be read just once. Blocking on the other would make this primary disappear, contrary to essentiality on that face. Thus every bottom gate is an XOR.

If there are two bottom gates, the claim follows. Otherwise the second gate reads the first result and a primary. An output AND cannot read a primary, since blocking it would make the answer constant. It would therefore read the two intermediate results. But then the first gate summarizes a pair before the third bit is used. Hence the output is an XOR, proving the claim.

For $c\ne0$ there are exactly three accepting assignments. Their number modulo two is the coefficient of $x_1x_2x_3$ over $\mathbb F_2$, so the degree is three. This needs at least two ANDs, since one AND gives degree at most two. Together with the two XORs this excludes a three-gate circuit. For $c=0$ we test equality of the three bits. Here three gates suffice and exactly two are XORs, since the test is nonlinear even with one input fixed.

\Section{all-2}{2}{Lists and circuits}{Lists and circuits}

Imposing $x_1\oplus x_2\oplus x_3=0$ keeps the three signs distinct but makes the third the product of the first two. Fixing $x_1\oplus x_2$ either cancels the first two signs or replaces their sum by a single sign. Both operations lower the dimension by one, yet they affect the number of summands differently. We track both quantities.

\Subhead{The problem on a list}

Take a list $T$ of pairwise distinct nonzero linear forms $\lambda_i$ on $\mathbb F_2^f$ spanning the full dual space. We call these forms directions. For $z\in\mathbb F_2^f$ put
\[
          x_i=\lambda_i(z),\qquad s_i=a_i(-1)^{x_i},\qquad
          H=c+\sum_{i\in T}s_i,\qquad a_i\in\{1,-1\}.
\]
The coefficients $a_i$, called the phases of the signs, and the constant $c\in\mathbb F_3$ are fixed. We accept precisely the points $z$ where $H=0$. We call the names of the bits $x_i$ primaries. An assignment is admissible if it arises from some $z$. A circuit may read any of the $x_i$ and must return $[H=0]$ on every admissible assignment. We often identify a name with its bit, sign or direction. Bits and directions add over $\mathbb F_2$, signs over $\mathbb F_3$. A phase change that flips a sign $s_x$, for instance, multiplies it by $-1$. Complementing the corresponding bit is free.

Write the length, index and potential of the list as
\[
                 m=|T|,\quad k=2f-m,\quad Q=6f-2m=2f+2k .
\]
The relations of the list are the vectors in the kernel of the map $e_i\mapsto\lambda_i$. We identify a relation with the set of names whose directions sum to zero. On the relation space, $p$ denotes the parity of the length and $e_x$ the coordinate of the name $x$. All relations have even length if and only if there is a shift $\omega$ flipping every sign. Indeed, this is the solvability criterion for the equations $\lambda_i(\omega)=1$. If also $c=0$, we call the list with its given phases and constant \textbf{critical}. Then $\omega$ is a period of the answer.

A triangle is a triple whose directions sum to zero. The product $\pi$ of its three signs is constant. Their sum is zero when all three equal $\pi$, and $-\pi$ on the other three assignments. Thus a single AND on any two signs, testing whether both equal $\pi$, distinguishes the two possible contributions of the triple. A sublist is a \textbf{direct summand} if its span meets the span of its complement only at zero. Then for any admissible assignment to the remaining signs, the signs of the sublist range over all their admissible assignments. We often call such a sublist direct. A negative quadruple consists of four signs whose directions sum to zero and whose product is $-1$. Its sum is always a nonzero sign. Any three signs determine the fourth, and the sum is the opposite of the majority of those three. For example, with three plus signs the fourth is minus and the sum is $-1$. With two plus signs and one minus the fourth is plus and the sum is the same.

\Subhead{The linear system allowed in the model}

Under successive restrictions it helps to leave the order of some XOR computations unspecified. We therefore extend the model. Before running the ordinary acyclic circuit we may solve a system
\[
                           Ay=Nx+\gamma
\]
with a square invertible matrix $A$ over $\mathbb F_2$. We call the unknowns $y$ auxiliaries. A row of width $w\ge3$, counting all occurrences of $x,y$, costs $w-2$. In the model we work with, every row has width at least three. Whenever a transformation creates a row of width two we identify its two names up to phase. A row of width one fixes a constant. We require invertibility for arbitrary formal inputs, including inadmissible ones. The right-hand sides of these equations cannot use nonlinear outputs. We allow both cyclic systems and the empty system.

Let $G$ be the total cost of the rows and ordinary gates, and let $I$ count the distinct primary names read. All our lower bounds use the quantity
\[
                       V=G+I .
\]
Each name read contributes exactly once to $I$. In particular, fixing a name read once and deleting one gate saves two units of $V$.

A port of a signal is an argument position to which the signal is fed. We use $d$ with the appropriate subscript to count all its positions in the rows and ports of the ordinary circuit, including the circuit output. For an auxiliary this includes occurrences as the name being defined. In a normalized system a primary or ordinary gate is private if $d=1$, and an auxiliary is private if it occupies one row position and one external port. We can incorporate XORs with no AND ancestors into the system. Conversely, we can extract private computations as XOR trees preceding the first ANDs. Both operations preserve cost. The \ChapLink{prices}{3}{substitution lemma} gives the detailed normalization and counting rules.

\Section{all-3}{3}{The four induction hypotheses}{The four induction hypotheses}

We induct on the rank $f$ of the list. We allow all choices of directions, phases and constant term for which some assignment is accepted. At each rank we prove a lower bound and three statements about equality. These are the four fields of \texttt{RankClaims} in Lean.

\textbf{A.} If there is an accepting assignment, then $V\ge Q-6$. The only possible exception has $f=4,m=5,Q=14$, the five directions sum to zero and there is a unique accepting point. In that case $V\ge Q-7$.

In the remaining three statements assume $Q\ge16$ and $V=Q-6$. We work with the \emph{given} normalized circuit. All its gates are live, every primary counted in $I$ is used and rows of width two have been contracted. We identify wires up to inversion. Changing to another optimum can change the ports.

\textbf{Balance.} Some shift reverses all signs that lie in no triangle. Each sign $s_i$ has a single charge. It is zero if $i$ lies in no triangle and equals $s_i s_j s_k$ for \emph{every} triangle $\{i,j,k\}$ containing $i$. Thus if two triangles share a sign, their products must agree. We count the shared sign only once in the congruence
\[
                        3c+\sum_{i\in T}\mathrm{charge}(i)
                           \equiv0\pmod9 .
\]
We use integer representatives for $c$ and the signs. The choice of representative for $c$ does not matter.

\textbf{Ports.} Every triangle is a direct summand. Exactly two of its names $a,b$ are read. Both are private and feed a common AND detecting, up to phase, the pair $s_a=s_b=\pi$.

We abbreviate Balance and Ports together by \textbf{P}. Since the triangles are direct summands, they are disjoint. Each contributes $3\pi$ to the sum of charges. Dividing by three gives our usual form of the balance equation
\[
                              c+\sum_{\rm triangles}\pi=0
                              \qquad\text{in }\mathbb F_3 .
\]
The existence of the shift says exactly that every relation among the remaining signs has even length. In particular P makes a triangle-free equality critical.

\textbf{Symmetry.} Suppose in addition that $Q\ge22$, there are no triangles and the following condition holds.
\[
 \tag{AndPorts}
 \begin{gathered}
   \text{Each AND reads at most one primary.}\\
   \text{Every primary read by an AND is private.}
 \end{gathered}
\]
Then a nonzero shift $z$ of the input space admits the following labeling. A primary $i$ has label $\lambda_i(z)$. Labels add at an XOR and sum to zero in each row. At an AND both arguments and the output have label zero.

These rules mean that every signal changes by its label under the shift. This follows by invertibility of the linear system and then by induction over the gates. The rule is independent of phases. The output label can initially be either bit. If it is one, the shift interchanges acceptance and rejection, which forces $Q\le20$ by \ChapLink{spectrum}{2}{§2 on shifts}. If it is zero, the shift is a period. At equality we will have $k\ge3$, so the same lemma shows that the shift reverses every sign.

We call the labeling for simultaneous complementation with output label zero an \textbf{LA labeling}. Every primary has label one. An affine signal has the label given by its direction evaluated at $\omega$. We call label zero even and label one odd. A constant mark in a restriction has a different meaning. It specifies a bit reaching one particular port on that restriction.

\Subhead{Three consequences used in the proof}

The first two consequences use A through the current rank. Each is proved by a separate induction using only its own conclusion at smaller ranks.

\textbf{B.} Allow one additional affine bit $p$ on the same space at a cost of three regardless of how often it is read. If there is an accepting assignment, $G+I+3\ge Q-6$ without exception. Both the matrix and the external gates can read this bit. Here $I$ excludes $p$.

\textbf{Rank.} At equality $V=Q-6$ with $Q\ge16$ the names read have rank $f$.

The third consequence describes the critical equalities even when an AND reads two primaries or a primary has a second occurrence.

\textbf{R.} For a critical list, either there is an LA labeling or the circuit contains one of the configurations below on a direct negative quadruple. A critical list cannot contain a triangle.

We call the alternative configurations in R obstructions. Each description specifies \textbf{all} occurrences of the primaries of the quadruple and every use of its internal signals up to the outgoing wires. We allow permutations of names, a common choice of which sign phase represents bit one, and phase changes on the outgoing wires.

\Point{\textbullet}With four names read there are two pairs of single-use primaries feeding ANDs $J,K$. Each AND detects two equal signs, with the same phase chosen for both pairs.\par
\Point{\textbullet}With three names $x,a,b$ read, the possibilities are\par
\[
 \begin{array}{lll}
       R_0=x\oplus a,             &J=x\land\neg R_0,&K=b\land R_0,\\
       R_0=x\oplus a\ \text{or}\ x\lor a,&J=x\land a,&K=b\land R_0,\\
       R_0=x\lor a,               &J=x\land a,&K=(b\lor J)\land R_0 .
 \end{array}
\]
We call the first row a switch. The XOR may appear as an explicit three-term equation. Only one wire $K$ leaves the configuration in the last row. In all other cases two wires $J,K$ leave it, each with a single reader.

\Subhead{How to obtain R}

Here is the order of the argument, which matters when applying R at a smaller rank. Suppose we know the four induction statements through rank $d$. We can recover R through rank $d$ by induction on the rank, using the following local results.

For $Q\le20$ or $k\le4$ use the small cases listed in §6, steps 4--6. Their conclusions about critical lists concern the given circuit. They use R only at smaller ranks. For $Q\ge22$ and $k\ge5$, a critical list is triangle-free. If the condition on AND ports holds, Symmetry gives LA. Suppose now that there is no LA labeling. Then the condition on AND ports fails, and the \ChapLink{ports}{17}{reconstruction in §§1--4} applies. A repeated primary at an AND gives assignment 2 there. If both primaries of an AND are private, blocking either gives assignment 3. These exhaust the failures of the condition and yield precisely the configurations above. The reconstruction needs P only in smaller ranks.

Conversely, every displayed configuration violates the condition on AND ports. In the switch, $x$ occurs both at $J$ and in $R_0$. In the other configurations an AND reads two primaries. Thus in the main step, for a critical list without an LA labeling, excluding an obstruction is equivalent to imposing the port condition. This is why the induction can carry Symmetry and recover R when needed.

\Section{all-4}{4}{Consequence for independent inputs}{Consequence for independent inputs}

For $n\ge4$ take a circuit with $G$ gates for the original test. Its list has $m=f=k=n$, empty matrix and $Q=4n$. Among networks for this list choose one of minimum price $V$. The given circuit uses at most $n$ primaries, so $V\le G+n$. The exception in A has $Q=14$, whereas $4n\ge16$. Thus
\[
                        4n-6\ \le\ V\ \le\ G+n .
\]
This gives $G\ge3n-6$. Equality forces $V=Q-6$, so P applies. An independent list has no triangles. The balance identity in P therefore gives $c=0$. If $c\ne0$, we need $G\ge3n-5$. Together with the three-input argument and the construction in §1 this proves the formula.

Assertion R gives a further conclusion. Every optimal circuit on independent inputs with $n\ge4,\ c=0$ has an LA labeling, since no direct quadruple is possible. This also holds for three inputs by §1 of the \ChapLink{small}{4}{small-case lemma}. We need this stronger conclusion within the induction. Consider an AND on two primaries and block it by fixing one of them. If a critical optimum remains, knowing its function alone does not tell us how to pass to the opposite phase. An LA labeling lets us study changes in the internal signals for any choice of phases. In dependent projections this property has exceptions. For each exception R specifies every port of a particular circuit fragment.

\Section{all-5}{5}{Choosing a section}{Choosing a section}

We compare two quantities. The savings on passing to a section equal the decrease in $V$. The cost is the decrease in potential, accounting for zero groups retained temporarily. A rank drop of one costs six. Each sign that disappears returns two units. In particular, we can use the following rules.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lc@{}}\toprule
Condition when fixing one bit $q$ & Adjustment to the base cost of six \\
\midrule
Direction $q$ is on the list & $-2$ \\
Two signs become equal & $-2$ per pair \\
A pair cancels and its direction is retained & $+2$ per pair \\
\bottomrule\end{tabular}\end{center}

Indeed, two equal signs add to a single sign of the opposite phase. As long as its common direction remains, we count a canceling pair with weight six in place of its previous four. We can fix this direction later at nonpositive cost. The \ChapLink{prices}{3}{general rules} also cover subsequent coincidences. On two parallel hyperplanes the equal and canceling pairs exchange roles. Thus the average cost is at most four for a primary and at most six for an arbitrary bit. In the absence of triangles, fixing any primary costs exactly four.

Suppose $V=Q-6$ and on a section of new potential at least sixteen the savings reach the cost. By A in smaller rank, the savings must then be exact. In particular we cannot delete even one more gate from the remaining graph. Once the zero groups are gone we have an equality case of smaller rank to which we can apply P and R.

\Subhead{An example of exact savings}

Suppose $Q\ge20$, there are no triangles, and $x$ is read twice, by an XOR and an AND. Suppose the AND has a single reader distinct from that XOR. On the side blocking the AND we lose the name $x$, both readers of $x$ and the gate following the AND. At cost four, with no further losses, we obtain equality in smaller rank. If the projection is also triangle-free, P gives $c+s_x=0$. On each relation of the original list, the length parity equals the coordinate $x$, since deleting that coordinate gives a relation of the projection. If a triple $a,b,h$ appears, then $\lambda_a+\lambda_b+\lambda_h=\lambda_x$ and its product changes sign on the opposite side. There, for a suitable assignment to the other names, a different pair of values must be detected. If two private inputs fed a single AND directly and the third name was unread, the pair detected could not change. In the proof we track which other paths from these inputs could exist and where the phase change could originate.

\Subhead{Why use families of sections}

A common difficulty when fixing the sum of several bits is that the restriction costs six units while blocking the first AND saves five. Invertibility of the linear system helps here. We can delete several rows at once by assigning values to their boundary signals as well. After substitution the inverse matrix lets us recover the phases of all remaining wires.

On such a family of sections the balance identity in P takes the form
\[
               c+\sum_{i\in C}s_i+\sum_\nu\pi_\nu=0,
\]
where $C$ is the set of names that become constant on the section and $\pi_\nu$ are the products of triples in the projection. As the phases vary, the summands become characters of the parameter space. If at least three fixed signs give distinct nonconstant characters and the other fixed signs duplicate none of them, at least three triples are necessary. Each has two free shifts preserving all other signs of the projection. Comparing the changes under these shifts lets us recover the dependence on a pair of free bits in the original circuit. This yields the parity of relations in P and lets us study LA labelings in R. Below we verify when the wires survive, including what happens if blocking removes one of them.

\Section{all-6}{6}{Order of induction and structure of the proof}{Order of induction and structure of the proof}

Assume A, Balance, Ports and Symmetry in all ranks below $f$. By §3 this also gives R in those ranks. At rank zero A follows from nonnegativity and the other three statements are vacuous. At rank $f$ we first establish A. We can then use B and Rank up to and including $f$. We prove P and Symmetry together, keeping the circuit fixed whenever we draw conclusions about its ports. A smaller equality below always means equality in smaller rank. A small value of $k$ alone does not constitute a base case.

\Subhead{General lemmas and the start of the induction step}

\Point{1.}The \ChapLink{spectrum}{2}{spectral bounds} guarantee both acceptance and rejection for $Q>10$. For $k>2$ a nonzero period must flip all signs. The \ChapLink{prices}{3}{substitution rules} give exact counts in the reversible system and the external circuit. The \ChapLink{small}{4}{small cases} include the exceptional potential fourteen. \ChapLink{network}{5}{Assigning several signals} uses only matrix properties and the cost rules.\par
\Point{2.}\ChapLink{lower}{6}{Bound A} uses A in smaller rank and, in §4, P in smaller rank on two parallel sections for a name read twice. \ChapLink{paid}{7}{Bound B} uses A at the current rank and B only in smaller ranks. \ChapLink{rank}{8}{Full rank} uses A and its own assertion in smaller ranks.\par
\Point{3.}At equality $V=Q-6$ with $Q\ge16$ we now have $I\ge f$. The total number of extra reads in a normalized system is\par
\[
\begin{aligned}
    \beta&=G-I+1\\
         &=\sum_{x\ \text{read}}(d_x-1)
          +\sum_y(d_y-2)+\sum_{g\ \text{ordinary}}(d_g-1)\\
         &=2k-5-2(I-f)\ge0 .
\end{aligned}
\]
It follows that $k\ge3$. For $k=3$ we have $\beta\le1$, and for $k=4$ we have $\beta\le3$. In both cases, after merging rows we can simply expand the equations into XOR trees.

\Subhead{Small indices and triangles}

\Point{4.}\ChapLink{intersections}{9}{Intersections of triangles} and the \ChapLink{three}{10}{case of index three} yield, for $k=3$, a direct sum of three groups, each a single sign or a triangle. Assertion P holds and R is vacuous. For $k\ge4$ we use the \ChapLink{bits}{11}{majority and threshold lemmas} and the \ChapLink{fivebits}{12}{lemmas on five names}. We treat \ChapLink{cubes}{13}{four and five independent signs} separately.\par
\Point{5.}The \ChapLink{free}{14}{free-bit lemma} lets us replace a direct negative quadruple by one independent sign under the conditions stated there. \ChapLink{triangles}{15}{Lifting triangles} proves P in the presence of a triangle when $k\ge4,\ Q\ge20$. Its §5 also applies to $f=5,\ m=6$ with a unique dependence of length three.\par
\Point{6.}The analysis of \ChapLink{six}{16}{six signs of rank five} proves P. For a direct negative quadruple and two free signs, §4 proves LA under the condition on AND ports. The \ChapLink{base}{18}{proof for index four} handles a failure of that condition and the triangle-free cases with $k=4,\ f\ge6$. It uses §§1–2, §§4–5 and a special case of §7 of the \ChapLink{ports}{17}{tight restriction lemma}, checking the assumptions at each application.\par

To see that the cases are exhaustive it suffices to use $Q=2f+2k,\ m=2f-k$ and $k\le f$. For $k=4$, rank four means an independent list and rank five means six signs. With $k\ge5$ and $Q\le20$, only five independent signs are possible. Assertion R is vacuous for every list containing a triangle.

\Subhead{One remaining case of the induction}

It suffices to rule out the following situation, called \texttt{MainCase} in Lean.
\[
          Q\ge22,\qquad k\ge5,\qquad V=Q-6,\qquad
          \text{no triangles}.
\]
There is no nonzero shift admitting the linear labeling rules. If the list is critical, the condition on AND ports holds.

To see sufficiency, take a triangle-free equality in this range. If the list is noncritical, no such shift exists by \ChapLink{spectrum}{2}{§2}, and the condition for critical lists is vacuous. Thus excluding \texttt{MainCase} proves Balance. Ports is vacuous. If the list is critical and satisfies the port condition, excluding the same case proves Symmetry.

Choose a counterexample on the given list with as many primary names read as possible. Since $G+I=Q-6$, this is equivalent to minimizing $G$. Move the XORs preceding the first ANDs into the linear system. We distinguish two cases throughout the remaining chapters.

\Point{P.}The list is noncritical. Either $c\ne0$ or some relation has odd length. The free-bit lemma and P in smaller rank exclude a direct negative quadruple.\par
\Point{R.}The list is critical. It has no LA labeling and satisfies the condition on AND ports. By §3 this means exactly that it has neither LA nor an obstruction. The stability argument in \ChapLink{ports}{17}{§6 on ports} justifies the subsequent changes of circuit.\par

\Point{7.}\ChapLink{ports}{17}{Tight restriction of a primary} shows that each primary is read at most twice. In P, tight blocking on $x$ gives $p=e_x,\ s_x=-c$. In R such blocking would give an obstruction. The \ChapLink{pair}{19}{branching pair lemma} rules out a branching auxiliary whose value is, up to phase, the sum of two primaries that are read.\par
\Point{8.}\ChapLink{parallel}{20}{Parallel sections} give a rank bound in terms of the remaining cost, criteria for excluding the exception at potential fourteen, and phase identities. \ChapLink{lifting}{21}{Lifting a triple} rules out certain configurations of triples of singleton groups in a projection where the savings cover the cost. The proof uses two independent shifts preserving all other signs.\par
\Point{9.}\ChapLink{direct}{22}{Direct assignment in two phases} shows that assigning an auxiliary and deleting one row cannot guarantee six units before we count single-input blockings. In R an even auxiliary requires analyzing the same quadruple on both sides.\par
\Point{10.}\ChapLink{multi}{23}{Assigning several rows simultaneously} rules out equality under the conditions on the numbers of assigned signs and boundary names stated in that lemma. We first use the version without AND absorption in the \ChapLink{degree}{24}{degree bounds}. Each branching auxiliary then has a distinguished row yielding at least four units under direct assignment, and its degree is three if it has two outgoing ports. These restrictions also allow the version of simultaneous assignment with AND absorption.\par

\Subhead{Analyzing the first AND}

\Point{11.}\ChapLink{collisions}{25}{Collisions} and \ChapLink{block}{26}{lifting under blocking} rule out the main cases where one restriction saves enough. The \ChapLink{ternary}{27}{three-primary argument} handles the case where we are one unit short and the blocking input is the sum of three primaries each read twice.\par
\Point{12.}A \ChapLink{branch}{28}{branching AND input} is impossible at a first AND in P. In R every branching auxiliary feeding any AND is even, and no primary directly feeds a first AND.\par
\Point{13.}The \ChapLink{private}{29}{private pair} argument in §§1–3 and the \ChapLink{cycle}{30}{cycle} argument treat two related kinds of support. For a private pair the cycle argument needs only the freedom to flip both members together and a description of the intersection of the leaf sets. The cycle argument then completes the analysis of the private pair in §§4–6.\par
\Point{14.}\ChapLink{first}{31}{Choosing the first AND} reduces all possibilities to two final cases. In P the first ANDs receive two primaries. In R both their inputs are even and there is a tight blocking without collisions.\par

\Subhead{Final steps}

\Point{15.}In a violation of R the smaller optimum left by tight blocking cannot contain an \ChapLink{obstacle}{32}{obstruction on a quadruple}. By R in smaller rank it therefore has an LA labeling. \ChapLink{two}{33}{Lifting the labelings} rules out both one and two violations when the gates that passed signals through are restored. With two violations we use the difference between the labelings on the two sides.\par
\Point{16.}In a violation of P, a tight restriction of a primary at a first AND gives a critical optimum in smaller rank. The \ChapLink{five}{34}{five-sign analysis} shows that if this optimum has an LA labeling we can transfer the phase with one extra gate or shorten the circuit. If it has an obstruction, the original problem has a direct summand of five signs. Choosing two assignments to those five signs, one with zero contribution and one with nonzero contribution, lowers the potential by ten and preserves the violation in smaller rank. Every case leads to a contradiction.\par

Thus \texttt{MainCase} is impossible. The induction gives A, Balance, Ports and Symmetry at every rank. As shown in §4, A and Balance on an independent list imply the desired lower bound.

\Section{all-7}{7}{Checking the proof in Lean}{Checking the proof in Lean}

The theorem \texttt{KnuthConjecture.knuth} proves the formula in §1 for every $n\ge3$ and every residue. The theorem \texttt{KnuthConjecture.conjecture} gives a lower bound against every circuit and a matching circuit for every length, including $0,1,2$.

The proof of \texttt{KnuthNet.main\_step} excludes the counterexample of §6. The induction \texttt{MainStep.claims} then gives the four assertions of §3. The theorem \texttt{KnuthNet.manuscript} collects A, B, Rank, P and R. It applies to the given normalized network. The three alternatives for a fragment in R are recorded in \texttt{Fragment} by the inputs, the gates and their connections. The chapter guide in \texttt{paper/README.md} links each part of the argument to its Lean files.

The proof of \texttt{lower\_of\_main} follows §4. It uses \texttt{kLower\_three} for three inputs. For $n\ge4$, \texttt{cube\_inst} puts the circuit on the full cube and \texttt{best\_chart} supplies a minimum network with $V\le G+n$. For the critical residue A gives $V\ge4n-6$. For the other two residues \texttt{MainStep.network} gives $V\ge4n-5$, since equality in A would force $n+r\equiv0\pmod3$ by \texttt{cube\_balance}. Finally \texttt{conjecture\_of\_main} combines the lower bound with the construction and the cases $n=0,1,2$.

\Subhead{Small cases in the formal proof}

The bounds for small circuits use restrictions, periods and degree over $\mathbb F_2$. In \hyperlink{section-three-1.2}{Chapter~10,~§1} a blocking assignment determines the two products on five independent signs. The resulting count of accepting points is used in \hyperlink{section-lower-4.2}{Chapter~6,~§4}. For six signs with a relation on four of them, \hyperlink{section-six-4.2}{Chapter~16,~§4} uses the two levels of a majority. These arguments avoid a search over circuits or sign tables.

\Section{all-8}{8}{An auxiliary check on wire restoration}{An auxiliary check on wire restoration}

The following experiment illustrates the cases in \ChapLink{obstacle}{32}{the proof of R}. Neither proof uses its output.

In the proof of R we must account for every way of feeding two different signals into an AND when restoring wires. The computational check of wire restoration concerns §§1–4 of the \ChapLink{obstacle}{32}{exclusion of obstructions}. In each of the five configurations on $q=0$ the program restores the read by $T$ of $M=qE$ and a possible read by $U$ of $q$. For each insertion it chooses a signal and any subset of its internal reads, including the empty subset. The second insertion may precede or follow the first. On affine wires we also allow corrections by $q$, including separate corrections on the two reads of a pure selector.

Before applying the structural restrictions of §1 we obtain 72\,824 descriptions with repetitions. Afterwards 90 remain, all for the switch. The program checks distinguishability for all affine tables $E$ on three bits, comparing phases in pairs with the same linear part. For a negative product it checks whether replacement codes are available. For a positive product it checks the conditions on $E$ and the detection of the extreme points. The experiment tests local consequences on abstract wirings. The proof itself justifies the restrictions on the circuit and counts the deletions.
\Chapter{spectrum}{2}{Sign sums, acceptance and periods}{I}{The proof and its ingredients}

In our \ChapLink{all}{1}{notation}, $\chi_\lambda(z)=(-1)^{\lambda(z)}$. Distinct characters are linearly independent over both $\mathbb F_3$ and $\mathbb Q$. Indeed, the sum of $\chi_\lambda\chi_\mu$ over the whole space is zero for $\lambda\ne\mu$ and $2^f\ne0$ for $\lambda=\mu$.

\Section{spectrum-1}{1}{When does an accepting assignment exist?}{When does an accepting assignment exist?}

For a nonempty support $X$ let $L_X$ be the span of all pairwise sums of its directions. Its dimension is the affine dimension of $X$. A nonzero constant contributes the direction zero.

\textbf{Lemma.} If a sign sum over $\mathbb F_3$ with support $X$ never vanishes, then $|X|\ge3\dim L_X-2$.

\textbf{Proof.} First we prove $N\ge3d-5$ for a sum $S$ of $N$ signs with distinct directions of rank $d$, assuming $S$ never vanishes. Comparing constant terms in $S^2=1$ gives $N\equiv1\pmod3$.

A translation can flip one sign alone precisely when its direction lies outside the span of the others. Then the others must sum to zero everywhere, since one choice of the free sign cancels any nonzero sum. For $N>1$ this contradicts independence of characters, so $d<N$. Together with $d\le1$ for $N=1$ this settles $N\le4$.

For $N>4$ fix the product of two signs with directions $\lambda,\mu$. On either half we take directions modulo $\langle\lambda+\mu\rangle$. The pairs that merge are disjoint. Each has equal signs on one half and opposite signs on the other. Choose the half with $p$ equal pairs and $q$ opposite pairs, $p\ge q$.

Replace each equal pair by one negated sign ($2=-1$) and erase opposite pairs. We lose $p+2q$ terms and at most $1+q$ dimensions, one for the equation and at most one per erased pair. The sum still has distinct directions and no zero, so $p+2q\equiv0\pmod3$. If $p>q$, then $p\ge q+3$ and we lose at least $3(1+q)$ terms.

If $p=q\ge1$, erasing the first opposite pair costs no dimension. Otherwise a translation within this half would flip that pair alone. On the other half it would flip just the sign replacing that pair, impossible since at least two signs remain there. A single survivor would require $p=q=1$ and no unpaired signs, giving $N=4$. Thus we lose $3q$ terms and at most $q$ dimensions.

In either case we lose at least three terms per dimension, proving the rank bound by induction on $N$. Now multiply the original sum by $(-1)^w$ for a fresh bit $w$. The new directions $(\lambda,1)$ have rank $\dim L_X+1$ since their pairwise sums span $L_X\times\{0\}$. Hence
\[
                 |X|\ge3(\dim L_X+1)-5=3\dim L_X-2 .
\]

\textbf{Corollary.} If $H=c+\sum_{i\in T}s_i$ has no zeros, then $Q\le10$, and for $c\ne0$ we even have $Q\le6$. Indeed, when $c\ne0$ we get $m+1\ge3f-2$. When $c=0$ we have $\dim L_T\ge f-1$ and $m\ge3f-5$. At $Q=10$ with no accepting point we must have $c=0,\ \dim L_T=f-1$. A shift flipping all signs then exists, since it need only annihilate all directions in $L_T$ and flip one direction in $T$.

If every assignment is accepted, then $H$ vanishes identically and $m=f=0$. Hence for $Q>10$ there are both accepting and rejecting assignments.

\Section{spectrum-2}{2}{Periods}{Periods}

Suppose a shift preserves the indicator $[H=0]=1-H^2$. Write $H=A+B$, where $A$ consists of the fixed terms, including the constant, and $B$ of the terms that change sign. From $(A+B)^2=(A-B)^2$ we get $AB=0$.

\textbf{Lemma.} If the shift flips some but not all signs in $T$, then
\[
                 m\ge2f-2,\qquad Q\le2f+4,\qquad k\le2 .
\]
At equality $c=0$ and there is also a shift flipping every sign.

Let $X,Y$ be the nonempty supports of $A,B$. By induction on the total number of terms we show that $AB=0$ implies
\[
           |X|+|Y|\ge 2t+2,\qquad t=\dim(L_X+L_Y).
\]
If $L_X,L_Y$ coincide, each support contains at least $t+1$ elements. Otherwise, interchanging the supports if necessary, we may assume that $X$ meets $s\ge2$ cosets of $L_Y$. The part of $A$ in each coset separately has zero product with $B$, since $Y$ lies in one coset and the products have disjoint supports. Each part therefore contains at least two terms. Keeping just one part loses at least $2(s-1)$ terms, while the dimension drops by at most $s-1$. Indeed, it suffices to add back the differences between a representative of the retained coset and representatives of the other cosets. This proves the induction step.

To obtain the entire direction space from $L_X+L_Y$ it suffices to add one representative each of $X,Y$. If $c\ne0$, take zero as the first representative. Then $f\le t+1$ and $m=|X|+|Y|-1\ge2f-1$. Otherwise $f\le t+2,\ m\ge2f-2$. In the latter case equality implies that the two representatives are independent modulo $L_X+L_Y$. We can choose a shift annihilating this span and flipping both representatives. It flips every sign and preserves the answer.

In particular, for $k\ge3$ a nonzero period is possible only for a critical list. Indeed, when every sign flips we have $A=c,\ B=\sum s_i$ and $B$ does not vanish identically.

\Subhead{A shift interchanging acceptance and rejection}

Suppose instead that the answer changes at every point under the shift. Then exactly one of $A+B$ and $A-B$ is zero. Consequently $A$ and $B$ are both nonzero at every point. Write $f_A,f_B$ for the ranks of their sets of directions and $m_A,m_B$ for the numbers of their nonconstant terms. The corollary of §1 applied separately on the two spans gives
\[
          Q=6f-2m\le (6f_A-2m_A)+(6f_B-2m_B)\le20
\]
since $f\le f_A+f_B$ and $m=m_A+m_B$. Thus when $Q\ge22$ and $k\ge3$ any nonzero shift admitting the linear labeling rules of \ChapLink{all}{1}{§3} gives a critical list and an LA labeling.

\Section{spectrum-3}{3}{Affine answers}{Affine answers}

Let $F(z)=[H(z)=0]$ be nonconstant and affine. For a fresh bit $w$ put
\[
              H'(z,w)=H(z)+(-1)^w-(-1)^{w+F(z)} .
\]
This equals $H\ne0$ if $F=0$ and $2(-1)^w\ne0$ if $F=1$. Both new directions involve $w$ and they differ since $F$ is nonconstant. By §1, $6(f+1)-2(m+2)=Q+2\le10$, so $Q\le8$.

If $F$ is a literal of primary $i$, averaging $H$ on the accepting half gives $c+s_i=0$ since every other sign is balanced there. Thus $H'$ has the same nonzero constant term $c$ as $H$. The sharper bound of §1 gives $Q+2\le6$, hence $Q\le4$.

\Section{spectrum-4}{4}{Two useful sensitivity tests}{Two useful sensitivity tests}

If a sign sum with a constant vanishes identically on a section of dimension $j$, independence of characters forces each nonzero direction of the projection to occur at least twice. The directions still span a space of rank $j$, so $m\ge2j$. If the constant is nonzero and no direction has become zero, identical vanishing is impossible.

If $s$ is a sign free over all the others, the test $[R+s=0]$ depends on it at every assignment with $R\ne0$. In particular, suppose that after collecting like terms on a section, a nonzero group is free over the others and the answer is independent of it. Then the sum of all other groups and the constant vanishes identically. Thus removing the zero groups leaves just this one frequency in the spectrum. If the section has dimension $j$, there must be at least $j-1$ zero groups. Giving each such group weight six and the nonzero group weight two, we find that $6j$ minus the total weight is at most four.
\Chapter{prices}{3}{Substitutions in the linear system and labels}{I}{The proof and its ingredients}

We use the \ChapLink{all}{1}{notation of the main theorem}. The following counting rules cover systems with dependent primaries and unread names. They apply to both ordinary circuits and systems with invertible matrices.

\Section{prices-1}{1}{Cost and savings}{Cost and savings}

Choose an origin and linear coordinates on an affine section of dimension $j$. Each restricted sign has the form $\pm\chi_\mu$ for a direction $\mu$ on $\mathbb F_2^j$. The phase may depend on the choice of origin. Since the admissible values of the other bits come from common coordinates, passing to these signs requires only phase changes at the circuit inputs and on the right-hand sides. Group the terms of $H$ by their restricted directions, moving constants into $c$. Give each remaining group weight two if its coefficient is nonzero and six if it is zero. For total weight $W$ write
\[
                       S=6j-W,\qquad \rho=Q-S .
\]
We call $\rho$ the cost of the section and the decrease in $V$ the savings. If the original problem already had groups of weight six, take the difference of the two values of $S$. The gain is the savings minus the cost. Costs add over successive operations. The potential $S$ always satisfies $S\le4j$ because the nonempty groups span a space of dimension $j$. Here and below a zero group is nonempty but its coefficients sum to zero.

When fixing a nonconstant affine bit of direction $q$, start with six. Restriction to the translation space of the hyperplane takes directions modulo $\langle q\rangle$. Each group therefore becomes constant, remains alone or belongs to one pair at this step. Subtract the weight of the group of direction $q$ if present. For each pair of groups differing by $q$ (a collision), adjust the cost by $-2$ if two nonzero contributions merge into a nonzero one, by $+2$ if they cancel, and by $-6$ if at least one contribution was zero. Indeed, two distinct directions coincide on the section exactly when their sum is $q$. For two nonzero contributions one phase of $q$ makes the signs opposite. In the other phase they are equal and add to a single sign of the opposite phase. Thus the average cost over the two phases is at most six. For a direction of weight two it is at most four, and for weight six it is nonpositive. An already constant bit requires no restriction and costs zero.

\textbf{Pair rule.} Given two primaries, we can either fix their sum over $\mathbb F_2$ at cost at most four or fix both at cost at most six. If the sum is known, the first option works. If one primary is constant or belongs to a zero group, first fix it at nonpositive cost and then the other at cost at most four. Otherwise, if both costs for the sum are at least six, both equal six. Choose the phase that cancels the two contributions. Their common direction now has weight six, so we can fix it at nonpositive cost.

\textbf{Eliminating zero groups.} If the directions with nonzero coefficients have rank $h$ and number $m_1$, then $S\le6h-2m_1$. Indeed, zero groups contribute at most their number to the rank. The \ChapLink{spectrum}{2}{spectral lemma} therefore guarantees both acceptance and rejection when $S>10$. We may fix one zero group at nonpositive cost and repeat until none remain. At $S=10$, if an accepting assignment exists, we preserve acceptance by choosing an accepting phase when both costs are zero and the strictly negative cost when the costs differ.

Sometimes we need to make all current zero groups constant at once. Choose uniformly among the possible joint values of their directions in the current projection. The rank of the restrictions is at most the number of these groups, so their disappearance covers the dimension loss. The remaining directions become constant or form groups of equal projections. A singleton retains weight two. Two terms have average weight four because their relative phase takes either value with equal probability. Three or more have weight at most six. Thus the average additional cost is nonpositive. For $S\ge10$ with an accepting assignment we can choose an assignment of nonpositive cost preserving acceptance by the same rule. Indeed, a strictly negative cost gives new potential above ten. If every cost is zero, choose the values at an accepting point. All original zero groups are now constant, and we can eliminate any new ones by successive restrictions.

After projection keep one primary per group, counting the loss of names read separately from gate costs. It is sometimes convenient to postpone identifying distinct names read with the same projection. In particular we may set them all to constants at once and still count every occurrence. Fixing a name read in a zero group saves at least the name itself. If the direction of a zero group is unread and determined by the others, simply delete the group and increase $S$ by six. More generally, if the names read have rank $j$, every unread zero group can be deleted. This preserves rank, circuit equations and answer. Otherwise, for a group independent of the others there is a shift flipping it alone. In particular, with a single equation and a group of two original names, this shift flips only that pair in the original list.

\textbf{Application at equality.} On a proper section with $S\ge16$ of an equality case $V=Q-6$, A in smaller rank ensures that the savings cannot exceed the cost. Indeed, after further restrictions, with final potential $Q'\ge S$ and initial savings $a$, we have
\[
          Q'-6\ \le\ V'\ \le\ Q-6-a .
\]
For $a\ge Q-S$ all inequalities become equalities. Thus once the savings exactly cover the cost, any further strict saving is impossible. Nor can we raise the potential without increasing the circuit cost. This excludes both a surviving read of a zero group and the possibility of deleting such a group. The same conclusion holds for $S\ge12$ if further restrictions exclude the sole exception at $Q=14$. When invoking P or R after further restrictions we also check the threshold $Q'\ge16$ or cite a separate small-case lemma.

\Section{prices-2}{2}{Counting positions}{Counting positions}

In the matrix system $Ay=Nx+\gamma$, each auxiliary occupies at least one row position. Row width counts all positions except the constant. A row of width $w\ge3$ costs $w-2$. We can split it into three-term rows at the same cost by replacing two summands with a new auxiliary and adding a row defining it. Conversely, if an auxiliary occupies exactly two row positions and has no ordinary readers, we may add those rows and delete the name. We call this a merge. Before any repeated terms cancel, the cost is unchanged. The number of rows drops by one. Invertibility is preserved since either row uniquely recovers the deleted name.

Delete unused gates in the ordinary circuit. If both inputs to a gate coincide up to phase, a constant or a literal of the signal replaces the gate. In a minimum circuit two ordinary gates, one a private input to the other, cannot have a common immediate predecessor. A single binary table would replace both gates.

Write $d$ with a subscript for the total number of positions occupied by a symbol in rows or at ordinary ports, including the output. Suppose the linear system has $n_y$ rows and there are $n_g$ ordinary gates. We assume a nonconstant answer and remove unused gates and constants from external ports before counting. The total number of positions is the sum of widths plus $2n_g+1$, or $G+2n_y+n_g+1$. After eliminating auxiliaries of degree one we obtain
\[
   \beta=G-I+1=\sum_{x\ \text{read}}(d_x-1)
                      +\sum_{y}(d_y-2)+\sum_g(d_g-1)\ge0 .
\]
If an additional formal input $p$ is read, include its contribution $d_p-1$ on the right and replace $I$ by $I+1$ on the left.

A normalized system has no repeated names within a row and no auxiliaries of degree one, and all the merges above have been performed. An auxiliary of degree two now occupies one position in the equations and one external port. It is a \textbf{private output}. The remaining auxiliaries have degree at least three, and we call them branching. For primaries and ordinary gates, private means $d=1$.

In a system minimizing $V$ no two rows share a pair of names. Otherwise we can add a separate row for the XOR of that pair, saving two positions at the cost of one gate. The system remains invertible since the new and old solutions determine each other uniquely for every formal input.

If on the admissible domain an auxiliary coincides up to phase with another auxiliary, a constant or a primary, substitute for it and delete one row. Indeed, after substitution the matrix has full column rank by injectivity of the map on unknowns. Delete a row leaving an invertible minor. None of the remaining widths increases, and the resulting solution is the required one on admissible inputs. Here we may use the ordinary nonnegative cost $\max(w-2,0)$ for each remaining row. For a short row, substituting its constant or literal into the other equations does not increase any width. Since all initial widths are at least three, dropping the row saves at least one unit of $G$. The same argument eliminates an ordinary gate coinciding with an earlier signal. Substitution of an unread primary literal may preserve $V$ while reducing $G$. Minimizing $(V,G)$ excludes it, but studying the structure of a given circuit at equality requires a separate justification.

We can incorporate all XORs without AND ancestors into the system by adding rows and variables. Conversely, a private output can be extracted as an ordinary XOR tree with $w-1$ leaves because its column has a single position in the equations. The degrees of its predecessors stay the same.

\Section{prices-3}{3}{Short rows and propagation of marks}{Short rows and propagation of marks}

\textbf{In the matrix.} Temporarily charge formal costs $-1,0$ for widths one and two, respectively. Substituting a constant at a position saves one unit immediately. During normalization we count one unit of debt per auxiliary of degree one. Normalization increases the formal cost by at most the initial debt. The count also allows external ports receiving constants, saving one unit per port. The following rules suffice.

\Point{\textbullet}Deleting an auxiliary of degree one and its sole row of width $w$ saves $w-2$ and discharges the debt. This covers up to $w-1$ new debts. Invertibility follows by expanding along the column with a single position.\par
\Point{\textbullet}Two equal terms in a row cancel, saving two units and creating at most one new debt. We merge two rows through an auxiliary of degree two before canceling such terms, counting repeated positions separately.\par
\Point{\textbullet}A row of width one contains an auxiliary. Deleting the row costs one unit. At degree at least two, substituting its value into at least one other position covers this cost.\par
\Point{\textbullet}A row of width two identifies two distinct names up to phase, at least one of them auxiliary. Delete that auxiliary and the row. If its degree was at least two, the number of positions occupied by the other name does not decrease.\par

All these steps preserve invertibility and never produce a row of width zero. Each step reduces the number of rows or positions. In particular we may assign any set of primaries simultaneously and count one unit saved per occurrence. If some other operation leaves all widths at least two, we can first delete dead rows together with their variables without charging debt. We then normalize as usual.

\textbf{In the external circuit.} Mark the input positions receiving constants. Process the affected gates in topological order. With one constant a gate either passes the other input through up to phase or is blocked and marks all its readers. With two constants we remove the gate and again mark every reader. For a nonconstant answer no mark reaches the output itself. If we remove $g$ gates starting with $a$ marks, then
\[
          g=a+B+\sum_{v\ \text{became constant}}(d_v-1),
\]
where $B$ counts blockings with only one marked input. Indeed, each pass-through consumes one mark, whereas each constant creates $d_v$ marks at the expense of two or one. We count all original ports before pruning dead branches. Further simplifications can only increase the savings. For a constant answer we lose at most one unit for the output port. In particular, if the savings exactly cover the cost without bonuses for blocking or branching, each unmarked port passes through to at least one surviving read unless its loss is expressly allowed in the hypotheses.

\textbf{Direct assignment.} Let $\mathcal I(q)$ denote the support of row $q$ of $A^{-1}$, that is, the unique set of rows whose left-hand sides sum to $q$. For $i\in\mathcal I(q)$ we may set the auxiliary bit $q$ to a constant and delete row $i$ and column $q$. The complementary minor is invertible by the inverse matrix formula. On the section the old solution satisfies the remaining equations. For a nonconstant answer, including external marks but before blocking bonuses, we save at least
\[
                 N(q,i)=d_q+w_i-2+p_i-[q\in i],
\]
where $p_i$ counts the private primaries in the row and $w_i$ is its width. This counts the cost of the deleted row, every occurrence of $q$ outside it and the names lost. In a normalized system such an assignment leaves all widths at least two and all other auxiliaries of degree at least two. Indeed, a private auxiliary output other than $q$ could not have been in the deleted row. Invertibility requires it to occur at least once in the remaining matrix. Every other auxiliary losing a position initially had degree at least three.

We can separately delete the defining row of a private system output that is no longer needed. Any occurrence of $q$ in such a row is counted only once.

\Section{prices-4}{4}{When an ordinary circuit suffices}{When an ordinary circuit suffices}

Suppose the auxiliaries contribute at most four to $\beta$. In a normalized system without repeated pairs we can obtain all needed outputs with an ordinary circuit using no more gates and reading no more names.

Using the determinant expansion choose a nonzero diagonal in $A$. In each row draw arcs to its diagonal auxiliary from the other auxiliaries in the row. Ordering the strongly connected components topologically gives a block triangular matrix with invertible diagonal blocks. Singleton components can be evaluated directly. In a component of $s>1$ vertices each row and column has at least two positions inside the block. Some row has at least three, since otherwise the columns sum to zero. No pair of names repeats, so $\binom{s}{2}\ge s+2$, giving $s\ge4$. Each of these auxiliaries has total degree at least three by normalization. Thus only one such block is possible, of size four and contributing exactly four.

In this case all six pairs occur. One row contains a triple $u_1,u_2,u_3$ and the three pairs connect the fourth name $z$ to each $u_i$. The equations of the block have the form
\[
              z+u_i=t_i\quad (1\le i\le3),\qquad
              u_1+u_2+u_3=t_0 ,
\]
where the $t_i$ are sums of incoming terms with phases. For $i=1,2,3$ each $t_i$ has at least one term. Computing the nonempty sums leaves a budget of $4+[t_0\text{ has summands}]$. When $t_0$ is empty, the three pairwise sums $t_i+t_j$ suffice for $u_1,u_2,u_3$, and $u_1+t_1$ gives $z$ up to phase. Otherwise $z$ is unnecessary outside the block since it already occupies three positions. Five XORs suffice.
\[
     v=t_0+t_3,\quad u_1=v+t_2,\quad u_2=v+t_1,\quad
     v'=t_1+t_2,\quad u_3=v'+t_0 .
\]
Neither the number of names used nor the cost has increased.

At equality in the lower bound the total cost cannot decrease. The transformation preserves the affine values at the AND ports. An LA labeling of the ordinary version gives one of the original system, since at every output of the linear system the label is the change under simultaneous complementation.
\Chapter{small}{4}{Elementary tests and the rank-four exception}{I}{The proof and its ingredients}

Here we need only the \ChapLink{all}{1}{basic definitions}, the \ChapLink{spectrum}{2}{spectral bounds} and the normalization rules for the \ChapLink{prices}{3}{linear system and marks}. For ordinary circuits on independent inputs we sometimes fix two bits and count the distinct resulting functions of the remaining bits. We call them the rows of the table for that pair. If both bits are private and feed the same gate, there are at most two rows. All row counts below refer to independent coordinates. For a symmetric function of $l$ bits, write its values at weights $0,\ldots,l$ in order. The rows for pair weights $0,1,2$ are the three segments of length $l-1$ starting at positions $0,1,2$, respectively. This gives a way to check all the counts below for symmetric functions.

\Section{small-1}{1}{Three bits}{Three bits}

We saw in \hyperlink{section-all-1.2}{Chapter~1,~§1} that testing equality of three bits requires three gates and testing weight two requires four. In either case every pair has the three rows $0,z,\neg z$.

Majority of three independent bits requires four gates. Its three rows are $0,z,1$, so two gates do not suffice. In a three-gate circuit the only repeated read must be of a primary $x$ at a bottom gate. If any AND reads $x$, blocking there removes both reads of that primary and gives an extra saving from marks, even though a function of two essential bits remains. Thus both reads are at XORs. If one is at the output, the bottom XOR receives $x,y$ and flipping $x,y$ would always change the answer, which is false when $x\ne y$. If both precede the output, either both are bottom gates and flipping all three inputs preserves the answer, or successive additions cancel $x$. Both are impossible. Four gates suffice by the formula $(x\land y)\oplus(z\land(x\oplus y))$.

By \hyperlink{section-all-1.2}{Chapter~1,~§1}, a three-gate circuit for equality has two XORs and one AND. The two XORs must both be bottom gates. Indeed, fixing any one input to zero leaves the indicator that both others are zero. Hence the polynomial over $\mathbb F_2$ contains all three quadratic terms. If there were just one bottom gate, the AND would be the second gate by the same argument as in Chapter~1. Multiplying an XOR of two primaries by a literal gives at most two quadratic terms, and the final XOR cannot add a third. Thus two comparisons feed the AND, giving an LA labeling.

\textbf{Corollary.} Four gates on four independent bits, one a control bit, cannot single out two opposite points at one control value and one point at the other. The output phase may be chosen separately on each side. In the first case exactly one gate disappears, the reader of the control bit. It passes its other input through. If it is an XOR, the other setting would also leave just one AND. If it is an AND, the other setting blocks it and removes one of the three remaining gates as well. Again at most one AND remains. This gives degree at most two over $\mathbb F_2$, whereas the indicator of a single point has degree three.

\Section{small-2}{2}{Equality of all signs and its labeling}{Equality of all signs and its labeling}

For $m\ge2$ in the ordinary model the function $[x_1=\cdots=x_m]$ requires $2m-3$ gates. Every optimum has an LA labeling. This includes output complementation and arbitrary choices of primary phases.

\textbf{Two accepting words.} Compare the computations on $0^m$ and $1^m$. Call a signal fixed if it has the same value in the two computations, and changing otherwise. This distinction refers only to these two words. There are $m$ changing primaries and, say, $t$ changing gate outputs. The answer is fixed.

For each of the $N=m+t$ changing signals introduce a bit specifying which computation to follow. Require each fixed signal to keep its common value. What conditions on the new bits ensure that the gates compute the prescribed values?

\Point{\textbullet}With two fixed inputs there is no condition. With one changing input, a changing output copies its choice bit. A fixed output gives no condition.\par
\Point{\textbullet}With two changing inputs an XOR has fixed output and requires equal choices. An AND with fixed output forbids just one of the two unequal choices, giving an implication.\par
\Point{\textbullet}An AND with two changing inputs and changing output gives $z=x\land y$ or $z=x\lor y$ on the choice bits. Indeed, the two input literals are both enabled on the same word.\par

Write $W$ for the total number of positions in these constraints, two per equality or implication and three per AND or OR. At a gate the number of positions plus the number of fixed input ports is at most two, plus one if the output changes. Discard unused gates. Of the $G-t$ fixed gate outputs, all but the answer have a reader. Thus
\[
             W+(G-t-1)\le 2G+t,\qquad W\le G+2t+1 .
\]

\textbf{Counting positions.} Both constant choices satisfy the system. They are the only solutions. Indeed, a solution gives an accepting input, hence a constant word, and all later choices are then forced in order.

Any such system on $N\ge1$ variables has $W\ge 2N-2$. At equality it has $N-1$ equalities. To see this, suppose $N>1$ and $W<2N$. No variable is absent, so some variable occurs once. A lone occurrence in an implication or at an input of an AND or OR is impossible. Starting at the appropriate constant solution we could change that bit alone. Otherwise we can solve for it and delete its constraint. The remaining system still has just the constant solutions and we have removed at least two positions. Induction proves the bound, with equality only if every deletion removes an equality.

Taking $N=m+t$ gives $G\ge2m-3$. Comparing all bits with the first and conjoining the comparisons attains the bound. At equality there are $m+t-1$ equalities. At most $t$ copy an input choice to a gate output. The other equalities each come from an XOR, so there are at most $m-2$ ANDs.

\textbf{Labels.} Suppose an AND sees an input that changes under simultaneous complementation. Take the first such AND. Up to this gate, every signal either stays fixed on every complementary pair or flips on every pair. Let $p$ indicate the blocking value of the changing input. It selects exactly one word of each pair. The product of $p$ and the equality test singles out one word and has degree $m$ over $\mathbb F_2$.

In computing this product we may replace the chosen AND by its blocked value, then spend one AND to multiply the answer by $p$. This uses at most $m-2$ ANDs. A circuit with $k$ ANDs has degree at most $k+1$. Indeed, expand a monomial in reverse gate order, reducing squares to first powers. Each AND can increase the degree by at most one. This contradiction proves that all AND inputs are fixed under complementation. Taking the changes as labels gives LA.

\textbf{Two changing operands.} Suppose fixing $m-h$ inputs of an ordinary circuit leaves the equality test on $h\ge2$ independent bits, up to phases and output complementation. Assume every primary is read and every gate other than the output has a reader. Compare the two equal words on this face. If $G\le m+h-2$, at least $h-1$ XORs have both operands changing between these words.

Indeed, introduce choice bits as above. If $t$ gate outputs change, there are $N=h+t$ choice bits. The two constant choices are the only solutions since every mixed choice of the $h$ free inputs changes the answer. Count one port for each fixed primary and each fixed gate output other than the answer. Thus
\[
             W\le 2G+t-(m-h)-(G-t-1)\le 2N-1 .
\]
The same deletion argument gives at least $N-1$ constraints other than implications. Indeed, while $N>1$ there is a variable occurring only once. Its constraint cannot be an implication, and deleting the variable with its constraint preserves $W<2N$. At most $t$ of these constraints come from changing outputs. The remaining $h-1$ or more come from XORs with two changing operands.

\Section{small-3}{3}{Five directions summing to zero}{Five directions summing to zero}

Suppose five distinct directions span a space of dimension four and sum to zero. All five names are available, including a possible name with zero coefficient. We prove the following claims.

\Point{1.}If all coefficients are nonzero and $V\le9$, then $c$ equals the product of all five signs and the only accepting point is the one where all signs equal $c$. In this case $V\ge7$.\par
\Point{2.}If one coefficient is zero, then $V\ge8$, and for $c\ne0$ we even have $V\ge9$.\par

As we show below, at least four names must be read in every case we seek to exclude. For $V\le9$ we then have $\beta\le2$. By normalization an ordinary circuit suffices. To apply the argument to a system we minimize $(V,G)$ among the admissible circuits. The lower bound on the number of names read comes from periods and is independent of the model.

\textbf{Five terms.} Multiplying the entire sum by $-1$ if necessary, arrange that the product of the signs is $1$. The number of minus signs is even. For $c=1,-1,0$ the accepting layers have weights $0,2,4$, respectively. There is no nontrivial period. The weight-four layer has odd size, and flipping two or four bits moves some weight-two word out of its layer. Hence $I\ge4$, or a nonzero shift would fix every bit read. Counting positions gives $V\ge2I-1\ge7$. For the layers of weights two and four suppose $V\le9$.

With $I=4$ we obtain the weights $\{1,2\}$ or $\{3,4\}$ on four independent bits. Setting any bit to one leaves majority or its complement. Since $G\le5$, every primary is private. Every pair has at least three rows, a contradiction.

With $I=5$ the circuit is a tree reading each bit once. If a primary feeds the output directly, both settings give nonconstant functions and the output is an XOR. This primary equals the parity of the other four. Thus the four-leaf subtree tests weights $\{2,3\}$ or $\{1,4\}$ up to complementation. Again every pair has at least three rows.

In a split into two and three leaves any assignment on two leaves is compatible with every assignment of the same parity on three. First consider even weights on both sides, namely $0,2$. Testing total weight two requires an XOR of the subtree outputs up to phases, and weight four requires an AND. For odd weights the first part has weight one. Thus for the weight-two test the three-bit subtree distinguishes $0$ from $2$ and $1$ from $3$, and its value is determined by weight. This gives majority or equality up to phase. For the weight-four test the root AND needs the same enabling input at both accepting weights of that subtree. The subtree therefore separates weights $2,3$ from the others, giving majority up to phase. Neither function can be computed with two gates.

\textbf{Four terms.} Denote the four corresponding independent bits by $x,y,z,w$ and the additional bit by $p=x\oplus y\oplus z\oplus w$ up to phase. For $c\ne0$ normalize to the test for weights $\{0,3\}$ by complementing all inputs if necessary. Five points are accepted, so $I\ge4$. Then $V\le8$ requires $I=4,\ G\le4$. In the original basis setting any bit to one leaves the weight-two test. In the only other basis up to permutation, the condition is
\[
          [p=0,\ x=y=z=0]\ \lor\ [p=1,\ x+y+z\ge2],
\]
where the last addition is over the integers. Setting $p=1$ or $x=0$ leaves majority or equality. Thus in every case all primaries are private. But every pair gives at least three rows. In the second basis it suffices to take the values $00,01,11$ for the pair $x,y$ and $00,01,10$ for the pair $p,x$.

For $c=0$ the test is for weight two on four bits. The only nonzero period flips all four and preserves only $p$ among the available bits. Hence $I\ge4$, and $V\le7$ would give $I=4,G=3$. In the original basis each pair has three rows. In the other basis $p=0$ leaves the complement of equality of three independent bits with only two gates. This is impossible.

\Section{small-4}{4}{All cases of rank four with five signs}{All cases of rank four with five signs}

Suppose $f=4,m=5$ and all five terms are nonzero, so $Q=14$. For $V\le8$ precisely the following cases are possible.

\Point{\textbullet}The unique relation has length five and $c$ equals the product of all five signs. The test singles out one point and $V\ge7$.\par
\Point{\textbullet}There is a direct triple of product $\pi$ and two independent signs, with $c+\pi=0$. We have $V=8$. In the circuit itself two members of the triple are read privately by the same AND, detecting up to phase that both equal $\pi$. The third is unread.\par

Indeed, $k=3$, so the period lemma gives read rank four. The condition $Q>10$ rules out a constant answer, and a period flipping all signs fixes no read. Counting positions gives $I=4,\ G\le4,\ \beta\le1$. The equations contain no cycles. Even for a circuit that is initially unnormalized we can first minimize the cost when proving weak inequalities. At equality in the lower bound no deletion can reduce $V$. Expanding the equations into XORs preserves the property of two primaries directly feeding an AND.

Section~3 handled length five. For length four we read the outside sign and three names of the quadruple. With negative product the quadruple contributes, up to phase, the majority of the three signs read. Indeed, for a positive majority the quadruple has three plus signs and one minus, and conversely for a negative majority. A suitable phase of the outside sign leaves majority itself up to phase, but at most three gates remain. With positive product the quadruple contributes a nonzero value precisely at the two opposite points of equality, with different signs there. For $c=0$ the test singles out two opposite points of the four-dimensional cube, requiring five gates by §2. For $c\ne0$ the two settings of the outside bit give the complement of equality of three bits and a single point. The corollary of §1 applies.

Suppose the relation has length three and $a,b$ are the names read from the triple. Setting $s_a=\pi$ gives the triple sum $\pi-s_b$. Thus $c+\pi=0$ by §1, $G=4$, and $a$ is read only once. The same holds for $b$. Write $u,v$ for the signs outside the triple. At $s_a=s_b=\pi$ we require $u=v=-\pi$, and otherwise $u=v=\pi$. The entire problem is equality of three bits with the indicator $[s_a=s_b=\pi]$ substituted for the first bit up to phase. Its degree over $\mathbb F_2$ is three. Indeed, equality of three bits contains the products of the first argument with each of the others. So at least one of the reads of $a,b$ is at an AND. Otherwise setting $s_a=\pi$ would remove one XOR and the original circuit would have just one AND by §1. This AND with primary $a$ or $b$ must disappear also when the other primary is assigned, since the remaining three-gate circuit has no primary directly feeding an AND. Only one gate disappears, so both primaries feed it. The function being tested determines the pair it detects. Both cases are attainable by testing for a single point on four names read and by the three-gate equality test with one substitution, respectively.

\Section{small-5}{5}{Six signs with positive product}{Six signs with positive product}

Suppose six directions of rank five have a unique relation involving all six and the product of the signs is $1$. For $c=0$ the only accepting words are the two constant ones. Then $V\ge12$.

The read rank is at least five. If $V\le11$, then $\beta\le2$ and ordinary circuits suffice. Reading five names already requires seven gates by §2. With six names read the circuit is a tree reading each input once. Consider the split at its root.

\Point{\textbullet}For two and four leaves restrict to even weights on both sides. The four-leaf side must distinguish all zeros, all ones and a mixed assignment. One bit cannot do this.\par
\Point{\textbullet}For three leaves on each side, even weights on both sides require detecting only the joint all-zero word and odd weights only the joint all-one word. Both subtrees are essential in each situation, so the root has exactly one accepting input pair. Each subtree therefore tests equality of three bits up to phase. Two gates do not suffice.\par
\Point{\textbullet}For one and five leaves the answer is nonconstant at both phases of the first bit. Hence the root is an XOR. The five-leaf subtree must give parity with its value reversed at the two constant words, up to phase. Every pair has at least three rows, which is impossible.\par
\Chapter{network}{5}{Assigning signals in a reversible system}{I}{The proof and its ingredients}

Consider any part of a computation consisting of an invertible system $Ay=Nx+\gamma$, all the primaries it uses, and the primaries feeding outgoing ports directly. At each such port we must preserve the corresponding bit on a chosen affine section, up to a known phase. We may mark some ports by specifying constants on them. We need not mark every constant. Thus the task is to compute a set of outputs. For each mark we must specify a value, and for all other ports we must supply a computation valid on the \textbf{entire} resulting section. Here we need no properties of the rest of the circuit. The marks have yet to propagate through ordinary gates. The current sign list may contain zero groups in the sense of the \ChapLink{prices}{3}{counting rules}.

Here the cost of the linear system is the sum of the row costs and the number of primary names used. A name with an outgoing port counts as used. In successive assignments we may keep distinct primaries with identical projections until we explicitly identify them. We always compute the potential $S$ from the actual groups of signs. Put
\[
     F=\text{savings in the linear system}+
             \text{number of marked ports}-\text{cost of the section}.
\]
Count each mark once. Further operations leave already marked ports alone. For a step of codimension $l$ and cost $\sigma$ within the preceding section, write
\[
                 z_*=\max(0,2l-\sigma/2),\qquad Z=\sum z_* .
\]
Assigning one form or applying the pair rule counts as one step, even when the latter fixes both signs. For a single assignment at cost $\sigma\le4$, the discount $4-\sigma$ is at least $z_*$ and is strictly larger for positive $z_*$. For an arbitrary form at cost $\sigma\le6$ the same holds with six in place of four. In particular, fixing a primary with $d$ positions in the cheaper phase gives $F\ge d-3+z_*$. A bit already constant requires no further equation. The bound for a primary follows by removing the name and all $d$ positions, which may include outgoing ports. Rows of width one have formal cost $-1$ before normalization, as in §3 of the counting rules.

\Section{network-1}{1}{Two outgoing ports}{Two outgoing ports}

\textbf{Lemma.} Suppose a signal has at least two outgoing ports. There is a section on which the signal is constant and a computation of the required outputs on that section. All outgoing ports of the chosen signal are marked, and
\[
                                F\ge-1+Z .
\]

Each recursive call uses strictly fewer equations. We will need the structure of the algorithm itself. In this single-assignment algorithm we may choose the phase of the requested signal. All internal requests have at least two ports.

We induct on the number of rows. Start with a system without auxiliaries of degree one, counting their outgoing ports. For the initial system with widths at least three, deleting dead variables achieves this. Recursive calls also allow short rows as long as there is no debt. Normalize as in §3 on counting positions. This can only improve $F$, and the number of equations does not increase. The requested ports survive or become marked. If the signal becomes a primary, fix it with $d\ge2$ and the desired bound follows. If it is known to be constant, simply mark its ports and optionally remove any computation that becomes unnecessary. The rows are already normalized, so when external ports disappear we can delete dead variables immediately without increasing the cost. If normalization has already marked the requested ports, again nothing more is needed. Otherwise let the signal be an auxiliary $D$ with $d_D\ge3$. If there is an $i\in\mathcal I(D)$ with $N(D,i)\ge5$, apply direct assignment using this row in a phase costing at most six. This gives the required bound.

In the remaining cases we make a joint assignment in the rows $\mathcal I(D)$. For later applications we first describe this operation for arbitrary degree of $D$ and arbitrary row widths, assuming the induction hypothesis for smaller systems.

\Section{network-2}{2}{Joint assignment}{Joint assignment}

Let $I=\mathcal I(D)$ and $r=|I|$. The number of occurrences of $D$ in these rows is odd. Let $h$ count the other auxiliaries occurring in $I$, and let $2h+2u$ be their total number of positions in these rows. Each multiplicity is positive and even because the left-hand sides sum to $D$. In a normalized system each of these $h$ names has total degree at least three, since otherwise its two or more occurrences in the equations would already have led to its elimination by merging. Rank gives $h\ge r-1$. Write
\[
       b=h-r+1,\qquad
       s=\sum_{i\in I}\big(\text{number of primary positions in }i+p_i\big).
\]
Here $p_i$ is the number of private primaries in that row.

Expanding the determinant along rows $I$, choose a set $X$ of $r$ columns for which both the minor on rows $I$ and the complementary minor on the remaining columns are invertible. Necessarily $D\in X$, since otherwise the rows of the first minor sum to zero. Call the other $b$ auxiliaries from rows $I$ boundary auxiliaries. We will need to assign them, but for now they remain in the equations. Denote the second minor by $A_0$.

\textbf{Temporary ports.} Delete rows $I$, provisionally setting $X$ to zero elsewhere. Mark their outgoing ports. For each occurrence in $I$ of a name outside $X$ introduce a temporary outgoing port. This preserves the degrees of all names outside $X$, though some rows may become short. First fix the primaries at temporary ports one by one, before normalizing $A_0$. Choose any order. The formal cost of any short rows is valid. There is no debt before normalization, since for names outside $X$ ports replace all positions lost with those rows, and substituting primaries preserves auxiliary degrees. Section~3 also gives a variant in which it suffices to assign the sum of two primaries in the same row.

Now normalize the remaining system. Each boundary signal has at least two temporary ports. Request their assignment one signal at a time. Induction applies because we have already removed at least one row and normalization adds none. After each call every remaining request either retains its two or more ports or has already received a constant. If several requests have come to refer to the same name, one call suffices. When assigning a name we mark all its ports together.

\textbf{Why the original equations hold.} Let $Y$ comprise all unknowns outside $X$. For an arbitrary value $\xi$ of $X$ the remaining equations have solution
\[
           Y(\xi,x)=Y(0,x)+A_0^{-1}A_{\bar I,X}\xi .
\]
On the chosen section the primary values and coordinates of $Y(0,x)$ entering rows $I$ are known constants. For terms in the same row it suffices to know their sum. Substitution into these rows gives a system for $\xi$ with matrix
\[
     A_{I,X} + A_{I,\bar X} A_0^{-1} A_{\bar I,X} .
\]
This is the invertible Schur complement of $A_0$. A kernel vector together with the change $A_0^{-1} A_{\bar I,X}\xi$ would give a kernel vector of the full matrix $A$. Thus $\xi$ is constant throughout the section. Correct the values on the marked ports of $X$ and adjust phases at the ports of the other variables. The marks remain valid. A nested call always returns constants for the system it received, with zero provisionally assigned to the variables deleted by outer calls. Starting with the last call, we can therefore correct the constants successively at temporary ports and then at actual ports. This recovery places no conditions on the phases left unchosen. In particular the solution needs no acyclic evaluation order.

\textbf{Count.} Let $L$ count the temporary ports. Deleting the rows and substituting for $X$, including their constant ports, gives
\[
   \sum_{v\in X}d_v+\sum_{i\in I}
      \big(w_i-2-\#\{\text{positions from }X\text{ in } i\}\big)
         =\sum_{v\in X}(d_v-2)+L .
\]
Subtract one unit for every temporary port, since later steps count its mark and the original system had no such port. The initial contribution is therefore
\[
                  \sum_{v\in X}(d_v-2)\ge r+d_D-3 .
\]
Each private primary costs at most two units and each other primary at most one, with the corresponding $z_*$ added to the gain. A repeated primary in $I$ gives at least one unit of slack since it is assigned only once. The boundary costs at most $b$ with all the $z_*$ from boundary assignments added to the gain. Thus choosing cheap phases gives
\[
                   F\ge r+d_D-3-s-b+Z .                       \tag{1}
\]
The bound holds for every admissible choice of $X$. In particular, extra units from degrees above three in columns of $X$ other than $D$ and from combining boundary requests improve it.

\Section{network-3}{3}{Completing the induction for two ports}{Completing the induction for two ports}

Suppose all $N(D,i)\le4$ in §1. If $d_D\ge4$, then $d_D=4$ and all rows of $I$ contain $D$, have width three and satisfy $p_i=0$. By odd parity and the two external ports there is just one such row, containing two primaries. Formula~(1) gives $F\ge Z$.

If $d_D=3$, the equations contain $D$ just once, in row $i_0\in I$, and $w_{i_0}+p_{i_0}\le4$. The other rows of $I$ have width three and $p_i=0$. Thus
\[
     s+2h+2u\le3r,\qquad
     s\le r+2-2b-2u,\qquad
     F\ge-2+b+2u+Z .
\]
This suffices if $b+2u\ge1$. In the remaining cases a single repeated primary, one extra unit of degree for a member of $X$ other than $D$, or strict inequality in the bound on $s$ also suffices.

Suppose $b=u=0,\ s=r+2$ and all primaries in $I$ are distinct. Connect two rows by an edge for each shared auxiliary name other than $D$. There are $r-1$ edges in total and the graph is connected. Otherwise summing the rows of a component without $D$ would give a zero row on the left side of the matrix system. Hence the graph is a tree. For $r>1$ choose a leaf without $D$. It contains two nonprivate primaries. For $r=1$ and width four take any two of the three primaries. For $r=1$ and width three take both primaries, one of which is private because $s=3$.

\textbf{One pair in place of two restrictions.} As the very first operation apply the pair rule of §1 on counting to the chosen primaries. If they merge, only their sum is needed in their row. Outside it identify the primaries with the appropriate phase. This preserves invertibility of $A_0$, and repeated terms on the right may remain until normalization. Omit the two corresponding temporary ports and do not subtract their two marks. Counting the primary lost and the cost $\sigma\le4$ gives $2+1-\sigma\ge-1+z_*$. Compared with two charges of one unit each, this already gives the needed improvement of one, or even two if one primary is private.

Fixing both for $\sigma\le6$ gives two names and at least four positions if neither is private, or three if one is private. We obtain $6-\sigma$ in place of $-2$ or $5-\sigma$ in place of $-3$. In both cases the improvement is at least $1+z_*$ since $z_*=\max(0,2l-\sigma/2)$ and $l\le2$. Equality for positive $z_*$ is possible only for $l=2,\sigma=6$. Assign the other primaries individually. This proves the lemma.

\textbf{Structure of the recursion at equality.} For $F=-1$ and $Z=0$, joint assignment has at most one boundary call at each level, since $b\ge2$ would give slack. If $b=1$, this call assigns only individual primaries and one boundary signal on fewer rows. If $b=0$, the recursion ends. Thus in the entire request, apart from ordinary primary restrictions, at most one of the following two operations can occur.

\Point{\textbullet}Direct deletion of a row with $N(D,i)=5$ at cost six.\par
\Point{\textbullet}One merge in the last call, in a row with two nonprivate primaries.\par

Neither operation need occur. Indeed, assigning two names at cost six would give $Z>0$, and at lower cost the full discount would give a strict gain. This also excludes deletion with $N>5$ or at cost below six.

\Section{network-4}{4}{Prescribing a phase and giving up a port}{Prescribing a phase and giving up a port}

Formula~(1) also applies to the first joint assignment of an arbitrary auxiliary $D$ regardless of its degree and number of external ports. Only boundary requests in the remaining system require two ports.

If $D$ is nonconstant and we need a prescribed phase, choose it at the first direct assignment of a primary that makes $D$ constant. Such a step exists since $D$ is determined by the sum of the primaries in rows $I$. Immediately before that step the form is nonconstant and agrees up to phase with the primary being assigned, which determines the required choice. If this costs more than four, take the opposite phase at cost at most two. We save at least two units, and the discount strictly exceeds the corresponding term of $Z$. The same check applies after a preliminary pair operation provided that operation has yet to make $D$ constant.

Suppose now that we can leave one port unrestored throughout the hyperplane of the phase obtained. If it belongs neither to the primaries assigned in $I$ nor to the members of $X$, we can drop it before normalizing the remainder, provided we did not count the external position as marked and its auxiliary retains at least two positions. A boundary name still has two temporary ports and must occur in the matrix $A_0$ by invertibility. The request therefore remains valid. For a primary outside $I$ one remaining position suffices, and losing the last saves the name as well. In every case we must check separately that the subsequent computation can dispense with the port.

\Section{network-5}{5}{Costs of all prefixes}{Costs of all prefixes}

Start with the original list of distinct nonzero directions with nonzero coefficients. Suppose we assign primaries $x\in T_0$ in some order and after every prefix, for every admissible choice of phases, both costs of the next assignment are four. Then the directions of $T_0$ are independent. For any sum of the directions of at least three distinct members, the number of collisions is even and all pairs lie outside $T_0$.

Indeed, a dependence would make one assignment cost zero, so all phases are available. No direction with zero contribution is ever fixed or involved in a merge, since otherwise the average cost would be less than four. When two nonzero contributions merge we can choose the phase to make them cancel. Subsequent projections of directions are independent of phases. Thus such a group never merges again or becomes constant. Only names in $T_0$ project to zero, and every remaining group consists of one or two terms.

The final total weight of the groups is constant. A singleton contributes one to half this weight. A pair $i,j$ contributes $2-s_i s_j$, namely one if it survives and three if it cancels. On the phase cube of $T_0$ each such product is a character up to phase, determined by the sum of the two directions. By linear independence of characters over $\mathbb Q$, for each nonzero sum in the span of $T_0$ the pairs are equally split between the two phases. Every pair with such a sum and one endpoint in $T_0$ lies entirely in $T_0$, since these are the only names projecting to zero. By independence the sum of two of them cannot equal a sum of three or more.
\clearpage\pdfbookmark[0]{II. Base cases and the start of the induction}{part-II}
\Chapter{lower}{6}{Lower bound A in the joint induction}{II}{Base cases and the start of the induction}

We prove the following assertion in the \ChapLink{all}{1}{model with a reversible linear system}.

\textbf{A.} If at least one assignment is accepted, then $V\ge Q-6$. The only possible exception has $f=4,m=5$, the five directions sum to zero and exactly one point is accepted. In that case $V\ge Q-7$.

This is the first field of the induction in \ChapLink{all}{1}{§3}. At rank $f$ we use A and P only below $f$, and P only at equality with potential at least sixteen. In particular neither Symmetry nor a port assertion at the current rank is required.

\Section{lower-1}{1}{Descent and a read with a collision}{Descent and a read with a collision}

Suppose there is a violation and choose the lexicographically least $(V,G)$ for the given list. We use the \ChapLink{prices}{3}{cost and normalization rules} and the \ChapLink{spectrum}{2}{spectral bounds}. Section~4 of the \ChapLink{small}{4}{small-case bound} excludes a violation in the original exception. We have $V\le Q-7$. An accepting point and independence of characters give a nonconstant answer, since already $Q\ge7$. The answer cannot be a primary literal. Thus $I\ge2,\ V\ge3,\ Q\ge10$.

Call a proper section paid for if the savings in passing to it reach its cost $Q-S$. Suppose $S\ge10$ and the section contains an accepting point. Fix the zero groups at nonpositive cost while preserving acceptance. Applying A in smaller rank to the resulting problem shows that the savings can cover the cost only under the following conditions.
\[
          V=Q-7,\qquad S=14,\qquad V'=7 .
\]
Indeed, writing $Q'\ge S$ for the final potential and $V'$ for the final cost, we have
\[
          Q'-7\le V'\le V-(Q-S)\le S-7 .
\]
Equality in the left inequality is possible only in the rank-four exception. Further restrictions can neither save anything extra nor raise the potential. For $S>10$ both acceptance and rejection are automatic.

Recall the rule for deleting a pair. If two unread signs cancel on a one-bit section, either the other directions determine their common direction or there is a shift along the section flipping just the pair. In the latter case the shift would be a period on the parallel half where the pair contributes one nonzero term. This is impossible if that half has an accepting point. It is also impossible if its potential exceeds four, even without assuming acceptance, by §4 of the \ChapLink{spectrum}{2}{sensitivity test}. Thus in all these cases we can delete the group and recover six units. Once full read rank is established, it alone will imply this for a completely unread pair when one bit is fixed.

\textbf{Preliminary observation.} Suppose $Q\ge14$ and fixing a name $x$ that is read produces coincident pairs. There are only two possibilities.

\Point{1.}One phase costs two, there is exactly one pair, it survives and $Q=16$.\par
\Point{2.}Both phases cost four, $Q=18$, and fixing a member of a canceling pair that is read must lead to the exception.\par

Indeed, if the costs differ we may choose a phase costing at most two, while losing the name and at least one position. A cost below two is already impossible. At cost two we reach the exception and there is no canceling pair. Deleting such a pair or fixing it further and losing a name read would give slack. The other half has potential $Q-6>4$, as needed for the deletion rule. Thus the surviving pair is unique. If both costs are four, there is a canceling pair on each half. Take a half with an accepting point. Deleting the pair gives a strict improvement. Fixing a member that is read at nonpositive cost gives at least four deletions, namely two names and at least two positions. We may make the assignments in the circuit simultaneously. Only the second case remains.

\Section{lower-2}{2}{Read rank in a putative violation of A}{Read rank in a putative violation of A}

First exclude a proper section with acceptance and nonpositive cost, allowing the deletion of zero groups in computing this cost. Otherwise $S\ge Q$ means the section is automatically paid for. We can retain all original computations, identifying coincident signs and keeping one primary name in each zero group until we fix it. By §1 the only possibility is $Q=14,\ V=7$ with the exception reached. On the final section four independent bits are read, and the transition has lost no name. The original answer therefore also singles out a unique assignment to these four bits, since every assignment to them was attainable under the restriction.

At $Q=14$ the preliminary observation excludes every name read from every triangle. Set any of the four to its rejecting value, the opposite of its coordinate in the unique accepting word on the bits read. This leaves $Q'=10$ without acceptance. Hence the remaining constant term is zero and there is a shift flipping all remaining signs. In particular, originally $c\ne0$, and any triple of directions summing to zero would have to contain the name just fixed. Indeed, a surviving triple cannot have all its signs flipped. Since a triangle containing a name read has already been excluded, there are no triangles at all. Take a direction $\lambda$ outside the span of the names read. It exists since $f>4$. Its coefficient in $H^2$ is twice the product of $c$ and the signed coefficient of $\chi_\lambda$, hence nonzero. Yet $1-H^2$ depends only on the four bits read, a contradiction.

Let $K$ be the common kernel of the directions read. Every shift in $K$ preserves the answer. Consider an arbitrary period, possibly outside $K$. If it acts differently on two unread directions $a,b$, then both halves defined by $q=a+b$ have accepting points. Their costs are
\[
                6-2[q\in T]\ \pm\ 2\sigma,\qquad
       \sigma=\sum_{\{i,j\}:\,\lambda_i+\lambda_j=q} a_i a_j ,
\]
where $s_i=a_i\chi_{\lambda_i}$ and the sum is over the integers. For $q\notin T$ we have $3\mid\sigma$ since periodicity makes the coefficient of $\chi_q$ in $H^2$ vanish. If $q\notin T$, positivity of both costs implies $\sigma=0$. If $q\in T$, it gives $|\sigma|\le1$. Either way both costs are at most six. On the half where $a,b$ cancel, deleting the pair gives the forbidden nonpositive cost. Thus every period flips either all or none of the unread signs. In particular, every nonzero shift in $K$ flips all unread signs.

If $K\ne0$, its dimension is therefore one. The period lemma and the position count give
\[
        2f-3\le 2I-1\le V\le Q-7\le 2f-3 .
\]
Thus $I=f-1$, every read is unique, $c=0$, and there is also a shift flipping all signs. On the $I$ independent bits read we have an ordinary formula. Indeed $\beta=0$, so after merging rows the equations expand into an XOR tree before each output. Let $A_0$ be the sum of the signs read and $B_0$ the sum of the rest. Then $A_0B_0=0$ identically and acceptance requires $A_0=B_0=0$. For $I=2$ both assignments with $A_0=0$ are accepted by symmetry, so $B_0$ vanishes identically, contradicting independence of characters.

For $I\ge3$ no period flips a nonempty proper subset of the bits read. Indeed, for such a period we can also require all unread signs to stay fixed by adding a shift from $K$ if necessary. In the product of the fixed and changing parts of $H$, consider the sum of the directions of a fixed sign and a changing sign, both read. Independence of the bits read makes the contribution of this pair unique, since the shift in $K$ separates mixed pairs. This gives a nonzero coefficient in a product that vanishes identically.

A bottom XOR in the formula would give such a period on a pair. A bottom AND is also impossible. At every accepting assignment, flipping a single bit read must change the answer because $A_0=0$ is required. Thus both inputs of the bottom AND would have to be enabling at two opposite accepting assignments. This contradiction proves full rank.

\Section{lower-3}{3}{There are no triangles}{There are no triangles}

We now have
\[
      4f\ge Q\ge 2f+6,\qquad
      \beta\le2k-6-2(I-f).
\]
For $f=3$ we would have three independent bits and at most two gates, which is impossible. At $Q=14$ only $f=4,m=5$ is possible, handled in §4 of the \ChapLink{small}{4}{small cases}. Hence $Q\ge16,\ k\ge3$ and a nonzero period can only flip all signs.

We rule out the two situations of §1. At $Q=16$ with a cheap phase costing two there is exactly one pair. Thus on the other phase the same five directions summing to zero remain, but one sign coefficient is now zero. Indeed, the cheap phase has no zero groups and reaches the exception. On the other phase too we save two units, leaving $V'\le7$, contrary to §3 of the \ChapLink{small}{4}{five-direction lemma}.

At $Q=18$ with both costs four we have $V=11$ and $f\le I\le6$. Both sides have accepting points, since fixing $x$ gives $S=14$. Then assigning a member of a zero pair that is read imposes a second independent equation. Two equations before reaching the exception already require $f\ge6$. Thus $f=6,m=9$ and no further equation is needed. The eight directions still nonconstant after the first equation give equal numbers of surviving and zero pairs, with at least five distinct directions in the projection. So there are exactly two coincident pairs. A member of the zero pair is read, since otherwise we could delete the pair. Assign this member. The cheap phase must reach the exception. The five remaining terms must have five distinct nonzero directions after the second restriction. Thus it produces neither merges nor additional constants, and its two phases play equal roles. On both we have $V'\le7$, so the product of the five remaining signs equals the same constant $c+s_x$. Hence the five directions already sum to zero on the first hyperplane. But changing the value of $x$ preserves the four singleton directions in this list of five and replaces the fifth direction of one coincident pair with that of the other. The two sums cannot both be zero.

Thus no triangle contains a name that is read. If there is a completely unread triple $a,b,h$, assign $a$ so that $b,h$ cancel. All coincident pairs also consist of unread names. Delete the zero groups, since the projections of the names read already have full rank. The cost of fixing $a$ after deleting the pair $b,h$ is at most $4+2-6=0$, and each additional coincidence only lowers it. This is a contradiction.

\Section{lower-4}{4}{Why primaries cannot be read more than once}{Why primaries cannot be read more than once}

Fixing any primary $x$ that is read now costs exactly four. We first show that neither phase can save four. Otherwise $Q=18$ and the exception arises immediately after the assignment, so $f=5,m=6$. On the other phase $V'\le9$ with the same five directions. In fact, even without saving four, when $f=5,m=6$ both phases give $V'\le9$. If the five projected directions sum to zero, both phases require
\[
                          c+s_x=\prod_{i\ne x}s_i
\]
by the \ChapLink{small}{4}{five-direction lemma}. Both values on the left are nonzero only if $c=0$. Then the original six signs have product $1$, and §5 of that lemma gives $V\ge12$, a contradiction.

Since four deletions are impossible, a primary has at most two reads. If there are two, both are in rows or XORs, since blocking an AND would give an extra mark. Nor can a primary feed an AND with a private partner. Blocking would remove the name, the AND and a gate following it, together with the partner's name, the private gate itself or the row defining the private output of the system.

Suppose $x$ is read twice. Fixing it saves three units on each side, so we reach equality at potential $Q-4$. Indeed, the remaining cost is at most $(Q-7)-3=(Q-4)-6$, and we ruled out the exception at $Q-4=14$ at the start of this section. By A in smaller rank all bounds are therefore tight. For $Q=16$ we get $f=4$ from $I\ge f$ and $\beta\ge1$. On the four-bit cube one phase of $x$ leaves a noncritical three-bit problem, for which the three remaining gates do not suffice. For $Q=18$ we likewise get $f=5$, and each side leaves a direct triple with two free signs by §4 of the small cases. For $Q\ge20$ we can apply P in smaller rank on both sides.

\textbf{The count used in Lean.} For $Q=20$ and $f=6$ each section has rank five, seven signs and price ten. By \hyperlink{section-three-1.2}{Chapter~10,~§1} it accepts at most ten points. The two sections together therefore accept at most twenty of the sixty-four points. This rules out a translation interchanging acceptance and rejection, which would require exactly thirty-two. This is the last step of the index-four argument for A in Lean. It uses only the rank-five case in smaller dimension.

The graphs after substitution are identical up to phases. In the matrix the rows containing $x$ have simply lost one position, and two-term rows are contracted. Two such rows are disjoint because they could not have shared a pair before substitution. All other simplifications giving a saving are forbidden. In the external graph only the XOR readers of $x$ have been bypassed. In particular we may apply P to the same graph on both sides.

The projected directions are identical. Each triple of the projection comes from three original directions summing to $x$ and its product changes when $s_x$ changes. The identity
\[
                         c+s_x+\sum_\nu\pi_\nu=0
\]
on both sides implies $c=0$ and the existence of at least one such triple. Suppose its members $a,b$ feed a common AND $K$ privately and $h$ is unread. The name $h$ was unread before as well, since otherwise we would have saved another unit.

\textbf{Two phase changes.} Before fixing $x$ both arguments of $K$ came through private XORs, respectively $a+x$ and $b+x$ up to phase. Indeed, each port must change phase when $x$ changes, since $K$ detects the pair $s_a=s_b=\pi_\nu$. Each requires at least one of the two removed positions of $x$. We compare phases relative to the actual signs $s_a,s_b$ before restriction. Whatever origin we choose in the projection, a direct primary input retains its phase relative to its sign. In the ordinary circuit a phase change requires an XOR passing the primary through. In the matrix a primary can reach an auxiliary port directly only by contracting a row containing this primary and auxiliary, here a former three-term row with $x$. Substitution in a wider row or identification of two auxiliaries cannot give a direct primary input. One pass-through cannot supply two distinct names. Thus both positions are used. The names $a,b$ and both pass-throughs were already private before substitution, since none of their other positions could have disappeared.

Put $W=T\setminus\{a,b,h\}$. The rank of $W$ is $f-2$, since $x$ remains in it and fixing $x$ splits off a direct triple of rank two. Over each assignment to $W$ we can choose both signs $s_a,s_b$ equal to the product of the triple, so that all three signs are equal and contribute zero. Replacing $K$ by the corresponding constant gives $[\sum W=0]$. Although $x\in W$, it is no longer read once both XORs are removed. Thus we lose three names $x,a,b$, both XORs and $K$. We also lose at least one reader of $K$, since $Q_W=Q-6\ge12$ and the answer is nonconstant. Seven deletions at cost six contradict A in smaller rank even allowing for the exception.

\Section{lower-5}{5}{All primaries read are private}{All primaries read are private}

No row contains two primaries $x,y$. Otherwise assigning their sum can remove both names and two positions. At width at least four it suffices to substitute this sum. At width three remove the XOR and mark at least one of its reads. For this count we need only consider phases with a nonconstant answer.

Indeed, if the phase $s_x=s_y$ costs at most two, then $S\ge14$ and we already have a contradiction. Otherwise the phase $s_x=-s_y$ costs at most eight. We can delete the common direction of the pair. If we could not, there would be a shift flipping only $x,y$ and hence leaving the computation unchanged, contrary to the period lemma. After deletion the cost is at most two, so this phase too gives a nonconstant answer and a strict improvement. The same argument applies to an ordinary XOR on two primaries.

For $\beta\le4$ an ordinary circuit suffices by the \ChapLink{prices}{3}{analysis of a cyclic component}. The conversion cannot reduce $V$ or $(V,G)$, so by §4 all primaries read in the ordinary circuit are private as well. But then there can be no bottom gate. We just ruled out an XOR, and an AND would have a primary with a private partner. Henceforth $\beta\ge5$, giving $2f+11\le Q\le4f$ and $Q\ge24$.

Incorporate all pure XORs into the equations and take a first AND. A nonlinear gate exists by the \ChapLink{spectrum}{2}{spectral lemma on affine answers}. No auxiliary argument $q$ coincides with a constant or literal, by minimality of $(V,G)$. Up to phase its value is the sum of all primary positions in the rows of the support $\mathcal I(q)$. Thus at least two rows there contain primaries. Each satisfies $w_i+p_i\ge4$ because all primaries are private.

If $q$ branches, then $d_q\ge3$. Direct assignment through any of these rows gives
\[
                   N(q,i)=d_q+w_i-2+p_i-[q\in i]\ge d_q+1\ge4.
\]
If the blocking phase costs more than six, the other costs at most four and the savings cover the cost. Otherwise use blocking, which yields at least one more unit. Indeed, the first AND has no nonlinear ancestors. Marking only the constant ports of $q$ produces a single-input blocking at this AND. All paid assignments under consideration cost at most six, ruling out the exception. Thus $N(q,i)\le4$ for every row. This requires $d_q=3$ and the presence of $q$ in every row containing a primary. But the number of occurrences of $q$ in the support is odd and less than three because of the external port. This is a contradiction.

Both arguments of the first AND are therefore private outputs of the system, since a primary would require a branching partner. Denote them by $q,E$. At least one row $i$ containing a primary in $\mathcal I(q)$ differs from the only row containing $q$. Then $N(q,i)=w_i+p_i\ge4$. In the blocking phase we gain the continuation of the AND and the defining row of $E$ as well. This row lies outside $\mathcal I(q)$ since column $E$ has just one position, and $q$ has no other positions in the equations. The savings therefore do not overlap. We can save six units by blocking and four on the opposite side, enough to cover the cost in one phase. This final contradiction proves A at the current rank.
\Chapter{paid}{7}{One arbitrary affine name}{II}{Base cases and the start of the induction}

We prove B. In addition to the primaries allow one affine bit $p$ on the same space. It may occur on the right-hand sides of equations and at ordinary gates. The count $I$ includes only primaries read directly. Whenever there is an accepting assignment,
\[
                         V_p=G+I+3\ge Q-6 .
\]
We charge three units once, regardless of the number of reads. The bit $p$ need not be independent of the primaries read. In the equations $p$ is a separate formal input, and we require correctness at its prescribed affine value. There is no exception. We use A at the current rank and B only at smaller ranks. We use \ChapLink{network}{5}{joint assignment}. We use the \ChapLink{prices}{3}{cost rules} throughout.

\Section{paid-1}{1}{Rank and the absence of cheap restrictions}{Rank and the absence of cheap restrictions}

Given a violation, minimize $(V_p,G)$ at this rank. During normalization treat $p$ as a separate formal input. The bit $p$ is necessary, nonconstant and distinct from every primary up to phase. Otherwise withdrawing permission to use it adds at most one primary and saves at least two units. This suffices by A even in the small exception. We have $Q\ge V_p+7\ge10$. By the \ChapLink{spectrum}{2}{spectral bounds} the answer is nonaffine, so $I\ge1$. Counting ports gives
\[
                     \beta=G-I\ge0,\qquad V_p=2I+3+\beta .
\]

A section is paid for if the savings in passing to it reach its cost $Q-S$. On a proper section with $S\ge10$ and an accepting assignment this is impossible while retaining the three-unit charge for $p$, by B in smaller rank after fixing the zero groups. Indeed, with final potential $Q'\ge S$ this would give
\[
          Q'-6\le V'_p\le V_p-(Q-S)\le S-7 .
\]
The bit $p$ is restricted along with the other forms and remains affine. We need not use the paid bit. If we give up $p$, A allows exact payment only at $S=14$ when we reach the exception without any further gain. For $S>10$ both acceptance and rejection are automatic.

The directions of the names read together with $p$ have rank $f$. Otherwise let their common kernel have dimension $r>0$. It consists of periods fixing at least one sign read directly. By the period lemma,
\[
          2I+10\le V_p+7\le Q\le2f+4,\qquad
          I\le f-3,\quad r\ge f-I-1\ge2 .
\]
Suppose two unread signs have directions with different restrictions to the kernel. A period exchanges the two halves defined by the sum of their directions $q$, so both have accepting points. Both costs are at most six. Indeed, for $q$ on the list this follows from the average cost four and the impossibility of nonpositive cost. Outside the list the adjustment to six is, up to sign, twice the sum of pairwise products of coefficients for pairs differing by $q$. This sum is divisible by three, since periodicity makes the coefficient of $\chi_q$ in $1-H^2$ vanish. Again we exclude nonpositive cost while retaining the full charge.

On the half where the pair cancels we cannot delete it and recover six units. This would give nonpositive cost while $p$ remained an affine function of the spanning directions. Hence a shift flips just this pair. Since the restricted directions span a space of dimension $r\ge2$, the unread signs fall into at least two classes according to their restrictions. Adding shifts through a representative of another class gives a shift of any pair of unread names. Their images on the signs span the space of all even vectors on the $m-I$ unread coordinates. Its dimension is $m-I-1\ge f$ by $m\ge2f-2,\ I\le f-3$, yet these shifts fix at least one directly read bit and thus lie in a space of dimension at most $f-1$. This contradiction proves
\[
            I\ge f-1,\qquad 4f\ge Q\ge 2f+8+\beta,\qquad k\ge4 .
\]
Now no period flips just a proper nonempty subset of the signs.

\textbf{Disappearance of a pair.} If a pair not read directly cancels on a section defined by one equation, either we may delete the common direction or a shift flips just this pair. In the latter case the shift changes $p$. Otherwise the simultaneous flip would be a period on the whole original domain. For each assignment to the remaining names choose the point where $p$ equals a prescribed constant. This creates no other coincidences. Every other direction vanishes on the shift, whereas the direction of $p$ takes value one. Removing the zero group with a rank loss of one leaves $S$ unchanged and saves the three-unit charge. The same rule applies when both names were originally used only through their sum and the assignment has absorbed that sum.

Every name $x$ that is read is clean, meaning it is not the sum of two other directions on the list. With collisions and unequal restriction costs, one phase costs at most two, covered by the name and a position. With both costs four there is a canceling pair. Fixing a member that is read at no additional cost gives another name and position, or we apply the pair disappearance rule. We count multiple constants in one row by the normalization rules. Here $S\ge12$ by $Q\ge2f+8,\ f\ge k\ge4$, and giving up $p$ saves at least five units at cost four.

Each name read from the list now occurs at most twice. If it has two ports both are in XORs, including rows of the system, and an input to an AND cannot have a private partner. Otherwise blocking at cost four removes the name and at least three units besides. Indeed, marks from the primary in rows count towards the savings at widths of at least two. The first constant produced by external marks gives a bonus for single-input blocking. A private partner gate can be deleted together with the AND since it did not read this primary. The same applies to a private system output, and a private $p$ as partner saves three units instead of one.

For $k=4$ we have $I=f-1,\ \beta=0$. After merging rows this gives a formula on independent inputs. A bottom AND would contain a primary with a private partner. A bottom XOR would give a period flipping at least one and at most two of at least three directly read primaries. Consequently,
\[
                  k\ge5,\qquad Q\ge20 .
\]
At $Q=20$ we have a five-bit cube. Any cost at most eight leaves $S\ge12$.

\Section{paid-2}{2}{Where the additional input can occur}{Where the additional input can occur}

Incorporate all XORs without AND ancestors into the system. Suppose a branching auxiliary $B$ has nonzero coefficient at the formal paid input $p$ after solving the system. Set $B$ to a constant and make $p$ an auxiliary in place of $B$. This column exchange preserves invertibility because in the column basis of $A$ the replacing column has a one at position $B$. The form $B$ is nonconstant on admissible data by minimality. On the chosen section the old value of $p$ together with the old values of all other unknowns gives a solution. Uniqueness means that the new column recovers $p$ for all its external readers too. We save the three-unit charge and at least three units from occurrences of $B$. All widths are still at least two, so we can eliminate degree-one auxiliaries before normalization if needed. A phase costing at most six suffices. For a private $B$ with such a coefficient and a port at an AND the same argument gives six units on blocking and five on passing through. If blocking costs more than six, passing through costs at most four.

In these operations and below, the check for the exception when giving up $p$ and exactly covering cost six is always the same. We need $Q=20$. On the five-dimensional cube the restriction must fix the parity of all five bits, since all five directions survived and sum to zero. On the other half the product of the five signs is opposite and the constant is unchanged. By §3 of the \ChapLink{small}{4}{five-direction lemma} this requires $V\ge10$, although giving up $p$ saves at least four and leaves $V\le13-4=9$. Here and below a cost of at most four admits no exception.

A private affine output cannot be the answer. Once we move private rows with a port at an XOR outside the system, the remaining system contains no $p$. Indeed, all nonzero coefficients of $p$ in the solution affected only these private outputs. Removing their unit columns and corresponding rows leaves the same zero response to $p$ and hence a zero column on the right-hand side. The extracted XORs do not feed a first AND, that is, an AND without AND ancestors. Their immediate readers were XORs with AND ancestors. They remain ordinary gates in all subsequent assignments.

\textbf{Two exclusions in the remaining matrix.} No row contains two private primaries. At width at least four assign their sum, removing two names and two positions. At width three assign the sole auxiliary output, removing two names, the XOR and at least one position. Thus both costs must be six. When the pair itself cancels, the disappearance rule gives an extra gain of at least three.

A row $B=x\oplus y$ on two primaries cannot have $B$ branching. Otherwise assigning $B$ gives at least four units on either side, counting $d_B\ge3$ and the loss of at least one of the two names. If both costs are six, choose the phase retaining a nonzero contribution from the pair itself. Another pair cancels. This gives two extra units on fixing a member that is read, or we apply the pair disappearance rule. Indeed, the deleted row for $B$ contains no other auxiliaries. Normalization allows the substitutions of $B$ and the fixed primary to be counted together.

\Section{paid-3}{3}{Bound for joint assignment}{Bound for joint assignment}

Include all directly read primaries in the linear system. The outputs of this system, including primaries, feed external ports. A separate source supplies $p$ to external ports as well. Apply the \ChapLink{network}{5}{assignment lemma} retaining all outputs. There is also a second option. When blocking a first AND $M=DE$ by $D=0$, we may leave one port in the computation of $E$ unrestored. In such applications the direction of $D$ is outside the list and creates no collisions. Count the deleted $M$ in the linear system, so every read of $M$ receives a mark. If we need not restore one leaf of a private $E$, we can also include its XOR in the deleted part, accounting for marks on the other leaves. This variant requires correctness of the output on the section, and we compute rank from the affine signals we still recover.

In every application we assign a nonconstant signal $D$, so the section is proper. Suppose the remaining linear system has row cost $g$ and reads $u$ primaries. Outside it there are $G_e$ gates with excess $\beta_e$ among these gates, $a$ marks and $v$ unmarked incoming ports, including the ports of $p$. The output port counts. For a section of dimension $j$ with intermediate potential $S$ put
\[
          F=V_p-G_e-g-u-3+a-(Q-S).
\]
This is the gain before bonuses in the external graph. From $G_e+1=a+v+\beta_e$ we obtain
\[
     g+u+3+v+\beta_e=S-(Q-V_p)+1-F\le S-6-F .
\]
The recovered unmarked outgoing forms have rank at least $j-1$ on the section. Otherwise two independent shifts would preserve all of them. The shifts also preserve the marked forms since they are constant on the section. For an original affine form the change under a shift is the same at every point. Thus in the first variant these are two periods of the original answer, and in the second they are two periods on the entire hyperplane $D=0$. In the second variant the lost port could only affect the argument of the blocked $M$, so it is unnecessary throughout that hyperplane. This hyperplane has no collisions or lost directions and has index $k-2\ge3$. Here, as in the original problem, the only possible nonzero period is the simultaneous flip. Thus $v\ge j-1$ and $u+1\ge j-1$. External gates retain all their readers until marks propagate. When absorbed, $M$ itself and any deleted XOR computing its argument are excluded from the external gates. Hence $\beta_e\ge0$. The left-hand side is at least $2j$.

Suppose $F\ge0$, or $F\ge-1$ with a guaranteed bonus of at least one in the external graph whenever the answer is nonconstant. By parity $4j\ge S\ge2j+6$. Hence $S\ge12$, both acceptance and rejection occur and all bonuses count. Fixing the zero groups while retaining the charge now contradicts B in smaller rank.

Call a row distinguished if $w_i+p_i\ge4$. \textbf{Every branching auxiliary $D$ has a distinguished row in $\mathcal I(D)$.} Otherwise, in the notation of §2 of the assignment lemma, we have in total
\[
           s\le3r-1-2h-2u'=r+1-2b-2u',
\]
where $u'$ is half the excess over two occurrences per other auxiliary in these rows. Also $s\le r$, since there are no private primaries here and two primaries in a row would give a branching pair as in §2. Indeed, an auxiliary other than $D$ occurs an even number of times in the support and so cannot be a private output. Using the second bound for $b=0$ and the first for $b>0$ gives
\[
                         F\ge r+d_D-3-s-b\ge0 ,
\]
which is impossible. Thus directly assigning $D$ via a distinguished row saves at least $d_D+1\ge4$ units.

The paid name $p$ cannot be a direct argument of a first AND. If $p$ branches or its partner is private, assigning $p$ itself gives at least six units with blocking and four without, including the three-unit charge. For blocking we count one unit per reader of $p$, one bonus and, in the single-read case, deletion of the private partner. For a private $p$ with branching partner $D$, that partner can no longer be a primary. Assign $D$, removing the charge for $p$ on blocking and retaining it on passing through. If blocking costs at most six we have slack, and otherwise passing through costs at most four. Section~2 applies throughout.

\Section{paid-4}{4}{A branching input to a first AND}{A branching input to a first AND}

Let $M=DE$ be a first AND with branching auxiliary $D$, with phases included in the arguments. Either phase of $D$ saves four units. Both costs must therefore be six, since a lower cost would be covered. On blocking we gain one unit for single-input blocking in addition to $N(D,i)$ by marking only the original external ports of $D$. Thus
\[
                  N(D,i)\le4\qquad (i\in\mathcal I(D)).
\]
The degree of $D$ is three, and $\mathcal I(D)$ has exactly one row $i_0$ containing $D$ by odd parity and the external read. It satisfies $w_{i_0}+p_{i_0}=4$. Every other row in the support has width three and no private primary.

If there are collisions, some pair cancels on blocking. Losing a name read from this pair by a further free restriction gives the sixth unit. If the name is already counted in $p_{i_0}$, choose any other row in the support for direct deletion. It also gives four units without private names. If $\mathcal I(D)=\{i_0\}$, the row contains only primaries besides $D$ and cannot have width three by the exclusion of a branching pair. Thus in this case it contains no private names. If neither member is read, apply the pair disappearance rule. This excludes collisions.

A primary $E$ would be private and give the sixth unit. So would a private system output. Indeed, its defining row lies outside $\mathcal I(D)$ and does not contain $D$. Otherwise we could replace $D$ in that row by the constant enabling $M$, shortening the row. Hence $E$ is a branching auxiliary subject to the same restrictions.

If $\mathcal I(D)$ contains two positions of $E$, its only other position is the port at $M$. When blocking on $D$, give up this port and merge the two rows through $E$. They share no other names. If one contained $D$, it was $i_0$, and the width plus the number of private primaries in the merged row is at least five. If neither did, the sum is at least four. In either case the row lies in the new support of $D$, so direct assignment via this row gives five units and blocking gives one more. Replace $M$ itself by a constant immediately. This covers cost six.

Thus by parity $\mathcal I(D)$ does not contain $E$. Apply joint assignment requesting the blocking phase of $D$. We first obtain $F\ge-1$ with ports preserved on blocking, or $F\ge0$ in the opposite phase.

\Point{\textbullet}For $r=1$ we have $D=x\oplus y\oplus z$ up to phase on three primaries each read twice. Apply the pair rule to $x,y$, then assign $z$. The sum $x+y$ alone does not determine $D$, since $D$ has no collisions. Assigning both $x,y$ at cost six or less also leaves $D$ undetermined. Indeed, it is neither a literal nor a sum of two primaries. Two units suffice in place of three separate unit charges as in §3 of the assignment lemma. If forced to take the other phase, we gain two units of slack on $z$.\par
\Point{\textbullet}For $r>1$, row $i_0$ contains at least two auxiliaries besides $D$. Without them the support of $D$ would consist of one row, and with just one such $R$ its support $\mathcal I(D)\setminus\{i_0\}$ would contain no distinguished row. Thus every row has at most one primary and none has a private primary. We have $s\le r$ and $s\le r+2-2b-2u'$. Hence $r-s-b\ge-1$. When assigning primaries before normalization, at the step that makes $D$ constant choose the requested phase, or if it is more expensive take the other with two units of slack.\par

In the opposite phase the first variant of §3 applies. On blocking, after assigning the primaries give up the port of $E$ at $M$ before normalizing the remainder, as in §4 of the assignment lemma. It retains two positions and occurs in no row of $\mathcal I(D)$. The mark on the port of $D$ at $M$ now covers removal of $M$ itself, and at least one mark from $M$ adds a unit. This is the second variant of §3 with $F\ge0$, completing the analysis.

A primary at a first AND would require a branching partner. Thus both arguments of every first AND are private system outputs. At least one such pair exists since the answer is nonaffine.

\Section{paid-5}{5}{Rows of two private outputs}{Rows of two private outputs}

Write $M=DE$ and denote their defining rows by $i_D,i_E$. Let $l_D=w_{i_D}-1$ count the XOR leaves and $p_D=p_{i_D}$ the private primaries among them. Define the same quantities for $E$. Here $l_D\ge2$ and $p_D\le1$. If $\mathcal I(D)$ contains a distinguished row $i\ne i_D$, direct restriction via it gives at least four units. This covers cost four on passing through. On blocking we gain two more units from single-input blocking and the private row for $E$. That row lies outside $\mathcal I(D)$ and does not read $D$. The average cost of the two phases is at most six. If blocking costs more than six, passing through costs at most four, so one phase is paid for. The same holds for $l_D+p_D\ge4$ using row $i_D$ itself.

Consequently,
\[
       l_D+p_D\le3,\qquad
       \mathcal I(D)\setminus\{i_D\}\ \text{contains no distinguished rows}
\]
and likewise for $E$. Row $i_D$ cannot have exactly one auxiliary leaf $B$ besides $D$. Indeed, $B$ branches and $\mathcal I(D)\setminus\{i_D\}=\mathcal I(B)$ would contain a distinguished row by §3.

For any such $D$ we can save at least three units on passing through and at least five on blocking. This follows from $N(D,i_D)=l_D+p_D$ together with the row for $E$ and single-input blocking, or, for $l_D=2,\ p_D=0$, from the following two possibilities. With two primaries, two names read merge, giving the third unit. With two auxiliaries take another row of $\mathcal I(D)$ to obtain three units directly. Thus the costs of blocking and passing through, in that order, are
\[
                       (6,6)\quad\text{or}\quad (8,4).
\]

\textbf{Three leaves.} If $l_D=3$, then $p_D=0$. Given a collision with at least one member read, compute $D$ with one direct XOR on the two members of that pair, introducing at most one primary name. This decreases $(V_p,G)$ lexicographically since one XOR replaces the two of its own row. The column of $D$ is absent from every other row. If there are collisions and all involve only unread signs, some pair must cancel on blocking. Otherwise at least one surviving pair would bring the cost down to at most four. Apply the pair disappearance rule. When giving up $p$, besides the three-unit charge we get at least one mark from $p$, since it occurs neither in the system nor at $M$. We may count that mark together with those from $M$. This gives at least nine even at cost eight. Hence there are no collisions and we can block for six. We then remove both trees and $M$, lose the private names and place a mark from $M$. This gives $l_D+l_E+p_D+p_E$ units, so $l_E=2,\ p_E=0$.

\textbf{Two leaves.} When $l_D=2$ there are only two possibilities.

\Point{\textbullet}At costs $(6,6)$ there are no collisions.\par
\Point{\textbullet}At $(8,4)$ there is a unique collision, and its pair cancels on blocking.\par

Indeed, in the first case collisions would give a canceling pair on blocking. Fixing it for free gives another name, and a completely unread pair admits the disappearance rule. Likewise in the second case there can be no cancellation on passing through. When the loss of one name has already been counted by merging two primaries at $D$ itself, cancellation of this pair adds one more loss. When we deleted a different row, it had no private primaries. Thus any name read that we lose by fixing the canceling pair contributes beyond the earlier count. For $l_D=2,\ p_D=1$ we already counted one member of the pair in its own row as private, but the second member still gives another unit. In every case we would obtain the extra unit needed.

If $D=a\oplus b$ up to phase on primaries, there is a collision, so precisely $a,b$ cancel on blocking. Fixing both in this phase costs eight. The span of the constraints has only three nonzero directions, $a,b$ themselves are clean, and their sum has exactly one collision. Let $t$ count the reads of $a,b$ outside the two rows. Fixing the pair gives $l_E+1$ units from the two rows and $M$, another $2+p_E$ from the names, $t$ marks from $a,b$ and one from $M$. No private primary in $i_E$ can coincide with $a,b$. Every other row has at most one position from $a,b$, since otherwise a pair would repeat. After deleting $D,E$ and making the substitutions, every other row has width at least two. Consequently,
\[
                        l_E+4+p_E+t<8 .                         \tag{1}
\]
In particular $l_E=3$ is impossible, since then $a,b$ are both read twice and $t\ge1$ by the absence of repeated pairs.

\Section{paid-6}{6}{Two auxiliary leaves}{Two auxiliary leaves}

Suppose $D$ has two auxiliary leaves $B,R$. In the only possible collision we cannot read both members, since on passing through they would merge and supply the needed fourth unit. Every row of $\mathcal I(D)$ other than $i_D$ contains at least two auxiliaries, since otherwise we would have a branching pair of primaries. Thus each has at most one primary. At least three distinct names read must occur there, because $D$ is neither a literal nor the sum of two names read. All these occurrences are nonprivate.

We cannot have $l_E=3$. Blocking through $D$ already gives six units thanks to the two XORs in $E$. If the cost is still eight, fix the canceling pair. For a completely unread pair we obtain a discount by deletion or give up the charge with slack. If one name $a$ is read, it gives the seventh unit. For direct assignment of $D$ delete a row $i\ne i_D$ of $\mathcal I(D)$ that does not contain $a$. The name $a$ has a read outside $i_E$ since $p_E=0$ and the row has no repetitions. Mark only its port outside $i_E$. No other mark in that row comes from $D$ since the only position of $D$ in the system belongs to $i_D$. If we choose an external port, its mark counts together with the continuation from $M$. This gives the eighth unit and covers the cost.

This leaves $l_E=2$. If both leaves of $E$ are primaries read twice, then $t=2$ in (1), which is impossible. In the other cases keep $E$ as an external XOR and $D$ in the system. This preserves the support of $D$. The $r$ rows of $\mathcal I(D)$ contain $h$ auxiliaries besides $D$ occupying $2h+2u'$ positions in total. Write $b=h-r+1\ge0$. The number of primary positions is $s=3r-1-2h-2u'$. Each row has at least two positions on the left besides $D$, so $2h+2u'\ge2r$. By the joint assignment formula with $d_D=2$, choosing cheap phases gives
\[
                F\ge r-1-s-b+Z=-2+b+2u'+Z\ge-1+Z .           \tag{2}
\]

If one of the two primaries in $E$ is private, request the blocking phase of $D$. The opposite phase gives two units of slack and is impossible by §3. On blocking we leave the port of the private primary at $E$ unmarked since it lies outside the system. Thus $E$ gives no mark at the second port of $M$, and we get a bonus for single-input blocking in the external graph. This contradicts §3 with all outputs preserved.

\textbf{Cycle.} Suppose $E=U_1\oplus U_2$ up to phases on two auxiliary leaves. We need $u'=0,\ b=1$, since otherwise (2) already gives $F\ge0$. In particular $h=r$, each of the $h$ variables occupies two positions in the support, and every row has exactly two such variables. The $s=r-1$ primary positions all have distinct names since a repetition saves at least one more unit in the assignment lemma. By the same lemma, apart from $D$ every member of the eliminated column set $X$ has degree exactly three.

Connect rows through shared auxiliaries other than $D$. The graph is a simple cycle. Indeed, the degrees are two, no two rows share two names, and invertibility gives connectivity since the rows in a separate component without $D$ would sum to zero on the left. In every row except $i_D$ the third leaf is a distinct primary read twice, and $D$ is their sum up to phase. There are at least three such primaries.

For now keep all ports and assign these $r-1$ primaries individually. If any step permits a cost below four, choose it and then take a cheap phase at every subsequent step. The discount of at least two gives $F\ge1$, which is impossible. Since the average cost is at most four, induction on the number of signs assigned gives both costs equal to four at every step for all phases. By §5 of the assignment lemma the number of collisions for $D$ is even, and by §5 here it is at most one. Hence there are no collisions.

If some $U_i$ lies outside $X$, choose primary values blocking $D$ and before normalization give up the port of this $U_i$ at $E$. If $U_i$ is a boundary name it retains both temporary ports and a position in the remaining matrix by invertibility of the complementary minor. If $U_i$ is absent from the support it retains at least two positions. Giving up the port does not affect (2). The port of $U_i$ is needed only by the private $E$, whose sole reader is blocked on the entire hyperplane of this phase. If the remaining port of the second leaf of $E$ is marked, we lose its mark but recover the unit by deleting the XOR $E$ itself. If the port is unmarked, removing $E$ only improves the bound. Counting $M$ in the part we remove, the mark at $M$ covers removal of $D$ itself, and we obtain at least one mark from $M$, giving $F\ge0$. The second variant of §3 applies.

Finally suppose both $U_i$ belong to $X$. They have two positions each in the support of $D$ and their only other position at $E$. Choose a $U_i$ distinct from $B,R$. This is possible since otherwise $D$ and $E$ coincide up to phase. The two rows containing the chosen $U_i$ contain primaries $x,y$ read twice. First apply the pair rule to these two names, then assign every other primary in the support.

If the rule assigns both names at cost at most six, we gain at least two units over two direct assignments costing eight. This gives $F\ge1$ while preserving all ports. Suppose instead it fixes their sum at cost at most four. Leave $U_i$ unmarked at $E$. It will pass the primary $x$ through up to phase. Outside the support the selected column $U_i$ is absent from the matrix, so it has no effect on the remaining system under the provisional zero assignment. Within the support add the two corresponding rows and defer recovery of $U_i$. The known sum $x+y$ now suffices for them. The smaller minor on the remaining $r-1$ rows and $X\setminus\{U_i\}$ is invertible. Indeed, we added two rows in an invertible minor and deleted a column together with the row containing its only remaining position. In the Schur complement proof in §2 of the assignment lemma this is ordinary elimination of a column with two positions. Once we assign the boundary signal, every member of $X$ other than $U_i$ will be constant. Back-substitution into one of the two rows expresses $U_i$ as $x$ with a constant phase.

Replacing two direct primary requests by the sum recovers one unit. The two positions of the pair in the support and one lost name give $2+1-4=-1$ in place of $-2$. This covers the lost mark at the port of $U_i$. We may request blocking at the first decisive direct assignment since the sum $x+y$ alone does not determine the phase of $D$. In the opposite phase we get two units of slack. Immediately after assigning the primaries, we then restore the port of $U_i$ at $E$ as an additional outgoing port of $x$ with a phase determined after solving the equations. At this point $x$ is still available at no extra primary cost. Before normalization after the merge it has two original occurrences outside the support since $x,y$ were each read twice. The boundary request preserves the new port along with all others, a contradiction by the first variant of §3. On blocking we need no port of $U_i$ at $E$ at all. The second leaf of $E$ is marked. Its mark covers deletion of $E$, and the mark at $D$ covers deletion of $M$. With at least one mark from $M$ we have $F\ge0$, impossible by the second variant of §3.

\Section{paid-7}{7}{The last equality case and the paid input}{The last equality case and the paid input}

Thus each first AND receives two pairs of primaries. If the pairs are disjoint, choose for assignment a pair of primaries both read twice whenever such a pair exists. Then $t=2$ in (1), and otherwise $t=p_E=1$. Both are impossible. With a shared leaf, $M$ tests equality of three literals. If an outer literal has an external read, fixing it at cost four lets us replace three gates by one AND on the others, remove the name itself and remove one read outside the triple. If that read is in the system, the primary constant removes one position by normalization. The shared leaf already has two positions. There are no external reads.

In equivalent implementations we can choose any two of the three literals for one bottom comparison. We simply change which literal is compared with both others. We can write both comparisons as rows of the system. All other ports remain unchanged and minimality of $(V_p,G)$ is preserved. By §5 each comparison has a unique collision and the contributions cancel when the literals disagree. Thus in the phases of the literals all three coefficients are equal. Write $M=[s_1=s_2=s_3]$ up to phase.

At $s_i=-s_j$ we remove two XORs, $M$, three names read and the continuation of $M$. If all the other bits, including the third of the triple, determine the common bit of the pair, deleting the group lowers the cost from eight to two, which suffices. Hence for each pair a shift flips just that pair. On $s_1=s_2=s_3$ only this triple merges in the projection. Indeed, the three nonzero combinations of the two equations are the comparison directions, each with a unique collision. If the other bits determine the common bit, deleting the group gives cost six, covered by two XORs, $M$ and three names while retaining the charge for $p$. Hence there is a shift flipping just the entire triple. Together with the pair shifts this makes the three bits completely free at each outside assignment $w$.

Write $S_0(w)=c+\sum_{i>3}s_i$ and $(-1)^t=s_1s_2s_3$. On $M=1$ the answer is $[S_0=0]$, and on $M=0$ it is $[S_0=(-1)^t]$. For each $w$ all four pairs $M,t$ are possible. For some $w$ we have $S_0\ne0$, since $f\ge5$ and the remaining characters are distinct and nontrivial.

On mixed triples transmitting the product requires $p=t\oplus L(w)$ with $L$ affine. Indeed, for each fixed $w$ with $S_0\ne0$ the answer distinguishes both phases of $t$. On the six points $p,t$ must agree up to phase, and these points do not lie in a hyperplane.

If a shift $v$ on the other directions fixes all those read, it gives
\[
                 S_0(w+v)=(-1)^{L(w+v)+L(w)}S_0(w) .
\]
To see this, on $M=0$ change the phase of $t$ to preserve $p$ and compare both answers as functions of $t$. By independence of characters the shift is zero or flips all remaining signs. At least one of them is read directly since $I\ge f-1>3$. Hence $I\ge f$. Also $\beta\ge1$ because of the common predecessor. Thus $Q\ge2f+11$. The cases $Q=20,22$ with $f\ge Q/4$ are impossible.

The potential for $S_0$ is $Q-12\ge12$, so its zero test has both accepting and rejecting assignments. When $M=1$ we can choose $p$ freely. Besides three names and three gates we need six more units. The charge for $p$ gives three. If $p,M$ have at least three ports in total, the constant marks suffice. With one port each choose to block the AND reading $p$ or replace $p$ by the other argument of its XOR with the appropriate phase. The latter substitution is valid since the other argument is independent of the private $p$ and we may choose $p$ for each $w$. Either way the reader of $p$ sends out at least one more mark.

Private $M,p$ cannot meet at the same gate. When $S_0=0$ we must distinguish $M=1$ from $M=0$ independently of $p$, and for some $S_0\ne0$ we must also distinguish the two phases of $p$ on $M=0$. These are three distinct functions of the outside arguments. Before the meeting point a mark from $M$ could have passed through a gate only if we had already received a bonus. These deletions occur in the ordinary circuit. In total we save the required twelve units.

\Section{paid-8}{8}{The exception after removing the triple}{The exception after removing the triple}

By A only $f=7,\ m=8,\ Q=26$ remains. From $I\ge7$ and $V_p\le19$ we obtain $G\le9$. At $M=1$ at most $G-6$ gates remained for testing a single point, which requires at least three. Thus $G=9,\ I=7$. In particular exactly four of the remaining five names are read directly. On $M=0$ set $p$ to an arbitrary constant. As the three-bit computation below shows, the answer stays nonconstant for either choice of constant. We remove three gates of the triple and at least two more by marks. With four gates on four independent primaries the remaining circuit computes
\[
                      [S_0(w)=(-1)^{L(w)}]
\]
up to the choice of phase in $L$. Normalize the remaining even five-bit word $w$ so that the unique accepting point for $[S_0=0]$ is zero and $S_0=6-2|w|$. Absorb the sign $\pm1$ from reversing all signs into $L$. By §4 on counting positions an ordinary circuit suffices, since with four gates and at least one name read we have $\beta\le4$.

Set any one of the four available bits to one. The five-bit word now has three independent bits $a,b,d$ and a fourth bit equal to $1+a+b+d$ over $\mathbb F_2$. At triple weight at most one the total weight is two, and at triple weight at least two the total is four. Thus on the triple we test majority with an affine correction
\[
                   ab+ad+bd+\lambda a+\mu b+\nu d+\delta
                      \qquad\text{over }\mathbb F_2 .
\]
Every pair of inputs has exactly three rows. Indeed, for fixed $a,b$ the slope in $d$ is $a+b+\nu$. Of the two pairs of rows with equal slope, one pair has equal constant terms and the other has distinct ones, since the four constant terms sum to one.

Thus at least three gates are necessary after any such restriction. Each of the four bits is essential since it is already essential after fixing any of the other three in this way. Each is read exactly once, since otherwise fixing it would leave at most two gates. A bottom gate combines two leaves read once. Setting either of the other two bits to one would give at most two rows for this pair. This final contradiction proves B.
\Chapter{rank}{8}{Read rank at equality}{II}{Base cases and the start of the induction}

Suppose $Q\ge16,\ V=Q-6$. Then \textbf{the directions read have rank $f$}. We prove this within the main induction, using A and the same assertion in smaller rank. Let $W$ be the span of the directions read, $r$ its dimension and $K$ their common kernel. Suppose $t=\dim K=f-r>0$. Each shift in $K$ is a period fixing at least one sign. By the \ChapLink{spectrum}{2}{spectral bounds} and the \ChapLink{prices}{3}{position count},
\[
         2f+4\ge Q=2I+5+\beta\ge2r+6 .
\]
Here $\beta\ge0$ is odd. In particular $I\ge1$ since the answer is nonconstant. By A the given circuit minimizes $V$ and we may use all normalizations preserving $V$ in counting positions. To prove full rank for the given circuit itself, it suffices to choose representatives from among the names already read at each identification.

\Section{rank-1}{1}{Two halves outside the span of the directions read}{Two halves outside the span of the directions read}

Let $q\notin W$. A shift in $K$ changes the value of $q$, so both halves have an accepting point. Projection modulo $q$ is injective on $W$. As in §2 of the proof of A the costs are
\[
                     6-2\nu\pm2\sigma,\qquad
           \nu=[q\in T],\qquad \sigma=\sum_{\lambda_i+\lambda_j=q,\ i<j}a_i a_j,
\]
where $s_i=a_i\chi_{\lambda_i}$, and for $\nu=0$ we have $3\mid\sigma$.

The cost cannot be negative. Indeed, we can keep the same graph with phase changes at the inputs because distinct directions read remain distinct and nonconstant. A negative cost gives $S>Q\ge16$, contradicting A after fixing the zero groups. At zero cost there are no canceling pairs, since fixing a member that is read would save more, and we can delete a completely unread pair. Otherwise there would be a shift flipping only that pair, contradicting acceptance on the other half by §1 of the proof of A. At zero cost we obtain the same equality in dimension $f-1$ with the same $G,I,r,Q$.

Now suppose two unread names collide and both costs are positive. By the formula above neither exceeds six. On the side where the unread pair cancels, acceptance on the opposite side again requires the other directions to determine its common direction. Deleting this zero group gives a discount of six and the potential is now at least $Q$. Thus the original cost is exactly six and deletion restores equality. All other canceling pairs are also completely unread and their common directions are independent over the remaining nonzero groups. Otherwise we could fix a name read or delete one more such pair without losing rank, giving a strict improvement. Remove the remaining zero groups along with their free coordinates and keep the graph. This leaves every nonzero contribution unchanged. If $b$ pairs canceled, we obtain equality with the same $G,I,r,Q$ in dimension $f-b$. Indeed, fixing $q$ cost one dimension and deleting the remaining free zero directions cost another $b-1$. Each deletion decreases both $6j$ and the total weight by six. The argument works for any choice of the first pair among those canceling. By induction on read rank we obtain $b=t$.

\Section{rank-2}{2}{One lost dimension}{One lost dimension}

Suppose $t=1$. Then
\[
                 Q=2f+4,\qquad r=I=f-1\ge5,\qquad \beta=1 .
\]
In particular $c=0$ and there is a shift flipping all signs. By §4 of the counting rules, on the $r$ independent bits read we have an ordinary circuit with one extra edge.

\textbf{Observation.} On $r\ge4$ independent bits a circuit with $\beta=1$ cannot have the simultaneous flip as its only nonzero period. Indeed, if one phase of $x$ removed dependence on $y$, symmetry would remove it in the other phase too. This would give another period. A bottom AND would have at least one private primary, and setting its partner to the blocking value would render that primary inessential.

Thus a bottom gate is an XOR. It must contain a repeated primary $z$ since otherwise flipping the two bits would give a period. The circuit is a formula with just one $z$ occurring twice. If there are two bottom XORs, both contain $z$ and flipping $z$ together with both its neighbors preserves the answer. With one bottom XOR on $z,y$ the circuit is a chain in which each subsequent gate adds a primary other than $y$. No such gate can be an AND, since blocking by its primary would erase dependence on $y$. A chain of XORs alone has extra periods. This proves the observation.

Hence the equality described in §1 in dimension $f-1$ is impossible if the simultaneous flip survives. Indeed, there $Q=2(f-1)+6$, giving index three. The bits read form a basis, with $\beta=1$ unchanged. By the period lemma the simultaneous flip would be the only nonzero period. In particular, zero cost is impossible for a $q\notin W$ preserved by the simultaneous flip. If among the unread signs some change on $K$ and others stay fixed, take $q$ to be the sum of the directions of one of each. The simultaneous flip preserves this sum. By §1 one side gives precisely the forbidden smaller equality, since all surviving singletons and contributions of merged pairs still flip together.

It remains to consider the case where every unread sign changes on $K$. There are $m-r=r$ such signs. Choose coordinates $(w,\xi)$, where $w$ consists of the independent bits read and $\xi$ changes on $K$. Translate $w$ to remove the phases of the signs read. Consider the integer-valued functions
\[
           A_0(w)=\sum_{i=1}^{r}(-1)^{w_i},\qquad
           B_0(w)=\sum_{S\subseteq[r]} b_S(-1)^{\sum_{i\in S}w_i},
           \qquad H=A_0+(-1)^\xi B_0\pmod3 .
\]
Here exactly $r$ of the $b_S$ are nonzero and each is $\pm1$. Each coefficient of the integer product $A_0 B_0$ is one of the numbers $\sigma$ in §1 for a direction with coefficient one at $\xi$. Indeed, precisely the pairs consisting of one read and one unread direction give a sum with that coordinate. A change of origin multiplies all terms with a given sum by a common phase. Whenever such a pair exists, its sum is preserved by the simultaneous flip, so $\nu=0$. The coefficient is divisible by three. A nonzero value would give nonpositive cost. Thus $A_0 B_0=0$ over the integers.

For odd $r$ the sum $A_0$ never vanishes, a contradiction. For even $r$ the function $B_0$ is supported on the layer of weight $r/2$. The Fourier inversion formula
\[
        b_S=2^{-r}\sum_{|w|=r/2} B_0(w)\prod_{i:w_i=1}(1-2[i\in S])
\]
expresses $S\mapsto b_S$ as a real polynomial of degree at most $r/2$ in the membership bits. A nonzero multilinear polynomial of degree $d$ on $r$ bits is nonzero at no fewer than $2^{r-d}$ points. Indeed, arbitrarily fix the bits outside a monomial of degree $d$. Its coefficient survives. But $2^{r/2}>r$ for even $r\ge6$.

\Section{rank-3}{3}{Two or more lost dimensions}{Two or more lost dimensions}

Suppose $t\ge2$. Now zero cost is impossible for any $q\notin W$, since §1 would lower the dimension while retaining the deficient rank $r$.

Partition the unread directions into classes by their restrictions to $K$. For any pair from distinct classes the sum $q$ of the directions lies outside $W$. By §1 the side on which this pair cancels costs six, and $t$ pairs cancel in total. Every such pair is completely unread. None of their directions lies in $W+\langle q\rangle$. Otherwise its image after the first projection would lie in the span of the directions read, although after deleting any other pair the remaining canceling directions are independent modulo that span. In particular no unread name belongs to the zero class. We could simply pair it with a name from a nonzero class.

Let $\eta=q|_K$. Outside class $\eta$ there are exactly $2t$ unread names from the canceling pairs. Indeed, every nonzero group after projection lies in the image of $W$, since after deleting the zero directions the remaining rank is $r$. The cost $6-2\nu-2a+2t=6$ gives the number of surviving pairs $a=t-\nu$. Each consists of a name read and an unread name, since after projection both lie in the span of the directions read and no unread name is in the zero class. If $\nu=1$, then $q$ itself is also an unread name of class $\eta$.

Thus the sum of any two distinct nonzero classes present is also present and contains at least $t$ names. Together with zero, the classes form a subspace, which must be the full dual of $K$ by the rank of the original directions. Each nonzero class is a sum of two others. Since exactly $2t$ names lie outside each such class, all classes have the same size $h\ge t$. We get
\[
                   (2^t-2)h=2t,\qquad t=2,\qquad h=2 .
\]

Denote the three pairs of directions by $a_0,a_1$, $b_0,b_1$ and $d_0,d_1$. Here $a_i$ denotes the direction itself. For $q=a_0+b_0$ the second canceling pair must be $a_1,b_1$. The same holds for the other choices of two classes. Hence
\[
                  a_0+a_1=b_0+b_1=d_0+d_1=\tau\in W,\quad\tau\ne0 .
\]
For $q$ the two pairs cancel simultaneously. Thus the ratios $s_{a_0}/s_{a_1}$ and $s_{b_0}/s_{b_1}$ agree on this half. They agree everywhere since both have direction $\tau$. The same conclusion holds for all three classes. They give a single nonconstant sign $\epsilon\chi_\tau$.

Let $w$ specify the values of all names read. Take the half of this domain given by $\epsilon\chi_\tau=1$. At each such $w$ the six unread terms contribute
\[
                  -(A_1+B_1+D_1),\qquad
              A_1=s_{a_0},\quad B_1=s_{b_0},\quad D_1=s_{d_0}.
\]
The product $A_1B_1D_1=\theta(w)$ is fixed and is a sign of direction $a_0+b_0+d_0\in W$. Under shifts in $K$ the values of $A_1,B_1$ range over all four pairs. The contribution takes both values $0,\theta(w)$. Let $J$ be the constant term plus the sum of the signs read. Independence of the answer from these shifts implies $J(w)=\theta(w)$. Otherwise exactly one of $J$ and $J+\theta$ would be zero.

Project the directions read modulo $\tau$. Their rank is $r-1$. For each nonzero direction in the image, except possibly the direction of $\theta$, there must be two names read, by independence of characters in the identity $J=\theta$. Thus $I\ge2(r-1)-1$. But $f=r+2,\ m=I+6$, whence
\[
                   Q=6r-2I\le2r+6 .
\]
On the other hand $Q\ge2I+6\ge4r$. This gives $r\le3,\ Q\le12$, a contradiction.

Thus the read rank is full. In particular,
\[
                   \beta=2k-5-2(I-f)\ge1,\qquad k\ge3 .
\]
\Chapter{intersections}{9}{Intersections of triangles}{II}{Base cases and the start of the induction}

We use \ChapLink{rank}{8}{full read rank}. For $Q\ge20$ and $V=Q-6$ triangles are pairwise disjoint. In each triangle either two names are read privately or no name is read. For $k=3,\ Q=18$ we prove the same conclusions about intersections and the numbers of names read. Privacy will follow in the \ChapLink{three}{10}{classification for index three}. The case $Q=16$ at that index is proved there directly. We count collisions, treating the small cases explicitly.

\Section{intersections-1}{1}{Contribution of a pair}{Contribution of a pair}

For a nonzero direction $q$ write $\nu=[q\in T]$. In a chosen phase let $a$ pairs survive and $b$ pairs cancel, of which $b_0$ are completely unread. We can delete these $b_0$ pairs immediately since the projections of a read basis remain. Thus the cost is
\[
                  \Delta=6-2\nu-2a+2b-6b_0 .
\]
When $Q-\Delta\ge16$ the \ChapLink{prices}{3}{cost rules} allow us to save at most $\Delta$ units. To see this, we may first fix all remaining zero groups by choosing joint values with total additional cost at most zero. The same rules justify this simultaneous restriction. In the graph we can count one unit for each original occurrence of a name being fixed. Simply wait until the phases of all these names have been chosen, substitute them simultaneously and only then identify the reads of coincident signs with nonzero contribution. Any new zero groups arising in further restrictions can also be removed at nonpositive cost.

Subtract the cost adjustments from the number of units saved. On the right we have $6-2\nu$. On the left $q$ itself contributes $1+d_q$ if read. Each pair contributes at least the following amounts.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcc@{}}\toprule
Names read in the pair & Survives & Cancels \\
\midrule
0 & 2 & 4 \\
1 & 2 & $d_i-1$ for the name $i$ read \\
2 & 3 & $d_i+d_j$ \\
\bottomrule\end{tabular}\end{center}

Indeed, survival gives a discount of two and, when both are read, the loss of one name. Cancellation of a pair with one or both members read costs two extra units and removes each such name with all its positions. The contributions are nonnegative. For $Q\ge20$ the threshold is automatic whenever $\Delta\le4$.

\Section{intersections-2}{2}{The case $Q\ge20$}{The case Q is at least 20}

There cannot be a pair of names read and a pair of unread names with the same sum of directions and opposite products of signs. Call the phase where the first pair survives positive. It contributes three units and the unread pair four. This is impossible if the threshold holds. Thus in the positive phase $\Delta>4$. Since $b_0\ge1$, we get $b-a\ge3$. The opposite phase now has at least three more surviving pairs than canceling pairs. The bound applies. Besides the two chosen pairs, contributing at least four in total, there are at least three more surviving pairs contributing at least six. The sum exceeds six, a contradiction.

Suppose a name $x$ that is read lies in a triangle. Take $q=x$. In the phase with $a\ge b$ we have $\Delta\le4$. Of the four units on the right, $x$ itself uses at least two. There is a surviving pair, using at least two more. Thus $d_x=1$, exactly one pair survives, and at most one of its members is read. At most one pair cancels. If such a pair exists, exactly one member is read, with a single port. Then the other phase also has $a=b=1$. The same count gives one member read in each pair.

This is impossible. The two pairs summing to $x$ have opposite products of signs. Regrouping the same four names into the two read and the two unread would give the situation just excluded. Thus for $q=x$ there is only one pair. Its two members cannot both be unread, since on the canceling side $\Delta=0$ and $x$ saves two units. We have proved that each member of a triangle that is read is private, belongs to exactly one triangle, and that triangle has two names read.

Suppose two triangles meet in an unread $q$. No pair for this direction has exactly one member read. For $a\ge b$ the right-hand side is four. Each pair contributes at least two. Thus there are exactly two pairs, each contributing two. A surviving pair must be completely unread. In the other phase it cancels, $\Delta\le8-6=2$, and the total contribution is already at least six. This proves disjointness.

\Section{intersections-3}{3}{The case $k=3,\ Q=18$}{The case k=3, Q=18}

By rank and the position count, $\beta=1-2(I-f)\ge0$, so the names read form a basis. There are three names outside it. Fix a name $x$ read from a triangle. Every coincident pair contains an unread name. No pair is completely unread. Indeed, choose the phase where such a pair cancels and delete it immediately. Even if there is another pair and it too cancels, the cost is at most two. If it cancels, fix its member that is read at nonpositive additional cost. We then save at least four units at cost at most two. With no second pair or with a surviving second pair we save two at nonpositive cost. A excludes this even allowing for the exception.

If there are three pairs choose a phase where at least two survive. The cost is at most two. If the third cancels, fixing its member that is read gives an additional name and mark, which is impossible. If all survive, the cost is negative. With two pairs of equal products we can also achieve zero cost. This leaves two pairs with different products, each with one member read.

Let the pairs be $y,u$ and $z,v$, where $y,z$ are read. On $s_y=s_z$ the signs $s_u,s_v$ cancel. Delete them again. Together with the merge of $y,z$ this gives cost zero while losing one name. There can be at most one other coincidence or constant projection since at most one unread name remains. A constant projection or additional merge only lowers the cost. If the extra pair cancels, the cost is two, but fixing the pair further removes one more name and a mark. Thus $S\ge16$ remains. All cases give a contradiction.

Thus fixing a member read from a triple gives exactly one pair with one name read. Two such triangles cannot share an unread member by independence of the read basis. A completely unread triple, if present, would use all three unread directions. None can be both the sum of two directions read and the sum of the other two unread directions, as would happen if a triangle with reads passed through it. Indeed, for $q$ with two such pairs, delete the unread pair immediately on the side where it cancels. If the pair read survives, the cost is $4+2-2-6=-2$. If it too cancels, the cost is two and its names and positions give four units. No other collisions are possible for this $q$ since all remaining names are independent members of the read basis and $q$ is already expressed by one basis pair. Thus the triples are again pairwise disjoint.
\Chapter{three}{10}{Index three}{II}{Base cases and the start of the induction}

At equality $V=Q-6$ with $Q\ge16,\ k=3$ the list is a direct sum of \textbf{three} groups. Each group is a single sign or a triangle. Assertion P holds in full, including the port condition. In particular $f\le6$. We prove this strengthening of P for $k=3$ by induction on $f\ge5$ within the main induction. In particular, in smaller rank at the same index we may use the decomposition into three groups itself. We do not use the general triangle lifting theorem.

By \ChapLink{rank}{8}{read rank}, $Q=2f+6,\ I=G=f\ge5,\ \beta=1$. The names read form a basis. We use the \ChapLink{prices}{3}{ordinary graph} of §4. For $\beta\le3$ the normalized system has no nontrivial components, so we need only expand its equations into XORs. A private primary feeding an AND still does so after this conversion. On the independent bits read there is no period flipping a nonempty proper subset since $k>2$. Indeed, any shift on the read basis determines a unique shift in the original space, and flipping a nonempty proper subset of the basis would flip a nonempty proper subset of the list.

\textbf{A blocking assignment.} There are two inputs $x,y$ such that fixing $x$ at some value $s$ makes the answer independent of $y$. To see this, take a bottom gate. It has a private input since $\beta=1$. An AND gives the required assignment. An XOR on two private inputs would give a period on two bits.

Suppose then that the bottom gate is an XOR on $u,v$, with $v$ repeated. Use $u\oplus v,v$ as coordinates in place of $u,v$. After removing this gate we have a tree on $f$ inputs. All are essential since a change in one new coordinate flips just one or two old bits. A bottom XOR in this tree would give a period flipping at most three old bits. At a bottom AND use $v$ as the blocking input if it is present. Otherwise choose a blocking input different from $u\oplus v$. Its partner is either an unchanged input or $u\oplus v$. In the latter case the old input $u$ becomes inessential. This proves the claim.

\Section{three-1}{1}{Seven signs in rank five}{Seven signs in rank five}

On any nonconstant restriction, fixing one or two of the original inputs removes at least one or two gates, respectively, by the \hyperlink{section-prices-3.2}{marking rule}. We use this count throughout.

Write $x,y,a,b,d$ for the five independent signs read. The two remaining signs $u,v$ are signed products of them. Each product uses at least two variables and the two supports differ. We will prove that, after relabeling,
\[
                 u=\pi xy,\qquad v=\rho ab,\qquad c+\pi+\rho=0
                 \quad\text{in }\mathbb F_3 .
\]

\Subhead{What a blocking assignment implies}

Fix $x=s$ as above. Write the sum as $A+yB$, where $A,B$ depend only on $a,b,d$. The two choices of $y$ give the same answer precisely when $AB=0$ in $\mathbb F_3$. Indeed, if $A,B$ are both nonzero, exactly one choice gives zero.

If neither product involves $y$, then $B=1$. But $A=c+s+a+b+d+u+v$ cannot vanish identically. At least one of the three characters $a,b,d$ cannot be canceled by the two products. Here we use independence of the characters over $\mathbb F_3$, which follows from orthogonality since the cube has size eight.

If both products involve $y$, write them as $yP,yR$ on this face. Wherever $A=c+s+a+b+d$ is nonzero, $1+P+R=0$ forces $P=R=1$. Choose $b,d$ to cancel $c+s$. Both values of $a$ now give $A\ne0$, so neither $P$ nor $R$ involves $a$. The same holds for $b$ and $d$. Thus $u$ and $v$ both have support $\{x,y\}$, which is impossible.

We are left with $u=yP$, $v=R$ on the face. Put $h=c+s$. The condition becomes
\[
             P=1\quad\Longrightarrow\quad h+a+b+d+R=0 .
\]
If $P$ is constant, $u=\pi xy$ and $v$ omits $y$. Otherwise order $a,b,d$ so that $P$ uses an initial segment.

\Point{\textbullet}If $P$ uses only $a$, set $P=1$ and choose $b,d$ to cancel $h+a$. This would give $R=0$.\par
\Point{\textbullet}If $P$ uses all three signs, take the constant triple $(t,t,t)$ with $P=1$. Reversing any two signs keeps $P=1$ and changes $a+b+d$. Some two occur in $R$ with the same exponent, so reversing those two keeps $R$ unchanged. This is impossible.\par
\Point{\textbullet}If $P=ab$, choose $a=b$ and $d$ so that $h-a+d=0$. Again $R=0$. Thus $P=-ab$. At $b=-a$ we need $h+d+R=0$ for both values of $d$. Hence $h=0$ and $R=-d$ there. Since $R$ is a signed product, it is either $-d$ or $abd$ on the whole face.\par

In the first case $v=\rho xd$ and $u$ omits $d$. Interchanging the products gives the same situation as for constant $P$. We next exclude the second case.

\Subhead{Two opposite points and a single point}

On $x=s$ the sum is $a+b+d+abd+y(1-ab)$. The answer is yes precisely for $a=b=-d$. On $x=-s$ it remains to test
\[
                 s+a+b+d+\delta abd+y(1-\epsilon ab)=0 ,
\]
where $\epsilon,\delta\in\{1,-1\}$ record whether $u,v$ change when $x$ changes. For $b=a$ the left side is $s-a+(1+\delta)d+(1-\epsilon)y$. For $b=-a$ it is $s+(1-\delta)d+(1+\epsilon)y$.

If $\delta=1$, set $y=-s$. On $x=-s$ only $a=b=d=-\epsilon s$ is accepted. On $x=s$ we still have the two opposite points $a=b=-d$.

If $\delta=-1$ and $\epsilon=1$, set $a=-s$. For either $y$ we accept $(x,b,d)=(s,-s,s)$. Only for $y=-s$ do we also accept its opposite. If $\delta=\epsilon=-1$, set $d=-s$. Now $(x,a,b)=(s,s,s)$ is accepted for either $y$ and its opposite only for $y=-s$.

In each case fixing one input leaves at most four gates. But on one value of the control bit we have two opposite points and on the other just one point. This contradicts the corollary of \hyperlink{section-small-1.2}{Chapter~4,~§1}.

\Subhead{The two pairs}

We may now take $u=\pi xy$ with $y$ absent from $v$. Setting $x=\pi$ turns $y+u$ into $-y$ modulo three. If $v$ uses all of $a,b,d$, four independent signs and a signed product of three of them remain. They require five gates by \hyperlink{section-small-4.2}{Chapter~4,~§4}. If $v$ uses $x$ and exactly two of $a,b,d$, set $y=\pi$ instead. We get the same contradiction.

Suppose $v=\rho xa$. Set $x=\pi$ and fix $a$. On $-y,b,d$ we have at most three gates, so by \hyperlink{section-small-1.2}{Chapter~4,~§1} the constant
\[
                     c+\pi+a(1+\rho\pi)
\]
must vanish for either value of $a$. Thus $\rho=-\pi$ and $c=-\pi$. Interchanging $y$ and $a$ gives $c=-\rho$, impossible.

This leaves $v=\rho ab$. Setting $y=\pi$ and $a=\rho$ leaves $-x,-b,d$ and gives $c+\pi+\rho=0$ in the same way. This proves the assertion.

\textbf{How many points are accepted?} Subtract $\pi$ from $x+y+\pi xy$ modulo three. The resulting sign is $-\pi$ if $x=y=\pi$ and $\pi$ otherwise. Do the same for the second pair. These two signs and $d$ must agree. Each pair has one way to give one sign and three ways to give the other. The number of accepting points is therefore $3\cdot3+1\cdot1=10$ if $\pi=\rho$ and $3\cdot1+1\cdot3=6$ otherwise.

\Section{three-2}{2}{From five to six dimensions}{From five to six dimensions}

Assume $f\ge6$. We show that each unread sign is the signed product of two signs read. This is the induction statement we need from §1.

\Subhead{Finding a triangle}

Take a blocking assignment $x=s$ as above. Suppose $x$ belongs to no triangle. Fixing $x$ leaves $m-1$ distinct nonconstant signs, rank $f-1$ and potential $Q-4$. The answer no longer depends on the basis bit $y$. We may set that bit to a constant in the circuit without restricting the domain further. This saves two names and at least two gates. Thus the new price is at most $(Q-4)-6$. For $f\ge7$ this contradicts \ChapLink{rank}{8}{full read rank} at equality, since we read only $f-2$ bits. Here and below A rules out a strict saving.

For $f=6$ we have to justify the same conclusion at potential fourteen. The section has rank five, eight signs, four independent bits $w$ read and four unread signs. By A we have exactly four gates. There is a nonzero period reversing the lost basis bit. By \hyperlink{section-spectrum-2.2}{Chapter~2,~§2} the constant term vanishes and there is also a simultaneous reversal of all signs.

Suppose the first period changes some unread signs and fixes others. Take $q$ to be the sum of the directions of one of each. The simultaneous reversal fixes $q$, so $q$ is absent. The first period changes $q$, so projection modulo $q$ preserves the read basis. As in \hyperlink{section-rank-1.2}{Chapter~8,~§1}, the costs are $6\pm2\sigma$ with $3\mid\sigma$. A negative cost is impossible by A. At zero cost there can be no canceling pair. Deleting a completely unread pair gains six since the read basis survives, and fixing a member that is read saves a name and a gate. Either gain exceeds the one unit allowed by the exception. If both costs are six, delete the selected pair where it cancels to get zero cost again. Thus on one side at zero cost the simultaneous reversal survives and the four reads remain independent. In rank four and potential fourteen this is the only nonzero period by the period lemma. Four gates are impossible by the observation in \hyperlink{section-rank-2.2}{Chapter~8,~§2}.

If all four unread signs change, the sum on the section has the form $A_0(w)+(-1)^\xi B_0(w)$, where $A_0$ is a sum of four independent signs and $B_0$ a sum of four distinct characters with phases. Independence of the answer from $\xi$ gives $A_0B_0=0$ over $\mathbb F_3$. A sum of four signs vanishes modulo three precisely when its integer sum vanishes. Thus the integer-valued function $B_0$ is supported on the six points $A_0=0$, and among them we accept those with $B_0=0$. By simultaneous reversal of all signs at least one opposite pair is accepted. If two such pairs are accepted, the support of $B_0$ has size at most two, which is impossible. Indeed, the square of the maximum absolute value of $B_0$ is at most $16$ while the sum of squares is $64$ by orthogonality. Thus the answer detects a single opposite pair, again requiring five gates by \hyperlink{section-small-2.2}{Chapter~4,~§2}.

\Subhead{Lifting the pairs}

Consequently $x$ belongs to a triangle. By the \ChapLink{intersections}{9}{intersection lemma} the triangle has two read names $x,z$ and one unread name $u$. Its other two signs merge when we set $x$ to the product of the triangle. We lose two units of potential and at least two of price. The section is therefore an equality case of index three with the remaining $f-1$ basis bits read. The same holds with $z$ fixed instead.

Let $v\ne u$ be any unread sign. In the first section it is still unread, so by induction it is the product of two read signs up to phase. Neither can be the merged sign. Otherwise the direction of $v$ plus that of another sign outside the triangle would equal the direction of $z$ or $u$ before projection, contrary to disjointness. Thus the expression for $v$ in the original basis uses two names outside the triangle and possibly $x$, but omits $z$. The other section shows that it omits $x$ as well. This proves the induction statement.

The $m-f=f-3$ unread signs now give disjoint pairs among the $f$ reads. Hence $2(f-3)\le f$. In rank six the three pairs use all six inputs.

\Section{three-3}{3}{Ports}{Ports}

\textbf{Three bits.} In each triangle write $\pi$ for the product of its signs. Call its two read signs a pair. Encode each of them by the bit that is one when the sign equals $\pi$. If these bits are $x,y$, the sum of the three signs is
\[
                \pi+\pi(-1)^{xy}\pmod 3 .
\]
Indeed, when $x=y=1$ the three signs are all $\pi$. Otherwise their sum is $-\pi$. A singleton contributes its own sign. We now have three groups of independent inputs, of sizes $2,2,1$ or $2,2,2$. Each group supplies one sign $s_i$. The test is
\[
                  K+s_1+s_2+s_3=0,\qquad K=c+\sum_{\text{triangles}}\pi
                  \quad\text{in }\mathbb F_3 .
\]

\textbf{One free input per group.} Fix one member of each pair to one. Each $s_i$ now depends on a single free bit. Marking the $f-3$ fixed inputs leaves at most three gates. If $K\ne0$, the test is weight one or weight two on three bits, requiring four gates by \hyperlink{section-small-1.2}{Chapter~4,~§1}. Thus $K=0$, which gives balance. The test is equality of $s_1,s_2,s_3$ and needs three gates. Every fixed input was therefore read just once. Either member of each pair could have been fixed, so both are private.

Compare the two words on this face for which the three signs agree. By \hyperlink{section-small-2.2}{Chapter~4,~§2}, at least two XORs have both operands changing between these words. Call these XORs comparisons. None reads a fixed input.

\textbf{Fixing a whole group.} Independently of the preceding choice, set all $r$ inputs of any one group to constants. Each remaining group must now supply the same prescribed sign. On a singleton this accepts one bit value. On a pair it accepts one or three words. The two groups are disjoint, so the number of accepted words is odd. The restricted function has degree $f-r$ over $\mathbb F_2$ and needs at least $f-r-1$ ANDs. An AND reading a fixed input is constant or unary on this restriction. Hence at least $f-r-1$ ANDs of the original circuit avoid the chosen group.

Together with the two comparisons this accounts for all but at most $r-1$ gates. For a pair the reader of its fixed member is among the unaccounted gates, so it is the only one.

\textbf{The common gate.} Every XOR is a comparison. Indeed, a singleton leaves no unaccounted gate. With three pairs, an XOR that is not a comparison would have to be the reader of the fixed member of \emph{each} pair, which would require three inputs.

Consequently the reader of each fixed member is an AND. Exchanging the roles of the members shows that both readers of a pair are ANDs. Both must fit in the one place left for that pair, so they coincide. This gate must detect $x=y=1$ up to output phase. Otherwise the private pair would identify this word with another, although setting the other two group signs to $-\pi$ distinguishes them. This proves the port condition.
\Chapter{bits}{11}{Modifying a majority circuit}{II}{Base cases and the start of the induction}

We analyze the small transitions needed for a list with one dependence. In this chapter the inputs are independent bits of an ordinary circuit. We use the \ChapLink{small}{4}{small cases} and the \ChapLink{prices}{3}{balance of marks}.

\Section{bits-1}{1}{Forms of four-gate majority circuits}{Forms of four-gate majority circuits}

Write $M(a,b,z)=ab\lor(az)\lor(bz)$, where juxtaposition denotes AND. Majority requires four gates. We describe all optimal circuits. Both the cost and the positions where arguments are read matter for the count.

A primary $a$ may feed the root. The root must then be an XOR, since fixing $a$ either way leaves a nonconstant result. The remaining three gates compute $M\oplus a$ up to phase, singling out two opposite points on three bits. By §1 of the small cases this requires two independent comparisons and one AND.

Suppose no primary feeds the root. There are two extra reads. At least one primary is read repeatedly, since otherwise a bottom gate would combine two private inputs whose pair has three distinct rows. A bottom gate with one private argument must be an XOR, since no choice of the other argument can make the first inessential.

\textbf{All gates private.} The root has two branches, one with one gate and one with two. Denote the former by $A(a,b)$. For an XOR root, the derivative of the second branch with respect to $z$ equals $a\oplus b$. Here the derivative is the XOR of the two restrictions. With two gates such a derivative is possible only for a product up to phases with arguments $z,a\oplus b$. Indeed, the branch must use all three inputs. If $z$ feeds the bottom gate the derivative is a product of two unary functions of the remaining inputs, whereas $a\oplus b$ has two ones on a diagonal.

For an AND-type root, normalize to OR by complementing all three primaries and the answer together if needed. Then $A=ab$, since only for $a=b=1$ is majority one independently of $z$. The second branch must be zero on $00$ and pass $z$ through on $01,10$. It uses all three inputs. If its bottom gate combines $a,z$, then at $b=0$ it must compute $az$ up to phase. It will then fail to pass $z$ through at $a=0,b=1$. The same applies to $b,z$. This leaves
\[
                M=A\lor(zT),\qquad A=ab,\qquad
                T=a\lor b\quad\text{or}\quad T=a\oplus b .          \tag{1}
\]

\textbf{A branching gate.} There is only one, with two reads, and just one primary $a$ is read twice. The branching gate is a bottom gate. If it were second in topological order, both final gates would read it and the fourth would read the third. We could then combine the third and fourth tables into one. A later gate cannot have two readers. Hence up to permutation and phase the gate is $T=a\oplus b$. It remains to select $a$ at $T=0$ and $z$ at $T=1$ on independent $a,z,T$.

The root cannot read $T$ directly. It would be an XOR, and the other branch would have to compute in two gates a function taking value $a$ at $T=0$ and $\neg z$ at $T=1$ up to an overall phase. Every pair has at least three distinct rows for this function. If both readers of $T$ occurred in succession, the fourth table, without a read of $T$, would need a primary, a case already excluded. Thus the two readers of $T$ are gates on $T,a$ and $T,z$. The first must be constant at $T=1$, since otherwise on that face the root table would be a projection onto the second signal up to phase. Similarly the second is constant at $T=0$. We obtain either the XOR of two products $a\neg T,zT$ up to phases or, after possibly complementing the three primaries and the answer,
\[
                 M=A\lor(zT),\qquad A=a(1\oplus T),\qquad T=a\oplus b. \tag{2}
\]

\Section{bits-2}{2}{Changing phases and setting constants}{Changing phases and setting constants}

A single change means reversing the phase on a subset of wires from one signal or feeding a common constant into those positions with the wire phases taken into account. This is precisely the change produced by restoring one gate that passed its second input through after the first was fixed. For several successive pass-throughs we may apply the changes in sequence on overlapping sets of ports. We include the output port in this count.

\textbf{One phase change cannot give a constant.} With a primary at the root a nonlinear term remains since the comparisons sharing a variable are independent. In the other versions with an XOR root the derivative in $z$ remains nonconstant. In (1) and (2), unless the phase at the output of $zT$ changed, choose $z$ to make this product vanish. The term $A$ is nonconstant under any phase change, since its arguments in (2) are independent. If the phase changed immediately after the product $zT$, there are still cells with $T=1$ and $A=0$ where $z$ matters. Finally, complementing the answer preserves nonconstancy.

\textbf{Two changes cannot turn majority into $a\lor b\lor z$ or $abz$.} With a primary at the root at most one AND remains, insufficient for degree three. In the other versions with an XOR root the derivative in $z$ stays affine after two changes, whereas for either target function it singles out one cell. Complementing the inputs and output together in the reduction to (1) or (2) merely exchanges the OR and AND targets.

In (1) and (2) the value of $A$ is $ab$. The bit $z$ must remain essential. Thus the path from $z$ to the output allows only phase changes. The new function has the form
\[
        \varepsilon\oplus
        \big(A'\lor(\eta\oplus((z\oplus\alpha)T'))\big).
\]
Each one among the bits $\varepsilon,\eta,\alpha$ costs a separate operation. These three signals each have one reader and occur in neither $A'$ nor $T'$. Changes to $A',T'$ can affect several ports at once. Let $(a,b)=(r,r)$ denote the only cell requiring $z$. For OR we have $r=0$ and for AND we have $r=1$. We need
\[
        A'(r,r)=0,\qquad T'(r,r)=1,\qquad
        \varepsilon\oplus\eta\oplus\alpha=0 .
\]
Hence the path from $z$ uses either two operations or none. With two, $A,T$ remain unchanged. But $T(0,0)=0$ and $A(1,1)=1$. This leaves $\varepsilon=\eta=\alpha=0$.

\Point{\textbullet}If the target is AND, then at $z=0$ we need $A'=0$ in all four cells and $T'=ab$. An XOR yields only an affine function. Obtaining $ab$ from an OR requires complementing both inputs and the output, while substituting a constant makes an input inessential.\par
\Point{\textbullet}If the target is OR, at $z=0$ we need $A'=a\lor b$. In either version we must complement the output of the AND computing $A$. Indeed, without this inversion a product of two unary functions in (1) cannot have three ones, and in (2) the first factor would have to be constant one and the second would be affine. For the product before output inversion to be one at $00$, version (1) requires two more operations. In (2) the last operation must change $a$ at the first port of the product. But we need $T'=1$ at the port paired with $z$ in cell $00$ and $T=0$ in the product before inversion in the same cell. Changing $a$ only at the first port leaves $T$ unchanged. If we also change $a$ in the computation of $T$, both reads of $T$ will agree, which again is impossible.\par

\Section{bits-3}{3}{A weight threshold}{A weight threshold}

Testing for weight zero or one requires at least seven gates on four independent inputs and at least nine on five. Indeed, every pair gives three different rows on the other bits. Some primary must therefore be read repeatedly. Setting it to zero leaves the same problem on one fewer bit. On three bits this is the complement of majority. With six gates on four inputs we would remove exactly two, with both readers passing their second arguments through. Complementing the answer would yield an optimum for majority. At most two changes would give the other phase, which now requires the OR of all three bits. Section~2 rules this out. Passing from four to five requires at least two more gates.

\Section{bits-4}{4}{Two control bits}{Two control bits}

Suppose a function on inputs $d,v$ and three independent bits $w$ has the following restrictions.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcc@{}}\toprule
 & $v=1$ & $v=0$ \\
\midrule
$d=1$ & majority with input phases & zero \\
$d=0$ & truth table of weight three & equality with input phases \\
\bottomrule\end{tabular}\end{center}

At least seven gates are necessary. We apply the count of XORs with two changing operands from \hyperlink{section-small-2.2}{Chapter~4,~§2}. A function of odd weight on $m$ bits has degree $m$ over $\mathbb F_2$, so it needs at least $m-1$ ANDs. If fixing $m-3$ inputs gives equality of the other three up to phases, we also need two XORs. Thus $m+1$ gates are necessary. At equality both operands of every XOR change between the two equal words on this face.

The row $d=0$ has odd weight $3+2=5$ on four bits and the required equality face. It needs five gates. The row $d=1$ also needs five, since fixing the essential bit $v$ to one leaves majority. Thus in a circuit of six gates the bit $d$ is read only once and its reader must be an XOR. Blocking an AND there would also remove a reader of its output.

The whole table has odd weight $4+0+3+2=9$ on five bits. On the equality face $d=v=0$, both operands of every XOR must therefore change. The bit $d$ is fixed on that face, a contradiction.
\Chapter{fivebits}{12}{Two problems on five signs}{II}{Base cases and the start of the induction}

We give two small-case bounds allowing every choice of names read. This chapter concerns ordinary circuits. We will apply both bounds when six signs have a single relation.

\Section{fivebits-1}{1}{Weight four on five bits of even parity}{Weight four on five bits of even parity}

On five bits constrained to have even parity, testing weight four requires at least six gates. If only four names are available, at least seven are necessary. Complementing every bit turns the problem into detecting weight one on five bits of odd parity. With access to four, this leaves a test for weights zero and one on four independent bits, covered by §3 of the \ChapLink{bits}{11}{threshold argument}. Three names cannot suffice since the number of accepting points is odd.

Suppose all five names are read. By §3 of the \ChapLink{small}{4}{small cases} at least five gates are necessary. With five gates exactly one primary or gate has two reads.

\Subhead{Four bits of odd parity}

On four bits of odd parity, testing weight one requires at least three gates. Omitting one bit leaves the complement of majority on three independent bits, requiring four gates. With three gates we obtain a tree with four single-use leaves. The root split $1+3$ is impossible. Both restrictions by the single leaf are nonconstant on their respective layers, so the root must be an XOR. Subtracting the single bit from the answer gives the test for weights one and two on the remaining free triple, impossible with two gates.

Thus the root joins two pairs. On each pair the bottom gate distinguishes $00$ and $11$ since the other pair can be mixed. Normalize the bottom output phases so that $00$ gives 1 and $11$ gives 0. The bottom gate has the same value at both mixed assignments. Otherwise with the first pair mixed the entire root table would be a projection onto the second pair, impossible when the second pair is mixed. The two pairs have the same mixed value. Indeed, if the values are $r,s$, the root table $T$ satisfies $T(p,s)=p$ and $T(r,q)=q$, whence $r=s$.

For $r=s=1$ the pair functions are $\neg(ab),\neg(cd)$ and the root is AND or XNOR. For $r=s=0$ the pair functions are $\neg a\land\neg b,\neg c\land\neg d$ and the root is OR or XOR.

\Subhead{A primary bit branches}

Suppose $x$ is read twice. At $x=0$ we must test weight one on four bits of odd parity. Two positions are removed, leaving exactly a three-gate tree. Both deleted positions passed the other input through up to phase. At $x=1$ we may make two changes on the wires of this tree. Now among the even four-bit words we accept only $0000$. In particular, on the product of two even pairs $\{00,11\}\times\{00,11\}$ exactly one point is accepted. Each argument of the root must distinguish $00$ and $11$ on its pair. The root table including its output phase has exactly one entry equal to one, so the XOR variants are excluded.

If the root at $x=0$ was an OR, we must reverse the output phase. In addition, to accept $0000$ both inputs must now give 0 in place of 1. This requires another insertion on each of the two separate branches, at least three in total.

If the root at $x=0$ was an AND, the output phase stays unchanged. On $\{01,10\}\times\{01,10\}$ the answer is always zero, so in at least one pair both mixed assignments must give 0. On this pair we must change $\neg(ab)$ to $\neg a\land\neg b$. This requires complementing both inputs and the output. Substituting a constant for an argument cannot work either since both inputs are needed.

\Subhead{A gate branches}

Every primary is private. Each bottom pair $x,y$ distinguishes $00,11$, as seen by giving the remaining triple weight one. Thus up to phase the bottom gate singles out $00$ or $11$. If it detects $11$, setting $x=0$ blocks the gate and removes it together with a reader. The name $y$ disappears, leaving only three gates to compute the complement of majority on a free triple. Thus each bottom gate detects $00$.

If $u=[x=y=0]$ has just one reader, that reader cannot combine it with a single bit. Denote the other three bits by $z,w,v$. At $u=0$ any triple $z,w,v$ is possible since the first pair may be mixed or equal to $11$. Only $000$ is accepted. At $u=1$ the triple must be odd and we must detect weight one. In the partial table of $u,z$ against $w,v$ there are three pairwise incompatible rows.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcccc@{}}\toprule
$u,z$ & $00$ & $01$ & $10$ & $11$ \\
\midrule
$0,0$ & 1 & 0 & 0 & 0 \\
$0,1$ & 0 & 0 & 0 & 0 \\
$1,0$ & — & 1 & 1 & — \\
\bottomrule\end{tabular}\end{center}

A single bit cannot encode them. The branching gate $D$ must therefore itself be a bottom gate. Indeed, with at least two positions before $D$ in topological order, at most two remain afterwards. Both must read $D$ and the first of them $J=g(D,L)$ must feed the last. Then one table on $D,L$ would replace $h(D,J)$, which is impossible. If instead $D$ is second and is not a bottom gate, it reads the bottom gate $u$ and a primary $z$, excluded by the table.

Thus $D=u=[x=y=0]$. At $u=0$ we need the single point $000$ on three independent bits $z,w,v$. Removing $u$ and both its readers leaves exactly two gates. Both removed readers passed their other arguments through, so again we have two changes, now with parameter $u$. Choosing phases and leaf order, at $u=0$ we have $\neg z\land(\neg w\land\neg v)$.

At $u=1$ we must accept the three weight-one points on the odd triple and reject $111$. If the output phase changes, rejecting $111$ requires both inputs of the root AND to change from 0 to 1 at $111$. This would require an insertion on each branch besides the output insertion. If the output phase stays unchanged, the single-leaf branch must allow both values of $z$ and needs at least one insertion. The pair $w,v$ now needs the function $\neg(wv)$ since on the odd layer the pair determines $z$ and we must exclude precisely $11$. Changing $\neg w\land\neg v$ to $\neg(wv)$ requires three phase changes. This proves the claim.

\textbf{Corollary.} On six bits of odd parity, testing weight one requires at least seven gates, and with seven all six names are read once. Indeed, setting any bit read to zero leaves the problem of §1. Access to only five names requires at least nine gates by the bound for weights zero and one on five independent bits.

\Section{fivebits-2}{2}{A positive quadruple and a free sign}{A positive quadruple and a free sign}

Suppose $u_1u_2u_3u_4=1$ for four signs with this single relation. Add an independent sign $z$. When $c\ne0$, testing whether the sum is zero requires at least six gates even if all five names are available.

Let $P,N$ be the indicators of the all-plus and all-minus points of the quadruple. Two gates suffice for each point, using a conjunction of three literals on any three names. Degree and rank force precisely this in a two-gate optimum. Computing $P,N$ together in three gates is impossible. Indeed, the first indicator obtained, say $P$, has an AND on two plus signs as an ancestor. At $N$ both this AND and $P$ are zero. Their common zero set contains more than one point even after fixing any one additional sign consistently with $N$. A single last gate cannot isolate the second point.

The indicator $D$ of the other six points, those of weight two, requires three gates. On three of the four names this is the complement of equality, and on four names connectivity requires at least three gates. Crucially, no phase changes or constant substitutions on the wires of such an optimum can give a single-point indicator. With three names we have two XORs sharing an input followed by an AND up to phases. One AND is insufficient by degree. Four names give a formula. For a root split $1+3$ both restrictions by the single sign are nonconstant, so the root must be an XOR. Taking the XOR with that sign, expressed as the parity of the other three, gives majority of three up to phase. Two gates cannot compute it. For the split $2+2$, when the signs within both pairs agree the test asks whether the pairs differ. Thus the root is an XOR. After any changes, on this rectangle we obtain the XOR of two unary functions up to phase or a constant. The same holds on the product of two mixed pairs. These rectangles cover the admissible domain and the weight on each is even.

We may reverse all signs and the whole sum, so take $c=1$. The sum of the quadruple equals $1$ at $P$, $-1$ at $N$ and zero elsewhere. For $b=[z=-1]$ we have
\[
                          F(0,u)=P,\qquad F(1,u)=D .
\]
Flipping $b$ changes the answer everywhere except at $N$, where it is identically zero.

Suppose a minimum circuit has at most five gates. If $b$ is read at least twice, setting $b=1$ leaves three gates for $D$. Thus there are exactly two reads, both pass the other input through, and there are no other deletions. At $b=0$ the same positions merely change the phases of the signals passed through or supply constants. This cannot produce $P$. Thus $b$ is private.

Follow the unique path from $b$ until the first AND or the first branch. Up to that point only XORs occur, so the bit transmitted has the form $b\oplus Y(u)$ and the graph makes the other incoming signals independent of $b$. With no AND or branch all the way to the output, $F$ would also change when $b$ changes at $N$.

\textbf{An AND comes first.} Its partner, including phase, equals $1-N$. Indeed, it must enable the gate at the other seven points and cannot be constant in a minimum circuit. Denote the partner by $E$. Compute the same $E$ separately and feed one to its readers in its place. The resulting answer $L$ agrees with $F$ outside $N$, so it suffices to multiply by $E$ at the end. Computing $E,L$ together takes at most four gates. Indeed, we can bypass at least the indicated AND while retaining the whole computation of $E$. Set $b=0$. This eliminates at least one further position. If the first reader of $b$ was bypassed, the bit $b$ passed through it has another port since outside $N$ the result depends on $b$. It cannot itself be all of $L$ since $F(0,u)$ is nonconstant even outside $N$.

Thus three gates give $E$ and $L(0,u)$. The second has no gate $E$ among its ancestors, so two gates suffice for it. Of its two possible values, the indicator of $P$ and the indicator of $\{P,N\}$, the latter requires three gates. This leaves $P$. Together with $E$ we have computed both point indicators with fewer than four gates, which is impossible.

\textbf{A branch comes first.} Let the branching signal be $H=b\oplus Y(u)$. For each $u$ we can set $H=h$ independently by choosing $b=h\oplus Y(u)$. Both answers on the quadruple can be computed by removing the last XOR defining $H$ and substituting $h$ at every one of its ports. Their weights sum to seven. The side with odd weight has degree three on three independent bits and needs two ANDs. Thus $H$ has exactly two readers, both passing the other input through on that side. Bypassing them leaves exactly two ANDs on three independent signs. There are no further deletions. In particular the path from $b$ to $H$ contained exactly one XOR, since otherwise replacing $H$ would also remove its private predecessor.

Suppose first that a gate computed $Y$. It survived on the odd-weight side, so it belongs to the tree of the two remaining ANDs. If it is the upper gate of the tree, the single bit $Y$ determines the answer for both phases of $h$. If it is the lower gate, both answers are determined by $Y$ and one additional primary $u_i$. Indeed, passing to the other phase of $h$ only changes phases or sets constants at the two pass-throughs. Yet from the two answers and $Y$ we recover $P,N$. Simply set $h=Y$ and $h=1\oplus Y$ for $b=0,1$, respectively. A bit $Y$ on two signs and one additional sign cannot single out both points. Among three independent signs, the all-plus pair and the all-minus pair would need distinct singleton classes under $Y$, impossible for one bit.

It remains that $Y$ is a primary up to phase. One side of $h$ gives three ones and the other four. Indeed, $P$ requires $b=0$ and the six mixed assignments require $b=1$, with every primary taking three plus signs and three minus signs there. The four-point set consists of $P$ and the three mixed assignments with the selected sign negative. This is not an affine hyperplane since the signs there split in the ratio $1:3$. Yet changing phases and substituting constants for wires in a two-AND formula on three independent bits can give weight four only for a literal. If three or two leaves remain essential, the weight on their own cube is odd. This contradiction proves the claim.
\Chapter{cubes}{13}{Independent signs in ranks four and five}{II}{Base cases and the start of the induction}

In the \ChapLink{all}{1}{main induction} we prove P and R for four and five independent signs. This means that $G=3n-6$ implies $c=0$ and that all such circuits admit an LA labeling. By bound A every circuit under consideration has $I=n$ and minimum cost. We also need the three-independent-bit cases from §1 at the \ChapLink{all}{1}{start of the proof} and §§1–2 of the \ChapLink{small}{4}{small cases}.

Sections~1--2 give a common argument for ordinary circuits. In Lean, \texttt{four\_independent} and \texttt{five\_independent} separate the price bound from the labeling argument. After eliminating the equations, the price bound invokes \texttt{kLower\_four} or \texttt{kLower\_five}. At the end of §2 we give the edge count used in both of these proofs and the formula argument for four inputs. Section~3 treats the remaining equations.

\Section{cubes-1}{1}{Primaries feeding ANDs}{Primaries feeding ANDs}

Let $n=4$ or $5$. At smaller lengths starting from three we have the exact formula and an LA labeling of every critical optimum. Consider an ordinary circuit of size $3n-6$ either with $c\ne0$ or critical without an LA labeling. Each primary has at most two reads. Indeed, one of its restrictions can be chosen to leave a noncritical problem, allowing only two deletions by \ChapLink{prices}{3}{mark propagation}.

In the critical problem no primary can directly feed an AND. With two reads, direct blocking would give a third deletion. With one read, writing $J=xU$ after choosing phases, blocking by $U$ requires rejection. Indeed, $U$ is independent of $x$, and adjacent weights cannot both be accepted. The partner cannot be a primary since every coordinate face contains an accepting point. If it branches, we may feed one to all its readers and multiply the answer by $U$. The continuation under this substitution depends on $x$, so the marks count and the circuit becomes shorter. If $U$ is private, blocking by $x$ removes $U,J$ and the continuation of $J$.

In the noncritical problem choose such a circuit with the fewest primary inputs to ANDs. Normalize $x$ so that $x=0$ leaves a critical problem. If there are two reads and one is at an AND, blocking must occur at zero since one allows only two deletions. Thus write $J=xU$. The second read is at an XOR. Two blockings in one phase would cost four deletions, except when the second gate with the same $x$ directly reads a private $J$, in which case we can shorten. Indeed, after the first blocking the mark from $J$ could disappear on the way to the second read of $x$ without a further bonus only by a pass-through. To avoid a blocking bonus at the second read, that mark is needed directly at its other port. Reading $J$ together with $x$ at an XOR is also excluded. The budget permits $J$ just one reader, and a single table on $x,U$ would replace the two tables. By the three-deletion budget $J$ has exactly one reader, $T=J\oplus L$ or $T=(1\oplus J)L$ after choosing phases. At $x=0$ we remove $J,T$ and the second reader of $x$, leaving a critical optimum with an LA labeling. At $x=1$, bypassing $J$ and the read at the XOR leaves the same graph up to phases and the restoration of $T$ with $U$ in place of $J$. The smaller optimum gives definite labels to every predecessor of $T$. Bypassing the second reader of $x$ may pass one of these signals through.

\Subhead{Transfer with one gate}

We give the phase change argument, which will be useful again. Let $F(w)$ be the answer at $x=1$ and $\Phi(w,v)$ the result of supplying an independent bit $v$ in place of $T$. For the labels $b,e$ of the signals $U,L$ we have
\[
      U(\bar w)=U(w)\oplus b,\quad L(\bar w)=L(w)\oplus e,\quad
      \Phi(\bar w,v\oplus e)=\Phi(w,v).
\]
The last identity holds for both values of $v$ since the critical graph passed $L$ through here. We can compute $F(w\oplus t\mathbf 1)$ with a new bit $t$ using one extra gate. For an XOR reader add $bt$ to $T$. For an AND reader with $e=0$ add $bt$ to $U$ at this port. For an AND reader with $e=1$ take $D=U$ for $b=0$ and $D=[U=L]$ for $b=1$. Then $D$ is invariant under complementation. On $D=0$ we have $T=L$ at both points, so the answers agree and are zero since $F(w)$ and $F(\bar w)$ test for two different values of the sum. On $D=1$ we have $T=0$ at both points. For $e=1$ we have $\Phi(w\oplus t\mathbf1,0)=\Phi(w,t)$. Thus $D\land\Phi(w,t)$ suffices. We remove $T$ and add at most two gates. But multiplying the sum by $(-1)^t$ shows that this is a critical problem on $n$ signs. The gate count is at most $(3n-6)-2+1$, contradicting A at the current rank.

If $x$ is read only once, at $J$, its partner $U$ is private and is not a primary, as in the critical problem. The three deletions allow blocking only at zero, and again $J$ has a single reader $T$ passing through at $J=0$. Move $U$ to the output as a factor. If $T$ is an AND, then $x$ now feeds it alone and blocks at one, impossible by the condition just verified for any such input. If $T$ is an XOR, the number of primary inputs to ANDs has decreased since both factors are computed by gates. Both cases give a contradiction.

\Section{cubes-2}{2}{Mask rank and degree}{Mask rank and degree}

Let $A,X$ count ANDs and XORs. In each input of each AND expand all XORs, treating earlier ANDs as separate symbols. Call the linear part in the primaries its mask. A shift in the common kernel of the masks preserves every AND in computation order, so it is a period or an antiperiod. There is no antiperiod since the truth table weight is not half the cube. For $n=4$ the weights are six or five, and for $n=5$ they are ten or eleven. By the \ChapLink{spectrum}{2}{period lemma} the only possible nonzero period is simultaneous complementation when $c=0$. If this shift is in the kernel, all masks are even and we obtain an LA labeling. Thus the rank is $n$, giving $X\ge n$ since a nonzero mask at an AND input can now come only from an XOR output.

For $c\ne0$ the weight is odd and the degree over $\mathbb F_2$ equals $n$. Hence $A\ge n-1$. Indeed, write the output as an affine form in the inputs and AND symbols, then substitute the ANDs in reverse order. In multilinear form each substitution of a product of two affine forms increases degree by at most one. For $c=0$ the same bound holds. On the face $x_n=0$ we need a noncritical function of odd weight and degree $n-1$. We can save one AND if arbitrary XORs are allowed. Take the first AND with an odd mask. Depending on the value of this input, flip all primaries or leave them alone so as to block the gate. XORs suffice to make the choice. Indeed, all preceding AND inputs have even masks and the selected input changes by one under simultaneous complementation of the primaries. The choice is affine in the original primaries and the preceding AND results. All earlier ANDs are preserved, subsequent computation uses the chosen assignment, and the answer stays unchanged. Hence $A-1\ge n-2$.

Thus $2n-1\le3n-6$. Only $n=5,\ X=5,\ A=4$ remains. Every XOR feeds an AND directly, the XOR masks form a basis, and the output is an AND.

\textbf{Inputs to a first AND.} Consider a bottom XOR $P$ on two primaries. When their signs agree we obtain the same type of problem on four inputs with the new sign reversed. In the noncritical case we can remove at most two gates, so $P$ is private. In the critical case if $P$ branches it has exactly two readers, both passing through. This gives a critical optimum with an LA labeling. Restore $P$ with label zero and give its readers the labels of the arguments passed through. Only an AND reader with an odd second input can violate the rules. A single such error is impossible. Indeed, treating its output as a separate input with label one gives an unchanged answer under complementation. When $P$ blocks, the original and complemented assignments feed the same constant to that port. By the labeling this means that either constant works at the original assignment. Thus we could always pass the second input through and remove the AND. Hence if there is branching, both readers are ANDs and both second inputs have label one.

Thus every XOR with no AND ancestors is a bottom gate. Otherwise a bottom XOR would have an XOR reader besides its required AND reader. Both inputs to a first AND are bottom XORs $U,V$, both private. Indeed, if one branched, the other would have label zero, which we have just excluded.

Take a shift that changes only the mask of $U$ among the basis masks. When $V$ blocks, every AND is preserved in computation order, and so is the answer. Here we use that among all XORs only $U$ changes its linear part and that it is private. Let $B$ be the sum of signs changing under the shift and $C$ the sum of the others together with $c$. Both groups of variables are nonempty since the mask of $U$ is even and changes. At $B\ne0,\ C\ne0$ the answer differs, so $V$ takes one value throughout this set. This is possible only if the input pair of $V$ is exactly one of the two groups of variables. Indeed, if its inputs lie in different groups, flipping all of group $B$ changes $V$. If both lie in a group with a third variable, for either choice of their signs we can obtain a nonzero sum by choosing the third sign.

Thus the pair of $U$ shares exactly one sign with the pair of $V$, since the mask of $U$ changes. The common primary is read nowhere else since both allowed ports are occupied. Fix the two unshared signs of the pairs so that the inputs of the first AND are opposite for both values of the common primary. Its value will have no effect on the answer, yet we can choose the other two free signs to make the sum without this primary, including the constant, nonzero. This contradiction proves the claim for ordinary circuits.

\Subhead{Counting branches in the formal proof}

Here is the starting point of the two separate lower bounds in Lean. In a minimum ordinary circuit for $L(n,r)$, $n\ge4$, let $d_1$ be the number of primaries read once and $B_\oplus,B_\land$ the numbers of XORs and ANDs read at least twice. We claim that
\[
                        d_1\le 1+B_\oplus .
\]

Fix two primaries $x,y$ and call the other inputs $z$. For every $z$ the answer depends on both $x$ and $y$. Indeed, it tests whether $x+y$ is zero, one or two. In particular we can obtain both
\[
                     \neg x\land\neg y,\qquad x\oplus y
\]
by taking $z$ of weight $r$ or $r-1$ modulo three, respectively. In either case take the least nonnegative representative and put that many ones first. There are at least two spare coordinates. The coefficient of $xy$ over $\mathbb F_2$ is one in the first test and zero in the second.

Starting from a primary read once, follow the path through private XORs. Stop at a branching XOR or at the first AND, whichever comes first. The path cannot end at the output without either event, since flipping the primary would then always flip the answer. Assign the primary to the branching XOR if it comes first.

Two primaries $x,y$ cannot be assigned to the same XOR. All their paths to the output would pass through it. For fixed $z$ its value is affine in $x,y$, and the answer is a nonconstant unary function of that value. This excludes the first of the two tests.

Suppose two primaries $x,y$ remain unassigned. At the first AND reached from $x$, the other operand $U$ is independent of $x$ and can attain its blocking value by minimality. It must depend on $y$. Otherwise at a setting of $z$ giving that blocking value, neither value of $y$ would allow $x$ to affect the answer. Thus the first AND reached from $y$ is no later than the one reached from $x$. Interchanging $x$ and $y$ shows that it is the very same gate.

Both operands of this gate are affine in $x,y$ with coefficients of $x,y$ independent of $z$, since only XORs have occurred on the paths. The coefficient of $xy$ in their product is therefore independent of $z$. Once again all paths from the pair to the output pass through the gate. For fixed $z$ the answer can only preserve or complement its value, leaving this coefficient unchanged. The two tests contradict this. Hence at most one primary remains unassigned, proving the claim.

Write $d(v)$ for the number of gates reading $v$, and put $E=\sum_v\max(0,d(v)-2)$ over all primaries and gate outputs. Put $q=1+B_\oplus-d_1$. Each gate has two distinct operands, and every gate other than the output is read at least once. Counting the $2G$ incoming edges at their sources gives
\[
\begin{aligned}
           2G&=(2n-d_1)+(G-1)+B_\oplus+B_\land+E,\\
            G&=2n-2+B_\land+E+q .
\end{aligned}
\]
All three extra terms are nonnegative. At four inputs and six gates all vanish. Thus each signal has at most two readers and only XORs can branch among the gates.

At five inputs a bottom gate must read a primary that is read again. Otherwise the two tests above would both factor through the same bit on the pair, up to complementation. Fix this repeated primary to leave a noncritical four-input test. Once the seven-gate bound for this test is known, the two deleted reads give $G\ge9$. At nine gates we have exactly one unit to distribute among $B_\land,E,q$.

\Subhead{A four-input formula in the Lean proof}

Here is a separate way to exclude the formula case in the four-input lower bound. After complementing all inputs if needed, the noncritical test $F$ accepts weights zero and three. We claim that every formula for $F$ needs at least eight leaves. Since a binary tree with six gates has seven leaves, a six-gate circuit would have to reuse an intermediate result.

Suppose there are at most seven leaves. Each bit is essential, so some bit $x$ occurs just once. Let $w$ be the weight of the other three bits. Then
\[
               D_xF=F|_{x=0}\oplus F|_{x=1}=[w\ne1].
\]
On the path from $x$ to the root, an XOR leaves the derivative unchanged. An AND multiplies it by the bit that says whether the other input enables the gate. Hence the derivative is the product of these enabling bits.

The support of $D_xF$ projects onto every pair of the other three bits. Indeed, set the third to their disjunction. Every nonconstant factor of the product must therefore use at least three leaves, since it is one throughout the support. Two such factors use up all six leaves outside $x$. If there is only one nonconstant factor, it computes $D_xF$ and needs at least five leaves. Otherwise, compiling the formula with one gate per internal node and complementing its output would test weight one on three bits with at most three gates, contrary to \hyperlink{section-all-1.2}{Chapter~1,~§1}.

Thus at most one leaf belongs to a sibling at an XOR. On the support of $D_xF$ every AND on the path passes its argument, up to phase. There the restriction $F|_{x=0}$ must be constant or a literal. This is impossible. Keep any one of the three bits zero and change the other two from $00$ to $11$. Both points are in the support, yet the answer changes.

\Section{cubes-3}{3}{The possibility of a cycle}{The possibility of a cycle}

For four inputs $\beta=3$, so \ChapLink{prices}{3}{§4 on the linear system} reduces the problem to an ordinary circuit. Take five inputs. We have nine units for the equations and gates together. Whenever an auxiliary occurs in just one equation, solve that equation for it and compute it by an XOR tree before the ordinary gates. This preserves the price and the values at all AND ports. Continue until the system is empty or every auxiliary occurs in at least two equations.

\Subhead{How many primaries can enter the system?}

Suppose $h>0$ equations remain, of total cost $r$. Write $p$ for the number of primary positions in them, counting repetitions, and $g$ for the number of ordinary gates. Then
\[
                  4\le h\le r,\qquad p<r,\qquad g+r=9 .
\]
Indeed, there are $h$ auxiliary columns. If each occurred twice, the sum of the rows of the auxiliary matrix would vanish. Thus there are at least $2h+1$ auxiliary positions among the $2h+r$ positions. This gives $p<r$. Some row contains at least three auxiliaries. Each occurs again in a different row, and those three rows are distinct since two rows cannot share a pair of names. Hence $h\ge4$. Each row costs at least one.

If the forms entering the ordinary circuit do not span rank five, some nonzero shift fixes them all. The answer is then unchanged, so by \ChapLink{spectrum}{2}{§2} the list is critical and the shift reverses all signs. It gives an LA labeling, with zero labels throughout the ordinary circuit. We may therefore assume full rank. A connected circuit with $g$ gates reads at most $g+1$ different inputs. Hence $g\ge4$ and $p\le4$.

\Subhead{At most three primary positions}

Fix a primary in an equation, or any primary if $p=0$. Choose its sign so that the new constant $c+s_i$ is nonzero. Every auxiliary is now an affine function of at most two remaining primaries. Their XOR costs one gate and supplies every such function up to phase, since constants and the primaries themselves are free. Together with the $g\le5$ ordinary gates we get at most six gates on four independent inputs. The noncritical case requires seven by §§1--2. The argument applies for every initial value of $c$.

\Subhead{Four primary positions}

Now $r=5$ and $g=4$. The ordinary circuit reads exactly five independent affine forms and is a read-once formula. Indeed, the four gates have eight input positions. The five leaves and three intermediate results already account for all eight. One primary $x$ occurs in no equation. It must itself be a leaf, since otherwise flipping $x$ would be a period fixing the other four signs.

First take the critical case. In the new coordinates simultaneous complementation acts by a fixed vector of changes to the leaves and preserves the answer. Each subformula changes by a constant bit. To see this, fix the other leaves so that every gate along its path transmits its value. This is possible by independence and the fact that each sibling takes both values. After the shift the same path must still transmit, since the answer as a function of the selected leaves is unchanged and nonconstant. Comparing the two output phases proves the assertion. At an AND the two arguments attain all four pairs. A shift of their two bits can change the AND by a constant only if both bits stay fixed. These are precisely the rules for LA.

\Subhead{A leaf and its derivative}

For the noncritical case normalize $c=1$. Write $F$ for the answer and $D_xF=F|_{x=0}\oplus F|_{x=1}$. Flipping $x$ changes no other leaf. If its path to the root contains only ANDs with phases, $F$ is monotone in $x$ after a fixed choice of phase. But the all-plus assignment and an assignment with three minuses including the sign of $x$ are both accepted. Flipping $x$ alone rejects in each case. The two changes have opposite orientations.

There must therefore be an XOR on the path. At the first such XOR the sibling cancels from the derivative. Above it the derivative either stays unchanged at an XOR or is multiplied by the enabling bit of the other argument at an AND. No leaf of the canceled sibling can occur again. Flipping one such leaf preserves $D_xF$. In the original coordinates this is a fixed nonzero shift of the other four bits, by independence of the five affine forms.

Let the other signs be $u,v,w,t$. The derivative vanishes precisely when
\[
                            1+u+v+w+t=0\quad\text{in }\mathbb F_3 .
\]
Indeed, otherwise exactly one choice of the sign of $x$ gives acceptance. Suppose a period of the derivative flips $u$. Its zero set contains both $(-,-,-,-)$ and $(-,+,+,+)$. After the shift, $u$ is positive in both points and the other three signs still cancel in pairs between them. The two left-hand sides therefore sum to $4$, impossible modulo three. This excludes every nonzero period and completes the proof.
\clearpage\pdfbookmark[0]{III. Triangles and tight restrictions}{part-III}
\Chapter{free}{14}{A free bit and a direct negative quadruple}{III}{Triangles and tight restrictions}

We use the \ChapLink{all}{1}{definitions} and the \ChapLink{prices}{3}{substitution rules}. Here we count gate savings separately from names lost. We prove a lemma on a free sign and then analyze the substitution for a majority gate.

\Section{free-1}{1}{A free bit}{A free bit}

Suppose that for each admissible assignment to the other names both phases of bit $t$ are available and it has no effect on a nonconstant answer. The graph is structurally normalized. Every ordinary gate has a path to the output, row widths are at least three, rows have no repetitions, auxiliaries of degree two without external ports have been merged out and all remaining auxiliaries have degree at least two. For §1 we need only exclude repetitions of $t$ itself within a row. Other terms on the right may remain separate. We count before any functional simplifications that could use the irrelevance of $t$.

If $t$ occupies a position, we can remove at least two units of $G$ along with it. For two positions the constant marks suffice. For a single port at an AND we block. For a sole external XOR using $t$ we substitute its other argument for $t$ in the appropriate phase, removing this XOR and at least one reader. Neither $t$ itself nor an XOR with the sole port of $t$ can give the output since the answer is independent of $t$.

If $t$ occurs in the system, its column $N_t$ on the right is nonzero. For any $B$ in the support of $A^{-1}N_t$ set $B$ to a constant and make $t$ an auxiliary in place of $B$. This column exchange preserves invertibility. At each outside assignment the solution gives an admissible choice of $t$, possibly depending on the assignment. The positions of $B$ save at least $d_B\ge2$ units. Every width after substitution is at least two, so if $t$ is dead we can eliminate it without loss before contracting rows.

\Subhead{Three deletions}

First extract private output rows with a port at an XOR. Delete their unit columns together with the corresponding rows and turn the positions of other symbols in these rows into external ports. A maximal XOR tree consists of an XOR immediately before a branch, an AND or the output, together with all XOR ancestors attached to it by private edges. Suppose all occurrences of $t$ are in rows or XORs, and \textbf{after extraction} no row or such tree contains two occurrences of $t$. Then at least three deletions are possible. If $t$ remains in the system and $d_B\ge3$, the column exchange suffices. For $d_B=2$ the sole port of $B$ leads to an AND, since $B$ itself changes when $t$ changes and cannot be the answer. Choose the blocking phase to obtain the third deletion.

If $t$ lies outside the system, choose the XOR block with $t$ whose root comes first and write it as $H=t\oplus L$ with a suitable phase. By the choice of root we can obtain $L$ without $t$. Regroup the XORs within the tree, leaving inputs on branching edges untouched. A path from another occurrence of $t$ to $L$ would go through the root of an earlier block. In the other reads of $t$ substitute $L$ with the phase that makes $H$ the desired constant. The signal $H$ itself cannot give the output, since otherwise the output would change when $t$ changes. The final XOR disappears, followed by two reads or a single AND and its continuation. We may reorder the computation since in the graph the substituted signal $L$ depends on no read of $t$.

We can conveniently check these conditions on a second graph of the same structure with different phases. If $t$ is essential there and has only two reads, they cannot meet before branching in one row or XOR tree. We can make all the relevant regroupings and identifications simultaneously in both graphs without using agreement of particular phases, even when substituting constants on one side.

\Subhead{One read}

Suppose $t$ occupies exactly one position, in a row or XOR. Assume the circuit was optimal before the bit became irrelevant, and the sole bit read here is free in both graphs. In passing between graphs we may identify other primaries up to phase without simplifying the graph. We need the following alternative. Either we save at least four units of $G$, or after extracting private output rows, $t$ lies outside the matrix, its first maximal XOR tree has a single port at an AND, and the other argument of that AND is a primary or branching signal with no ancestor $t$.

Extract all private output rows. If the sole occurrence of $t$ remains in row $i$, each responding $B$ with $(A^{-1})_{Bi}=1$ now has $d_B\ge3$. For $d_B\ge4$ column exchange suffices. If $i$ retains at least three positions after substitution of $B$, deleting the row of the dead $t$ gives the fourth unit. Otherwise $w_i=3$ and all responding names occur in $i$. Their number is odd and at most two, hence one. Indeed, row $i$ has scalar product one with column $i$ of the inverse matrix, and bit $t$ occupies one of the three positions. The column of this unique $B$ is the unit vector for row $i$. Extract its definition too as an XOR with two reads.

Outside the system we may replace the root $H=t\oplus L$ by any signal computed without $H$ or $t$. The final XOR disappears. With three readers their marks suffice. With two readers including an AND, choose a blocking value for it. With two subsequent XORs take the earliest reader block by root, $R=H\oplus K$. A repetition of $H$ in it would contradict optimality of the original circuit. The choice of root makes $K$ available without $H$. Replacing $H$ by $K$ up to phase also removes $R$, which cannot be the output since the answer remains nonconstant after this substitution. We also lose two readers of $R$ or its sole AND and the continuation. In particular this rules out the newly extracted $B$ with two reads. With only one port of $H$ at an AND and a private gate as partner, choosing the blocking value again gives four. The other cases give the required alternative.

\Section{free-2}{2}{Cost of a quadruple}{Cost of a quadruple}

Suppose $V=Q-6,\ Q\ge18,\ k\ge4$ and the list has a direct negative quadruple. For $k=4$ assume in addition that $c\ne0$, or the remainder $W$ contains a triangle, or its sum $S=c+\sum W$ never vanishes. We can then replace the quadruple by a single free sign, saving at least six units of $V$ in the reversible linear system model. The potential drops by six, leaving equality with $Q'=Q-6$. For $Q'=14$ we have $k=4,\ f=6$ and the exception in A is impossible since the list of five contains an independent direction.

For $Q\ge22$, P in smaller ranks now gives two exclusions. First, a triangle that is not direct cannot coexist with the quadruple. Every relation contains the whole quadruple or none of it, so replacement would preserve a relation linking this triangle to the rest. Second, for $k\ge5$ a triangle-free violation of P has no such quadruple since the violation involving $c$ or odd relations would survive.

Denote the other $m-4$ signs by $W$. They have rank $f-3$ and index $k-2\ge2$. After replacement we need
\[
             g(t,w)=[S(w)+s_t=0],\qquad S=c+\sum W .
\]
The sum of the quadruple is a nonzero sign opposite to the majority of any three of its signs. The sensitive set of $w$ is given by $S\ne0$. It is nonempty and meets every affine hyperplane in the domain of $W$. Otherwise every nonzero direction on such a hyperplane would have multiplicity at least two. For $k\ge5$ this contradicts $m-4<2(f-4)$. For $k=4$ equality would require all the directions of $W$ to form pairs in projection over $f-4$ independent directions. There are no constant terms on the hyperplane except $c$, so $c=0$. Then $W$ admits a simultaneous flip by a shift along the hyperplane and has no triangles, contrary to the additional assumption. Since the quadruple is free over $W$ we must read at least three names.

\Subhead{Four names read}

Keep the signs of any pair opposite. Both signs of the other pair are equal and transmit $t$ up to phase. We need to save three gates, since three names disappear. If some pair has at least three reads in total, it suffices to set its signs to opposite constants. Thus every sign is read once. If two inputs feed the same gate, using this pair to transmit the common bit makes the gate pass it through up to phase by essentiality of $t$. Remove the gate and set the other pair to constants, retaining both its reads in the count. If the inputs feed different gates and one port is at an AND, choose the opposite pair containing this input to block the AND. This single-input blocking gives a third deletion. Even if the other member of the pair occurs in the system, one constant in its row leaves width at least two. Further simplifications can wait until after external propagation of marks.

Suppose only rows and XORs remain. Feed equal signs to one pair and opposite signs to the other. The bit of the second pair is now free for each value of the first and all other admissible inputs, and the answer is independent of it. Its occurrences cannot meet within one block, in particular within one row. Otherwise exchanging the roles of the pairs would make it inessential when it must transmit the answer. Thus §1 gives three deletions.

\Subhead{Three names read}

We must test $g$ on the majority of $x,y,z$ up to phase, since the fourth sign is determined by these and is unavailable in the graph. Suppose we cannot save four gates and two names. Then any two of the three have at most three reads in total, by setting them to opposite constants. A lower cost $V$ is already impossible. Transformations preserving cost in this part use only these three names of the quadruple and the original names in $W$.

If $z$ is private and occurs in a row or XOR, then at $x=y$ it is irrelevant and the common bit transmits $t$ up to phase. The single-read alternative of §1 applies, with four deletions impossible by assumption. Thus after extracting private output rows the only path from its first XOR block passes through an AND with a primary or branching partner.

\textbf{A repeated read.} Suppose $x$ is read twice. The names $y,z$ are private, and fixing $x$ and either of them to opposite constants removes exactly three positions, leaving an optimum in $G$ for $g$ on the available inputs. Here optimality is under the assumption that four gates cannot be saved. Any further shortening would give the required six units of $V$. None of the three feeds an AND. Indeed, two of them cannot directly feed the same AND with one private input, since blocking by the other and fixing the third oppositely still requires distinguishing the values of the private input. Otherwise, when a private input blocks and $x$ is fixed oppositely, the external AND has a single mark and the two reads of $x$ cannot generate a constant before it without another single-input blocking. For an AND reading $x$ choose the member of $y,z$ that shares neither a gate position nor a row with the other read of $x$. This is possible since $y,z$ cannot be in one row. Otherwise flipping both would preserve the answer for sensitive $w$ with initially equal $y,z$. The first three positions are now distinct and blocking gives the fourth. In the linear system a single substitution in a row of width at least three leaves width at least two. We can process explicit repetitions and further constants after counting the external single-input blocking.

By the single-read rule already proved for $z$, an AND lies on every path from this bit. Its partner $B$ is a primary from $W$ or a branching signal. Set $x,y$ to opposite values. The port on the side of $z$ cannot become constant since that bit is essential. After fixing $x,y$ the partner is independent of $z$, since the path from $z$ does not branch before this AND. A branching $B$ cannot be marked constant, as each reader beyond the first would give slack. If a signal is bypassed, the value passed through inherits all its uses. The external graph has no single-input blocking, so each such port retains at least one read through the pass-throughs. Inside the system after extracting private outputs neither $y,z$ occurs, so the only primary substituted is $x$ and each width stays at least two. Contract two-term rows by substitution up to phase. If the partner's affine value on the domain of $W$ is constant, it must be enabling by essentiality of $z$, and bypassing the AND would give the fourth deletion. If it is nonconstant, the blocking hyperplane would be insensitive, impossible by the initial rank count. If instead an ordinary branching gate is passed through, move its factor to the output. Feed the enabling constant to all ports of $B$ while retaining the computation of $B$ itself, and multiply the output by its literal. Blocking by $B$ forces rejection, and on passing through $z$ remains essential, so we gain two marks at the cost of one additional AND. This is a strict improvement, excluding repetition.

\textbf{All three read once.} Among optima with the same inputs minimize the number of ANDs with exactly one of the three names as an ancestor. Ordinary XORs before nonlinear gates need not belong to the matrix. The rule for a single read of $z$ applies to each of the three. Thus after extracting private outputs none of the three occurs in the internal equations. The earliest AND receiving these names directly or through their first XOR blocks cannot receive two names at once. Otherwise the one-bit output of this AND would have to transmit three distinct functions of the third bit at a sensitive $w$. Two single-use names in one XOR tree are likewise impossible by flipping both.

Thus this AND receives one name. Its other argument depends only on $W$. When this argument blocks, the answer must be zero since at a sensitive $W$ every name is essential. Remove the AND by setting its other argument to the enabling phase here, retaining the other reads of that argument, and multiply the output by it. The new AND has all three names among its ancestors since the continuation depends on all of them and the factor is independent of them. For the other surviving ANDs the set of ancestors among the three names is unchanged. This contradicts the choice of optimum and proves the claim.
\Chapter{triangles}{15}{Lifting triangles}{III}{Triangles and tight restrictions}

Assume $V=Q-6$. We use P in smaller ranks and apply the \ChapLink{all}{1}{symmetry argument of §3} to critical projections there. In the notation of that section, R says that we can use LA as soon as we have excluded every obstruction. The \ChapLink{prices}{3}{cost rules} identify the ports on which to test this.

\Section{triangles-1}{1}{Scope}{Scope}

Suppose $Q\ge20,\ k\ge4$. By the \ChapLink{rank}{8}{rank lemma} the names read span the whole space. By \ChapLink{intersections}{9}{counting collisions} all triangles are pairwise disjoint. Each triangle containing a name read contains exactly two such names, both private. We prove P whenever a triangle is present.

Section~5 also applies for $f=5,\ m=6,\ Q=18$ if the only relation is a triple. It is necessarily direct and at least two of its names are read. Setting any member read to phase $\pi$ costs two and gives $Q'=16$. Thus it is private and the two others cannot both be read since merging them would give slack. Replacing the coincident signs by a single opposite sign gives equality on four independent bits, and P in smaller rank yields $c+\pi=0$. Section~5 will determine the ports of this triple.

\Section{triangles-2}{2}{Preliminary exclusions}{Preliminary exclusions}

Denote the selected triangle by $D=(x,y,z)$, its product by $\pi$ and the remaining signs by $W$. Section~1 gives two cases.

If $D$ is not direct, the original list contains no direct negative quadruple. Indeed, any such quadruple is disjoint from $D$ since every minimal dependence meeting a direct summand lies wholly in it. The quadruple itself contains no triangle. By §2 of the \ChapLink{free}{14}{quadruple replacement lemma} we obtain equality at potential $Q-6$ in smaller rank. The triangle $D$ remains nondirect, contradicting P when $Q-6\ge16$. For $Q=20$ the same conclusion follows from §4 of the \ChapLink{small}{4}{small cases} since the new list has rank four and length five.

The same argument excludes another, direct triangle with the ports of P when $D$ is not direct. In a triangle of product $\delta$ the sign sum is $\delta$ plus a free sign. This sign is $-\delta$ on the pair detected by the AND and $\delta$ otherwise. Supply the free bit in place of the AND and add $\delta$ to the constant. The potential drops by two, matching the savings of one name and one gate. Again we have equality in smaller rank with $D$ still nondirect.

\Section{triangles-3}{3}{An unread triangle}{An unread triangle}

If no name of $D$ is read, then $W$ has rank $f$ and $D$ is not direct. On $s_x=-\pi$ the signs $s_y,s_z$ are opposite. We need no circuit change to eliminate them. All directions of $W$ remain distinct and nonzero since otherwise a triangle through $x$ would meet $D$. The rank is $f-1$, the constant $c-\pi$ and the potential $Q$. Apply P to this equality case.

\Subhead{Comparing the two halves}

Consider two possibilities in the projection.

\Point{\textbullet}A triangle $B$ with the ports of P.\par
\Point{\textbullet}A direct negative quadruple $B$ with one of the circuits in R. We will use this possibility after ruling out the first.\par

Let $d=|B|=3$ or $4$. In the projection $B$ is a direct summand with one relation involving all $d$ signs. In the original space the directions of $B$ sum to zero or $\lambda_x$. Call $B$ old or new, respectively. On the other half $s_x=\pi$ directness in the projection is unchanged, and the product of the signs changes precisely when $B$ is new.

On this second half $s_y=s_z$. With the other signs $w=W\setminus B$ fixed we test
\[
          C(w)+\sum_{b\in B}s_b-s_y=0,\qquad
          C(w)=c+\pi+\sum w .
\]
The assignments $w$ have rank $f-d$. On every affine hyperplane of their domain $C$ is nonconstant. Indeed, constancy would require each nonzero direction to repeat, whereas for $k\ge4$ and $d\le4$
\[
              |w|=m-3-d<2(f-d-1).
\]
Here and below $\sum w$ denotes the sum of the signs and $|w|$ their number.

Choose any $d-1$ bits of group $B$ as free coordinates $v$ over $w$. Then $s_y=\alpha(v)\eta(w)$ for signed characters with phases. The character $\eta$ is nonconstant. Otherwise $\lambda_y$ lies in the span of $B$ and $\lambda_x$. Replacing a subset of $B$ by its complement using the relation in the projection, we need at most two members of $B$. Then one direction among $y,z$ is a sum of zero, one or two members of $B$. This is either impossible by distinctness of the nonzero directions or gives a triangle containing $y$ or $z$.

We list the assignments $v$ that the circuit must identify at fixed $w$. The first projection specifies all ports of the names in $B$ and the graph is unchanged.

\Point{1.}For a triangle these are the three pairs on the two bits read other than the pair detected by its AND. On an old triangle their sum is constant. On a new one the sum is zero for one pair and nonzero for the other two.\par
\Point{2.}For a quadruple with four reads take $J=K=0$ in the phases of R. On an old quadruple this gives all four words of weight one. On a new one it gives the zero word and four words with one set bit in each pair. The sum is constant in the first case. In the second it differs between the zero word and the other four.\par
\Point{3.}For a quadruple with three reads take the zero word on those bits and the three words of weight one. In all three circuits of R the outgoing wires are zero on these words. For an old quadruple the full weight is one, for a new one zero or two.\par

In the old case the differences of the listed assignments span a space of dimension $d-1$. If $\alpha$ is nonconstant, two of them give opposite $s_y$. With the group sum constant, equality of answers requires $C(w)+\sum_{b\in B}s_b=0$ for every $w$, which is impossible. Thus $\alpha$ is constant. But then $y,z$ are expressible through $x,w$. Directness in projection and the original zero relation of $B$ imply that $B$ is direct in the original list. Section~2 excludes both possibilities.

In the new case choose two listed assignments with different sums. For at least one phase of $\eta$ the values $\sum_{b\in B}s_b-\alpha(v)\eta$ also differ. Otherwise adding the two equalities would give equal sums. Throughout the hyperplane of this phase the two different values must give equal answers. This leaves only one residue for $C(w)$, which is impossible.

\Subhead{Simultaneous reversal of signs}

Thus after restricting to $s_x=-\pi$ there are no triangles. By P we have $c=\pi$ and all relations are even. By R and the preceding analysis an LA labeling exists. The shift flipping every sign in $W$ while preserving $s_x$ is unique since $W$ spans the whole space. Applying the same conclusion with $y$ or $z$ in place of $x$ shows that this shift fixes all of $D$.

The graph reads only $W$. Hence by the LA labeling it also preserves the answer on $s_x=s_y=s_z=\pi$. Here we test $\pi+\sum W=0$. On this section the directions of $W$ are distinct and nonzero since the nonzero elements of the span of $D$ are its three directions and no other triangles pass through them. Thus the sum of the signs in $W$ is nonzero somewhere, and reversing it changes the answer. This contradiction excludes an unread triangle.

\Section{triangles-4}{4}{Two names read}{Two names read}

Suppose $x,y$ are read. They are private by §1. On $s_x=\pi$ disjointness gives cost two, so we lose the name and exactly one unit in the circuit. The sign $-s_y$ represents the image of the pair $s_y,s_z$. We obtain equality in smaller rank with potential $Q-2$ and constant $c+\pi$.

We record an observation about passing a signal through. An ordinary gate with a constant in this situation passes its second input through up to phase. If the position of $x$ was in the matrix, one row loses a position. Keep the row if its remaining width is at least three. At width two substitute one name for the other up to phase. This contraction can pass a primary $a$ to the old ports of an auxiliary only in a row $B=x+a$ up to phase. Identifying two auxiliaries alone cannot do this. No other deletions occur. If $a$ now feeds an AND privately, it either fed it originally or reached this port by precisely the indicated pass-through. Any extra read of the value passed through survives. We may leave affine XORs in the ordinary circuit and avoid optional transformations.

No new triple arises here. It cannot include the merged name by disjointness, since otherwise there would have been another original triple through $y$ or $z$. Suppose a triangle $a,b,h$ arises among the others, with $a,b$ read. By P in the projection it is direct, $a,b$ feed a shared AND privately and $h$ was unread even before. On the other half the product of the triple changes sign since the three original directions sum to $\lambda_x$. The pair $s_y,s_z$ cancels. Outside both triples at least one nonconstant term remains, and all such directions are distinct in projection. Thus at some outside assignment the new distinguished pair must be separated from the other three. All four settings of $a,b$ remain available with all other readings unchanged, even for fixed $s_y$, since in the first projection the direction of $y$ was in the complement of the direct triple. No original direct port of this AND can work, since its old blocking value would now make the second bit inessential. With no other deletions all paths from both names go through this AND. Indeed, a port that underwent no pass-through was already direct and private, and a single three-term row or XOR could have passed through only one of the two names up to phase. Any extra branching would still be visible afterwards. Two distinct primaries must pass through, but we had only one pass-through. The same holds on $s_y=\pi$.

The first projection already gives the balance $c+\sum\pi_i=0$. Eliminate $z$ from the relations using the triangle. In any relation on $x,y$ and the remaining directions, the other triangles occur either in full or not at all, as seen in the projection by $x$. Subtract them. For coefficients $p,q$ at $x,y$ and length $\ell$ of the remainder the two projections give $\ell+q=\ell+p=0\bmod2$. Thus $p=q$, so there is a shift flipping just the two signs $s_x,s_y$. If $D$ is direct then $p=q=0$ and $\ell$ is even. The other triples split off by the first projection.

\Subhead{A linked triangle at potential twenty}

We first give the argument for $Q=20$ used in the formal proof. Here $f=6$ and $W$ consists of five signs. Suppose there is no direct triangle. By the preceding paragraph $x,y$ can be flipped together with $W$ fixed. The sign $s_z$ is determined by $W$, since otherwise the triangle would be direct. Thus $W$ has rank five. On $s_x=\pi$ the sign $s_y$ is therefore a product of some of the five signs, up to phase. The simultaneous reversal on this section makes the number of factors odd. A single factor would repeat a direction. Thus there are three or five factors. The other section gives the same product up to phase.

The read rank is six. At most seven names are read since $z$ is unread. With $V=14$ we have $I=6,\ G=8$ or $I=7,\ G=7$, and can expand the equations into ordinary XORs. On fixing $x$ we lose at least one gate.

\textbf{Three factors.} On $s_x=-\pi$ the test on $W$ has nonzero constant $c-\pi$ since $c+\pi=0$. Reversing all five signs if necessary, the accepted weights are zero and three. We can compute the extra input $s_y$ using two XORs. This would give at most $8-1+2=9$ gates on five ordinary inputs. The five-bit lower bound is ten. Equivalently, A and Balance in smaller rank give price at least fifteen for these five independent signs.

\textbf{Five factors.} On $s_x=\pi$ the six signs have constant term zero and just one relation, involving all six. We use \hyperlink{section-six-1.2}{Chapter~16,~§1} and \hyperlink{section-six-2.2}{§2}, which only require smaller cases. Six inputs need at least seven gates. With five inputs seven gates suffice only for the positive product, when the test is equality of the five independent inputs, up to phases. Thus $I=6$ and $G=8$.

Count gates in the \emph{original} circuit, excluding every gate reading $x$. On $s_x=\pi$ the two equal words force four XORs with changing operands by \hyperlink{section-small-2.2}{Chapter~4,~§2}, with $m=6$ and $h=5$. These XORs cannot read $x$.

On $s_x=-\pi$ the accepted weights on $W$ are again zero and three. There are $1+\binom53=11$ accepting words, so the function has degree five over $\mathbb F_2$. Every available input is affine in $W$, including the product sign in bit notation. We therefore need four ANDs. An AND reading $x$ is constant or unary on this section and contributes nothing to the degree bound.

The four XORs and the four ANDs leave no gate to read $x$, a contradiction.

\Subhead{A linked triangle at larger potentials}

Suppose $D$ is not direct. Then $W$ has rank $f-1$ and the direction of $z$ belongs to its span. Indeed, over $W$ we are free to flip $x,y$ together, and one more degree of freedom would give directness. At $s_x=-\pi$ we have $s_y=-s_z$. The triangle contributes the constant $-\pi$ and we replace $y$ by a paid affine form on $W$. From
\[
         6(f-1)-2|W|=Q
\]
and the \ChapLink{paid}{7}{paid-name theorem} we can save at most one unit besides the two names. In particular $x$ cannot block an AND. The other phase costs two and likewise permits no blocking. The same holds for $y$.

Include in the matrix all XORs without AND ancestors. If $y$ occurs in row $j$, some auxiliary $B$ has a nonzero response to this row. Supply $B$ itself as the paid bit on $W$. Delete $j$ and column $B$ using the invertible complementary minor. Replace the remaining occurrences of $B$ by the paid name. This works since $y$ occurs only in $j$. Row $j$ does not contain $x$, since otherwise flipping $x,y$ together would preserve all readings, and $k>2$ rules out such a period on the triangle. Thus fixing $x$ removes one more position outside row $j$. The other widths are at least two, and before merging we can eliminate degree-one auxiliaries without debt. This gives at least two units in addition to the names, a contradiction. The argument for $x$ is symmetric. Thus both feed ordinary XORs with AND ancestors.

Return to $s_x=\pi$. The sole pass-through is at an XOR with such an ancestor. This preserves all ANDs, every direct primary port at them and the presence of an AND ancestor of the reader of $y$. In this projection each direct summand within $W$ is direct in the original list as well. Indeed, the list here consists of $W$ and the direction of $z$, and restoring $x,y$ adds one free bit and a second copy shifted by $z$. A triangle within $W$ would therefore have both directness and the ports of P in the original list, excluded by §2.

Consequently $c=-\pi$ and the projected list is critical. By R we get an LA labeling. Indeed, an obstruction within $W$ would give an original direct negative quadruple, and an obstruction involving the new sign $-s_y$ is impossible. Its bit is read and its XOR has an AND ancestor, which never happens in the configurations of R for a primary with an XOR port.

At $s_x=-\pi$ the same pass-through occurs with a phase change. Criticality gives a shift of the domain of $W$ flipping all signs of $W$ and $s_z$, and it also flips $s_y$. The LA labeling preserves the answer. But the test is $c-\pi+\sum W=0$, where $c-\pi\ne0$ and $\sum W$ is nonzero somewhere. This contradiction proves directness.

\Section{triangles-5}{5}{Ports of a direct triple}{Ports of a direct triple}

Denote the other signs by $W$. At $s_x=-\pi$ the outside problem on $W$ has potential $Q-6$ and violates balance because $c+\pi$ changes to $c-\pi$. If $Q-6\ge16$, then by A and P in smaller rank we can remove at most three gates after deleting the names $x,y$. For $Q=20$ with a triangle we have $k=4,\ f=6$, and $W$ has rank four and five signs. It has no dependence of length five since by P on $s_x=\pi$ all dependences are even after removing the direct triples. With balance violated, §4 of the small cases requires $V'\ge9$, giving the same three-gate limit. For $Q=18$ from §1 there are three independent signs with a nonzero constant here, requiring $V'\ge7$ and giving the same conclusion. In the phase $s_x=\pi$ a single pass-through leaves an optimum in which $y$ is essential. Indeed $S_0=c+\pi+\sum W$ is nonzero somewhere and the test is $S_0-s_y=0$. Moreover $S_0$ cannot vanish identically on a hyperplane of the domain of $W$, since otherwise independence of characters would require $m-3\ge2(f-3)$.

If $x$ occurs in a row or XOR, the graph after the pass-through is the same up to phases on both halves. On the second half $y$ is free and irrelevant. It still has just one port. A common XOR or row with $x$ is excluded by the resulting period flipping just this pair and preserving $z$. If $y$ is read in a row or XOR on the second half, we can remove three more units by the argument on three deletions in §1 of the \ChapLink{free}{14}{free-bit lemma}. That part requires only freedom of $y$, identical graphs up to phases and optimality on the first half. In the system we may set any auxiliary responding to $y$ to a constant and replace its column by $y$. With three positions this suffices. A private output with one AND port gives a row position, a port and a blocking. We first extract private outputs feeding XORs into the ordinary circuit. Outside the system set the root of the XOR block containing $y$ to a constant, removing the last XOR and two readers or an AND and its continuation.

If $y$ feeds an AND, its partner on the first half cannot be affine by the property of $S_0$. A nonconstant affine signal would block at a sensitive point, and optimality rules out a constant. When this partner blocks, the answer is zero since both values of $y$ cannot be accepted. Thus the partner is a private ordinary gate. Otherwise feed the enabling value to all its former ports and multiply the final answer by the original enabling literal. Two or more marks for one extra AND give a strict shortening. The continuation under the enabling substitution is nonconstant since it is sensitive to $y$ at $S_0\ne0$. In the graph of the second half the partner is also private. Blocking via $y$ removes the partner, the AND and its continuation. Thus after the pass-through at $x$ we would lose three more units in every case. This is impossible.

Both reads are at ANDs. They pass through on sign $\pi$, since otherwise we would exceed the budget on the first half. If the ANDs differ, set both signs to $-\pi$. Two initial marks and the first single-input blocking exhaust the three-gate budget. Thus all marked constants are private, the second blocking receives two marks and the first AND feeds the second directly. On the first half after the pass-through the partner of the second name is the other input of the first AND. By the preceding argument this is a private ordinary gate. The chosen blocking loses it as well as both ANDs and the continuation. This is a contradiction. Only a shared AND in the required phases remains. This proves P in the presence of a triangle under the stated assumptions.
\Chapter{six}{16}{One relation on six signs}{III}{Triangles and tight restrictions}

Consider $f=5,\ m=6,\ Q=18$ in the main induction. At $V=12$ we prove P and obtain LA for every critical list satisfying the condition on AND ports. Only for a direct negative quadruple with two independent signs will we need the reconstruction in \ChapLink{base}{18}{the proof for index four} to finish R. We use P and R in smaller ranks, in particular on four independent bits.

By \ChapLink{rank}{8}{read rank} we have $I=5,\ G=7$ or $I=6,\ G=6$. Since $\beta\le3$, we can expand the system into ordinary XORs. The changes of the affine signals under simultaneous complementation still determine the LA labels of the auxiliaries uniquely. No direct primary port at an AND changes. If an obstruction of R has an XOR of a pair of primaries read directly by an AND, this XOR was either an ordinary gate or the three-term row itself. In a tree with more than two leaves the root cannot have two primary arguments. Contracting degree-two auxiliaries without external ports merges rows into a row of width at least four. Equality in A excludes repetitions leading to savings. Thus an obstruction after expansion was already present in the system itself.

\Section{six-1}{1}{Equality of six bits of even parity}{Equality of six bits of even parity}

Testing equality on six bits of even parity requires at least seven gates. With $I=5$ this is \ChapLink{small}{4}{equality of five independent bits}, §2, where every optimum has an LA labeling. We show that $I=6$ also requires seven gates.

\textbf{The extra parity condition.} Suppose $G\le6$. Introduce choice bits as in \hyperlink{section-small-2.2}{Chapter~4,~§2}. There are $N=6+t$ variables. There are at most five three-term constraints since each needs a changing gate output and the answer is fixed. The number of positions satisfies
\[
                       W\le G+2t+1\le 2N-5 .
\]
This time we know only that the two constant solutions are the only solutions of even parity on the six primaries. Allow the parity to be any linear form vanishing on both constant words. Count its positions separately from $W$.

Choose such a system minimizing the number of variables plus the number of constraints. Remove any equality or implication by identifying its variables, including in the parity. This deletes two positions and at most one variable. The same rule applies to a three-term constraint with repeated variables, since identifying the inputs gives an equality and identifying an input with the output gives an implication.

If a variable is absent from the constraints, we can use it to supply the required parity. Indeed, if absent from the parity too, changing it alone would work. The remaining system would have only constant solutions even without the parity condition. By \hyperlink{section-small-2.2}{Chapter~4,~§2} this gives $W\ge 2(N-1)-2$, a contradiction.

Only constraints $z=x\land y$ and $z=x\lor y$ remain. Write $h$ for their number. Then
\[
               h\le5,\qquad 3h+5\le 2N .
\]
At least five variables occur just once. Call them leaves. Each leaf has coefficient one in the parity. For an input leaf this follows by changing it alone at the blocking constant word, zero for AND and one for OR. A result leaf absent from the parity could simply be eliminated with its constraint.

\textbf{A constraint with an input leaf.} Suppose $P$ has an input leaf and blocking value $b$. Among solutions of the constraints alone, setting all three entries of $P$ to $b$ forces every variable to be $b$. Indeed, we can change the leaf to meet the parity, keeping the other entries of $P$ at $b$. Every other variable must therefore already be $b$. Also the result of $P$ cannot be a leaf. At the transmitting constant word one could then flip that result and the input leaf together, preserving parity.

At most one constraint with an input leaf can have a given blocking value. Otherwise change a leaf in one while the other stays fixed. Suppose there are two such constraints, with opposite blocking values. Keep both and repeatedly delete any other constraint with a result leaf, together with that leaf. The two forcing properties just proved persist, since every solution extends by computing the deleted result. No variable can disappear from all constraints, and $2N-3h$ can only increase.

Every remaining leaf belongs to the two retained constraints. Indeed, any other input leaf can be changed at one of the two constant words. Neither retained constraint can have three leaves, since then it could independently take the opposite constant value. This accounts for at most four leaves, a contradiction.

If $P$ is the only constraint with an input leaf, at least three leaves are results of other constraints. Delete three such results with their constraints. The forcing property of $P$ persists, so all $N-3$ remaining variables still occur. But
\[
                     N-3\le 3(h-3)
\]
is incompatible with $3h+5\le2N$ and $h\le5$.

\textbf{Only result leaves.} We must have five constraints, each with a distinct result leaf. The other $N-5\ge5$ variables are free. After substitution the parity has degree at most two. Fix all but three free variables to zero. On these three bits the parity vanishes only at $000$, so it has degree three. This last contradiction proves the claim.

\Section{six-2}{2}{Dependences of lengths six and five}{Dependences of lengths six and five}

Let the product of the six signs be $\gamma$. For $\gamma=1,\ c=0$ we have the equality test just considered. For $\gamma=-1,\ c\ne0$ a common orientation gives the weight-one test on six bits of odd parity. By §1 on \ChapLink{fivebits}{12}{five signs}, neither six gates with all six names read nor seven with five suffice.

In the other two cases fixing any sign $s$ gives $c+s\ne\gamma s$, so the five remaining signs do not satisfy the single-point exception. By §3 of the small cases we need $V'\ge10$. Thus all primaries read are private and feed only XORs. Flipping the two inputs of a bottom XOR simultaneously would be a period, which is impossible.

Now suppose the dependence has length five and the sixth sign $z$ is independent. For $c\ne0$ set $z=-c$. After choosing phases we get the weight-four test on five bits of even parity. By §1 on five signs neither five gates with five names nor six with four suffice.

For $c=0$ normalize the product of the five signs to one. Setting $z=-1$ leaves the test in \hyperlink{section-small-3.2}{Chapter~4,~§3}. It costs at least six gates on four names and five on all five. Setting a sign of the five to plus leaves a positive quadruple and a free sign. By \hyperlink{section-fivebits-2.2}{Chapter~12,~§2} the same bounds suffice. In either case every read is private, since at most one gate can be lost.

\textbf{Five names.} The four signs read from the group are independent. At $z=1$ all four must be plus. At $z=-1$ exactly one or two of them must be minus. For a pair of the four signs, taking zero, one or two minuses in the pair gives three different rows. For a pair consisting of $z$ and one other sign, $z=1$ gives a singleton and an empty row, and $z=-1$ gives a row with several entries. A gate on a private pair cannot distinguish three rows.

\textbf{Six names.} Suppose the first gate combines $z$ with a sign $s$ of the group. It cannot be an AND since for either value of $s$ the answer can depend on $z$. Setting $z=s$ fixes their XOR. The pair now contributes $-s$ modulo three, so the five remaining signs, including $-s$, have product $-1$. The test on the other four names needs seven gates by \hyperlink{section-fivebits-1.2}{Chapter~12,~§1}.

If the first gate combines two signs of the group, it must distinguish two pluses from two minuses when all other signs are plus. Thus it is an AND recognizing one of these two pairs, up to phase. Fix one input at the blocking value. The gate and a reader disappear. At a plus sign the remaining test takes at least five gates as above. At a minus sign the remaining quadruple is negative and the test is a conjunction of a literal of $z$ with a majority of three bits up to phase. It too takes at least five gates. In either case only four gates remain.

\Section{six-3}{3}{One quadruple and two free signs}{One quadruple and two free signs}

For negative product and $c\ne0$ apply the \ChapLink{free}{14}{replacement of a quadruple by one sign}, §2. This would give a noncritical cube on three inputs with $V'\le6$, which is impossible. Negative product and $c=0$ give a critical list. We return to this case in §4.

Suppose the product is positive. Merging any pair by equality of signs also merges the second pair. We now need the indicator on four independent bits with the same $c$ since each pair gives one sign with reversed phase. For $I=6$ we have just six gates. By induction this is possible only for $c=0$ with an LA labeling on the same graph. The labeling transfers immediately to the original domain since both identified primaries have label one.

Suppose $I=5,\ G=7$ and we read $x,y,z$ from the quadruple and both outside signs $u,v$. All five are independent and the sign sum is
\[
                    c+u+v+x+y+z+xyz .
\]
Both outside reads are private by §2 on five signs, choosing the restriction to leave a nonzero constant term. After any single primary restriction the other four bits are essential. For an outside restriction this follows from the positive quadruple with one sign. Fixing a sign of the quadruple leaves a direct triple and two outside signs. The two bits read in the triple give, up to phase, an AND substituted into an essential argument of the three-bit indicator.

Thus a bottom AND with a private input is impossible. A bottom XOR on two private inputs is excluded by the absence of a period. No bottom gate reads two of $x,y,z$ when $c\ne0$, since merging those two as above would remove it, while the cube requires seven gates. For $c=0$ such an XOR with its reader would also remove too much, two gates instead of the one allowed. If the gate is an AND, both arguments must repeat. Blocking through one removes three gates even though the remainder with a direct triple requires five. Indeed, if the blocking sign has value $s$ then the product of the remaining triple is also $s$. After replacing the triple by one sign the constant is $2s\ne0$, and §4 of the small cases applies with four available names.

Up to permutation this leaves a bottom XOR on $u,x$. Supply a free bit $d=[u=x]$ in its place. This is valid since $u$ has no other reads. We get a six-gate circuit on $d,v,x,y,z$.

\textbf{Nonzero constant.} Reverse all signs if necessary to set $c=1$. Substitution gives the following table on the remaining three independent signs.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcc@{}}\toprule
 & $v=1$ & $v=-1$ \\
\midrule
$d=1$ & a majority of $x,-y,-z$ are positive & reject \\
$d=0$ & $x=-1$ and at least one of $y,z$ is positive & $x=y=z$ \\
\bottomrule\end{tabular}\end{center}

The left entry of the second row has weight three, so six gates do not suffice by §4 on \ChapLink{bits}{11}{two control bits}.

\textbf{Zero constant.} At $d=1$ we need $v$ to agree with the majority of $-x,y,z$. At $d=0$ we require $v=x$ and the three signs $x,y,z$ must not all agree. The derivative in $v$ on the second side is nonconstant.

We need the following lemma on an independent summand. If $v$ is a fresh independent bit and $g$ is nonconstant and requires $l$ gates, then $v\oplus g$ requires $l+1$. Fixing $v$ proves this. In an optimum there is a single chain of XORs from $v$ to the output, with all internal vertices private. Indeed, fixing $v$ removes exactly one gate in either phase, so $v$ is private and is read at an XOR. Regroup its tree up to the first branch, AND reader or output as $R=v\oplus L$ with suitable phase. The entire computation of $L$ is available without $v$. If $R$ is not the output, substitute for $v$ the appropriate phase of $L$, making $R$ constant. At a branch at least two readers are bypassed. With a single AND choose its blocking phase to remove the AND and a following gate. In the latter case the AND itself cannot have been the output since for every setting of the other inputs the answer must change with $v$. Optimality prevents two reads of $R$ in a single gate. We bypass the immediate readers of $R$ or the blocked AND and its reader even when the new answer is constant. Thus we lose at least three positions including the final XOR of $R$ itself. We obtain $L\oplus g$ up to phase together with the computation of $L$. One XOR recovers $g$, a contradiction.

Thus at $d=1$ exactly five gates remain and $d$ is read once with its other input passed through. Switching from one to zero changes the phase on one wire or replaces a signal by a constant at some of its ports. The private XOR chain from $v$ to the output keeps derivative one in the first case. In the second the derivative is zero or one depending on whether the change hits the chain. This is a contradiction. Together with §§1 and 5 of the \ChapLink{triangles}{15}{direct triple analysis} this completes the required reduction.

\Section{six-4}{4}{The negative quadruple under the port condition}{The negative quadruple under the port condition}

Suppose the product is negative, $c=0$ and the condition on AND ports holds. We prove LA. The case where the condition fails will be settled by reconstruction in \hyperlink{section-base-1.2}{Chapter~18,~§1}.

Use bits and write $u,v$ for the outside bits and $x,y,z$ for any three bits of the quadruple. The fourth is $1\oplus x\oplus y\oplus z$. Three signs in the quadruple agree, so the sum of the four signs is twice their common sign. Thus the answer is
\[
           [\neg u=\neg v=\mathrm{Maj}(x,y,z)] .
\]
In particular a quarter of the assignments are accepted. There is no antiperiod.

Suppose LA fails. Expand each argument of an AND as an XOR of primaries and earlier AND outputs, up to phase. Call its linear part in the five independent bits a mask. A shift annihilating all masks preserves all AND outputs in order. It changes the answer by a constant. A nonzero such shift would therefore be a period and by the \ChapLink{spectrum}{2}{period lemma} would flip every sign, giving LA. Consequently the masks have rank five. We need at least three ANDs and at least one primary at an AND, since otherwise we would also need five XORs.

\Subhead{All six names read}

Here $G=6$. Some primary has two reads. Indeed, otherwise the first gate, necessarily an XOR, would consume two private inputs. If both are outside the quadruple or both inside, flipping just these two bits gives a forbidden period. If one is inside and the other outside, set their signs opposite. The XOR becomes constant and the other four signs are independent. Their test needs six gates, with only five left.

Thus the single extra read is used up and all gate outputs are private. Block an AND by its primary. We lose the AND, a reader and the gate supplying its other argument. Yet at least four gates are still needed.

To see this for a fixed outside bit, fix the other one equal to it. This costs a further gate and leaves majority up to phase. Even with the fourth name available, majority needs at least three gates. Two gates could read at most three names, and any three give ordinary majority. For a fixed member of the quadruple, some name of the remaining triple must be used. Fix such a name so that the last two signs coincide. This costs a further gate and leaves the three-sign test on independent bits, since two equal signs give their negative modulo three. It takes at least three gates. This proves the claim in both cases.

\Subhead{Five names read}

Now $G=7$. Both outside bits must be read, so we may take the five inputs to be $u,v,x,y,z$. By the port condition a primary read by an AND is private and its partner is a gate output. We shall use the following observation. If the partner must have its enabling value whenever the circuit accepts, and the answer still varies at that value, the partner is private too. Indeed, keep its computation, feed the enabling constant to all its readers and restore the test for the enabling value by one AND at the output. Two or more readers would give a saving.

Neither $u$ nor $v$ can feed an AND. Otherwise the observation applies since changing just that bit on an accepting assignment changes the answer. Blocking removes three gates as above. Fixing the other outside bit equal to the first removes at least one more, leaving at most three for majority.

Suppose two of $x,y,z$ feed ANDs. Call them $x,y$ in order of their readers. The partner of $x$ is independent of both. It must enable the AND whenever $u=v$. Indeed, choose $y\ne z$. The answer now changes with $x$. Thus the partner is private by the observation.

Let $b$ block the AND at $x$. Restrict attention to the assignments with $u=v$ or $x=b$. On this set the AND passes $x$ up to phase. Bypass it and discard its partner. The remaining five gates must still read both $u$ and $v$, as is seen by taking $x=y=z=b$. Fixing $u=v=0$ therefore leaves at most three gates for unrestricted majority, a contradiction.

\Subhead{One primary at an AND}

Let $x$ be that primary, $N$ its AND and $b$ its blocking value. Besides $x$ only XOR outputs can contribute nonzero masks. Hence there are exactly four XORs and three ANDs, and each XOR feeds an AND. Each XOR also reads a primary. Indeed, take just the primary terms at each XOR, omitting both kinds of gate outputs. These four sums together with $x$ must have rank five, since any shift fixing them fixes every gate in order. In particular the output is an AND $T$, distinct from $N$ since the answer varies at $x=b$. Denote the third AND by $M$.

Set $v=u$. We need
\[
                        F=u\oplus\mathrm{Maj}(x,y,z).
\]
Write $L$ for any affine form in $u,y,z$. Each argument of $T$ is of the form $L$, $N\oplus L$ or $M\oplus L$. Indeed, following XORs backwards we have at most one gate to follow at each step, and $x$ is read only at $N$.

Both arguments of $T$ are constant on one level $F=p$. At $x=b$ an affine form constant on this level is constant everywhere. To see this, set $z=b$ and vary $y$, then set $y=b$ and vary $z$. The coefficients of $y,z$ vanish. Taking $y=z$ gives both values of $u$ on the level. This also shows that $F$ at $x=b$ is not affine.

An argument $N\oplus L$ is impossible. At $x=b$ the signal $N$ is constant, so $L$ must be constant. But for $y\ne z$ the gate $N$ must transmit $x$, since the answer changes with $x$. On $F=p$ we obtain both values of $x$ by varying $u$, and hence both values of $N$.

Thus $M$ must change with $x$ for some fixed $u,y,z$. Moreover one argument of $T$ is $M\oplus r$ up to phase, where $r$ is zero or one of $u,y,z$. Indeed, take a reader of $M$. It cannot be $N$, whose other argument is independent of $x$. If it is an XOR, its other input is a primary. Its result still changes with $x$, so the AND reading it must be $T$. The other argument of $T$ is constant or differs from this one by an affine form constant on $F=p$. Hence
\[
                              M=F\oplus r
\]
up to phase.

Finally, both arguments of $M$ are constant on one level $M=q$. An affine form $L$ constant there is again constant everywhere. For $y\ne z$ we can attain the level for every $u,y,z$ by varying $x$. This leaves only the possible nonconstant part $y\oplus z$. But we also attain the level with $y=z$, since then $M=u\oplus y\oplus r$ up to phase and $r$ is at most one bit.

Each argument of $M$ is $L$ or $N\oplus L$. In the first case that argument is constant. If both have the second form, their XOR is constant. In either case $M$ is affine at $x=b$, contrary to the displayed equation. This proves LA.

\Chapter{ports}{17}{Tight restrictions of a primary and four-sign alternatives}{III}{Triangles and tight restrictions}

See the \ChapLink{all}{1}{notation and statements of P and R}. We use the \ChapLink{prices}{3}{cost of positions} and the \ChapLink{free}{14}{replacement of a direct negative quadruple by one sign}.

In the main step $Q\ge22,\ k\ge5,\ V=Q-6$, there are no triangles and P holds in smaller ranks. We consider two cases.

\Point{\textbullet}In case P the parity condition on relations fails or $c\ne0$. The replacement lemma excludes a direct negative quadruple. There is no nonzero period. Indeed, the simultaneous flip, if possible, could be a period only for $c=0$ by the identity $(c+\sum s_i)^2=(c-\sum s_i)^2$.\par
\Point{\textbullet}In case R all relations are even and $c=0$. The only nonzero period is simultaneous complementation. We first allow arbitrary ports, so as to recover R for every critical equality. After §6 we return to the port condition of the main step.\par

The analysis of a single restriction concerns the given circuit. For now we do not replace signals by unread literals. To use §§1–2 and §4 in small ranks it suffices to check the conditions on the projection stated there.

\Section{ports-1}{1}{Three ways to cover a cost of four}{Three ways to cover a cost of four}

Give a directly read $x$ the constant sign $s_x=\sigma$. Since there are no triangles, the other directions neither coincide up to phase nor become constant. The cost is four. Consider the following ways to obtain these savings, counting the name itself.

\Point{1.}The name $x$ occupies at least three positions.\par
\Point{2.}The name $x$ has at least two positions, one at an AND. Block it.\par
\Point{3.}The only position of $x$ is at an AND $M$ with a private partner, possibly a primary, or with at least two reads of $M$, or with a subsequent single-input blocking from $M$. Block $M$.\par

It suffices that the projection admit no exception to $V'\ge Q'-6$ and that P hold at equality. In the main step this follows from $Q'=Q-4\ge18$ and induction. In each of the three cases we save exactly three units besides the name. A single primary constant shortens every affected row by one position, leaving width at least two. Thus one primary assignment creates no short-row debt in the system, and a single-input blocking in the external graph earns its bonus. A single $x$ can have at most three positions. If there are three, all are in rows or XORs, since otherwise one phase would give a bonus. In case 2 the blocked $M$ has a single reader which passes the other input through. The other port of $x$ also passes through, possibly via a row. Two direct reads of $x$ cannot both block in the same phase. Otherwise at exact cost the first AND to become constant must be private and its output must supply the second mark of the second AND. To reach it without any other bonus it must feed it directly, but a private gate and its reader sharing an input can be combined.

In case 3 with a single read of $M$ the other losses besides $M$ are either a second blocking and a pass-through, or one pass-through and a dead gate or name removed at the other input to $M$. If a private auxiliary output is lost, its row has width three and is the only deletion beyond $M$ and the reader of $M$. With two reads of $M$ both pass through. These lists account for \textbf{all} three units. Nothing more can be removed after these losses. For counting purposes we also call shortening a matrix row while retaining width at least three a pass-through, although it cannot create a direct feed of an old input to a new AND port.

\Section{ports-2}{2}{How many triangles can appear?}{How many triangles can appear?}

By P the projection consists of direct triangles and a remaining list with even relations. A triangle $a,b,h$ in the projection gives in the original list
\[
                          \lambda_x=\lambda_a+\lambda_b+\lambda_h .
\]
Denote the product of the triple in the projection by $\pi$. Only $a,b$ are read in it. They share an AND $K$ in phase $s_a=s_b=\pi$. Over any admissible assignment to $W=T\setminus\{x,a,b,h\}$ and $x$ all four choices of $a,b$ are available even in the opposite phase $s_x=-\sigma$. At some such assignment on the other half we must distinguish the pair $s_a=s_b=-\pi$ from the other three. Indeed, the triple sum is zero at this point and has a common nonzero value elsewhere. At least one term lies outside the quadruple since $f\ge5$. In the projection these directions are distinct and nonzero. The outside sum is nonconstant and attains at least one of the two values that distinguish the answers.

\textbf{Lemma.} In each of the three cases of §1 at most one triangle appears.

We count the positions available to triangles. Each triangle requires two of the three units. To count, contract pass-throughs, retaining the positions on blocked and discarded gates until the end. Lost ports mean precisely these positions before deletion of the corresponding gate. For example, two successive blockings have two free inputs. A blocking with one dead gate loses the two inputs of that gate since its output already occupies the port at the blocked gate. Indeed, case 1 has three pass-throughs, case 2 two pass-throughs and a lost port at $M$. Case 3 with two readers of $M$ gives the same count. The other variants of case 3 have one pass-through and two units for losses, possibly including a second name.

\Point{\textbullet}If $h$ was read, both the name and a port are lost when it disappears. This is possible only in case 3 with $h$ as the partner at $M$.\par
\Point{\textbullet}Otherwise each pass-through to a direct port of $K$ costs at least one unit, and distinct such primaries require distinct pass-throughs. For a row this means $B=x+a$ up to phase, and $B$ need not be private before the port is lost. After assigning $x$ one row cannot pass through two different primaries. A two-term row between auxiliaries cannot interfere with this argument, since when fixing only $x$ no two shortened rows had a name in common besides $x$. A repeated pair in the matrix would allow a strict shortening.\par
\Point{\textbullet}Each \textbf{direct} input $a$ of $K$ requires a lost position of the other name $b$. On the opposite half at $s_a=-\pi$ the essential $b$ must have a path bypassing $K$. If after contracting its pass-throughs only $K$ could receive a change in $b$, there would be no such path. This holds for the linear system too. Flipping $b,h$ at fixed $x$ preserves all other primaries and changes affine outputs by the same differences on both halves. Contracting restricted rows of width two transmits these differences. A position can be lost only at the other input of a blocked AND or at an input of a dead gate. One blocked gate without dead positions has one such port, two blocked gates have two, and one dead gate has its two inputs. A private affine partner whose width-three row is deleted also has only two inputs. No further dead ancestors could remain without extra cost. In particular, inputs in a shortened row retaining width at least three do not disappear. We can also see this in the contracted graph before removing blocked gates. Every path carrying a change in $b$ past $K$ must leave its only surviving feed before $K$ and reach a lost port. For a formal check sever the connection from the output of $K$ to its readers, feeding a constant there. Consider the circuit after contraction but with all lost ports retained. If none of them carries $b$, then among the primaries changed by flipping $b,h$ together there is only one occurrence of $b$ at $K$. After the cut the surviving rows and signals receive no changes from either $b$ or the unread $h$. Expanding a contracted row containing $x$ transmits the change through the same positions in either phase. Expanding ordinary pass-throughs sends the second input along the same wires, while the new control ports come from $x$ or the blocking chain itself. By assumption its free inputs have no occurrences of $b$ after contraction. Thus even before contraction the change cannot pass on the second half when $K$ is blocked. A pass-through to several readers retains one position at each. We therefore never count a lost port twice for different variables.\par
\Point{\textbullet}If a lost name is the member $h$ of a triple, both its units belong to that triple alone. The pass-throughs or losses counted for different triples are disjoint since they concern distinct primaries. Within one triple a pass-through and a lost port after it use distinct units even if both carry the same name.\par

This proves the lemma. Let $p$ denote length parity as a linear functional on the relations of the original list, and $e_x$ the coordinate functional of the corresponding name. In the absence of triangles P on the projection immediately gives
\[
                  c=-\sigma,\qquad p=e_x .                       \tag{1}
\]
This is impossible in case R. If a triple is present, for $\rho=s_xs_as_bs_h$ we have $\pi=\rho\sigma$ and
\[
                       c+\sigma+\rho\sigma=0 .
\]
For $\rho=1$ we get $c=\sigma$, and for $\rho=-1$ we get $c=0$.

\Section{ports-3}{3}{When the quadruple must split off}{When the quadruple must split off}

We prove that in the presence of a triangle the only possibility is $\rho=-1$ with a direct quadruple. In P this is already excluded. We first restrict the possible gates on two names of the quadruple.

For $\rho=1$, equating the signs of any pair of the quadruple also equates the remaining pair. These two merges account for all coincidences. Directness of the projected triple makes the bits $a,b$ free over $W,x$. Changing phases preserves this freedom. Indeed, one of $a,b,h$ has been set equal in sign to $x$, the other two give a common free sign, and projection leaves $W,x$ unchanged. The cost is two. We cannot save even two units. In the new list $W,x$ still has no triangle, the extra sign is free and $c\ne0$, so P in smaller rank for $Q-2\ge20$ excludes equality. Hence $h$ was unread even before, since otherwise two names would disappear. Any binary gate on two of $x,a,b$, including a separate row for their XOR, is forbidden since we would lose one name and the gate itself.

For $\rho=-1$, if the quadruple is not direct then $x$ is expressible through $W$. Assign any of $a,b,h$ the sign $-s_x$. The other two signs are equal and free over $W$. Deleting the canceling pair leaves the same potential $Q$, and if needed we can recover $x$ for three units as a \ChapLink{paid}{7}{paid name}. Indeed, the rank drops by one as three terms disappear. Thus if $h$ is read we cannot remove any gate after losing three names. If $h$ is unread we cannot remove two gates after losing two names. An XOR on a pair from $x,a,b$ is forbidden since both it and its reader would disappear. For the pair $x,a$ or $x,b$ assign the second member the sign $-s_x$. For $a,b$ assign $s_h=-s_x$. This also applies to a separate row computing such a pair. Its auxiliary has at least one other position which receives a constant. Neither $a$ nor $b$ can have two positions with one at an AND. Otherwise on blocking, P already applies to the restriction of that name, and the triple containing $x$ must be direct in projection, yet $x$ is still determined by the others.

Now restore the paths. If $h$ was read and lost, $M$ tested two names of the quadruple, which is forbidden. In particular, for $\rho=-1$ we can set $s_h=-s_x$ and then replace $M$ by a constant or a literal of the paid $x$. So $h$ was unread. Losing another name would consume two units and leave fewer than the two required for the triple. Neither $a$ nor $b$ can directly feed the second port of the blocked $M$ in cases 2 or 3. For positive product this would be a gate on two forbidden primaries. For negative product the same name would also need another port since it remained at an input to $K$.

\Point{\textbullet}\textbf{Three pass-throughs.} In case 1 both $a,b$ must pass through to $K$ since no ports are lost. The first pass-through on such a path is an XOR on a pair from $x,a,b$, which is excluded. For a row this is exactly the identification of a primary with another name after assigning $x$.\par
\Point{\textbullet}\textbf{Two pass-throughs.} In cases 2 and 3 with two pass-throughs we cannot lose a port of $a$ or $b$ at $M$ even via an earlier pass-through. Only $x$ could control it. An XOR is forbidden, and an AND would be constant in the opposite phase, allowing us to replace $M$ by a constant or a literal. Thus the two pass-throughs feed different inputs of $K$ and are private. Their controls are $x$ or $M$, with the second port of $M$ independent of $a,b$ over $W,x$. Everywhere on the opposite half where the pairs must be distinguished, both gates acting as pass-throughs must change phase. Blocking one path would deprive $K$ of an essential argument, and passing through in the same phase would single out a different point. Thus both are XORs and $M$ changes value. For all other assignments of the outside signs the original XORs allow both values of $K$ with the same answer, and all reads of $M$ feed these pass-throughs. Thus we can replace $M$ by the literal $x$ in the appropriate phase.\par
\Point{\textbullet}\textbf{One pass-through.} In case 3 with a single pass-through at $T$ every path from a lost port to the answer goes through $T$. Indeed, with a second blocking we have a chain of blockings at $M$ and its only reader followed by the pass-through. With a dead partner we have a chain from it through $M$ to $T$. Neither chain branches before $T$. If the pass-through supplies one of the two arguments of $K$, then $T$ is private, and blocking the other direct input of $K$ rules out the required sensitivity to the first. If both inputs of $K$ are direct, it is a gate on two primaries of the quadruple, forbidden for $\rho=1$. For $\rho=-1$ a path bypassing $K$ would require a primary with two positions, one at an AND.\par

This proves the required separation. In particular, in P cases 1–3 always imply (1). Hence each name has at most two positions, and if there are two with one at an AND, the other is at an XOR or in the equations. Indeed, three positions or blockings in both phases would give incompatible values of $c$.

\Section{ports-4}{4}{Reconstruction on a direct negative quadruple}{Reconstruction on a direct negative quadruple}

In case R each of the three assignments above gives a direct negative quadruple. In this section we need only directness of the quadruple, the existence of a distinguishing outside assignment, the exact budget from §1 and direct private ports for the triple in projection for each tight restriction used. Denote the other signs by $W$. All eight assignments of the four signs with product $-1$ occur for each admissible $W$. The quadruple contributes a nonzero sign. For any $W$ with nonzero sum we must distinguish the values of this sign. Such assignments exist by independence of the characters. If one name is unread, we must distinguish the values of majority on the other three independent signs. Either common orientation of the bits will do.

We show that for assignments 2 and 3 the quadruple takes one of the following forms in the given circuit. We may reverse the phases of outgoing wires. We list all ports of the names read in the quadruple and every use of intermediate signals up to the outgoing wires.

\Point{\textbullet}If four names are read, there are two pairs of single-use primaries with ANDs $M,K$. Each AND singles out two equal signs, with the same phase for both pairs.\par
\Point{\textbullet}If three names $x,a,b$ are read, up to permutation we have\par
\[
\begin{array}{lll}
 R_0=x\oplus a,                 & M=x\land\neg R_0, & K=b\land R_0,\\
 R_0=x\oplus a\ \text{or}\ x\lor a, & M=x\land a,      & K=b\land R_0,\\
 R_0=x\lor a,                    & M=x\land a,      & K=(b\lor M)\land R_0 .
\end{array}                                                     \tag{2}
\]
In the last line only $K$ goes out. In the other cases two wires $M,K$ go out. The XOR may be an explicit row of the system. When two wires go out, each has one reader.

\Subhead{Four names}

As before, $a,b,h$ denote the triple after fixing $x$, and $a,b$ are read at a common AND $K$. If all four are read, $h$ is lost, $x,h$ are private, $M$ on them is blocked and the only reader $T$ of $M$ passes through its other argument. If, for instance, $T$ passes $a$ through to $K$, it has only this reader and the second argument $b$ of $K$ is direct. Set $b$ to its blocking value and take $s_a=-s_b$, $s_x=s_h$. Flipping the last two signs changes the answer for a sensitive $W$, although all paths from them stop at $K$. Thus both pairs are direct. Blocking one primary in each pair and applying P shows that the other AND singles out two equal signs. The two selected phases must agree. Otherwise both ANDs could be zero for either contribution of the quadruple.

\Subhead{Two ports, one at an AND}

Case 2 implies that only $x,a,b$ are read. Orient the bits alike so that $x=0$ blocks $M=x\land U$. The other position of $x$ gives a pass-through $R_0$. Gate $M$ has a single reader $T$ acting as a pass-through when $M=0$. After the two pass-throughs, $K$ receives $a,b$, with $K=a\land b$ up to phase. Here and below a gate acting as a pass-through at an input of $K$ may also be a defining XOR row. If neither $a$ nor $b$ reaches port $U$ after contracting the pass-through $R_0$, both names have paths only through $K$. Again both pass-throughs at the inputs of $K$ must change phase and we can replace $M$ by a literal as in §3. Hence port $U$ receives, say, $a$ before or after the pass-through $R_0$.

Suppose $U=a$ up to phase. At $x=1,\ a=0$ the answer is sensitive to $b$, so $a$ is not a direct input of $K$. Indeed, all paths from $b$ pass through $K$, which would be constant for a direct $a=0$. Passing $a$ directly through $T$ is forbidden since $M,T$ could then be replaced by one table. If both pass-throughs lead in succession to the argument $a$ of $K$, a direct $b=0$ gives $K=0$ both for $x=a=0$ and for $x=a=1$, although there is no other path out of the quadruple. This is impossible. Thus $R_0$ on $x,a$ feeds $K$ directly and $b$ either is direct or passes through $T$. Since $R_0(0,a)=a$ and $R_0(1,0)=1$, the gate is $x\oplus a$ or $x\lor a$. We must have $M=x\land a$, since otherwise at $b=0$ the assignments $x=a=0$ and $x=a=1$ would be indistinguishable. For $K=R_0\land T$ all information goes out through $K$ alone. It therefore computes majority, and at $x=a=1$ both $R_0$ and $T$ must be one regardless of $b$. We get $R_0=x\lor a$, $T=M\lor b$.

Suppose $U=R_0$ up to phase and $R_0$ passes through $a$. If $R_0$ is an AND with phases, it is constant at $x=1$ and $M$ is a constant or a literal. Thus $R_0=x\oplus a$. Gate $R_0$ has a reader other than $M$. Otherwise the two gates $R_0,M$ with a common argument $x$ could be replaced by one table, and the same holds for a private three-term row $R_0$. After deleting $M$ this second path must supply the only port of $a$ at $K$. A further pass-through of the same $R_0$ via $T$ is ruled out by privacy of $M$ and the shared argument. For $K=R_0\land T$ the sole result $K$ would be zero at $x=a=1$, which is impossible. Thus $K=R_0\land b$. To distinguish $x=a=1$ from $x=a=0$ we must have $M=x\land\neg R_0$.

None of the listed internal signals has any other inputs or outputs since after contracting $R_0,T$ we have only private $a,b$ at $K$ and have lost the single port $U$ at $M$. For a pass-through from a row the direct feed of $a$ after contraction ensures that the row was $R_0=x+a$ up to phase. Identifying two auxiliaries instead would not have passed through the primary $a$.

\Subhead{A single position at an AND with tight blocking}

If we lost the name $h$, the proof is complete. Suppose we did not. If $M$ has two continuations acting as pass-throughs and one of $a,b$ fed $M$ directly at its second port, that name has another position and a direct AND at the first one. Thus case 2 applies to it. In fact, for private $x$, blocking the second input would also remove $x$, exceeding the budget. If neither feeds $M$, we again need both pass-throughs via $M$ to $K$ and can replace $M$ by a literal. Suppose $M$ has one continuation and there is a single pass-through $T$ after one or two blockings. If $T$ passes an argument through to $K$, a second direct argument at $K$ is forbidden by the same reasoning as in the separation argument. Otherwise $K$ has two direct inputs $a,b$. If neither has a second port, $K$ must encode three distinct functions of the third bit at a sensitive $W$, which is impossible. Thus one of these same names has two ports, one at an AND. We have already handled case 2, and the direct negative quadruple is the same since each of its names belongs to a unique relation of length four.

\Subhead{Privacy of the two outgoing wires}

In every case with two wires the codes $00,10,01$ are attainable and the effective sign separates $00$ from the other two codes. Feeding zero on one wire and a new free sign in place of the other reduces $Q$ by six. Three lost names and two gates, or two lost names and three gates, give five. Hence the constant wire has only one continuation by the bound for $Q'\ge16$. For a direct negative quadruple and two independent signs we have $Q'=12$, leaving a test on three independent bits that also requires $V'\ge6$. With a single wire $K$ we can replace it by a new input without asserting privacy.

\Section{ports-5}{5}{Three positions}{Three positions}

Case 1 remains. Here $h$ was unread and there are no other paths from $a,b$ to $K$. Two different signs must pass through and both must switch phase. These are private XORs $x+a,\ x+b$ up to phase, one or both possibly in the matrix. Indeed, successive pass-throughs of the same primary with two changes due to $x$ do not switch phase. In the matrix two rows with $x$ have no other name in common. One position of $x$ remains in a row or XOR. Up to phase the gate $K$ tests $s_a=s_b=-s_x$. This coincidence gives one phase of majority, and everything else gives the opposite phase for the given $x$. Here $a,b$ are private and $h$ is unread. Thus this is a special case of a conditional triple with product $-s_x$. We give the labeling argument separately.

\Section{ports-6}{6}{Stability of the conclusion for the given circuit}{Stability of the conclusion for the given circuit}

We can now recover the obstruction alternative for the given circuit. Suppose an AND reads a primary with a second occurrence. Assignment 2 in §1 gives one of the forms in §4. If instead an AND reads two private primaries, assignment 3 gives one of the same forms. Thus failure of the condition on AND ports forces an obstruction. Conversely, each form in §4 visibly violates the condition. In the main step of case R we can therefore use either description.

When proving R for a violation of minimum rank we may apply the normalizations of §2 \ChapLink{prices}{3}{on the linear part}, including replacement of an auxiliary or ordinary gate by a previously unread name $u$. Such a replacement must remove exactly one unit of $G$ and preserve all previously read names. In the matrix this deletes one row of width three and replaces the eliminated column by a primary. An ordinary replacement deletes one gate and switches its outgoing wires to $u$. No other changes are needed for correctness.

LA in the new graph gives LA in the old one. Indeed, on restoring the deleted affine signal it receives label one because it changes under simultaneous complementation. For an ordinary gate agreeing with $u$ up to phase, LA on its unchanged ancestors forces both arguments to have definite labels. If it is an AND, at least one change is one and the value of the AND always changes. If one argument changes, the other is then constant. If both change, they agree up to the initial phases and we can simplify the gate. Both outcomes are impossible. If it is an XOR, its label is one. Back substitution preserves all other LA conditions.

This replacement cannot create an obstruction. If $u$ is absent from the names of its quadruple, the direct primaries at its ANDs were direct before as well. The numbers of positions of the old primaries could only decrease. Thus one of the two forbidden features would have occurred in the old circuit. If $u$ is read in the quadruple itself, the other three letters were already read before replacement by full rank on the direct summand. Thus the new circuit has two direct pairs. One of them omits $u$ and was direct before. Hence for a violation of R we can minimize $G$ and forbid agreement with any literal.

We also need to transfer the conclusion when changing \textbf{only} the linear part, retaining all old names and values at the ports of ordinary gates. LA depends on the labels at these ports, which are fixed by the changes under complementation. If a primary port of an AND appears, the old signal there already gave the same read literal, forbidden by minimality of $V$. Thus pairs of direct primaries cannot arise, including those in the second and third lines of (2). The switch remains. But $x$ already fed the AND $M$ directly. It had no other position. For a triple $x,a,b$ independent over $W$ with $h$ unread, changing only $x,h$ would then preserve all matrix signals. The signal $R_0=x\oplus a$ goes to two ANDs and would already have been computed in the matrix, which is impossible. For this last argument we include all pure XORs preceding nonlinear gates in the matrix, which leaves the conclusion unchanged. The same argument applies when adding one new name if $G$ drops by one, the two external ports of $R_0$ are preserved and the old primary positions unaffected by the change stay the same. If the added name belongs to the quadruple, the preceding argument with the other pair applies.

\Section{ports-7}{7}{Passing through one gate and the conditional triple}{Passing through one gate and the conditional triple}

\Subhead{A single labeling error}

We use the following principle for lifting a labeling. Suppose the answer is invariant under simultaneous complementation, LA has been verified up to $T$ except for a possible violation at $T$ itself, and $T$ is an AND of arguments $D,U$ with labels zero and one respectively. Treating $T$ as a separate input with label one, all LA rules hold in the continuation with output label zero. Then we can bypass $T$ by always passing through $U$ in the phase it would have for an enabling $D$.

Indeed, for a blocking $D$ the original assignment and its complement give the same constant at $T$. Both require the same answer. Applying the labeling of the continuation with a separate input $T$ shows that flipping this constant on the original assignment leaves the answer unchanged. On blocking we can pass through anything. Such an error is impossible in an optimum.

\Subhead{Two private sums sharing a signal}

Suppose there is no obstruction in a critical equality case. Let $a,b,h$ be such that over all the other signs $W$ the bits $a,b$ are free and
\[
                 P_0=s_as_bs_h
\]
is the sign of an affine form on $W$. It changes under simultaneous complementation since it involves three signs. Bit $h$ is unread. Call this a conditional triple. Suppose both names $a,b$ are private and go through two private XORs with a common signal $L$ (up to fixed phases) to one AND $K$ singling out $s_a=s_b=P_0$. Signal $L$ gives the bit of the sign $P_0$ up to phase. We allow private definitions of these XORs in the equations. There are no other paths from $a,b$. Since the pair is free over $W$ and coupled to $h$, the rank of $W$ is $f-2$.

\textbf{Lemma.} For $Q\ge22$ and R in smaller ranks such a circuit has LA. The same holds for $Q=18$ if $W$ consists of three independent signs.

Set $S=\sum W$ and choose $K=1$ for the selected pair. Then the sum of the triple is zero for $K=1$ and equals $-P_0$ for $K=0$. Both values are possible for each $W$. Substitute $K=1$ and delete the two XORs and their primaries. We get a test of $[S=0]$ at $Q_W=Q-6$. We have removed two names, three gates and at least one reader of $K$. The lower bound forces equality. Three independent signs also require $V_W=6$ by \ChapLink{small}{4}{§1 on small problems}. Hence $K$ is private and its only reader $T$ passes through its other argument when $K=1$. All other gates and names remain, including the computation of $L$.

If the exact circuit on $W$ has LA, the label of $L$ is one by complementation. Thus the restored XORs are even, as is the output of $K$. When restoring $T$ of type XOR we recover the labeling. The same holds if $T$ is an AND with an even second argument. For an odd second argument we use the single-error rule. This also settles the case of three independent signs where LA is necessary.

Otherwise R in smaller rank gives an obstruction on $W$. Among the restored positions only $T$ can pass a primary through to an AND input in this obstruction. If a primary appeared, the signal passed through by $T$ is a direct feed of this name. We can keep all remaining XORs in place in the ordinary part. Two single-use pairs are impossible since at least one of them would have been present in the original graph. The form with a common pair of twice-read names $u,v$ at an AND is also impossible. Otherwise one of them would already have fed it via a direct port in the original circuit, and after deleting $K$ its second read could not have appeared since the direct port remained. Both exclusions follow from §6.

There remains the switch $R_0=u\oplus v,\ J=u\land\neg R_0,\ N=z\land R_0$. The pass-through $T$ must affect the input $u$ of $J$. Otherwise the original direct input $u$ would already have had another position leading to $R_0$. The other names $v,z$ are read once in the exact circuit on $W$ and all their paths lead into the switch. These are the three independent visible bits of a direct negative quadruple whose fourth name is unread. For fixed remaining signs the values in the continuation depend on these three only through $J,N$.

If $u$'s second port in $R_0$ is unaffected by $T$, take $u\ne v$. Then $J$ is blocked and $z$ can set the effective majority arbitrarily. If the pass-through affected both ports, set $v=z$. Majority is fixed independently of $u$ and equals the common value of these two bits. Then even replacing $u$ by an arbitrary value at both ports of the switch produces outputs attainable for the same quadruple with the same contribution. In both cases choose the signs to make $S=0$. This is possible since the sum outside the negative quadruple is nonconstant and we can set the effective sign to the required phase. There is at least one sign outside it since $Q_W\ge16$.

Now change $K$ to zero at the same $W$, which is possible by free choice of $a,b$. Position $T$ has merely replaced the supplied bit. In the first case this does not affect the blocked $J$. In the second the switch still passes on a valid code for the same majority for some choice of $u$. Even if there were original paths through $L$, its readers outside the two private XORs were retained on $W$. Thus the continuation gives the same one, although at $K=0$ the test is $S-P_0=0$ and the answer must be zero. This contradiction proves the lemma.

In particular, the lemma applies to §5 with $P_0=-s_x$. In a violation of R without an obstruction at $Q\ge22,\ k\ge5$ each primary has at most two reads. If there are two, both are in rows or XORs. A direct primary at an AND is private, its partner branches and is not a primary, the AND itself is private and its sole continuation must act as a pass-through on blocking.
\Chapter{base}{18}{Index four}{III}{Triangles and tight restrictions}

The \ChapLink{all}{1}{main induction} still requires two cases of index four with $V=Q-6$. Neither contains triangles.

\Point{\textbullet}For $f\ge6$ we have $k=4,\ Q=2f+8\ge20$. We prove P and R together.\par
\Point{\textbullet}For $f=5$ we have a direct negative quadruple and two free signs, $c=0,\ Q=18$. By \hyperlink{section-six-4.2}{Chapter~16,~§4} LA holds under the condition on AND ports. Here we need R if that condition fails.\par

Suppose there is a violation. Either P fails, meaning $c\ne0$ or there is an odd relation, or we have a critical problem with neither LA nor an obstruction. By \ChapLink{rank}{8}{read rank}
\[
                 I\ge f,\qquad \beta=3-2(I-f) .
\]
Thus ordinary circuits suffice. Indeed, \ChapLink{prices}{3}{expansion of the linear part}, §4, for $\beta\le3$ simply expands the rows into XOR trees. The signals at AND ports remain unchanged as in the \ChapLink{six}{16}{analysis of six signs}. Both LA and any obstruction carry over to the original system.

\Section{base-1}{1}{Tight restrictions}{Tight restrictions}

For $f\ge6$ none of the three ways of obtaining a tight restriction of a primary in the \ChapLink{ports}{17}{analysis of ports}, §1, is possible. Indeed, in the absence of triangles a restriction costs four, leaving $Q'=Q-4\ge16$ and index three. By the \ChapLink{three}{10}{classification at index three}, equality would give $f-4\ge2$ direct triangles since the list has rank $f-1$ and $m-1=2f-5$ signs. In each, two primaries are read privately at one AND of the required phase. This contradicts the \ChapLink{ports}{17}{count for a single restriction}, §§1–2. We need only the stated properties of the projection, the absence of triangles in the original list and a nonconstant contribution from outside the quadruple in question.

For $f=5$ fixing a free sign cannot give four deletions. A negative quadruple and one sign remain at $Q'=14$, requiring $V'\ge9$ by §4 \ChapLink{small}{4}{on small problems}. Fixing a sign of the negative quadruple leaves a direct triple and two singleton signs at $Q'=14$. With four units lost this is an exact optimum with two private names of the triple at one AND by the same §4. Hence the conditions of \ChapLink{ports}{17}{§§4–5 on reconstruction} hold since the quadruple is already known to be direct and the free signs give nonzero outside sums. Thus any tight blocking of a primary in cases 2–3 of that analysis gives an obstruction, which is excluded. Three positions of one sign give LA by §7 there with three independent bits remaining. With neither of these possibilities, every primary at an AND is private and no AND reads two primaries. This is the port condition, so \hyperlink{section-six-4.2}{Chapter~16,~§4} gives LA. This finishes rank five.

In particular, for later use at $Q'=18$ we record two properties of \textbf{every} critical equality case with $f=5,\ m=6$. On a direct negative quadruple the classification conditions just given apply to each such port separately, even if the graph already has an obstruction. In all other cases we have LA by the analysis of six signs.

\Point{\textbullet}If two primaries directly feed an AND, it singles out equal signs.\par
\Point{\textbullet}If a primary and a private output of an affine computation feed the first AND, this output is the XOR of two primaries and lets the first sign pass when the two signs compared differ.\par

Indeed, for both types of ports blocking gives the exact cost four. In the four forms of obstruction the only private XOR at such a port is $R_0=x\oplus a$ before $K=b\land R_0$, with $J=x\land a$. In the switch $R_0$ branches.

For the rest of the chapter $f\ge6$. In either type of violation each primary has at most two reads. With two ports both are at XORs, and at a direct input of an AND the primary is single-use and its partner is a branching gate. Indeed, otherwise one of the three tight restrictions would apply, in particular blocking by a twice-read primary partner or loss of the name of a private partner. There are no bottom ANDs on two primaries.

\Section{base-2}{2}{A basis of read names and full rank of the masks}{A basis of read names and full rank of the masks}

A bottom XOR cannot have two private primaries $x,y$. Otherwise a free shift of such a pair would give a forbidden \ChapLink{spectrum}{2}{period}. In the absence of such a shift the common bit of the pair in the projection along $\lambda_x+\lambda_y$ lies in the span of the others. Otherwise a shift would change it while preserving everything else. In this case set $s_x=-s_y$ and erase both names. Since after this projection the others determine the common direction of the pair and it is unread, dropping the zero group restores six units of potential. The side costs at most eight, since otherwise the opposite side would cost less than four while removing both names, the XOR and a reader. By the \ChapLink{prices}{3}{cost rule}, §1, we can finish fixing the other zero groups for free. We obtain at least four deletions at a cost of at most two with $S\ge16$, impossible by A.

The row $I=f+1$ means $\beta=1$. If a gate branches, there can be no first gate. Indeed, there is no bottom AND and each bottom XOR would require a branching primary. If a primary branches, no AND has a primary port and the tree has at most two bottom XORs, hence at most one AND. For this last count contract gates with one primary leaf. In a binary tree with at most two remaining leaves there is at most one place where two gates can join.

Expand the XORs at the inputs of all ANDs, treating earlier ANDs as separate symbols. In each resulting expression take the linear part in the primaries as a direction on the underlying space. Any shift in the common kernel of these rows preserves all ANDs in order and thus changes the output by a constant bit. It is a period or an antiperiod. The kernel has dimension at most two since the period space has dimension at most one and any two antiperiods differ by a period. With one AND the rank is at most two, contradicting $f\ge6$. Thus only $I=f$ remains, with independent read names and $\beta=3$.

Call these linear parts masks. In fact there are no antiperiods. Split the sum according to the alleged antiperiod into a part preserved and a part changing sign. Both parts are everywhere nonzero since exactly one of the two sums with opposite phases vanishes. Their potentials are at most ten by the spectral lemma and add up to at least $Q\ge20$. Thus $Q=20,\ f=6$, the spaces of the two parts are independent and both potentials equal ten. Each rank is at least three, so both parts have rank three and length four. In each the absence of a zero gives a negative quadruple. Indeed, any three signs are independent, and for positive product we can take two pluses and two minuses. This is a direct sum of two such groups. Each group has an everywhere nonzero contribution. Replacing one by a new sign by the \ChapLink{free}{14}{replacement rule}, §2, leaves rank four, a unique relation of length four and $V\le8$. We have already ruled this out.

Thus in the absence of LA the masks of the arguments of all ANDs have full rank. Otherwise any nonzero direction in their kernel is a period and hence a simultaneous flip, which gives precisely LA.

\Section{base-3}{3}{No branching bottom XOR pair}{No branching bottom XOR pair}

Suppose $D=x\oplus y$ up to phase has $u\ge2$ readers. Let $x,y$ have a total of $r\ge1$ positions outside $D$. All are at XORs and none is paired with $D$ itself since that would give a literal.

On both the $s_x=s_y$ and $s_x=-s_y$ sides we remove the XOR itself, at least two of its readers and at least one name. The two costs sum to twelve since the absence of triangles prevents $D$ from having a primary direction.

If one cost is at most four, it equals four and we have equality since $S\ge16$. No pair cancels. Fixing a read member of such a pair would lose another name, while we could drop an entirely unread pair and recover six units since the basis of read names spans the projection. This also applies to the pair $x,y$ itself if it cancels since we have counted the loss of only one of its names. Thus there is exactly one merge, namely $x,y$ into a common sign up to phase. We have $u=2$ and both readers of $D$ act as pass-throughs. After the pass-throughs there are no further losses of names, gates or positions.

As in §1 this gives index three with at least two direct triangles. The merged name cannot belong to any of them since then the sum of the other two directions of the triple in the original space would equal the direction of $x$ or $y$. In each triple $a,b,h$ there are two private direct inputs $a,b$ to an AND $K$ of the required phase. The product of the triple reverses on passing to the other side since there were no triangles originally. On the other side only $x,y$ cancel. A nonconstant sum remains outside the given triple since there is at least one more triple with distinct nonconstant terms.

We show that on restoring the two pass-throughs we need both \textbf{for each} such triple. Indeed, on the second side for at least one choice of outside signs we must single out, among the four choices of $a,b,h$, the pair of values of $s_a,s_b$ opposite to the old ones. Directness of the triple in projection is independent of phase. The third name $h$ was unread even in the original circuit since on the first side only pass-throughs followed $D$. All paths from $a,b$ go through $K$ alone. If a primary at one input of $K$ was already direct, the newly selected value of this input would block $K$ independently of the other input. The two distinct primaries require different pass-throughs feeding them to $K$ on the first side. Different triples also require different pass-throughs. Two do not suffice.

Thus both costs are six. On the side of opposite signs $x,y$ cancel. If the others determine their common direction, drop it to recover six units, leaving one \ChapLink{paid}{7}{paid affine name} elsewhere for three. This gives a strict improvement since we have removed two names, $D$ and its readers. We can finish fixing the other zero groups, after which the paid name remains an affine function on the admissible domain.

Consequently the common bit $t$ of this pair is free and does not affect the answer. We save at least seven. Indeed, setting the two signs to opposite constants gives at least six for two names, $D$ and $u+r$ positions. For $u=2,\ r=1$ a single blocking would give a seventh unit. Without it, setting only $D$ to a constant makes both its readers act as pass-throughs since the sole external port of the pair is at an XOR and is not paired with $D$. The three initial marks go to distinct gates and no new constant arises before the first blocking. Now $t$ still has a read. By the \ChapLink{free}{14}{free bit rule}, §1, we can remove at least two units for $t$ besides the two names, $D$ and its readers.

This is impossible for $Q\ge22$. For $Q=20$ there are only two independent relations. If $j$ pairs in total have coincident directions, there are at least $j-1$ relations from the equal sums of disjoint pairs. With costs six the number of pairs is even, so there is exactly one other pair $a,b$. For $s_x=-s_y$ it survives. After deleting $x,y$ we have spent at most seven units of $V$ on five signs of rank four. By A their directions sum to zero. In particular, the common direction of $a,b$ is the sum of the four directions outside both pairs, which form a basis of the space of rank four. On the other side the same relation of directions holds and now the pair $a,b$ cancels. Its common bit is expressible through the four remaining signs with three XORs. These four are independent and the merged sign $x,y$ is free over them. Testing one residue on five independent signs takes at most $8-3+3=8$ gates, accounting for $G=f+2=8$ and the loss of $D$ and two of its readers. This contradicts A on the cube of rank five.

\Section{base-4}{4}{Accounting for the three extra reads}{Accounting for the three extra reads}

Denote the numbers of ANDs and XORs by $A,X$ and the number of primaries at ANDs by $p$. Nonzero masks of AND arguments come only from the $p$ names and from XORs with a direct AND reader. From $G=f+2$ and full rank we obtain
\[
           f\le 2A,\qquad f\le p+X,\qquad 3\le A\le p+2 .
\]

In particular, $p\ge1$. We continue counting ports.

Here linear XORs are those without AND ancestors. Join adjacent linear XORs along private edges. By minimality no such tree has a repeated leaf. Nor can it have two private primaries since flipping them together would give a period on the independent inputs. If a linear XOR branches, the earliest such XOR has at least three primary leaves by §3, of which at least two branch.

If no linear XOR branches, the first AND has two private gate arguments by §1. Each of the two trees needs a branching primary. A unique such primary $z$ would give only $z\oplus x,z\oplus y$ with two private $x,y$. Simultaneously flipping $x,y,z$ would be a period.

Thus at least two extra reads belong to primaries. By §1 each of the $p$ primaries at ANDs has a branching gate as its partner. Exactly one extra read remains for gates. Consequently exactly two primaries are read twice, exactly one gate $B$ branches, it has two reads and $p=1$ or $2$.

If $p=2,\ A=3$, both direct primaries have the same partner $B$. The six AND ports therefore give at most five distinct masks, contradicting $f\ge6$.

\Subhead{A full set of masks}

Thus $A=p+2$, that is, $f=p+X$. Each XOR feeds an AND, its mask is nonzero and all these masks together with the $p$ primaries are independent. In particular the output is an AND.

Each XOR reads at least one primary. Two ANDs would give a zero mask. Adding two XORs is excluded since it would require two branching gates. If an XOR reads another XOR, the latter can only be $B$ since it already has an AND reader. Adding such a $B$ to an AND would repeat the mask of $B$. There are exactly $f-p+2=X+2$ primary reads at XORs, so exactly two XORs are bottom gates. Denote them by $U_1,U_2$. They are private by §3. There are no other linear XORs since then a bottom XOR would have both an XOR reader and an AND reader. Thus the first AND $M$ receives $U_1,U_2$. Indeed, to read a primary it would need a branching linear gate.

Each other XOR has one primary. All these primaries together with $U_1,U_2$ and the $p$ direct names form independent uniform bits. Indeed, when the second argument is an AND, the XOR mask equals the direction of its primary. When the second argument is an XOR, it suffices to subtract the mask of $B$ already present. This transforms an independent system of $f$ rows into the rows of the indicated bits.

Besides the first AND $M$ we have $p$ gates $N_i$ with direct primaries and the output. Indeed, none of these $N_i$ can be the output since blocking at a primary leaves a nonconstant function. In each such phase a list of potential at least fourteen remains. Hence $B=M$ or $B=M\oplus z$ for a primary $z$ up to phase. Before $B$ only $M$ is available and every XOR must feed an AND, so there cannot be two consecutive XORs before $B$. Both bottom XORs, hence also $M$, are invariant under complementation of all read bits.

\Section{base-5}{5}{Two coefficients in rank at least six}{Two coefficients in rank at least six}

Take averages on the full cube and reduce them in $\mathbb F_3$ since the denominators are powers of two. In $F=1-H^2$ the product of two distinct signs has no direction in $T$ by the absence of triangles. By orthogonality of characters
\[
                    \mathbb E F=1-c^2-m,\qquad \mathbb E(Fs_i)=c
                            \quad(i\in T).                         \tag{1}
\]
The second equality follows from $-2c=c$. If the two values of a primary give the same number of ones in the answer, then $c=0$. It suffices that these counts agree modulo three. Phases do not matter when comparing zero and nonzero coefficients.

\textbf{Case $p=1$.} Denote the direct name by $x$ and its AND by $N$. Now $A=3$, so $f=6$ by $f\le2A$. Rank six requires all six arguments of the three ANDs. Thus there are no direct edges between ANDs and no repeated AND read of the same signal. Gate $B$ is an XOR with an XOR reader besides $N$. Gate $N$ itself cannot be the output since blocking at $x$ leaves a nonconstant answer. Before $N$ only one AND $M$ is available, and separate XORs from $B$ and $N$ feed the two inputs of the output. Thus up to phases
\[
  B=M\oplus z,\qquad N=xB,\qquad F=(B\oplus w)(N\oplus v).
\]
Here and below we may choose phases independently on each wire and on the answer. The signals $z,w,v$ are the three single primaries at the other XORs. For fixed $U_1,U_2,z,x$ the last two arguments are uniform and independent thanks to $w,v$. The fraction of ones is $1/4$ or $3/4$ for each $x$. From (1) we get $c=0$, and then for $m=8$ the mean equals $2$ in $\mathbb F_3$. But $1/4$ and $3/4$ give $1$ and $0$ respectively.

\textbf{Case $p=2$.} Let $N_x,N_y$ be the ANDs of the two direct names with $B$, with arbitrary phases. Both are private. Their shared mask from $B$ occurs twice, so $f\le2A-1=7$. The fourth AND is the output since neither of these two is the output. Before them the only possibilities are $B=M$ and $B=M\oplus z$. Both reads of $B$ are already taken. Between $N_x,N_y$ and the output each path can have at most one XOR with its own primary since each XOR must feed an AND. At least one path has such an XOR since besides $U_1,U_2$ there are $f-4\ge2$ XORs left and we used at most one for $B$.

\Point{\textbullet}If both paths contain such XORs, the output has the form $(N_x\oplus w)(N_y\oplus v)$. As above, we get $c=0$ and rule out $f=6$ by the mean. For $f=7$ we must have $B=M\oplus z$. This bit is uniform, so the probability that $N_x$ is one equals $1/4$ or $3/4$. For the two values of $w$ the probabilities of a one in the answer differ by $1/4$ in absolute value since $v$ makes the second argument an independent uniform bit. This contradicts (1) for $c=0$.\par
\Point{\textbullet}If only one path contains an XOR, then $f=6$, $B=M\oplus z$ and the output has the form $(N_x\oplus w)N_y$ up to phases. The fraction of ones is independent of $x$ since $w$ is uniform independently of $x,y,B$. But changing $y$ changes this fraction by $\pm1/4$. Again (1) fails.\par

This proves P and the alternative R at index four. Whenever Symmetry is required here, the port condition excludes every obstruction and LA supplies the nonzero shift. Together with \ChapLink{triangles}{15}{triangles}, \ChapLink{three}{10}{index three}, \ChapLink{six}{16}{six signs} and \ChapLink{cubes}{13}{cubes}, this leaves exactly the case of \ChapLink{all}{1}{§6}, with $Q\ge22$ and $k\ge5$. Indeed, for $k\ge5$ we have $f\ge k$ and $Q=2f+2k\ge20$, with equality possible only on five independent inputs.
\Chapter{pair}{19}{Excluding a branching pair of primaries}{III}{Triangles and tight restrictions}

Consider the \ChapLink{all}{1}{main step for P and R} at $Q\ge22,\ k\ge5$ on a list without triangles, with P and R in smaller ranks. In case P balance or parity fails, and in case R there is neither LA nor an obstruction. By \ChapLink{ports}{17}{tight restrictions} each primary has at most two reads in both cases. The aim of this part is to exclude a branching XOR of two read primaries in all such graphs, including a definition in the system. We may include all XORs without AND ancestors in the system.

\Section{pair-1}{1}{Two private positions}{Two private positions}

No row contains two private primaries $u,v$. If we can flip just this pair simultaneously we obtain a forbidden period. Otherwise on the section $s_u=-s_v$ the others determine the common direction in projection. Each half costs at least four before deletion of zero groups. Indeed, at lower cost it suffices to remove two names and two positions. At width at least four we remove one unit for each position in the row itself. At width three we remove the XOR and at least one port outside it. Thus the cost on $s_u=-s_v$ is at most eight, and after dropping the zero group to recover six units it is at most two. We get the same contradiction.

\Section{pair-2}{2}{Costs for a branching pair}{Costs for a branching pair}

Suppose we have a row $D=u+v$ up to phase with $D$ branching. Choose polarity $D=[s_u=s_v]$. Every other row has at most one of the three symbols $D,u,v$ since no pair is repeated. Reading $D$ together with $u$ or $v$ at one XOR gives coincident signals. Reading $D$ together with $u$ at an AND in R would give an obstruction. In P such an AND already gives $p=e_u$, so $D$ has just one collision. A second pair would give an even relation of length four containing $u$. Thus in the analysis of multiple collisions below there are no reads of $D$ and $u,v$ in one gate. If there is one collision it suffices to set $D=1$, with a pass-through or blocking at such an AND giving the usual bonus on blocking. On the side where $u,v$ agree at least one position remains outside the defining row by the absence of a period or nontriviality of the function for a free pair.

Assigning $D$ removes one unit for the XOR itself, and we count all other $d_D-1$ occurrences of $D$ in rows and external ports. Rows shorten to width at least two. Even when fixing $u,v$ together, each row receives at most one constant. At least one name disappears for equal signs and two disappear for opposite signs followed by fixing the common bit. If either cost is at most four, it equals four and the sole coincident pair is $u,v$. Any canceling pair would give an extra gain on fixing its read names or erasing an unread pair since the original read names span the space. Thus with multiple coincidences both costs are six.

On the side $D=0$ with both costs six the direction of the canceling pair $u,v$ in projection is free over the others. Otherwise drop it without loss of rank, recovering six units of potential, and supply an affine form for three if needed. We obtained five units before paying for it, a contradiction. In such arguments we finish fixing the zero groups at nonpositive cost after the chosen action, and all paid forms remain affine under these further restrictions.

Let $t$ be the free common bit of the opposite pair. It has at least one position outside the row $D$ by the absence of a period. With two positions outside the row $D$, or with $d_D\ge4$, we already remove at least seven instead of six from two names, the XOR itself and at least four marks. Thus $d_D=3$ and $t$ has one position. When we substitute constants for $D,t$, any single blocking and any branching of a marked constant are forbidden. In particular we can assign $D$ alone and bypass both its readers by pass-throughs without losing other positions.

By the \ChapLink{free}{14}{free position rule}, §1, if at least one port of $t$ survives structural normalization, we can remove at least two gates since we can choose $t$ freely. Here one old position of $t$ remains before normalization. Indeed, the row with $t$ does not contain $D$ and when $t$ was read directly in the ordinary circuit, $D$ could not have been read at the other port of the same gate. After assigning $D$ the remaining rows have width at least two. Two-term rows do not contain $t$ and pass through the other names without reducing their multiplicities. Deleting the row $D$ has not reduced the degree of any auxiliary. A repetition on contraction would give a strict improvement. We could also substitute a constant for $t$ with its mark and then cancel the repetition, which gives at least one extra unit by §3 \ChapLink{prices}{3}{on normalization}. In particular the method applies to a single surviving position of $t$ in the rows. External pass-throughs also preserve the position. Thus we get seven units in total. This excludes two costs of six.

Thus for $D=1$ only $u,v$ merge and they form a nonzero sign with phase reversed. There are exactly two positions of $D$ besides the defining row. We remove one XOR, both positions and one name. The potential is $Q-4\ge18$, equality holds and all affected external gates act as pass-throughs. On $D=0$ the cost is eight before deleting the zero group.

\Section{pair-3}{3}{Case P}{Case P}

The projection $D=1$ contains a triangle since otherwise the original list would also have balance and parity. Indeed, in any relation we count coincident directions modulo two, preserving the parity of the length. The merged name cannot belong to a triple since then the original list would also contain a triple. Denote the triple by $a,b,h$. The name $h$ unread in projection was unread before as well by the exact cost. The three directions before restriction sum to the direction of $D$. On $D=0$ we have distinct nonconstant signs outside the triple and the pair. Thus on this side too, for some outside assignment, we must single out one point among the four choices of the triple. Its product has reversed, however, so both $s_a,s_b$ must change values at the selected point. This requires two pass-throughs of distinct primaries $a,b$ to their common AND $K$. Indeed, assigning $D=1$ could not have removed any other port of $a,b$. External pass-throughs preserve all paths from the unmarked argument, and two rows with $D$ have no other common terms and contract independently. Thus if one argument of $K$ was originally direct, its newly selected value would block all paths from the other despite the required sensitivity. One pass-through cannot give two distinct primaries. In the matrix such a pass-through is possible only via a row $A=D+a$ with a phase, or $B=D+b$ respectively. A row of width at least four cannot pass through a primary after substitution, and identifying two auxiliaries leaves them auxiliary. In the ordinary part an AND acting as a pass-through will not do since on the other side we cannot lose an essential input. Thus both positions of $D$ are these two private XORs. There are no other reads of $a,b$ and no further simplifications were possible in projection.

Over the remaining names $W=T\setminus\{a,b,h\}$ we have two free letters $a,b$ since the triple is direct in projection, the direction of $D$ is expressible through $u,v$ and $h$ was unread. Set $K$ to its value for $s_a=s_b=s_h$. This choice is possible for any $W$ and $K$ singles out this phase on both sides because both XOR inputs change together. The triple contributes zero. We have removed two names, $D$, both XORs, $K$ and its reader, giving seven at a cost of six, a contradiction. This proves the exclusion in case P.

\Section{pair-4}{4}{Case R and exclusion of a primary partner}{Case R and exclusion of a primary partner}

In all equality cases of R of the given rank with neither LA nor an obstruction it now suffices to exclude a pair with two AND readers, then one and then none. Setting $D=1$ gives a critical equality case since a simultaneous flip preserves $D$.

If on $D=0$ the other signs determine the common bit $t$, erasing the pair restores six and we pay three for the affine bit. The savings of two exactly match the cost, so a single blocking is impossible. In particular, if $D$ has an AND reader, the simultaneous flip of $u,v$ is free over the others on both sides. With an AND reader there are one or two occurrences of the pair outside $D$, all at XORs or in the matrix by §7 on tight restrictions. Now on $D=0$ set the free bit to a constant. We get one or two marks according to the number of these occurrences. The two assignments of rank two leave potential $Q-8\ge14$. If this is fourteen, originally $f=6,m=7$, and on the five signs of rank four we retain a simultaneous flip by composing with a flip of just the pair. Thus the exception with an odd relation is impossible. Moreover, equality at cost eight is impossible here. The lemma on periods and the presence of a read name require a basis, and §4 \ChapLink{small}{4}{on small problems} applies. Thus all tight descents to $Q-8$ below have $Q-8\ge16$.

\textbf{No AND reader of $D$ has a primary partner $b$.} Otherwise $b$ is private and $J=Db$ is blocked on $D=0$. As always we have five units for $D$, its two positions and two names $u,v$. We have the name $b$ and a single blocking at $J$. At most one position outside $D$ remains for the pair $u,v$, and setting it to a constant gives exactly eight units. In particular $J$ is private.

We show that when we set only $D=0$ the other affected gates must act as pass-throughs. We have the second position of $D$ and the port from $J$. They belong to different gates since otherwise we could shorten this gate with the private $J$ because of their common input $D$. If we add the single position of $t$, no two new marks meet immediately in one gate except possibly at $J\oplus t$. Indeed, $t$ cannot have an AND in this position since the corresponding name is read twice, and a meeting with $D$ is already excluded. In rows $t$ and $D$ are also separate. Thus any new blocking would give another bonus. Only if $J\oplus t$ produced a constant and passed it directly to the second AND with $D$ could the last blocking fail to be single. Then by the exact cost $J\oplus t$ is private and all paths from $J$ go to the second AND with $D$. We can replace $J$ by the literal $b$ in the appropriate phase since on $D=0$ this second AND is blocked too. This shortens the circuit. The case without new blockings is also impossible. Setting only $D=0$ and bypassing the reader of $J$ and the second reader of $D$ leaves a free position of $t$, possibly multiplied by passage through $J\oplus t$. The free position argument gives two more deletions besides the seven. This proves the exclusion.

\Section{pair-5}{5}{Two ANDs reading the pair in case R}{Two ANDs reading the pair in case R}

Let the two readers of $D=[s_u=s_v]$ be ANDs $G=DA,\ H=DB$ in topological order, with phases in their second arguments. We use the notation and restrictions of §4. In this section $G$ denotes a gate. For $D=1$ both ANDs act as pass-throughs, for $D=0$ both are blocked and the common bit $t$ of the opposite pair is free.

\Subhead{The first labeling}

For $D=1$ there is no obstruction. Indeed, after deleting $D$ the matrix is the same except that $u,v$ are identified up to phase. No new direct feed into an AND could have appeared since the second ports of $G,H$ had no primaries and there are no other pass-throughs. If the two primaries $u,v$ have other reads, these are only at XORs or in the matrix. Other primaries feeding ANDs directly were single-use and remain so. An old pair of direct AND inputs would already have given an obstruction. Thus induction gives LA.

Restore label one to both $u,v$ and zero to $D$. For now give $G,H$ the respective labels of $A,B$ on passage through them. Two zeros already give LA. With exactly one label one we can make the pass-through at the corresponding AND unconditional. On $D=1$ everything stays the same and on $D=0$ the former result of this gate is constant. The second AND receives label zero at its second position and passes through or blocks alike on the two assignments compared. Simultaneous complementation with a flipped bit in place of the first result preserves the circuit answer by the labeling of the other positions. Since the true answer agrees on the two assignments, both substitutions for this result are correct, giving a shortening. This holds in either order of the ANDs. For a single odd pass-through treat its result as a formal input, with the other AND satisfying LA. Thus both pass-throughs have label one.

There is no direct read of $G$ at $H$. For $B=G$ up to phase we can either identify $H$ with $G$ or replace $H=D\neg G$ by $D\oplus G$ since $G$ implies $D$. In the latter case only one odd pass-through remains and the same argument works. Thus every direct reader of either of $G,H$ is an XOR. Otherwise the labeling at $D=1$ would have an odd AND input.

\Subhead{A cut and the sole port of the pair}

Cut the graph at the outputs of $G,H$, treating them as free inputs $g,h'$. Delete $D,G,H$ and all ordinary gates that have lost their paths to the answer. Denote the number of the latter gates by $\alpha$. Retain the entire matrix without the defining row of $D$, even with redundant rows. Let $g,h'$ have a total of $l$ positions left in the live ordinary part. Then $l\ge2$. Indeed, if all paths from $G$ went through $H$, we could permanently replace $G$ by $A$. For $D=1$ this changes nothing and for $D=0$ the gate $H$ itself is blocked. There is a path from $H$ since the original circuit is live.

On $D=0$ set $g=h'=0$ and set the common bit $t$ of the opposite pair to a constant in either phase. Let $s$ count the positions of $t$ in the retained rows and the live ordinary part. The bit $t$ occurs only in XORs and rows, at most once per row. We have already removed three gates $D,G,H$ and two names $u,v$. Count the remaining $l+s$ marks \textbf{after} pruning so that all ordinary marks are paid for on the live graph. From $Q_W=Q-8$ for $W=T\setminus\{u,v\}$ and §4 we obtain
\[
                          5+\alpha+l+s\le8 .
\]
There was at least one position of $u,v$ outside $D$, and their positions were at different gates. Thus $\alpha+s\ge1$, and for two positions $\alpha+s\ge2$. Hence there is exactly one position outside $D$, $\alpha+s=1$, $l=2$ and §4 gives $Q_W\ge16$.

Each of $G,H$ had one reader even before the cut. Indeed, there is no direct read of $G$ at $H$. If $\alpha=1$, the sole deleted ordinary gate is an XOR with $t$ and it fed $G$ or $H$. Feeding $G$ to it as well would give this XOR label zero in the first labeling, contrary to label one for $B$. Reading $H$ would give a cycle. A shared XOR reader of $G,H$ is impossible since then there is no path from $G$ to $B$ and the two ANDs and XOR simplify by $DA\oplus DB=D(A\oplus B)$. Thus on $D=0$ without fixing $t$ two distinct XORs $T_G,T_H$ act as pass-throughs.

If $\alpha=0$ and the position of $t$ is in the ordinary part, it retains a live path to the answer after the two pass-throughs. Even if $t$ itself is the second argument at a pass-through, it moves to the readers of this XOR. The matrix contains no $t$, so we can delete any rows that died on losing the inputs of $G,H$ independently of $t$. By the \ChapLink{free}{14}{free position rule}, §1, we have two more deletions besides the seven. This is impossible.

Suppose the position of $t$ is in row $i$ of the matrix. After the two pass-throughs all matrix ports except the cut ports $A,B$ are preserved at least once. For any responding $Z$ with $(A^{-1})_{Zi}=1$ (here $A$ denotes the matrix), set $Z$ to a constant and replace its column by $t$. This removes as many units as $Z$ has remaining positions in rows and ports. Indeed, all widths after the assignment are at least two, so we can delete the row $i$ with the sole position of the new auxiliary $t$ and then normalize as usual. If any other auxiliary has one position left after cutting off $G,H$, we can also delete it before contracting short rows at no additional cost. Thus each responding $Z$ has just one remaining position, in the matrix. The columns of the responding auxiliaries sum to the unit column for row $i$. By invertibility there is just one such $Z$ and it occurs in $i$ itself. The row deleted with $t$ must have zero cost after substituting $Z$, since otherwise we would lose two units beyond the seven. Its original width is three.

Thus both for $\alpha=1$ and in the row case we deleted exactly one extra XOR
\[
                          Z=t\oplus L
\]
with a phase, used only at one or both second ports $A,B$ of $G,H$. Here $t$ in the original circuit denotes one of the names $u,v$ with a phase. Observe that $Z$ feeds \textbf{exactly one} of the two ANDs. Otherwise either $G,H$ are identical or $H=D\oplus G$, and in the second case this replacement again leaves only one error in the first labeling.

After deleting $Z$ only $u,v$ among the originally read names are unread, and there are no other changes besides contracting $T_G,T_H$ and deleting $D,G,H$. This gives a critical equality case on $W=T\setminus\{u,v\}$ for $D=0$, $Q_W=Q-8\ge16$.

\Subhead{No obstruction could have appeared on the second side}

By the first labeling no retained AND had a direct primary. Indeed, all primaries in it have label one. The second substitution can pass through such an argument only via $T_G$ or $T_H$. This excludes all forms with three or four distinct primaries at ANDs. There remains the switch
\[
      R=x\oplus a,\qquad J=x\neg R,\qquad K=bR .
\]
Denote the corresponding fourth sign by $h$. In the first labeling $R$ has label zero at both ports since they feed retained ANDs. Two different names at the restored ports require different pass-throughs, so these pass-throughs are not consecutive. Thus $R$ was already $x\oplus a$. Indeed, we already need both XORs $T_G,T_H$ acting as pass-throughs for $x,b$. The only other possibility on the path into $R$ would be to take $x$ after its pass-through. In that case the resulting label at its output would be zero instead of the one at $x$ and $R$ would have label one. Before setting $D=0$ the two feeds of $x,b$ were $x\oplus G,b\oplus H$ up to phases or in the opposite order. Their reads go only to $J,K$ respectively, except for a possible read at the other of $G,H$ or at the deleted $Z$.

Consider either order of the two pass-throughs. Call the inputs $G,H$ paired with $x$ and $b$ respectively $G_x,G_b$. Apart from the deleted $Z$ and the second port of the other of $G,H$, all remaining paths from these signals pass through $J$ for the first and $K$ for the second. A direct path from the earlier signal through its XOR into the later one as its second argument is impossible since this XOR has label zero. When $Z$ feeds only one of $G,H$, a path through $Z$ can lead only to the one receiving $Z$.

On $D=1$ the same $x,a,b$ are free over the others except for $h$, and the common bit $u=v$ is free independently of them. This follows from the same shifts along the section as on $D=0$ and the simultaneous freedom of the pair. We can fix the signs outside $\{x,a,b,h,u,v\}$ with nonzero sum $S$. Indeed, there are terms with distinct nonconstant directions outside the quadruple since $D$ has no other collisions, $W$ has rank at least four and the quadruple has rank three.

For each value of $R$ we can choose the triple $x,a,b$ so that the answer depends on $u=v$. It suffices that $S$ plus the contribution of the quadruple be nonzero. For $R=0$ the assignments $000,111$ have opposite nonzero contributions for either product. For $R=1$ and positive product the contribution is zero, and for negative product we can choose a suitable $b$. The common sign of $u,v$ contributes $-s_u$, so a nonzero remaining sum implies sensitivity.

All information on $u=v$ goes through $Z$ and then to only one of $G_x,G_b$. If it goes to $G_x$, then for $R=1$ this information fails to reach the answer. Indeed, $J$ is blocked, there is no direct path to $G_b$ via the XOR by its label and there is no second path through $Z$ itself by acyclicity. Similarly, feeding $G_b$ would remove dependence for $R=0$. This is a contradiction.

\Subhead{The difference of the two labelings}

Thus induction gives a second LA labeling as well. Consider the continuation in which $D$ is retained with label zero and the outputs of $G,H$ are treated as two arbitrary formal bits. All other equations and gates have two labelings, giving $G,H$ two ones and two zeros respectively. Indeed, the first labeling used $A,B$ and the second used constants. On restoring $T_G,T_H$ in the second labeling the XORs simply pass through the labels. Give $u,v$ label one again, restoring $Z$ by XOR as well since it has no uses besides the deleted AND inputs. If $Z$ was a row, this is an independent definition in terms of the remaining signals. The output has label zero in both labelings by invariance of the test.

By the difference of the two labelings, flipping $G,H$ simultaneously with the primaries fixed always preserves the answer of the continuation, and each signal changes by a constant bit. In particular, $B$ changes by some $\ell$ when $G$ flips since it has no ancestor $H$. Set $B_0=B|_{G=0}$. Then $B=B_0\oplus\ell G$ and $G=DA$. It suffices to feed $G=0$ and in place of $H$ to compute
\[
                  H\oplus G=D\big(B_0\oplus(1\oplus\ell)A\big).
\]
This creates no cycles and replaces two gates by at most two. We also bypass at least the XOR reader of $G$. The strict shortening proves the required exclusion.

\Section{pair-6}{6}{One blocking or none}{One blocking or none}

Retain the notation $D=[s_u=s_v]$. Section 5 excludes two positions at ANDs besides the defining row of $D$. We now rule out one AND reader and then no AND readers. With one AND reader the other port of $D$ is in a row or XOR. With none, both are there. We have two ports beyond the row, and $D$ has no AND reader with a primary partner. For $D=1$ we have critical equality at $Q-4$. If it has LA, we immediately obtain LA in the original graph or a shortening. Indeed, restore $u,v$ with labels one and $D$ with zero. For a single AND with $D$ use the same argument for a single odd pass-through as in §5.

Denote the correction bit by $d=1\oplus D$. Suppose the smaller circuit has an obstruction. Fix one of the required negative quadruples there and its phases. Its direct primary AND inputs were either direct in the original graph or subject to corrections that vanish on setting $d=0$.

\Subhead{What can change}

For $d=0$ we removed the row $D$, the possible single AND with $D$ and all positions of $D$ in other rows or XORs, two without an AND and one with it. A new direct feed of a primary through the system is possible only via a row $X=x\oplus d$ up to phase. Indeed, at least two positions remain in each shortened matrix row, and two shortened rows have no names in common by the prohibition of a repeated pair with $D$. Contracting a shortened row between auxiliaries can pass one auxiliary through in place of another, but cannot supply a primary. In the ordinary graph a direct pass-through of a primary via an XOR with $D$ would be such a row after including pure XORs in the matrix. We consider passage through an AND with $D$ separately. All other rows and ports use the same names with the indicated identifications. Exact size excludes a repetition, a functional duplicate of a read primary or a dead read.

In particular, a primary originally feeding an AND directly retains its unique position. Such a primary cannot be one of $u,v$. Nor can the merged letter feed an AND directly. Indeed, in the old graph both $u,v$ were already read at $D$, and a row $X=u\oplus d$ or $X=v\oplus d$ duplicates the other read name. In particular $D$ cannot pass the merged letter through to an AND either.

We prove two auxiliary rules.

\Point{1.}If $T$ is the sole AND reader of $D$, the second argument of $T$ cannot be the corrected $X=x\oplus d$ up to phase. We could replace $T$'s input $X$ by $x$ in the required phase since they agree on $D=1$. If $X$ is private, this is a shortening. Otherwise at the same cost $x$ becomes a primary with two positions, one at $T$. By the \ChapLink{ports}{17}{classification of tight restrictions} this is possible only in the forms described there. The primary $x$ cannot have three positions since one would then be at an AND. In those forms a twice-read primary can occur at an AND with an affine nonprimary partner only in the switch, where one leaf of the explicit XOR row is this primary itself. But the partner here is $D$ with a defining row on $u,v$ without $x$. The classification applies to the specific graph and requires no rewriting. Since we ruled out a direct second argument earlier and have now excluded a correction, no pass-through via $T$ can give a new primary.\par
\Point{2.}If a branching auxiliary $R$ in the original graph computes the XOR of two read primaries, we can redefine it by an explicit row on these two. It suffices to replace any row from $\mathcal I(R)$, which is valid by invertibility of the complementary minor and preserves the other functions on the domain. The replaced row must have width three since otherwise there is a shortening. The degree of $R$ does not decrease and all its direct AND ports are preserved. Changing just the matrix while keeping the same affine outputs preserves the absence of LA and of an obstruction by \ChapLink{ports}{17}{stability}. Thus after excluding a pair with two AND readers we have also excluded such functional agreement with two AND readers. After the exclusion with one reader the same rule applies to one, and in the end it applies without a condition on AND readers. Contracting other variables leaves the new row for $R$ on two primaries unchanged. If $R$ then has more than three positions, the cost count of §2 applies without assuming degree three.\par

\Subhead{Distinguishability on the opposite side}

If the projected quadruple omits the merged letter, all eight assignments of the four signs with the prescribed product are admissible in the original list over all the other signs $W$. Indeed, shifts of the three free bits in projection preserve both $u,v$ since they preserve $D$ and the merged letter. On $D=0$ the product either remains negative or becomes positive. The sum of the signs outside the quadruple and the pair takes both nonzero values. It is nonconstant by the absence of other coincidences since at least one sign is present (in projection after assigning $D$ we have the merged name and at least one more dimension besides the three dimensions of the quadruple), and we can complement all signs. The pair on $D=0$ contributes zero. In the negative case we must distinguish one plus from three pluses. If three letters are read, this amounts to distinguishing majority. For positive product both extreme points must be distinguishable from any mixed assignment for a suitable choice of outside signs. With three letters read this means each of $000,111$ must be distinguishable from every other triple of bits except possibly the other extreme point.

For these requirements it suffices to look at the codes on one or two outputs of the fragment on $D=0$. Indeed, all read letters of the quadruple remain the same except in the case involving the merged letter. Shifts of the four signs preserve $D$. On $D=1$ all information from them reached the continuation only through the specified wires since after contraction all primary ports are explicitly listed in the obstruction. The affine outputs of the matrix change in the same way under the shifts on $D=0$ as well. A pass-through via an AND with $D$ becomes a constant on $D=0$, which also creates no new path. If it lies on an outgoing wire of the fragment, it suffices to consider distinguishability on the wire before this replacement.

\Section{pair-7}{7}{Forms with two corrected primaries}{Forms with two corrected primaries}

Two single-use pairs require a correction in each since otherwise a pair of direct primaries would already have fed the same AND. In the last two lines of (2) in the classification each twice-read primary $x,a$ at an AND input requires a correction since otherwise in the original circuit it would have had a second read while directly feeding an AND. Thus these cases require \textbf{two distinct} corrections and both readers of $D$ belong to rows. The merged letter is outside the quadruple since in these forms all read letters directly feed ANDs and the merged letter is read. The pair $u,v$ had at least one position outside the defining row, retained for $D=1$.

For two single-use pairs on $D=0$ each AND receives one flipped letter. Write them as $\neg x\land a,\ \neg b\land z$. For positive product, with $a=z=0$ we cannot distinguish $x=b=0$ from $x=b=1$. For negative product, with $a=0,b=1$ we cannot distinguish $x=z=0$ from $x=z=1$. This is forbidden.

Suppose in (2) the arguments of $M$ are $X=x\oplus d,\ Y=a\oplus d$. When $R$ is an OR both its arguments are also corrected since otherwise the original graph would have a repeated position of a primary with an AND port. Thus on $D=0$ for $x=a=1$ the result is independent of $b$, excluding positive product. For $a=1,b=0$ both outputs (or the sole output) are independent of $x$, excluding negative product.

If $R$ is an XOR, on $D=0$ we have $M=\neg x\land\neg a,\ K=b\land R$. We exclude negative product in the same way. Positive product requires $R=1$ at $x=a=1$ to distinguish $b$. Thus $R$ receives exactly one of the corrected feeds. Suppose $R=X\oplus a$ up to phase. The row has exactly this form since after contracting the two rows on $X,Y$ the widths of the other rows stay the same and the projection has an explicit row $R=x+a$. The only read of $Y$ is at $M$. In the original graph replace $Y$ and its row, retaining $X$, by the identities
\[
          R'=x\oplus a,\qquad M=X\land\neg R',\qquad R=R'\oplus d .
\]
Indeed, $X\oplus Y=x\oplus a$. There is no new direct primary at an AND and the old direct primaries remain single-use. The names $x,a$ had no direct AND read before either. LA is impossible because of the odd $X$ at $M$. We have obtained a pair $R'$ with one AND reader at the same size. We reach this case only after ruling out one AND reader, a contradiction.

\Section{pair-8}{8}{The switch with one AND reader}{The switch with one AND reader}

The remaining form is
\[
                   R=x\oplus a,\quad J=x\land\neg R,\quad K=b\land R .
\]
The port of $x$ at $J$ is corrected since in projection $x$ is read twice and has a direct AND port. The only possible merged letter in the quadruple is $a$. If there is an AND reader $T$ of $D$, the common bit of the opposite pair is free by §4. Thus the merged letter on the side of coincidence is free over the others and cannot belong to the quadruple.

The feed of $x$ to $J$ has the form $X=x\oplus d$, using the first of the two positions of $D$. The second position at $T$ cannot pass through a primary by the first auxiliary rule. Thus $b$ feeds $K$ directly. We check how $T$ can enter the fragment. Before computation of the selector $R$ it could only pass through $x$ or $a$, which is forbidden. When passing through the selector itself it can feed one or both ports at $J,K$. In the remaining cases the selector at both ANDs belongs to the original matrix. This exhausts the possibilities. The pure XORs left after the pass-through at $T$ form new rows in the matrix if they were outside it. The only possible such row in the switch is $R=x+a$. It has width three and cannot result from joining two rows of width at least three. If before $T$ we computed $x+a$ without using $X$, then on passage through $T$ to both ports the selector on the opposite side is constant. In every other variant such a $x+a$ would have two AND readers, which is forbidden (these may be $T$ and one of $J,K$). Thus except in the case of a constant in both places the original selector has the form $X\oplus a$ up to phase. On $D=0$ at every port without a constant it equals $1\oplus x\oplus a$.

If $J$ received a constant, then for $b=0$ the code depends on $x$ alone and can distinguish neither majority nor $000$ from all mixed points. If $J$ received the selector itself, then for $b=0$ we have $J=\neg x\land a,\ K=0$. This pair fails to distinguish $100$ from $110$ as well as $000$ from $100$. This completes the exclusion of one AND reader.

\Section{pair-9}{9}{The switch with two XOR positions}{The switch with two XOR positions}

In this case all ports of $J,K$ are affine in the original graph. The primary $x$ feeds $J$ as $X=x\oplus d$. If the merged letter is $a$, both original signals at the positions of $R$ have directions $x+u$ or $x+v$. If the directions agree, minimality makes them the same signal, giving a forbidden branching sum of two primaries with two AND readers. If their directions differ, they contract to one. Indeed, in projection they are the same signal since a duplicate would give a shortening. One of the two shortened rows is already used for $X$, so exactly one row $R_1+R_2+D$ with a phase remains. By invertibility at least one of the $R_i$ has another occurrence in the matrix. It branches and is read at an AND, which is also already forbidden by the second auxiliary rule. This argument excludes the merged letter.

On $D=0$ write the two outgoing wires as
\[
       J=\neg x\land(1\oplus x\oplus a\oplus j),\qquad
       K=(b\oplus e)\land(x\oplus a\oplus l)
\]
for $e,j,l\in\{0,1\}$. The corrections are constant since each argument is an affine signal. If $e=1$, both positions of $D$ are used for $X$ and the correction of $b$. One shared selector remains. It cannot have direction $x+a$ because of its two AND readers. Thus $j=l=1$. For negative product take $001$ and $101$, and for positive product take $000$ and $110$. Indeed, in the first comparison both wires are zero, while in the second both points give $01$.

If $e=0$, both outputs are always zero at $x=1,b=0$, so the product cannot be negative. Distinguishing $000$ from $100$ requires $j=0$. Distinguishing $111$ from $110$ requires $l=1$. In the only remaining case the original selectors have directions
\[
                R_J=x+a,\qquad R_K=x+a+D .
\]
In the exact projection there is just one row for their common feed, on $x,a$. Thus besides the row $X=x\oplus d$ the original fragment contains a row $R_J+R_K+D$ that contracts and one row defining one of $R_J,R_K$ in terms of $a$ and $x$ or $X$. The selectors have no other positions. At the same cost we can now compute
\[
                R_J=x\oplus a,\qquad R_K=R_J\oplus d .
\]
The feeds to the ANDs are unchanged, the two functions on the domain stay the same and the cost has not increased. A branching pair $R_J$ with one AND reader has appeared, which we have already excluded. Thus R has no branching sums of two read primaries.

\Section{pair-10}{10}{A functional consequence}{A functional consequence}

Thus in both cases the value of a branching auxiliary on the domain cannot agree up to phase with the XOR of two read primaries. For R we already checked this in §6 by successively excluding the possible numbers of AND readers. For P such agreement would likewise let us choose a row of the support and replace it by an explicit definition of the XOR of two read names. This preserves all other values by invertibility of the complementary minor, does not increase the cost and does not decrease the degree of the redefined signal. No read letter can disappear at the same row cost. If contracting other auxiliaries produces a repetition in a row, the original equality is already impossible. Without repetitions the contractions preserve the degree of the redefined signal and its row, so §§1–3 apply.
\clearpage\pdfbookmark[0]{IV. Families of affine sections}{part-IV}
\Chapter{parallel}{20}{Parallel sections at equality}{IV}{Families of affine sections}

We work in the \ChapLink{all}{1}{main step for P and R} at $V=Q-6$, $Q\ge22$, $k\ge5$, with no triangles and with P and R in smaller ranks. In case P balance or parity fails, and in case R there is neither LA nor an obstruction. In both cases the signals leaving the linear part span the space. Indeed, any shift preserving them would be a period. There is no period in case P, and in case R a simultaneous complementation fixing all these signals would give LA with zero labels throughout the ordinary part.

\Section{parallel-1}{1}{Rank and cost}{Rank and cost}

Include all read primaries in the linear part, even those with only external ports. On an affine section of dimension $j<f$ replace the linear part, including the names. The outgoing ports retain their values up to free phases, with some ports marked as constants.

We may first include one AND $M=DE$ in the part to be removed, replacing its output by a marked constant. Call this absorbing $M$. In this variant $D=0$ on the section and we do not need the port of $E$ at $M$ anywhere on this hyperplane. Count $M$ itself as one gate in the old linear cost and include the readers of $M$ among the outgoing ports. Assume the direction of $D$ is outside the original list, is not the sum of two directions and at least one original name is fixed on the section. For affine $E$ we need not restore its port at $M$. If $E$ is the result of a private affine XOR without AND ancestors, we may absorb it too, counting the cost of the XOR itself in the removed part and requiring neither of its two ports at the boundary. We also allow a branching ordinary gate $E$ with nonlinear ancestors. It loses just one port and retains at least one. In this case all outgoing affine signals are preserved, taking marks into account. Count external reads with the port of $E$ at $M$ already omitted.

Let $g,u$ be the cost of the resulting rows and the number of read names in the new linear part, $a,b$ the numbers of marked and remaining outgoing ports, $\beta_e$ the excess of reads of gates outside the replaced part over one per gate, and $G_e$ the number of these gates. Write $S=6j-2m_1-6m_0$ for the potential with weight six for a zero group and two for a nonzero group. Suppose
\[
      F=V-G_e-g-u+a-(Q-S)\ge0 .
\]
Then
\[
       2j\le g+u+b+\beta_e=S-5-F,\qquad S\le4j.
\]
Indeed, $G_e=a+b+\beta_e-1$ by counting ports including the output. The unmarked forms have rank $j$ on the section. Otherwise a shift along the section preserving them would preserve all retained outgoing forms on the entire original space since they are affine. Without absorption of $M$ this contradicts the original full rank of the outgoing signals. With absorption we have a period on the entire hyperplane $D=0$. There all $m$ directions are nonzero and distinct, the rank is $f-1$ and $Q-6>2(f-1)+4$ for $k\ge5$. Thus a nonzero period would flip all signs. It preserves at least one name by assumption. Hence $b,u\ge j$, proving the bound.

In particular, $j\ge3$ and $S\ge12$ by parity. Both acceptance and rejection occur by the \ChapLink{spectrum}{2}{spectral lemma}. Indeed, dropping the $m_0$ zero groups reduces rank by at most $m_0$ and leaves potential at least $S$ for the support with nonzero coefficients. Propagating the marks in the external graph gives cost at most $S-6-F$, with each single blocking and branching of a marked constant improving the bound by the usual accounting. On any parallel section, restricted to $D=0$ when absorbing $M$, the same bound $S-6-F$ holds with the \textbf{original} value of $S$. Indeed, to transfer the required affine values we need only change phases at outgoing ports and in the substitutions for primaries. For a constant answer we can take the empty circuit.

\Section{parallel-2}{2}{The exceptional potential fourteen}{The exceptional potential fourteen}

Suppose further that at least three original signs are constant on the original section. Assume also that
\[
        2(f-j)-(Q-S)/2\le F.                                      \tag{1}
\]
This follows by counting $Z=\sum\max(0,2l-\sigma/2)$ over assignment steps of rank $l$ and cost $\sigma$ if $F\ge Z$.

In the absorption variant assume that $D$ is the sum of the directions of at least three \textbf{distinct} fixed signs, possibly with added pairs whose directions coincide in projection and are nonzero within each pair. Among the fixed signs count only those with odd multiplicity. We need this representation only to control phases at $S=14$.

For $S=12,14$ the rank bound gives $j=3,4$ respectively. There are no zero groups since they would require $m_1+3m_0\ge j+2$. For $j=4$ consider the case of a unique relation of length five. From (1) we have $\rho=m-f\le1+F$ and from the rank bound $F\le1$. We show that this case is impossible.

Denote by $v_i$ the values of the signs constant along the section at its base point and divide the remaining signs into five groups according to the equal nonzero directions of their projections. For any choice of base point, if all five group sums $b_i$ are nonzero, §3 \ChapLink{small}{4}{on small problems} requires
\[
                   c+\sum v_i=\prod b_i                                  \tag{2}
\]
since the cost is at most $8-F$. All five primaries are available here. The formal circuit after substitutions remains a reversible system, as allowed in the small-case bound. If the groups are singletons, the left side contains at least three distinct nonconstant characters even on the whole hyperplane $D=0$ in the absorption case since $D$ has no collisions and its direction is outside the list. The right side has one character with a phase. This is a contradiction.

Suppose some group has size at least two. Allow all sign values at the base point to vary subject to the $\rho$ relations and possibly one additional condition $D=0$. All such assignments are possible since the original directions have rank $f$. Each of the $\rho$ relations meets either all five groups or none of them modulo two since the projected directions have one relation. The condition on $D$ meets each group evenly. We need a relation meeting all five groups oddly. Otherwise we could flip an entire group, preserving admissibility of the original nonzero $b_i$ and the left side of (2). If there is another relation, then $\rho=2,\ F=1$ and we can choose it even in every group.

For $\rho=2$ denote the relation even in all groups by $J$. If the part of $J$ on the fixed signs is linearly independent of the part of the additional condition on them (or is nonzero if there is no condition), assign signs with zero sum in one group. This is possible for any length at least two. Keep the sums nonzero in the other groups. Choose $v_i$ to satisfy the even conditions and if needed flip all signs of one of the surviving groups to satisfy the odd relation. Testing the sum of signs on four independent directions with their binary sum also available requires $V\ge8$ even with an arbitrary constant, and only seven units are available. This is exactly the second item of §3 on small problems concerning five directions with one zero coefficient. Thus choosing one zero group with four nonzero groups gives a contradiction.

In all other cases (including $\rho=1$) retain the original relative phases within all groups. Now the $v_i$ are arbitrary up to an additional condition on the product of at least three of them, or completely unrestricted. The relation $J$, if present, adds no constraints for fixed relative phases. We can satisfy the odd relation by flipping all signs in one group. It expresses the right side of (2) as the product of some $v_i$ with a phase. The left side has at least three distinct nonconstant characters. Again independence of characters gives a contradiction. This excludes the case of length five.

In all cases with $S\ge12$ applying the general bound after finishing the restrictions of zero groups gives $F=0$ and forbids any further simplification. Indeed, for $S\ge16$ the exception is unavailable, and for $S=12,14$ there are no zero groups and we have just ruled out the exceptional list. A zero group with a read name would give a further simplification on fixing the name. If it contains no read names after rewriting, we can erase it to recover six units. The read names span the space of dimension $j$ as proved above for the unmarked ports. We can finish fixing the other zero groups without decreasing the potential. Hence there are no zero groups.

\Section{parallel-3}{3}{Identities on a family}{Identities on a family}

In the equality case (1) gives $m-f\le0,1$ for $S=12,14$ respectively. Suppose that throughout the family of parallel sections, restricted if necessary by $D=0$ and some merge conditions, the same groups are nonzero and there are no zero groups. Then for $S=12$ the exact cost for three signs gives $c+\sum v_i=0$. For $S=14$ by \ChapLink{small}{4}{§4 on small problems}
\[
                       c+\sum v_i+\pi=0 ,
\]
where $\pi$ is the product of the signs of the unique triple. Indeed, by the lemma on periods at least four names are read. The cost of eight and connectivity give exactly four, and an ordinary circuit realizes the system. For $S\ge16$ the induction property of equality cases in smaller ranks gives
\[
                       c+\sum v_i+\sum\pi_\nu=0 .
\]
Thus if the signs $v_i$ give at least three distinct nonconstant characters with nonzero total coefficients and the products $\pi_\nu$ are characters with phases, then $S\ge16$. There are at least three triangles whose products vary on the family, one for each of these characters.
\Chapter{lifting}{21}{Lifting a triple from a tight projection}{IV}{Families of affine sections}

The assumptions of the \ChapLink{all}{1}{main step} are unchanged. In particular there are no triangles in the original list and $V=Q-6,\ k\ge5,\ Q\ge22$. We assume P and R in smaller ranks at potential at least sixteen. Internal names of degree two without ports have been contracted. We may include all pure XORs in the system and move private output rows out while retaining their leaves by \ChapLink{ports}{17}{stability}, §6.

\Section{lifting-1}{1}{Two free bits}{Two free bits}

Consider a paid section of rank $j$ with potential $S\ge16$ and no zero groups. We also allow $S=14$ if P has been established separately for the exact projection. Below the threshold of sixteen is needed only for $Q-6$ when deleting one triple from the original problem. All outputs of the linear part are restored up to phases and marked constants. We allow absorption of one first AND $M=DE$ on the side $D=0$, counting the ports of $M$ as marked. The rest of the circuit contracts only along marks. Outside there are no single blockings or branchings of marked constants since these would give a strict gain. We require equality \textbf{before} any such bonuses. The absorbed $M$, if present, has one port. Absorbing an arbitrary AND with a branching nonaffine partner requires the additional conditions of §4.

Suppose one direct triple in projection consists of singleton groups $a,b,h$. In the resulting circuit P says that $a,b$ are each read once at the same AND $K$ and $h$ is unread. Assume the following.

\Point{\textbullet}The name $h$ was unread before as well.\par
\Point{\textbullet}If we absorbed $M$, the two shifts along the section flipping only $a,h$ or only $b,h$ both preserve signal $E$. If we moved a private XOR out into $E$, for this check we require invariance of the outgoing signals lost on the way to it, or we keep its row in the original linear part and consider the value of $E$ directly.\par
\Point{\textbullet}A second direct triple of singleton groups in projection also satisfies the second condition. Here all three names may have been read originally. Below we allow other tests of sensitivity in place of this condition.\par

\textbf{Lemma.} The list $W=T\setminus\{a,b,h\}$ has rank $f-2$, the constant term $c$ is zero and all relations on $W$ are even. Case R gives a contradiction. Case P also gives a contradiction if the sum of the directions of the triple is a sum of an odd number of directions from $W$ or if each auxiliary with at least two outgoing ports has degree at most three. In the last condition count ports to private XOR trees moved out of the system as well.

The two specified shifts exist by directness and preserve all other original signs. The rank of $W$ is at least $f-2$ since $h$ was unread and the reads have full rank. Thus it is exactly $f-2$. Over every $w$ in the domain of $W$ all four pairs $s_a,s_b$ are possible, and $P_0=s_as_bs_h$ is the sign of an affine form on $W$, nonconstant by the absence of triangles in $T$.

Assign to each outgoing port of the original linear part the two-bit vector of its changes under these shifts. By affinity these are the same on the original domain and on the section. Marked ports have zero vector. All others retain their vector when we rewrite the linear part. Outside the system only wires passing through up to phase contract before the first retained position, so an unmarked port reaches at least one surviving read, with the sole possible exception of $E$ at $M$. For a chain of pass-throughs this follows by counting readers at each step. Two paths from unmarked ports cannot join in one pass-through since a pass-through has only one unmarked argument. At the end the only possible nonzero vectors at ports from the linear part are on the direct feeds of $a,b$ to $K$. Indeed, no other read primary changes under these shifts, and $a,b$ themselves do not occur in the remaining rows of the system.

Consequently at fixed $w$ information about these two bits leaves the linear part of the original graph through exactly two ports and goes only to $K$. The two distinct nonzero vectors correspond to two distinct ports. Both paths are private outside the system since otherwise extra ports would remain after the pass-throughs. On each path before $K$ there is only a chain of pass-throughs with control inputs from marked signals. Before restriction the control signals depend only on $w$. The two shifts of the second triple preserve them too since the marked affine outputs and both inputs of $M$ are invariant under these shifts.

Set $R(w)=c+\sum_{s\in W}s$. The first triple has sum zero for $s_a=s_b=P_0$ and $-P_0$ otherwise. Thus the answer is sensitive to the pair for $R\ne-P_0$. For $R=0$ we accept only the selected point, and for $R=P_0$ we accept the other three. For brevity call such a $w$ sensitive. Each AND control input in the chains must allow passage on sensitive assignments since otherwise a variable disappears. But over any $w$ the shifts of the second triple allow a sensitive assignment without changing $P_0$ or any control input. The sum of that triple takes two values with the other signs fixed. Thus the pass-throughs on the paths always let the signals through. An AND always allowing passage could be eliminated, so only XORs remain. For every $w$ the arguments of $K$ range over all four pairs. On sensitive assignments the gate singles out the point $s_a=s_b=P_0$ up to phase.

Neither $a$ nor $b$ can feed $K$ directly in the original graph. Otherwise the fixed phase of this input would contradict sensitivity in both phases of $P_0$. In fact every affine hyperplane in the domain of $W$ contains a sensitive point. If $R+P_0$ vanished identically on such a hyperplane, every nonzero direction would have multiplicity at least two, yet $m-2<2(f-3)$ for $k\ge5$. Here we include $P_0$ among the terms.

\Section{lifting-2}{2}{Cost of deleting the triple}{Cost of deleting the triple}

Replace $K$ by its value for the selected point, that is, the value it gives on the unique selected pair of arguments physically supplied to it. This gives $[R=0]$ for arbitrary $a,b$. On insensitive assignments this holds since both values of $K$ were already attainable and the pair affects the answer nowhere else. The potential of $W$ is $Q-6\ge16$, so we lose $K$ and at least one reader of $K$. We can also set both names to constants, deleting them and at least two other positions.

We refine the count to avoid using the already replaced $K$ for payment. All row widths remain at least two except for a possible common row $C=a+b$ of width three with a phase. Such a $C$ has vector $(1,1)$, so it has no external port, including at $M$ by assumption. Its other rows do not contain $a,b$ by the prohibition of repeated pairs. Substituting $C$ there keeps widths at least two and more than pays for deleting the row $C=a+b$. Thus each original port of $a,b$ in the rows indeed gives one unit independently of what happens to $K$. The direct external ports of these names lead into chains of pass-throughs before $K$, away from $K$ and its reader. One mark per port suffices here. This count requires no acyclic order of computation in the linear part.

We have at least six deletions at a cost of six, giving equality in smaller rank on $W$. There are no triangles in $W$, so P in smaller rank gives $c=0$ and all relations there are even. If the sum of the directions of the triple is a sum of an odd number of directions from $W$, we can turn any original relation vector into a relation on $W$ without changing the parity of its length. Indeed, by the two shifts the triple can occur only as a whole. This gives a contradiction in case P with such a sum.

\Section{lifting-3}{3}{Two private corrections}{Two private corrections}

The exact count of six deletions implies that both primaries are read once and $K$ has one reader. Denote by $A,B$ the outgoing ports of the linear part transmitting the two bits before $K$. Up to permutation $A=a\oplus L_a(w)$, $B=b\oplus L_b(w)$ for affine bits $L_a,L_b$.

Suppose $A$ is an auxiliary name. In this case $a$ occurs in one row $i$ since $A$ changes under the shift of $a$ and $h$ is unread. The formal coefficient of $a$ in $A$ equals one since $a$ is free over $W,b$. Delete row $i$ and column $A$, setting $A$ to a constant. The complementary minor is invertible by this coefficient. This is allowed after replacing $K$ since for each $w,b$ we can choose $a$ giving the specified value of $A$. Row $i$ itself does not contain $b$ since otherwise the two columns of the primaries $a,b$ would coincide and the two ports $A,B$ could not vary independently. The row savings are
\[
             s_A+w_i-2-[A\in i]\ \ge s_A ,
\]
where $s_A$ is the number of occurrences of $A$ in rows. All remaining rows have width at least two, and deleting $i$ creates no auxiliaries of degree one, as in \ChapLink{prices}{3}{direct assignment}, §3.

We can also set $b$ to a constant and remove at least one position. Here again the only short row that could shrink to one term would have the form $C=A+b$, where $C$ has no external positions by the vector $(1,1)$. Before deleting $i$ there were at least three positions of $C$. Thus even after losing one of them in $i$ there is another outside the row $C=A+b$. Substituting a constant there pays the debt and creates no new row of width one by the absence of repeated pairs. The external port of $A$ would also give one unit if it led to an XOR before $K$. We can spend two positions on everything besides the names $a,b$, $K$ itself and its reader. Hence $s_A=1$, $w_i=3$, $A\in i$ and the port goes directly to $K$. The row has the form $A=a\oplus L_a$ with a separate signal $L_a$ already available.

If instead $A=a$ feeds the external graph directly, the path to $K$ needs at least one XOR. At the first such $U=a\oplus L$ we can replace $a$ by the signal $L$ in the appropriate phase, setting $U$ to a constant. In the graph the value of $L$ does not depend on this occurrence of $a$. A further XOR before $K$ would lose another position besides $U$ and one position on assigning $b$. Thus there is only $U$ and $L$ is a marked signal with another use. With just one read we could delete it together with $U$ since $U$ is private and becomes unnecessary after replacing $K$. If the signal is a primary we lose a name. If it is an external gate that gave a marked constant or the absorbed $M$ itself, it has only one read by exact payment and we lose the gate itself. An auxiliary with one external read and internal occurrences is also possible and we count it as a signal from the system.

Thus the second XOR input is affine in both variants. In the case of a defining row $A=a\oplus L_a$ it is independent of $a$ since $A$ occurs in just one row and $a$ has no other reads. It is independent of $b$ by the zero change under the shift of $b,h$. The same holds for $B,b$. Each correction agrees up to phase with the bit of $P_0$ on all sensitive assignments. Thus it agrees everywhere since otherwise some hyperplane of $W$ would consist of insensitive assignments, which §1 already excluded. By minimal cost the two signals must be the same signal $L$. Thus the original circuit has exactly the conditional triple of \ChapLink{ports}{17}{§7 on primary ports}. This gives a contradiction in case R.

After deleting $K$ and the two private XORs, $L$ loses two reads. If it is a primary we already have an odd expression for $P_0$ with one term from $W$, so §2 applies. Moreover, at degree at most two we lose another name. If it is an auxiliary of degree at most three, it has at most one position left. This must be in the remaining system since the two deleted rows could only have been definitions of private outputs. The other rows have their original widths and deleting the row with the dead $L$ gives another simplification. In both cases we get more than six, a contradiction. Thus P would require an auxiliary $L$ of degree at least four with two outgoing ports when the private rows are moved out. If $P_0$ is given by an existing signal, $L$ is precisely this signal up to phase.

\Section{lifting-4}{4}{Alternative sensitivity checks}{Alternative sensitivity checks}

The proof of §1 needs the second triple only to obtain a sensitive assignment with the same controls for any assignment of the control inputs. Independence of $P_0$ from such an assignment is unnecessary.

\Point{1.}If all controls depend on just one affine form on $W$, the bound at the end of §1 already suffices.\par
\Point{2.}If all controls depend on two affine forms $D,E$ on $W$ and $P_0$ agrees up to phase with the bit $D$ in sign notation, then in R every nonempty section by $D,E$ contains a sensitive assignment. Otherwise the sum $S_0=\sum W$ would be identically equal to $-P_0$, a nonzero constant. Then we need at least one constant sign and at least two signs for each nonzero direction of the projection. We obtain $m-3\ge 1+2(f-4)$, contrary to $k\ge5$.\par
\Point{3.}If for all assignments of the control forms with the same directions in $W$ there is a nonzero direction of multiplicity one and $P_0$ is constant under these assignments, a sensitive point exists by linear independence of the characters alone.\par

For nonaffine $E$ the precise assumption on paths is essential. If a branch through this signal was lost before $K$, we must check separately that this causes no harm. It suffices that both original changes of the pair affect the answer only through $K$ and that on the two paths leading to it all control inputs remain independent of the pair, with the stated sensitivity check. Section 3 also requires that on the external segment every control signal obtained outside the linear part be private. In the application below where $E$ is computed using an AND we verify this by the choice of triple.
\Chapter{direct}{22}{One equation in both phases}{IV}{Families of affine sections}

Assume the \ChapLink{all}{1}{main step of P or R}, $Q\ge22,\ k\ge5,\ V=Q-6$, no triangles and P and R in smaller ranks at potential at least sixteen. In case P parity of relations or balance fails, and in case R there is neither LA nor an obstruction. For a violation we may minimize $G$ by \ChapLink{ports}{17}{§6 on ports}. Normalize the system in the sense of \ChapLink{prices}{3}{§2 on substitutions}. We may move private output rows out into XOR trees and back. In particular we may assume all pure XORs are in the system.

\Section{direct-1}{1}{The bound}{The bound}

For every auxiliary name $q$ and every row $i\in\mathcal I(q)$ we have
\[
                 N(q,i)=d_q+w_i-2+p_i-[q\in i]\le5 .
\]

Otherwise assign the cheaper phase of $q$ and drop this row. The direction of $q$ is outside $T$ since we can exclude agreement with a literal by choosing minimum $G$. A cost of at most six leaves potential at least sixteen. Thus the cost is exactly six, both costs are six and $N(q,i)=6$. No extra simplifications are possible. Neither side has canceling pairs. Indeed, the rank of all restored outgoing forms on each side is $f-1$ by \ChapLink{parallel}{20}{§1 on parallel sections}. Thus if a zero group has no reads after rewriting we can erase it, and if it has reads a further restriction removes another name. Hence all groups are singletons and there are no constants.

P in smaller rank holds on each side. In the absence of triangles parity of all relations and balance carry back. Indeed, a relation of the original directions remains a relation in the quotient by $q$ and the constant term of the sum has not changed. Thus case P requires a triangle. In R call a direction even or odd according to its label under simultaneous complementation. If $q$ is odd, the projection has an odd relation obtained from any expression of $q$ as a sum of directions of the list. Thus here too we need a triangle.

The products of all triangles change sign from one side to the other since the directions of each original triple sum to $q$. Balance on both sides gives $c=0$ and zero sum of the products. Thus if there is a triangle there are at least two. Only one name counted in $p_i$ could have lost all its reads since losing any other name would exceed the cost and \ChapLink{pair}{19}{no row contains two private primaries}. Apply the \ChapLink{lifting}{21}{triple lift} to a triple whose third name was unread before as well. The sum $q$ of its directions is expressed by the three terms of the second triple. This gives a contradiction in both P and R.

\Section{direct-2}{2}{An even direction in case R}{An even direction in case R}

In this case simultaneous complementation preserves $q$ and both projections are critical. The same graph remains on both sides up to phases. Indeed, the matrix contracts identically and the only external gates removed are XORs with $q$ as one argument. A direct port of $q$ at an AND is impossible because of blocking. Indeed, on one side the first such AND in topological order receives a single blocking that exceeds the budget. Here all pure XORs are in the system. The second port of this first AND cannot have another mark since that would require an earlier blocking.

LA on one side immediately lifts to the entire graph. The linear signals at output ports retain their labels and we restore only pass-throughs via XORs adding zero to the label. Thus induction in smaller rank gives obstructions on both sides.

\Subhead{The same quadruple}

Consider a direct negative quadruple giving an obstruction on the first side and choose a primary AND port at which blocking is tight. This is either input of a single-use pair or the twice-read $x$ in the other forms. After changing phases this port still gives a tight restriction since the port count guarantees the loss of four units independently of phases. Thus on the second side we obtain a direct negative quadruple on the same names by the classification of tight restrictions. This classification applies in smaller rank as well. At potential sixteen and under the assumptions of the small base cases with LA, direct ports are impossible. At potential eighteen the \ChapLink{base}{18}{small base cases} give exactly the same classification for circuits with such ports, including two free signs outside the quadruple. At potential twenty we use P at sixteen and §§1–4 on primary ports. The directions are the same on both sides and there is only one relation of length four through the chosen term. The uses of the primaries in the obstruction are the same.

The product of the quadruple is constant on both sides with the same value $-1$. Thus it is already a direct negative quadruple in the original list. Indeed, any other relation would project to a relation with the same part on the quadruple. A zero sum of the four directions in projection could lift only to zero or to $q$, but in the second case the products on the two halves would differ. The direction $q$ is expressible through the outside names $W$ since an expression for $q$ involving part of the quadruple must contain all of it or none.

Consider the ANDs in the original circuit forming this obstruction in projection. Between them there may have been additional XORs with $q$ passing through one argument in projection. If a form at an input of the first of these ANDs became a primary $x$, originally it was $x$ or $x\oplus q$ up to phase. In the former case it was a direct primary by exact size. No AND disappeared on assignment, so each first AND of the projection was first before as well. Throughout the hyperplane $q=0$ after fixing $W$, apart from the wires of the obstruction, signals leaving the linear part for the other gates were invariant under the free shifts of the quadruple. Indeed, all unmarked outputs passed through and the entire matrix after structural contractions contains no names of the quadruple except in a possible XOR of the obstruction itself. Marked outputs are fixed. These shifts preserve $q$ and the changes in affine outputs are the same everywhere. Thus in the entire circuit outside the fragment the only information about the quadruple comes through its one or two outgoing wires. All continuations of the XORs with $q$ acting as pass-throughs on internal wires are within this fragment since otherwise the extra read would remain after passage.

\Subhead{How many forms need correction}

Orient the bits in the quadruple as on the first hyperplane. Count the rank of the affine signals on the three free bits of the quadruple at fixed $W$. We need lower bounds specifically on the rank of the signals \textbf{from the matrix}, excluding direct primaries. A precomputed XOR without AND ancestors is included in the system.

\Point{\textbullet}With two single-use pairs each AND singles out equal bits on both sides. Thus the phases of both feeds in each pair change since otherwise one pair would have been direct in the original circuit. This gives four corrections of rank three.\par
\Point{\textbullet}In the last two lines of (2) in \ChapLink{ports}{17}{§4 on primary ports} the pair $x,a$ at $M$ singles out equal bits on both sides. When two ANDs use this pair, this holds for both regardless of their roles in (2) in \ChapLink{ports}{17}{§4 on primary ports}. Thus both feeds to $M$ have correction $q$ and give rank two. When $R=x\oplus a$ and $M=xa,\ K=bR$ we need to identify one more feed. For $x\ne a$ on the second side $M=0$ and $K$ must distinguish $b$, so the input of $K$ carrying the selector $R$ still tests inequality. Without a correction to $b$ the codes $(M,K)$ at $x=a=1$ and at $x\ne a,\ b=0$ would agree despite different values of majority. Thus $b$ is corrected too and the rank is three.\par
\Point{\textbullet}In the first line of (2) in \ChapLink{ports}{17}{§4 on primary ports} we have $M=x\neg R,\ K=bR$. For $x\ne a$ we need port $b$ at $K$, and for $x=a$ we need both values of $x$ via $M$ (for equal $x,a$ the result of $K$ is already zero). Thus on the second side $K$ and $M$ receive the same phases of $R$, testing inequality in both places. To distinguish majority, the two other ports must have the same polarities in the bits $x,b$. Otherwise for $x=a$ and for $x\ne a$ the code $00$ would occur for different values of majority. If neither port is corrected, the direct primaries $x,b$ are private by the absence of an obstruction in the original graph. Flipping $x,b$ together with all other signs fixed would then preserve the entire matrix. But it changes $R=x\oplus a$ supplied by the matrix, a contradiction. This argument allows the fourth sign, unread in projection, to have been read before assignment. Thus the matrix transmits $x\oplus q,b\oplus q,x\oplus a$ with phases, giving rank three.\par

In the distinguishability checks there is an outside assignment of nonzero sum on each side since in projection at least one direction remains outside the quadruple ($Q-6\ge16$) and all these directions are distinct and nonzero.

\Subhead{Shortening}

In the matrix we can now substitute constants from one admissible assignment for the primaries of the quadruple. Its other outputs, including $q$, remain unchanged except for feeds into the fragment. If the required rank is $r$, at least $r$ rows contain primaries of the quadruple by the rank of the right-hand sides $N$ on these three bits. Each such row saves at least one unit. For this it suffices to bound the cost after substitution above by $\sum_i\max(0,w'_i-2)$ since we can eliminate a row of width less than three without increasing any other width. We can retain the signal $q$ itself as an output if still needed.

In place of the fragment supply the required code of the effective sign to the continuation. We compute the sign on the old names with three gates for four names read (two ANDs on pairs and an OR), or four gates for three by the majority formula $(x\lor a)\land(b\lor(x\land a))$. For two outgoing wires we have the codes $00,10,01$ with $00$ singled out from the others in the phases of the given side (for $R=x\lor a$ the code $11$ is also possible). Take the wires directly from the outputs of $M,K$ in the phases of the first side. In the two-wire forms the polarity of the result of each AND at these \textbf{own} outputs stays the same since a pair singles out one point, $M$ with two primaries in (2) of \ChapLink{ports}{17}{§4 on primary ports} singles out two one bits in some common orientation, and $K$ singles out the enabling phase of $b$ with the selector open. When there is a pair of ANDs on $x,a$ in the two-wire case, precisely one of them ($R$) leads through a possible phase to $K$ and the other ($M$) to the output. The selector $R$ for $K$ is always open for $x\ne a$. Thus the all-zero code and both codes with one one are available in the indicated fixed polarities. In particular, if $R$ is an OR, $M$ on the second side singles out $x=a=0$, while $R$ enables on a mixed pair and blocks on $x=a=1$. Thus $K$ on a mixed pair must single out $b=0$ since otherwise assignments with different majorities would give the code $00$. Keep any XORs after the outgoing wires in the continuation. We can set one outgoing wire to zero and feed the sign to the second with a correction depending only on $q$. A single outgoing wire likewise requires only the sign with a phase depending on $q$. One extra XOR suffices. These substitutions are correct since for each $W$ both effective values and all codes used were attainable in the original fragment. With two wires setting one to zero also removes a reader. If a name of the quadruple disappeared in projection, the three remaining names suffice for the new computation. We have used no savings from loss of names.

Thus for two single-use pairs we remove at least three positions in rows, two ANDs and a reader, adding at most four gates. With two outgoing wires and three names read we remove three positions, two ANDs and a reader or two positions, three ANDs and a reader. We add at most five gates. With one wire we remove two positions and four ANDs, adding at most five gates. In every case there is a strict shortening. This excludes a two-sided assignment of an even $q$ for six.
\Chapter{multi}{23}{Assigning several rows at equality}{IV}{Families of affine sections}

This is an application of the \ChapLink{network}{5}{signal assignment lemma} in the equality case, using the same notation for the gain $F$ and the sum $Z$. We work under the assumptions of the \ChapLink{direct}{22}{main step of P or R}, including the read restrictions and the \ChapLink{pair}{19}{exclusion of a branching pair}. Here we establish conditions that rule out equality when assigning several rows at once. We give applications to different types of systems separately.

\Subhead{Assumptions and conclusion}

Let $D$ be an auxiliary bit and $\mathcal I(D)$ the support of the corresponding row of the inverse matrix. We require that these rows alone lead to the assignment of at least three distinct primaries. The initial bound on the gain below has the form $F\ge B+Z$. We include all guaranteed savings in $B$, including those from extra degree, repetition of a name or giving up a port, and account for costs in $Z$. Consider the following variants.

\Point{\textbullet}No AND is absorbed. For $B\ge0$ and a number $b\le2$ of boundary names as defined in §1 we obtain a contradiction.\par
\Point{\textbullet}We absorb an AND $M=DE$ on $D=0$ by the rules of §1. For $B_{\mathrm{lin}}\ge-1$ before absorption, $B\ge0$ after it and $b\le1$ we obtain a contradiction in R, and also in P if auxiliaries with two outgoing ports are known to have degree at most three. This last condition counts ports to private XORs moved outside. In this variant we give up at most one port of an affine signal as in §1. A nonlinear $E$ requires a separate check of the shifts detailed in §5.\par
\Point{\textbullet}For $B>0$ the conclusion that no such assignment exists requires no bounds on $b$, degrees or shifts. For $B=-1$ without absorption, in direct assignments of primaries in the first call both phases of each request cost four at every prefix.\par

Here and below we drop the absorption requirement when the desired phase is too expensive, adding a discount as in §1. Section 6 also treats an initial merge in a cycle.

\Section{multi-1}{1}{The bound}{The bound}

Let $I=\mathcal I(D)$, $r=|I|$. All auxiliaries other than $D$ occurring in $I$ have at least three positions each. Let there be $h=r-1+b$ of them with $I$ positions in rows $2h+2u$, and let $D$ have $z$ positions there. Then $b,u\ge0$ and $z\ge1$ is odd. Let $s$ count the primary positions in $I$ plus the number of private primaries in them.

Use §§1–3 of the signal assignment lemma with direct fixing of all primaries in $I$ and the bound $-1+Z_i$ for \textbf{each} of the $b$ boundary names. Recall the steps. By expanding the determinant along rows $I$ choose $r$ columns $X$ with two nonsingular complementary minors. We must have $D\in X$ since the rows $I$ on the left sum to the unit row for $D$. Delete rows $I$, initially assuming $X=0$, and put a temporary port on each occurrence of a name outside $X$ in $I$. Fix the primaries at these ports before normalizing the remainder. Then normalize and assign in turn the boundary names with two or more temporary ports. Back substitution using the Schur complement gives constant values of $X$ and phase corrections for the remaining signals. Including the temporary ports the initial gain is $\sum_{x\in X}(d_x-2)$. The primaries cost at most $s$ and the boundary at most $b$, so for cheap phases
\[
          F_{\mathrm{lin}}\ge B_{\mathrm{lin}}+Z,\qquad
           B_{\mathrm{lin}}= r+d_D-3-s-b+\eta.                         \tag{1}
\]
Here $\eta\ge0$ counts one unit for each position beyond three in the columns of $X\setminus\{D\}$ and at least one unit for a repeated primary in $I$. Without absorption take $B=B_{\mathrm{lin}}$. In $Z$ we count the sum of $\max(0,2l-\sigma/2)$ over operations of rank $l$ and cost $\sigma$. If $B_{\mathrm{lin}}\ge0$, we need no AND absorption.

When the right side without $Z$ falls short by one, use absorption of $M=DE$ on the side $D=0$ from the \ChapLink{parallel}{20}{rank count}. We require that the direction $D$ be outside the original list, that it be no sum of two of its directions and that it be expressible through three or more distinct names from $I$ taken with odd multiplicities. When choosing phases of primaries take the blocking phase at the moment when $D$ becomes constant. If it costs more than four, take the opposite phase for at most two and retain all ports. The discount is at least two and exceeds the corresponding term in $Z$, so in this case without absorption $F\ge1$ and $F\ge Z$.

On blocking in (1) give up one port of $E$ at $M$ if this is a signal outside $I$ whose initial degree after giving up the port is at least two for an auxiliary or one for a primary. For a private primary we also remove its name, giving a strict gain. For an auxiliary left on the boundary with two temporary ports we may also give up a port outside $I$ by §4 of the signal assignment lemma. Subtract the mark of $D$ at $M$ from $F_{\mathrm{lin}}$, add payment for deleting $M$ itself and add one mark for each of its readers. Thus $F\ge F_{\mathrm{lin}}+1$, where $F_{\mathrm{lin}}$ accounts for giving up this port. Write $B=B_{\mathrm{lin}}+1$ for this bound, increasing $B$ when we know of extra slack.

If $E$ is defined by a private output row with $l$ leaves, we can give up one leaf port under the same conditions, counting $l-1$ XORs removed. This pays for up to $l-1$ marks on the other leaves. At equality all other leaves are marked, hence constant along the section. On the entire hyperplane $D=0$ we may omit restoration of $E$. If $E$ is the result of a nonlinear gate with another reader, simply give up its port at $M$ without excluding any inputs from the linear part. At equality no simplifications at the other readers of $E$ beyond the initial count are allowed.

The sum in (1) applies to a system preserving all other outputs. All changes to the matrix use the initial guess of zero for the deleted signals. Correcting the values by the Schur complement changes only constants in equations and on wires. Thus varying phases changes neither the directions of the requested forms nor the directions of the restrictions of signals in the intermediate matrices.

\Section{multi-2}{2}{What may remain on the boundary}{What may remain on the boundary}

Suppose $B\ge0$, ignoring the discounts for cheap phases for now. If we forgo absorption because a phase is expensive, we retain all original ports and the gain is positive. Here and below $F$ denotes the gain after restoring phases by the Schur complement and normalizing the linear part, before propagating marks in the external graph. Summing the bounds with $F\ge Z$ gives condition (1) \ChapLink{parallel}{20}{on parallel sections}. It applies since the first step fixes at least three distinct signs and in the absorption case $D$ is a sum of at least three of them. Thus $F=Z=0$, all bounds are tight and no additional simplifications are allowed. In particular we obtain the prescribed phase at the first choice. In the absorption variant $M$ has one continuation. Direct restrictions of primaries in the first call cost exactly four and their directions are independent. Indeed, linear dependence would make an equation unnecessary at some step, giving a strict discount.

This already proves the case $B>0$. For $B=-1$ without absorption, if a phase cheaper than four is available at some step of the first call, take it and continue with cheap phases. The discount is at least two and strictly exceeds the corresponding term in $Z$. Again $F\ge Z,\ F\ge1$, which is impossible. The mean cost is at most four, so both costs are four. This argument applies to any order of assignment of primaries and all prefixes with previous costs four.

Now let $B=0$. Each boundary request with two or more temporary ports must cost exactly one unit, giving gain $-1$. By §3 of the \ChapLink{network}{5}{signal assignment lemma} processing one such request can involve \textbf{at most one} special action besides direct restrictions of primaries. Recall why this matters.

\Point{\textbullet}At equality a joint assignment while processing a request has zero or one new boundary request. This gives a chain. At each level except the last only primaries are fixed directly.\par
\Point{\textbullet}At the end of the chain we either have no special actions, make one direct assignment by a row $i$ with $N(q,i)=5$ at cost six, or merge two nonprivate primaries in one deleted row at cost four. In the last case we assign their sum \textbf{before} assigning the other primaries at this level. Each had at least one position outside the rows to be eliminated since a repetition would give slack. On merging, these positions remain as reads of the common primary.\par
\Point{\textbullet}The variant of the pair rule fixing both for six would give positive $Z$. A lower cost would give a strict discount. Thus every application of this rule in the chain must be a merge.\par

Normalization between assignments creates no repeated positions in a row. Removing them while paying any debt gives a strict improvement. No auxiliary of degree one appears in these actions. Replacing rows by temporary ports preserves degrees except at the port explicitly given up leading to $M$ or its private partner. Substituting constants removes only the substituted symbol from the other rows. Passing through a row of width two does not decrease the degree of the retained symbol, and on directly dropping a row all other auxiliaries retain degree at least two by the \ChapLink{prices}{3}{direct assignment rule}, §3. Each auxiliary name has at least one position in the equations by invertibility, so in particular two temporary ports suffice for degree at least three. Thus we eliminate every one-term row by substituting a constant. If two requests disappear with one assignment or already during normalization, there is slack.

\Section{multi-3}{3}{A family of phases}{A family of phases}

First take $b\le1$ and make no initial merge in the first call. We consider two special actions in §6. We can keep the decisions on rows, columns, contractions and requests as phases vary since they depend only on the positions of names, including repetitions and row lengths. Until the explicit pair rule we can retain distinct names with coincident directions in projection and ignore incidental equalities on the current admissible domain. At the end we check again by cost whether a merge is possible at the leaf. At equality we have just shown that assigning both is impossible. Thus a merge is always available. For any direct assignment of a primary in this sequence both costs must equal four at every prefix reached. For any direct assignment by a row with $N=5$ both costs equal six. Indeed, at lower cost this phase gives a strict improvement even if we must skip the required phase at the decisive step for $D$. With lower cost at an earlier step we can continue choosing cheap phases and use the same rule at the decisive moment. If early linear dependence already determines some request, this alone gives a strict discount.

There are no zero groups on any intermediate section reached. Indeed, such a group cannot become constant or merge with another on direct assignment without reducing the mean cost and thus giving a strict discount. When choosing a pair containing a zero group, we need only fix it at nonpositive cost and fix the second sign for at most four. If the merging pair omits a zero group but the merge makes another zero group constant or merges it, the mean cost of assigning this sum is at most zero, again giving a strict discount. This follows directly from the weights two and six. A zero group involved in none of these events would survive to the end, which is impossible.

We make the last argument precise. Introducing a zero group at an intermediate step does not preclude subsequent cheap moves. At the first step touching such a group the mean cost of a direct restriction falls below the required minimum and for an arbitrary assignment it is at most zero. On merging a pair disjoint from it, if the zero group itself is involved in a collision at the sum of this pair, the mean cost is again at most zero instead of the allowed four. In every case we can continue with moves satisfying the required bounds and obtain a strict improvement. If a phase is prescribed for $D$, we can always forgo absorption when the discount is at least two. If assigning both members of the chosen pair is cheap, take $l\le2$, $\sigma\le4$. Then $6-\sigma>\max(0,2l-\sigma/2)-1$, giving slack against the allowed $-1+z_*$.

Hence no direct primary restriction produces coincidences since otherwise either a discount is available or a pair cancels in the phase of cost four. On a merge for four only the prescribed pair coincides and it does not cancel. Indeed, without canceling pairs a cost of four permits exactly one coincidence, and fixing a direction of the spectrum at the same time would give cost at most two. The last direct move for six has neither constant primaries nor coincidences. Thus precisely the fixed primaries have become constants and there is at most one pairwise merge. For $b\le1$ if there is a merge, both positions of the common name survive to the end. At the time of this merge no other boundary requests are pending. Neither of the two primaries occurs in the remaining primary restrictions of this call since repetitions are excluded. Eliminating two-term rows does not decrease the degree of the retained primary, there are no extra simplifications and all unmarked positions pass through outside. When necessary we removed the port of $E$ before starting the recursion. Thus the merged name cannot belong to a direct triple since the read names there are private.

The parameters of the family of sections are the phases of all fixed primaries and, if there is a final direct move for six, the phase of its equation. For each directly assigned equation we can choose a fixed direction in the original space since at every step changing phases affects only constant terms. The directions of the equations together with the possible merge equation are independent since otherwise some step would have zero cost or the merge would fail to preserve the common bit. The phase of the merge is constant since the signs of the two original names must agree. When absorbing $M$ we impose one condition on the product of at least three primaries of the first call. Thus all directly fixed signs give distinct nonconstant characters. The contribution of each projected triple is also a character with a phase since the sum of the directions of the triple lies in the span of the assigned equations. For $b\le1$ by the \ChapLink{parallel}{20}{identities on a family} there are at least three triples whose products vary, all of their groups singletons.

\Section{multi-4}{4}{Shifts when restoring rows}{Shifts when restoring rows}

The following refinement matters when the port of $E$ at $M$ belonged to an auxiliary name with two other positions inside the system. After giving up the port this name may disappear on joining two rows. We cannot automatically treat its value as one of the remaining wires.

Color all signals of the linear part with their vectors of changes under the two shifts of each chosen direct triple of singleton groups, taken together. Thus the color space is a direct sum of two-dimensional spaces of the triples. Consider the following rewrites.

\Point{\textbullet}Assign constants to primaries and auxiliaries, including simultaneous deletion of rows if all their names are assigned or if a merge leaves only a pair of primaries with fixed sum. In the latter case assume the merged name belongs to none of the chosen triples. On assignment by the Schur complement the corrections to the remaining signals are constant along the section.\par
\Point{\textbullet}Normalize as usual without repetitions or dead variables. Substitute a constant for a row of width one, pass through with a phase for width two and contract an auxiliary of degree two without external positions.\par
\Point{\textbullet}At the very end we allow one direct assignment of a boundary auxiliary $q$ with two or more temporary ports. The assignment costs six and $N(q,i)=5$. Take the measure immediately before this assignment. Instead we may fix a primary or make one merge in a deleted row as in the first item.\par

If every position of an unmarked output survived, in all original rows each nonzero color and even all nonzero colors of any one row are supported on a single triple. This applies also to signal $E$ if its port was dropped before these actions and the initial degrees of auxiliaries stayed at least two.

Indeed, at the end of the equality case there are no nonzero colors in any retained row. The read primaries of the chosen triples go straight to a common AND without participating in rows. Without the last direct assignment we prove the assertion by reading the steps backwards. On expanding a contraction the color of the internal name equals the sum of colors in one part of the row. Repetitions with cancellation in this row have already been excluded, so precisely the terms with the same colors return and the new color has the same support. Undoing an identification of width two restores two equal colors. The other operations restore only signals constant along the section. In a direct pass-through of a merged pair of primaries both have zero color.

It remains to check the row $i$ deleted in direct assignment. After substituting $q$ in all other rows we can already use the backward argument for normalization. Among the symbols in $i$ besides $q$ there are at most $7-d_q-p_i\le4$ positions. If there are fewer than four, the assertion follows immediately since each color belongs to one triple and the colors of the entire row sum to zero. This uses the fact that every auxiliary in $i$ other than $q$ has a position in the remaining matrix by invertibility, and the color of each primary is known.

If there are four positions, then $d_q=3$ and in the matrix $q$ occurs in only one row $i_0$. If $i=i_0$, all other rows have width at least three. If $i\ne i_0$, only one row $i_0$ could have become a two-term row. In the latter case only one auxiliary can acquire a nonzero color. Indeed, before normalization we can eliminate the two-term row first. If it passes through a primary color, it contains one auxiliary and one primary. If it identifies two auxiliaries, their combined degree after identification is at least two and no new short row appears. The remaining contractions of widths at least three cannot remove all occurrences of a colored primary. Any repetition would give a strict improvement. Thus these rows contain no colored primaries and their auxiliaries have zero colors by invertibility.

Two different triples in $i$ would now require a pair of symbols of the same nonzero color for each. Each such pair needs at least one auxiliary since the primaries of the three possible colored names in a triple have distinct vectors. This is impossible and proves the assertion.

\Section{multi-5}{5}{Lifting}{Lifting}

First let $b\le1$.

For at least two of these three triples the third name was unread in the original list. Loss of a nonconstant primary other than the merged one is possible only at the last direct move for six. In particular we already excluded giving up a port of a private primary during absorption by the strict discount in §1. Then $d_q\ge3$, $N(q,i)=5$, and with two private primaries in the row all its positions except possibly $q$ must be these two primaries with $d_q=3$. A row without $q$ requires another auxiliary position, so for $p_i=2$ the row contains $q$ and expresses it through a pair. But then assigning $q$ inevitably gives a coincidence, already excluded. Thus at most one such name is lost.

Without absorption the phases of all assignments on the family are independent except for the fixed equality in a merge. Choose a triple whose product corresponds to one fixed primary $x$ of the first call and whose third name was originally unread. The sum of the directions of its members is either $x$ or $x+v+w$ if there is a merge of $v,w$. All these names are outside the triple. The \ChapLink{lifting}{21}{triple lift} gives a contradiction in both P and R.

In absorption with affine $E$, by §4 it changes under the shifts of at most one chosen triple. If we moved its private output row outside, all leaves except the one given up are marked and the argument applies to that leaf. There is a triple with an originally unread third name and invariant $E$, and another with invariant $E$. This suffices for §1 on lifting in R and also in P under the degree condition for auxiliaries with two outputs. If $E$ is nonlinear, use the same argument with a separate check that for the first triple the signal from both free bits goes only to its common AND and the controls before it are invariant under the shifts of both triples.

\Section{multi-6}{6}{Two boundary requests or an initial pair}{Two boundary requests or an initial pair}

Let $b=2$ without absorption. Then each request with two temporary ports uses the strong bound $-1+Z_i$ and at equality each is a chain as described above. Merging requests itself gives slack, as does eliminating one of them by a forced constant. The first call allows one special action (a merge or an arbitrary direct assignment for six) and the second allows one more. If a boundary variable becomes another primary variable after the first rewrite, retain it with both ports. The cost of the boundary assignment does not increase.

The proof about costs at every prefix and absence of zero groups is unchanged. With two calls we can have up to two merges, one at the end of each. If the first call makes a direct assignment for six, both its costs equal six by the same bound for the cheaper phase and any cancellation would inevitably survive to the end or cause a strict discount. On coincidence include the remaining name as one primary with a new sign for subsequent steps. On a further merge with a third sign choose the required phase of this new sign. If the merged image is fixed as a primary, it contributes one sign and still gives a separate parameter. We can parametrize the entire family by the signs of directly fixed images and the values of the equations of cost six with a fixed phase for each merge. These equations are independent of the merge equations and of each other. Each fixed sign of the first call still gives a character with a nonzero coefficient.

The final merge at the end of the last call cannot be in a triple since two reads survive. The first merge can give at most one triple with a nonsingleton group. Each arbitrary assignment for six loses at most one previously read name among the singleton groups as in §5. With two such assignments there are no merges at all. With at most one such assignment at most one triple can contain a group of size greater than one. Thus among the three required triples at least two have singleton groups and at least one of these has an originally unread third name. Since there is no absorption of $M$, we need no color for a discarded wire. Apply the \ChapLink{lifting}{21}{lift}. In P the directions of the desired triple sum to a fixed name of the first call possibly with up to two pairs from merge equations added. This is still an odd list outside the triple. In R one such lift suffices by the \ChapLink{ports}{17}{conditional conclusion}.

In the special case of a first merge \emph{before} assigning the primaries of the cycle in the \ChapLink{cycle}{30}{cycle analysis}, only one boundary request remains and after eliminating the rows the port of $E$ already depends only on the common bit of the first pair and constants. If this bit enters a new triple, we have already excluded that triple from those with singleton groups. If it does not, the signal $E$ is insensitive to every such triple. Thus the count in the previous paragraph works here too if after the first pair at least three signs remain to be fixed, with one blocking condition on their product. In this variant case P also requires the degree condition. The initial merge works as follows. On choosing two nonprivate primaries in adjacent rows of the cycle we assign their sum in place of two restrictions. One of the eliminated auxiliaries passes through this common bit with a phase, so its port at $E$ is unmarked. The difference $2+1-4=-1$ in place of $-2$ exactly covers the loss of the mark. We check the details of admissibility for the matrix in the application to a cycle. The variant of the pair rule fixing both for six gives two units and is already impossible by §2 since the port in this case is marked and no absorption is needed.
\Chapter{degree}{24}{Degrees of auxiliary names}{IV}{Families of affine sections}

We work under the assumptions of the \ChapLink{direct}{22}{main step}. In particular there are no triangles, primaries have $d_x\le2$ and each row has $p_i\le1$ by the \ChapLink{pair}{19}{pair exclusions}. In all direct assignments $N\le5$. We will apply \ChapLink{multi}{23}{simultaneous assignment of several rows} without absorbing an AND. Retain its notation $r,h,b,u,z,s$, with $I=\mathcal I(D)$.

\Section{degree-1}{1}{Systems without a distinguished row}{Systems without a distinguished row}

For every branching $D$ there is a distinguished row in $\mathcal I(D)$ with $w_i+p_i\ge4$. Here and below we assume the exclusion of a branching sum of two read primaries.

Suppose all rows in $I$ have three terms and no private primaries. Each has at least two auxiliaries. Indeed, every auxiliary in these rows branches. For $D$ this holds by assumption and for the others by their even multiplicities in the rows of the support and the contractions already performed. A sole auxiliary would then be a branching XOR of two read primaries. The formal expression for $D$ contains at least three distinct primaries with odd multiplicities since otherwise we obtain a constant, a literal or a forbidden pair. In the notation of the \ChapLink{multi}{23}{multirow step} we have $s=r+2-z-2b-2u$, whence
\[
          F\ge d_D-5+z+b+2u+Z .
\]
For $z=1$ we have $2h+2u\ge2r$ by parity, that is, $b+u\ge1$. For $z\ge3$ we already have $F>Z$. Thus $F\ge Z$ always holds and equality is possible only for $d_D=3$, $z=b=1$, $u=0$. Then $b=1$ and the conditions for simultaneous assignment without absorption hold. This gives a contradiction.

\Section{degree-2}{2}{Four positions with two outputs}{Four positions with two outputs}

A branching $D$ with at least two outgoing ports cannot have degree four or more. Here we also count ports to private output rows moved outside.

Indeed, $N(D,i)\le5$ for all rows by \ChapLink{direct}{22}{direct assignment in both phases}. By the previous section $d_D\le4$. For $d_D=4$ there is exactly one row $i_0$ with $D$ in $I$ by odd parity, and $w_{i_0}+p_{i_0}=4$. All other rows have width three and no private names. If $r>1$, then $i_0$ contains at least two other auxiliaries since with just one such $B$ there is no distinguished row in $\mathcal I(B)=\mathcal I(D)\setminus\{i_0\}$. Consequently $p_{i_0}=0$ and each row contains at most one primary. In the notation of the multirow step $s=r+2-2b-2u$, $b+u\ge1$. From (1) of the multirow step we have $F\ge-1+b+2u+Z$. At equality $b=1,u=0$ and $D$ is expressible through at least three distinct primaries. Again apply the multirow step without blocking to get a contradiction.

For $r=1$ we have a row $D=x+y+z$ with three twice-read primaries and a constant phase. Apply the \ChapLink{prices}{3}{pair rule} to $x,y$ and then assign $z$ in the cheap phase. The three directions are independent by the absence of triangles. We remove two XORs and three positions of $D$ outside the row. When fixing both for six we also remove two names with two positions outside the row, as well as $z$ with its position, giving eleven at a cost of at most ten. When merging for four we lose one name in place of four units from $x,y$. This gives eight for eight. No other row contains two of $D,x,y,z$ by the absence of repeated pairs. Thus on assignment by this row the other widths fall by at most one and the usual count pays for marked external ports. Here at cost at most ten the exceptional threshold requires a separate check.

When fixing both $x,y$ for at most six, \ChapLink{parallel}{20}{rank and small potentials} immediately exclude this case since three signs are fixed and $F\ge1$, $F\ge Z$. At cost six for assigning a pair of rank two its term in $Z$ is one and this unit is already covered. Thus we have a merge. For $Q=22$ choose $x,y$ in advance with equal coefficients in the unique relation of the original list. This is possible since $f\ge6$ and $m=3f-11$ with $k\ge5$ imply $f=6,m=7$. After two independent conditions the rank is four and for $S=14$ five signs remain. The coefficient condition means there is a shift flipping only $x,y$. In particular the merged name is free over the others and the exception of five directions summing to zero is impossible.

Now in both ranges of $Q$ there is no strict discount. There is no zero group at any stage by the same reasoning as in the \ChapLink{multi}{23}{multirow step}, using the exclusion of the exception just proved. Thus the sole coincidence is the surviving pair itself and both phases of $z$ give the exact cost four. For $S=14$ by §4 \ChapLink{small}{4}{on small problems} there is one triangle and $c+s_z+\pi=0$ on both sides. For $S\ge16$ we have $c+s_z+\sum\pi_\nu=0$. In either case there is a triple whose product changes, omitting the merged sign since the latter retains at least two reads. For $S=14$ we also know by the same §4 that the two read names of the triple are private and feed an AND directly. In particular we can use the lift even for $S=14$.

Use the \ChapLink{lifting}{21}{lift} with §4, item 3. Only the values of $z,D$ control the two bypasses on the paths to the common AND since all marks originate at these two signals. In place of a second triple the following check suffices. Each of the four sections by $z,D$ has a sensitive assignment. Among the projections of the remaining signs outside the merged pair and the triple there is at least one singleton group since the section of interest has dimension at least four and the triple and the merged sign give at most three. This group survives on every parallel section and cannot cancel. Thus the sum outside the triple plus its product cannot vanish identically. The third member of the triple was originally unread by the exact budget. In case R we already have a contradiction by §3 on lifting. In case P the lift gives $c=0$ and after deleting the triple all relations are even. The directions of this triple sum to $z$ or $x+y+z$ since its product changes on flipping $z$ at fixed sum $x+y$. In both cases substitution preserves parity, so all relations of the original list are even. This final contradiction proves the required degree bound.

Thus every branching $D$ has a row with $w_i+p_i\ge4$, so
\[
          4\le d_D+1\le \max_{i\in\mathcal I(D)}N(D,i)\le5 .
\]
Here $d_D\le4$ always holds, and with at least two outgoing ports $d_D=3$. The output count includes occurrences in private output rows since we can move them into ordinary trees without changing degrees or normalization of the other rows. Moreover, with four positions and at least one outgoing port, if the support of $D$ has only one row containing it, the entire analysis of §2 applies unchanged. With three occurrences of $D$ in the support and one outgoing port we retain only the bound $d_D\le4$ for now.
\clearpage\pdfbookmark[0]{V. Inputs to the first AND gate}{part-V}
\Chapter{collisions}{25}{Collisions at a linear input}{V}{Inputs to the first AND gate}

Assume the \ChapLink{direct}{22}{main step of P or R}, including the \ChapLink{pair}{19}{exclusions for primary pairs} and \ChapLink{degree}{24}{degree bounds}. A collision of direction $q$ is an unordered pair of primary directions with sum $q$. A pair survives if its signs agree on the section by $q$.

\Section{collisions-1}{1}{A branching name with a unique coincidence}{A branching name with a unique coincidence}

Suppose $B$ branches, has at least one external port and exactly one pair of names coincides modulo the direction of $B$. Then $B$ is impossible in both P and R.

Indeed, $\mathcal I(B)$ contains a distinguished row $i$, so $N(B,i)\ge4$. The side where the pair survives costs four. We have equality, $N=4$, $d_B=3$, $i$ contains $B$ and $w_i+p_i=4$. In particular there is a unique distinguished row since each distinguished row contains $B$ and the number of its positions in $\mathcal I(B)$ is odd and less than three. Write $r=|\mathcal I(B)|$.

For $r=1$ there remains $B=x+y+z$ with three twice-read names since a direct pair is forbidden. If at least one member of the coincident pair is read, redefine $B$ through the pair, removing one XOR and introducing at most one new name. This is impossible by minimality of $G$ and \ChapLink{ports}{17}{stability}, §6. When adding a new name we feed it only to the new equation for $B$ and all old values at AND ports remain unchanged. If neither member is read, cancellation on the other side recovers six at a cost of eight for assigning $B$. The read primaries still span the space and four deletions give a contradiction.

For $r>1$ with $z_B=1$, where $z_B$ counts positions of $B$ in $\mathcal I(B)$, the distinguished row contains at least two other auxiliaries. Otherwise the sole such auxiliary is expressible by the other narrow rows, contradicting the existence of a distinguished one. Thus each row has at most one primary and $p_i=0$ everywhere. As in the \ChapLink{multi}{23}{multirow step}, $F_{\mathrm{lin}}\ge -2+b+2u+Z\ge-1+Z$ since $b+u\ge1$.

Apply the \ChapLink{network}{5}{cost bound on prefixes}, §5. Any sequence of direct restrictions of the primaries of the support ends before normalization of the remainder. If at any prefix the cost falls to at most two, choose that phase and then always choose cheap phases. Before assigning the boundary the discount of at least two already ensures $F\ge1$ and $F\ge Z$ in the final result with all ports retained. This fixes at least three distinct primaries since $B$ agrees with neither a literal nor the sum of two read names. This is impossible by the \ChapLink{parallel}{20}{rank count}. Thus both costs are four at every prefix. By the stated lemma the number of collisions of $B$ is even, excluding a unique collision.

\Section{collisions-2}{2}{The case of two costs of six}{The case of two costs of six}

Consider a first AND $M=qE$ with a linear auxiliary argument $q$ and suppose $N(q,i)\ge4$ for at least one row.

Neither phase of $q$ can have cost below four. A cost of exactly four means a unique collision on the surviving side. Indeed, for any cancellation, if its group still has reads after dropping the row, further restriction gives another name. If no reads remain, we can erase the group without losing rank since all outputs of the system have passed through before propagation of marks. These outputs have full rank on the section in both cases by \ChapLink{parallel}{20}{§1 on parallel sections}.

\Subhead{Both costs are six}

Suppose there are collisions. With both costs six at least one pair survives on each side. Each such pair admits a shift changing exactly its two signs and no others. Indeed, without the shift, on the side of cancellation all other signs determine the common direction and we can erase it to recover six units. Allow a paid affine name of cost three at every read of this direction. On further restrictions of the other zero groups restrict its value as an affine form. By the \ChapLink{paid}{7}{bound for one paid name} this suffices to treat the deleted group as completely unavailable in the list. The cost of the assignment is now at most zero and we remove at least $4-3=1$ unit, a contradiction.

For branching $q$ exactly one member of each pair is read. Two are forbidden by the exclusion of a branching pair of read names and zero by the shift and the absence of a period. Choose two pairs $x,h$ and $y,l$ surviving in different phases, with $x,y$ read. We have
\[
          s_h=s_x P,\qquad s_l=-s_y P
\]
for one sign $P$ of direction $q$. Let $W$ denote all other signs. We can express $q$ in terms of them. Indeed, it is expressible through the read names but the coefficient of each of $x,y$ is zero by the shift of its own pair. Thus $W$ has rank $f-2$ and $x,y$ are free over $W$. Set $s_x=s_y$. The four signs contribute $-s_x$. The new rank is $f-1$, the length $m-3$ and the potential $Q$. At least one read name disappears, a contradiction.

For private $q$ assign the phase passing $E$ through at $M$. There is only one external mark, bypassing $M$ and passing through all reads of its second argument. On this half there is a canceling pair. The signals passed through after bypassing $M$ retain full rank on the section. Indeed, among the outgoing affine ports only the read of the constant $q$ is removed and the port of $E$ is copied to all continuations of $M$. If $M$ itself is the output, $E$ also has an answer port. At least one name of the pair remains. Since the pair can be flipped together with the other signs fixed, we can choose the common bit $t$ arbitrarily. We must remove two gates besides its name. With at least two positions assigning a constant does this immediately. With one external read at an AND we block it, and with one read at an XOR we make the XOR result constant by substituting its second argument for $t$. The output is nonconstant and independent of $t$. With one position in the system in row $j$ choose an auxiliary $B$ with nonzero formal coefficient of $t$ and set $B$ to a constant, making $t$ an auxiliary in place of $B$. This is an invertible replacement by the \ChapLink{free}{14}{free sign lemma}, §1. After normalization $B$ has at least two positions. When deleting the unique row with $t$ after substituting $B$, its length is still at least two. Thus we get the required two deletions.

It is important here that normalization before choosing a method for $t$ retains all ports, including constants with known phases in pairs yet to be merged. For a zero group with two separate names we can assign them simultaneously without identifying positions. Any extra simplification on normalization with one name remaining only helps the bound. If the choice of $t$ depended on the other names, they still range over all their admissible assignments. Delete the independent zero direction $t$, reducing rank by one and removing a group of weight six without changing the potential. We thus remove at least seven units at a cost of at most six. This excludes two equal costs when there are collisions.

\Section{collisions-3}{3}{One collision for a private argument}{One collision for a private argument}

As before let $N(q,i)\ge4$ for at least one row. The remaining case is cost four with a unique collision. By §1 the argument $q$ is private. Blocking at cost four is impossible by the bonus for a single blocking. Thus $M$ passes through $E$ in this phase and all values at outputs of the linear part except the port of $q$ itself reach external readers. Denote the surviving pair by $x,y$.

In case P the exact remainder needs a triangle. Otherwise $c=0$ and all relations of the remainder are even. Projecting each original relation replaces just the two names $x,y$ by a common one, adding their multiplicities modulo two. Hence the original length is even as well, contradicting the violation of P. The triangle omits the merged sign since otherwise the original list would have the same triangle with one of $x,y$. Suppose $a,b$ are read in the triple and $h$ is unread. Their two free changes with the other signs fixed remain possible on both sides of $q$. On the opposite side at least one nonconstant singleton sign remains outside the triple and the pair since $m\ge6$. Thus the answer must distinguish the pair in the changed phase for at least one assignment of the other signs.

\Subhead{A correction to a primary on a hyperplane}

We record a general rule. Suppose the projection by $q$ has a direct triple $a,b,h$ of singleton groups and all projected directions are nonzero. Then $a+q=b+h$ as directions in the original list, and this direction has a unique collision. Indeed, the members of any second pair would be distinct from $b,h$. In projection by $q$ this pair would express $a$ as the sum of two directions distinct from $b,h$. By freedom of the pair it would have to contain $a$, leaving zero direction for the other member. Thus any auxiliary output in such a direction is private by §1. If $a$ is read and $q$ is an existing auxiliary signal, we can replace the unique row of the private output $A$ by the definition $A=a+q$ without adding a name or losing invertibility. Indeed, since the column of $A$ has just one position, all other variables including $q$ are uniquely determined without this row. The cost does not increase. In R, §6 on ports applies since the values at all ports of the ordinary part are unchanged.

In the present case P, each of the ports $a,b$ at the common AND after assigning $q$ comes from some output of the linear part. The original direction of the corresponding output is either $a$ or $a+q$ for the first port, and similarly for the second. If it is $a+q$, by the general rule we can redefine its private row through $a,q$. The old row for $A$ did not contain $q$ since two private auxiliaries with the same unique row would have identical columns. We would obtain a branching $q$ with a unique collision and an outgoing port to $M$, which is also impossible. The same holds for $b$. Thus both ports come out of the system without corrections. Outside there is only the pass-through of $E$ at $M$, which can affect only one of the two paths. On the second side it gives a constant. No other outputs change under the two free shifts since on the first side no outgoing port was lost except the constant. If $M$ lies on one of the two paths, blocking removes one of the two essential bits. If it does not, the common AND still singles out the old pair, which is also impossible. Thus in P for $\max N(q,i)\ge4$ there are no collisions.

In R under the same conditions there remains the possibility of a \textbf{private even} $q$ with a unique collision on passage through $M$. Indeed, a sum of two primaries is always even. We consider this case after the analysis of odd arguments with branching.
\Chapter{block}{26}{Lifting a triple under blocking}{V}{Inputs to the first AND gate}

Here and below assume the \ChapLink{direct}{22}{main step of P or R}, the \ChapLink{degree}{24}{degree bounds} and the \ChapLink{collisions}{25}{exclusion of a single collision} for a branching signal with an outgoing port. If a primary $x$ occurs at an AND and has another read, then in P the blocking phase is $-c$ and on the space of original relations $p=e_x$, where $p$ measures length parity. In a violation of R there is no such read by the \ChapLink{ports}{17}{port classification}.

We prove two assertions.

\Point{\textbullet}In case P we cannot exactly cover six when blocking a first AND with a single reader by an auxiliary argument $q$ without collisions if we retain all unmarked external ports except the partner port and after paying for the AND itself and its continuation there remain only pass-throughs and meetings of two marks without extra gains. We allow losses of names and of the defining row of a private partner already paid for. Indeed, the exact remainder would then contain at least one direct triple. Otherwise the constant and parity of all relations carry back. Sections 1–3 then apply.\par
\Point{\textbullet}Even with incomplete payment for $q$ the configuration of §1 is impossible if there is a second disjoint triple with the same sum of directions $q$. In case R for this assertion we assume the third name of the chosen triple was unread in the original graph. The second triple need not be direct.\par

\Section{block-1}{1}{What is visible on the hyperplane}{What is visible on the hyperplane}

Let $M=qE$ be a first AND with private output. Its arguments can be primaries or auxiliaries, with $q$ an auxiliary name. Write $q=0$ for the blocking phase. Suppose direction $q$ has no coincidences and on the hyperplane $q=0$ the following configuration remains.

\Point{1.}There is a triple $a,b,h$ whose directions in the original space sum to $q$. On each half defined by $q$ the pair $s_a,s_b$ is free over all other signs except $s_h$. The product of the triple on the first half is $\pi$. Signs outside the triple remain nonconstant and distinct.\par
\Point{2.}For $q=0$ after passing through the outputs of the linear part without the port of $E$ at $M$, and after bypasses with a pass-through or two marks, $a,b$ directly feed a common AND $K$ with no other reads and $h$ is unread. The names $a,b$ were read before as well, as always happens with direct assignment, singleton groups and no introduction of new primaries. Only $q$ and $M$ generate marks outside, and the resulting external constants are private. If $q$ has a second external port (including a position in a private output row), then $d_q\le3$. If instead $d_q=4$ with one external port, the same exclusions rule out rewriting the linear part to give a second such port. Here $E$ is an affine output and in particular we allow losing it together with its defining row.\par

The assumptions on the direct inputs of $K$ and the unread $h$ in item 2 concern the hyperplane itself. In particular with two free bits the second half always has a sensitive assignment of the other signs. Their sum with the constant is nonconstant by independence of characters. Denote by $\alpha,\beta$ the bits indicating that $s_a,s_b$ differ from $\pi$, so on the first half $K$ singles out $(0,0)$ up to phase and on the second we must single out $(1,1)$ on sensitive assignments.

Consider the affine output of the linear part passing $\alpha$ through to an input of $K$ after contraction. If the output does not agree with the original $a$ up to phase, it equals $a+q$ up to phase on the entire domain. But this direction equals $b+h$ and has a unique collision. Indeed, the members of any second pair would be distinct from $b,h$. In projection by $q$ it would express $a$ as the sum of two directions distinct from $b,h$. By freedom of the pair it would have to contain $a$, leaving zero direction for the other member. Thus this output is private by the \ChapLink{collisions}{25}{exclusion of a single collision}, §1. We can replace its unique row by the definition $A=a+q$ without adding a name. If $q$ has degree three, it must already occur in this row since otherwise the new representation would give it degree four with two external ports (one at $M$, the other in the private $A$). Therefore in this case the row itself had the form $A=a+q$ since it has width three by minimality and there are no other signals in direction $a$. If $q$ has degree four, such a row is impossible even if $q$ already occurred there. If $q$ has degree two, its sole read is at $M$. In this case passing through $A$ would itself require a new position of $q$ on rewriting at equal cost.

With two such affine outputs $a+q,b+q$ redefine both at once. Then $q$ has at least one defining position besides the two private rows and the port at $M$. This gives the forbidden degree four. Rewriting preserves invertibility since only private output rows are replaced.

Each pass-through due to an external mark of $q$ outside $M$ requires another port of $q$ besides its definition. Thus outside the continuation from $M$ there can be at most \textbf{one} correction on the paths to $K$, namely a change to $a+q$ or $b+q$ or one pass-through by the external mark of $q$. Indeed, for $d_q=2$ there is no second external read, and for $d_q=3$ one correction in the system already leaves only one external port of $q$ besides the read in the private row. A pass-through by an external mark is either an XOR or an AND, and in the former case we can include the XOR of two affine signals in the system if it precedes the other marked gates.

\Section{block-2}{2}{When the mark from $M$ leads to an input of $K$}{When the mark from M leads to an input of K}

Gate $M$ itself is private. When its mark participates in a pass-through path, all changes of $E$ at this port also reach the answer only through $K$. If both inputs of $K$ are written as mismatch bits, then $K$ up to an overall phase is the indicator that both are zero. After substituting $q=1$, for some assignment outside the triple we must single out precisely the pair $(1,1)$. If the external marks from $M,q$ met at one gate before passage, one input of $K$ retains a direct uncorrected bit. It prevents singling out this pair even if we invert the answer since at the two points with direct bit one, $K$ is blocked both times and all information about the two free bits then passes only through $K$. The same holds if both corrections occur on one path. In this argument all other outputs of the original affine part, except for the lost $E$ at $M$, remain invariant under both shifts even at $q=1$ as in the \ChapLink{lifting}{21}{triple lift}.

Thus the mark from $M$ passes through, say, $\alpha$ and the other correction acts on $\beta$. On the side $q=1$ a pass-through of $\alpha$ via an AND controlled by $M$ will not work. For enabling $M$ it requires $\alpha=0$ and for blocking control the result of the AND acting as a pass-through is constant. We check both possible polarities since to transmit information through $K$ it suffices to distinguish the selected pair from the other three. We must allow for $E$ itself to depend on $\alpha,\beta$. If the first input of $K$ in mismatch bits is $\alpha\lor M$, the pair $(1,1)$ cannot pass. If this input is $\alpha\land\neg M$, it is zero for $\alpha=0$ independently of $M$. With the second correction $\neg\beta$ both points with $\beta=0$ are blocked and the point $(0,1)$ passes. Thus neither value of $K$ singles out $(1,1)$. It remains to check the case of a constant second input. A blocking constant would immediately make $K$ constant.

There is a boundary case in checking passage through an AND. If on the second path an external AND at $q=1$ feeds $K$ an enabling constant in place of $\beta$, the first nonlinear bit may suffice. Then this external AND is $R=\beta\land\neg q$ in mismatch bits with a single reader $K$. The first mismatch $\alpha\lor M$ fails to distinguish $(1,1)$ from $(1,0)$. In the variant $\alpha\land\neg M$, singling out precisely $(1,1)$ requires $E=\neg\beta$ on each sensitive assignment with $\alpha=1$. In particular the coefficient of $\beta$ in $E$ is one. Thus for every assignment on the second side $K$ before modification takes both values, even on insensitive assignments. Replace $E$ at $M$ by $\neg\beta$. On the first side and on sensitive assignments of the second side the behavior stays the same, and elsewhere correctness follows from availability of both values. But now $b$ has two AND reads at $M$ and $R$. In case P this is impossible by tight restriction of a primary. In case R when $h$ was unread before as well, the original dependence of $E$ on the change of $b,h$ already requires a second position of $b$ besides the direct feed into $R$. At the first AND the linear part computes the second feed $E$, so it cannot pass through $R$. This is forbidden by absence of an obstruction in the original circuit. We give the general application to R with possible loss of $h$ separately using two triples.

Only an XOR remains, so on the second side the first input in mismatch bits is $\alpha\oplus E$. If the correction on the second path is constant on this side, one affine bit cannot distinguish a single pair. Thus the second correction is also an XOR. The coefficient in $E$ of $\alpha$ is zero since otherwise for $\beta=1$ the pair is not distinguished by $\alpha$. On all sensitive assignments with $\beta=1$ we need $E=1$. Feed $q$ itself in place of $M$. On sensitive assignments the behavior of $K$ is unchanged. On insensitive assignments it formerly took both values since for $\beta=1$ the input varied with $\alpha$. The rest of the circuit did not distinguish these two values for fixed remaining signs and $q$. The sole output of $M$ was used on the path considered, so the replacement shortens the circuit without changing the answer. This is a contradiction.

\Section{block-3}{3}{When $M$ has a bypass}{When M has a bypass}

If the mark from $M$ does not enter a pass-through before $K$, then $K$ has at least one direct port, say $b$. The other port is either a direct $a$, a private gate or a private output of the system passing through $a$ on $q=0$. Privacy of an ordinary gate follows from the absence of losses of an unmarked output on any path at $q=0$, and for affine $a+q$ it follows from the exclusion of a unique collision. If the second argument is a primary then the two primaries have equal multiplicities since a combination of one and two ports removes five units on blocking the twice-read primary. Thus blocking at $b$ is tight in every case. This is immediately impossible in a minimal violation of R.

In a violation of P the blocking phase at $K$ is $-\pi$, so $c=\pi$ and $e_b=p$. If on the hyperplane $q=0$ there is another triple with original sum of directions $q$ omitting $b$, then the sum of these two triples gives an even relation through $b$, which is impossible. This also applies to the case of three primaries in the \ChapLink{ternary}{27}{analysis of three} where the three original primaries themselves form the other triple. At the exact cost of assigning $q$ the projected triples are direct. Thus the triple is unique and balance in projection requires $c=-\pi$, a contradiction.

Thus in the bypass case we need not analyze the contents of the discarded signal $E$ itself. The possibilities include a primary $h$, disappearance of $h$ in a dead row, two or three positions in the private row of $E$ itself and a degree loss for two auxiliaries in it. The proof uses only passage of all other outputs, absence of an extra single blocking and absence of any losses after contraction beyond those paid for.
\Chapter{ternary}{27}{A blocking input on three primaries}{V}{Inputs to the first AND gate}

Retain the assumptions of the \ChapLink{direct}{22}{main step}, the \ChapLink{degree}{24}{degree bounds} and the conclusions on \ChapLink{collisions}{25}{collisions}. Consider $M=DE$ when $D=x+y+z$ with a phase in a single defining row and each of the three primaries has two reads. The blocking phase is $s_xs_ys_z=\epsilon$. We exclude the following variants.

\Point{1.}The degree is $d_D=3$, $E$ branches and $M$ is a first AND. In R we also allow a branching $E$ with nonlinear ancestors and an arbitrary $M$.\par
\Point{2.}The degree is $d_D=2$, $E$ is private and defined by the sum of two auxiliaries distinct from $D$, and direction $D$ has no collisions. Here $M$ is a first AND.\par

\Section{ternary-1}{1}{The sum of two of the three}{The sum of two of the three}

Direction $x+y$ has no other collisions. Indeed, in the original row we can equate two leaves up to phase, removing two positions and leaving width two. We lose one name in both phases. On the side of coincidence at cost at most four, any other canceling pair would give another name and a mark or a discount of six with no reads at all. The names $x,y$ and the marked occurrences of the other pair are counted only once since the row is retained with its terms other than $x,y$ preserved until normalization. On the opposite side at cost at most four, further fixing $x,y$ themselves would give six.

Suppose both costs are six. On the side of opposite signs $x,y$ are free with all other signs fixed. Otherwise we could drop the common bit after projection to recover six, allowing one paid name for three. The names $x,y$ and two positions give four, a contradiction. Thus this is an inessential bit $t$ with two positions outside the row. Leaving them explicitly in the circuit lets us eliminate the common bit with savings of at least three gates.

For completeness we check the last bound. Substituting $x=y$ or $x=\neg y$ in the common row gives just $D=z$ with a phase, so only phases change. The two other ports of $x,y$ remain and cannot meet in a common XOR block before a branch or an AND. Otherwise on both sides flipping them together would be a period. Indeed, the graphs on the two sides differ only in phases. If the two reads of $t$ canceled in an XOR tree the function would be independent of $t$ on both sides. We do not use repeated identical inputs at a nonlinear gate. If $t$ occurs in the normalized system choose $B$ with a nonzero coefficient of $t$ and set $B$ to a constant, replacing the unknown $B$ by $t$. All $d_B$ positions are paid for. For $d_B=2$ first move outside the private trees that do not directly feed an AND. Then blocking gives the third deletion. If the system does not read $t$, choose the earliest root of an XOR block containing $t$, of the form $t+L$. Substitute $t=L$ in the required phase, removing the last XOR and two reads or a single blocking with its continuation. The block consists of XORs with private internal gates up to the first branch or AND, so we can separate the final XOR $t+L$ without changing the cost. Choosing the earliest root ensures that we obtain $L$ without $t$. In every case the \ChapLink{free}{14}{proof for a free sign}, §1, applies. Here the two-term row $D=z$ contains no $t$. Identification produces no repetition in another row of the system since the pair $D,z$ already occurred in the original row. We need no other contractions to preserve degrees. There are no external AND reads of $x,y$ at all in this check. Indeed, with both costs six there is another pair $u,v$ with the same sum of directions and the even relation on $x,y,u,v$ excludes $p=e_x$ and $p=e_y$. Both primaries are read twice, so an AND read would force one of these equalities in P. In R it is excluded independently of relations.

With three deletions we also lose both names $x,y$ and two positions of the common row. Seven against six is impossible. Thus only a unique collision remains. The same holds for the other two choices of pair.

\Section{ternary-2}{2}{Three paths to the projection}{Three paths to the projection}

In the first variant by the \ChapLink{collisions}{25}{collision lemma} there are no coincidences for $D$ since $N(D,i)=4$ and $D$ branches. In R with a nonlinear partner this already follows from odd parity of $D$. For the second variant absence of collisions is an assumption. The partner $E$ is none of $x,y,z$. If for instance $E=x$, first compute $D$ via $y+z$ and at $M$ in the enabling phase of $x$ feed the same pair in the required phase in place of $D$. The pair now branches since $D$ retains a second read. In R such a port of $x$ at an AND is already impossible.

Set $D=0$. Two units come from the row of $D$ and one from the continuation of $M$. In the first variant add the two remaining positions of $D$, and in the second add one position of $D$ and the row of $E$. We already have exactly five here and all unmarked inputs pass through except the port of $E$ at $M$. Otherwise at six P would apply to the projection with a triple $x,y,z$ in which all three names would be read. Indeed, before passage all three ports outside the row are retained. In particular $E$ is none of these names and has another read, and in the second variant the row of $E$ itself contains no primaries. On its deletion each of its auxiliary arguments retains degree at least two. No pass-through by a single mark loses an unmarked port and after substituting $D$ no two-term row contains any of $x,y,z$ by the prohibition of repeated pairs. Losing one of these three names must therefore be preceded by a separate additional simplification (for example a single blocking), and together with the lost name we then remove seven units. Thus $M$ is private and all gates affected by marked constants except $M$ pass through the second argument or have two marks and give a private constant. The old unmarked expressions remain in at least one place except for $E$ at $M$. This reasoning allows a nonlinear $E$ if it is an ordinary branching gate.

Set $s_z=\epsilon$, giving $s_x=s_y$. In the span of the two equations the directions $D,z,x+y$ give just one constant name $z$ and one surviving pair $x,y$ by the first section. Thus the cost is eight, six for $D$ and two for $z$. We additionally remove a position of $z$, the name $z$ itself and one name on merging. Rows with $D$ and with $z$ outside the defining row of $D$ are distinct by the prohibition of repeated pairs. If the external port of $z$ meets a mark, the usual accounting covers both as well. If $E$ is a branching auxiliary it retains at least two positions on giving up the port at $M$. If it is a primary it retains a read. Thus everything is paid for without debt.

For $Q\ge24$ we have equality. For $Q=22$ we have $f=6,m=7$ and one relation. Choose $x,y$ with equal coefficients in it. The common bit $t$ is free over the others and the exception of five directions summing to zero does not arise. Thus here too we have equality. In this small case \ChapLink{small}{4}{§4 on small problems} requires one direct triple. In both cases there are no further simplifications. Gate $M$ has one read. At the stage of assigning only $D$ all continuations with one mark pass through the second argument and those with two marks give a constant. The graph after this stage retains reads of $x,y,z$. There is exactly one read for $z$ to be fixed and at least two for the common bit $t$.

\Section{ternary-3}{3}{Where a triple could have arisen}{Where a triple could have arisen}

Denote the signs other than $x,y,z$ by $W$. Each triple of the last projection consists of members of $W$ since $t$ has at least two ports. Its directions in the original space sum to one of $D,z$ or $x+y$. The last two directions coincide on the first hyperplane $D=0$. We show that these two cases are impossible.

Indeed, in the second phase of $z$ on the same hyperplane $x,y$ cancel and the product of the triple reverses. Outside the triple there is at least one remaining sign from $W$, nonconstant and distinct from the others on this side. Indeed, $m=6$ is possible only for an independent list where no such triple could occur. Thus there are assignments where we must single out the changed pair. But assigning $z$ bypassed just one position with a pass-through and the third name of the triple was unread before as well. In the variant with a row of the system observe that the position of $z$ lies outside all previously shortened rows. Substituting $z$ removes one position and only one new two-term row can identify a signal with a primary name. Before the last substitution each of the two inputs of $K$ has either a direct feed or a pass-through via this single position as in the \ChapLink{ports}{17}{pass-through count}, §2. Thus at least one port already fed $K$ directly. On the opposite side its newly selected value blocks $K$. The other bit has no path bypassing $K$ since assigning $z$ gave only a pass-through preserving all other reads. This is a contradiction. In particular we may first eliminate the two-term rows after substituting $D$, keeping positions distinct until the next substitution. If the sole port of $z$ lies in the external graph, the same argument applies with one pass-through via that port.

There remains a triple whose directions originally sum to $D$. For $Q=22$ it gives the unique dependence in which all three signs $x,y,z$ occur together. Thus now the exception is unavailable for all three choices of the sign to fix and all three transitions are tight.

On the hyperplane $D=0$ itself both free changes of this triple are already admissible. Indeed, they exist after both assignments and preserve $x,y,z$. The third name was unread in the original graph. We show that assigning $D=0$ alone already gives the triple two direct private inputs to a common AND $K$. To see this first contract the pass-throughs and identifications after assigning $D$, before choosing an additional primary. In this graph $x,y,z$ have one read each. Otherwise assigning the corresponding name would itself give more than one position and together with the two lost names the savings would exceed eight. Each of the three choices removes exactly one pass-through with no other deletions. If for some choice the input $a$ or $b$ at $K$ uses this pass-through, the chosen primary controls it. On choosing a different primary the pass-through does not disappear. Nor can it receive a different primary in place of the $a$ or $b$ passed through. In the system such passage is possible only in a three-term row containing the chosen name, the primary passed through and one auxiliary output. On choosing a different name the row retains the read of $a$ or $b$ needed for the contradiction. Indeed, both names have one port each and on passing through one row of width two only the former position of the assigned sign disappears. In the ordinary part a gate acting as a pass-through on $a,z$ would on fixing $y$ continue to read $a$ together with the common bit of $x,z$. It could not be the required AND since the common bit is outside the triple, and for $b$ to appear in its place we would need to replace that very common bit. The other ports pass through or multiply and cannot disappear. Thus for all choices both reads were already at $K$. Here the triple $a,b,h$ itself survives in all three projections because $a+b+h=D$ for its directions, and its required AND always uses the names $a,b$ since $h$ was unread.

Now the \ChapLink{block}{26}{lift on blocking} applies. In the variant with a bypass, a direct read of a primary member of the triple gives a tight restriction, hence $p=e_a$ in P contrary to the even relation on two triples with common sum of directions $D$, or an immediate contradiction in R. This excludes the triple for affine $E$.

\Section{ternary-4}{4}{A branching nonlinear partner in R}{A branching nonlinear partner in R}

Consider what changes for an arbitrary ordinary $E$ with nonlinear ancestors. It loses exactly one position at $M$ and retains at least one. By §3 the triple with sum of directions $D$ on the hyperplane $D=0$ already has direct private inputs $a,b$ to $K$. Track the changes under shifts of $a,h$ and $b,h$ at the original affine ports. As in the \ChapLink{block}{26}{lift on blocking}, outside the continuation from $M$ the paths to $K$ contain at most one correction. Indeed, affine corrections of the form $a+D$ remain private and use another position of $D$, while a pass-through by an external mark of $D$ excludes an affine correction regardless of the nature of $E$.

Can an ordinary gate acting as a pass-through branch? The only unmarked position in the external circuit that failed to pass through is the port of $E$ at $M$. Any other branch would give an extra read in projection. Thus such a gate would be $E$ itself, passing through by the mark of $D$ to an input of $K$. The mark from $E$ cannot reach $M$. If the gate is an AND, on $D=1$ the gate $E$ would be constant and we could replace $M$ by a constant or a literal of $D$. If it is an XOR, its second input is an affine signal. Indeed, there are no other marks before it and after passage into $K$ this position receives a primary. Thus this XOR is already in the linear part and is excluded as a branching correction. Hence all pass-throughs to $K$ are private except for possible direct primaries before passage.

If at least one argument of $K$ is direct, the other is also direct or private. This gives a forbidden tight blocking of a primary. Two corrections remain, one from $M$. The paths to $K$ have no other outputs and $E$ is independent of the two free bits. Indeed, $E$ precedes $M$ and cannot depend on $K$. If either path has a branch into $E$, then after assigning $D$ it must also pass through via the second retained read of $E$. The only possible place for such a pass-through is an input of $K$, already excluded for branching $E$.

For $D=1$ on sensitive assignments both control signals must change the phases of passage to single out the opposite pair. Thus both pass-throughs use XORs and $M$ is one on these assignments. On insensitive assignments both values of $K$ were attainable for the same remaining signs, so we can feed $D$ itself in place of $M$ without changing the answer. This shortening excludes the triple for a nonlinear partner too.

\Section{ternary-5}{5}{The opposite phase at the same $D$}{The opposite phase at the same D}

In particular this rules out $Q=22$. By the property of equality cases in smaller ranks for all three choices of the fixed sign
\[
          c=-\epsilon,\qquad p=e_x=e_y=e_z ,
\]
since merging preserves parity in relations. Thus on both sides of $z$ within $D=0$ the pair $x,y$ has a free common bit $t$ over $W$. Here and for the rest of the section take $W$ on $D=0$. After fixing $z$ the rank is $f-2$ and removing the free $t$ leaves $W$ of rank $f-3$. When $s_z$ flips, the list $W$ with phases stays the same since a shift changing only $x,z$ is admissible. All relations on the projection $W$ are even and it has no triangles. Indeed, to lift a relation of this projection we can add only $z$, the pair $x,y$, all three names or none. The equality of coordinates $e_x=e_y=e_z$ forbids the first two possibilities, and in the last two parity on $W$ follows from $p=e_z$. On the side $s_z=\epsilon$ we have equality on $W,t$ at index $k-2$. We already have a contradiction for R where $c=0$. Index three is impossible by the \ChapLink{three}{10}{classification of this index} since there are no triangles and the potential is at least sixteen. Thus $k\ge6$.

In the graph after five deletions choose for $z$ one of the three names whose extra position did not meet a mark since there are at most two external marks from $D,M$. This position is in a row or XOR. Indeed, an AND would be blocked at $s_z=-c=\epsilon$, giving an extra loss. Thus for $s_z=\pm\epsilon$ the graphs agree up to phases. On $s_z=\epsilon$ we have equality for $[S(W)-s_t=0]$ and on $s_z=-\epsilon$ we need $[S(W)+c-\epsilon=0]$ with a nonzero constant, where $S(W)$ denotes the sum of the remaining signs.

In the last problem on $W$ the potential is $Q-12$, the index is $k-3\ge3$, the relations are even and there are no triangles. Thus induction requires a cost of at least $(Q-12)-5$. At potential twelve or fourteen this follows from the exact cost for three signs and the classification of rank four since for cost at most $(Q-12)-6$ the lemma on periods and connectivity determine the number of names. The same holds on assigning $t$ on the first side where a nonzero constant appears. Thus fixing $t$ in the first graph cannot remove three gates. It has exactly two ports, in rows or XORs, and they belong to different XOR blocks since $t$ is essential. In the second graph $t$ is inessential. Apply the \ChapLink{free}{14}{column exchange or choice of the first root} to remove at least three gates and the name $t$ beyond the eight units. This gives twelve deletions with eleven allowed, a contradiction.
\Chapter{branch}{28}{A branching input to an AND gate}{V}{Inputs to the first AND gate}

We work in the \ChapLink{direct}{22}{main step of P or R} with the \ChapLink{degree}{24}{degree bounds}, the \ChapLink{collisions}{25}{exclusion of collisions} and the conclusions on \ChapLink{block}{26}{blocking} and \ChapLink{ternary}{27}{three primaries}. Let $q$ be a branching auxiliary argument of an AND $M=qY$. We establish the following rules.

\Point{1.}In P no first AND has such an argument.\par
\Point{2.}In R every such $q$ is even, even if $Y$ is nonaffine. A first AND has no primary argument. For a branching argument of a first AND there is always a direct assignment of cost six with tight blocking of $M$ as described in §2. In particular, if $Y$ is private, one row on two nonprivate leaves computes it and $\max N(q,i)=4$.\par

Include all pure XORs in the linear part, that is, all XORs without AND ancestors. A first AND is one with no other AND among its ancestors.

\Section{branch-1}{1}{Two triples in case R}{Two triples in case R}

A single tight assignment of an odd $q$ with blocking of $M=qY$ and no collisions requires at least two direct triangles in projection. Indeed, without triangles the projection would admit a flip of all signs, impossible since the only such shift changes $q$. And one triple is insufficient when $c=0$.

Suppose the assignment counts the usual losses from the deleted row, deletion of $Y$ if private and no other losses except marks from $q$, bypassing $M$ and one continuation $T$ of $M$. If $Y$ branches and remains, we may treat its port at $M$ as unnecessary. On external paths only pass-throughs have then been bypassed, including a possible pass-through due to the second external port of $q$. Each unmarked port after such passage still gives at least one read except for explicitly discarded inputs of $Y$. The only possible meeting of two marks from $q,M$ gives no new way to obtain more than two pass-throughs. If they meet, one pass-through remains from the output of the common constant.

Let $K$ be the common AND of one triple. Count as corrections those arguments of $K$ that were not originally direct primaries. They could have been affine $a+q$ (in direction, if $a$ is passed through in the end) or results of pass-throughs due to marks. The direction $a+q$ is the sum of the other two members of this very triple. This is the unique collision by the \ChapLink{block}{26}{proof for a single triple}. Thus such an argument cannot branch since the exclusion of a unique collision in R from \ChapLink{collisions}{25}{§1 on collisions} suffices at any external port, including those outside the first AND. We can redefine a private argument through $q,a$ at the same cost. Thus as in the analysis of one triple there are at most two corrections to \textbf{all} common ANDs together, one due to $M$ and the other from a possible extra port of $q$ (including a port in a private row). Here we need the bound $d\le3$ only with two outgoing ports. At original degree four we cannot obtain even one such row correction.

If $K$ has a direct primary, the second argument can be neither a primary nor private. Otherwise blocking is tight, forbidden in R. Thus each $K$ has at least one correction and a sole correction must be a branching ordinary gate. But a correction made possible by $M$ cannot branch. Indeed, a gate on the path after $M$ could have no discarded port at $Y$ or $M$ itself, and all other unmarked pass-throughs of its outputs reach retained readers. Duplicating the primary passed through would contradict uniqueness of its read in projection. Thus at least one of the two triples either has no correction or has just one private correction, a contradiction.

This very argument also applies to a first AND with an odd private $q$ if a direct assignment for six gives tight blocking. In particular we may delete the entire private row of $Y$ with loss of private names counted in advance. The origin of the unread names in the triples matters little here. We need two direct unrepeated reads in each. For branching $q$ and private ordinary $Y$ we delete only $Y$ since the death of another gate would already give slack. If $Y$ also read $q$, we could bypass it at $M$ for active $q$ and shorten the circuit, which is excluded.

\Section{branch-2}{2}{Direct assignments with tight blocking}{Direct assignments with tight blocking}

Suppose $M$ is first, or we are in R and $q$ is odd. In the first case $q$ has no collisions by §2 on collisions and the exclusion of a unique collision since $\max N(q,i)\ge4$. In R for odd $q$ parity itself forbids collisions. Both phases cost six. We block $M$ on $q=0$.

Choose $i$ maximizing $N$. The direct assignments under consideration preserve all outputs of the linear part except marked constants and inputs explicitly removed on the side of $Y$. We save at least $N+1$, including the mark on the continuation of $M$. For branching $Y$ exclude its position at $M$ before propagating marks. This retains the other ports of $Y$ even if this signal also becomes constant. If $Y$ is private, we can add at least one more unit. Indeed, a private primary gives a name, an auxiliary its row and the names of private primaries in it, and an ordinary gate the gate itself. The deleted defining row of $Y$ lies outside the support $\mathcal I(q)$ since the column of $Y$ occurs only there. It cannot contain $q$ since otherwise for $q=1$ the sum of the other terms with a phase would suffice, shortening the circuit. The same reason excludes a read of $q$ by a private ordinary $Y$. Even after deleting the second row all remaining widths are at least two. We can keep any dead columns for now and eliminate them later without debt. If we drop an ordinary $Y$ with nonlinear ancestors in the external circuit, we remove only its two inputs besides the port at $M$.

Thus for $N\ge5$ or private $Y$ we already have at least six. Seven gives a contradiction and six gives a tight assignment. Then $M$ has one read. The external marks from $q$ besides $M$ and the mark on the continuation of $M$ give no new single blockings or branching constants. In P the \ChapLink{block}{26}{lift of one triple} applies and in R for odd $q$ we use §1. Thus such an assignment is possible only for even $q$ in R. For private $Y$ in this case $\max N(q,i)=4$ and we removed exactly one unit for $Y$.

There remains $\max N(q,i)=4$ with branching $Y$. Then $d_q=3$. In $I=\mathcal I(q)$ there is one row $i_0$ with $q$ and $w+p=4$, and the rest are narrow, that is, three-term rows without private primaries. There is exactly one such row since the number of occurrences of $q$ in $I$ is odd and less than three. For every row in $I$ we have $N=4$.

\Point{\textbullet}If $Y$ is a primary with a position in $I$, in direct assignment delete the very row with this position. We save four units, the continuation of $M$ and the name $Y$, again a tight direct assignment.\par
\Point{\textbullet}If $Y$ is an auxiliary with two positions in $I$ and $d_Y=3$, give up the port of $Y$ at $M$ and join these two rows. Deleting the port is allowed throughout the hyperplane $q=0$ and joining preserves invertibility. The sum of the rows of $I$ is unchanged, so the joined row belongs to the new support of $q$. It has no repetitions by the prohibition of a shared pair, and the parameter $w+p-[q\in i]$ equals four instead of three. Indeed, on joining we add two parameters equal to three and subtract two positions of $Y$. Thus direct deletion of this row gives $N=5$ and together with the continuation of $M$ we again obtain six.\par

The same conclusions apply to both assignments. In particular, at equality every such tight blocking preserves all outgoing affine signals outside $Y$, taking marked constants into account, and there are no additional losses. Here loss of a form from giving up a port of $Y$ is allowed only at the port of $Y$ at $M$ itself.

\Section{branch-3}{3}{Several rows}{Several rows}

For $r=|I|=1$ there remains a defining row $q=x+y+z$ on three twice-read primaries. This is exactly the case excluded by the \ChapLink{ternary}{27}{analysis of three primaries}, including nonlinear $Y$ for odd $q$.

For $r>1$ there are at least two other auxiliaries in $i_0$ by existence of a distinguished row for any branching name. Indeed, a sole such name would have an expression in terms of the other narrow rows of $I$ and without such names the support is a singleton. Thus $i_0$ has width four, $I$ contains no private names and each row has at most one primary by the exclusion of a branching pair. Primaries outside $i_0$ also have two positions. There are at least three primaries with odd multiplicity in $I$ by the exclusion of constants, literals and sums of two read primaries.

In the notation of \ChapLink{multi}{23}{simultaneous assignment of rows} we have $s=r+2-2b-2u$, $b+u\ge1$. Here the last inequality follows since each row has at least two auxiliaries besides $q$. Thus initially
\[
                  F_{\mathrm{lin}}\ge-2+b+2u+Z .
\]
For $b+2u\ge2$ we obtain a contradiction since at equality $b\le2$. Without slack there remains $b=1,u=0$, and any repeated primary or excess degree of a member of $X$ other than $q$ is also impossible. These conclusions still hold for private $Y$ when §2 gives tight blocking. In particular for the later analysis of even blockings in R note that in this case every row has two auxiliary positions besides $q$ and its own twice-read primary, and $i_0$ also contains $q$.

Now for branching $Y$ require $q=0$ and apply simultaneous assignment with absorption of $M$. If $Y$ is a primary outside $I$ or an auxiliary outside $I$, on giving up the port of $Y$ at $M$ it retains one position or at least two respectively. If the auxiliary $Y$ belongs to $I$, it has exactly two positions there and the remaining case is $d_Y\ge4$ by §2. Such a $Y$ lies outside $X$ by absence of slack. Thus it is a boundary signal for which we can give up a port while retaining two temporary ports and at least one position in the remaining rows. In all these cases the assumptions of simultaneous assignment hold and give the impossible bound $F\ge Z$.

If $Y$ is a branching ordinary gate, discard one port in the external graph before applying the rank count. At least one port remains. We preserve all outputs of the linear part. In the proof of the \ChapLink{parallel}{20}{comparison of parallel sections} count $M$ as part of what is removed as before and add the readers of its output to the marks of $q$. Count the external gates and the excess with one port of $Y$ discarded and its computation retained. The proof of the rank inequality still applies. Apart from the removed port no output dies in external pass-throughs. At equality we have at least three triples of singleton groups, and in two of them the third name was unread before as well.

We specify the choice of two triples in this case. Each retained $K$ acquired its direct ports via chains of pass-throughs of external signals controlled by marked constants. For a particular free change all nonzero changes of affine outputs enter the corresponding $K$ and nowhere else, except for a possible extra branch through the lost port of $Y$. If $Y$ itself is outside the chain passing through an input of $K$, this lost branch cannot receive the change before it reaches $K$. Otherwise $Y$ would retain a path via one of its remaining reads that in projection would either deliver the changing input to another retained gate or itself pass it through to $K$. The first is impossible by privacy of the read after projection and the second is excluded by the choice of chain.

Consider separately the case when $Y$ itself became a marked constant. Then before restriction it depends only on marked affine outputs. Indeed, $M$ is absent from its ancestors and all new marks here arise from meetings of two marks. Thus $Y$ is invariant under the shifts of every chosen triple. The only ordinary control signal that could have had another read in the original graph is $Y$ itself since it lost a port at $M$. Apart from that it retains exactly one read since there are no bonuses for branching of a marked constant. Of the two triples with an originally unread third name take one where $Y$ does not directly control a pass-through to $K$. If we have $M$ or the result of another meeting of two marks in its place, this control input is already private in the original circuit. This triple and any other satisfy the assumptions of the lift, including the privacy condition in §4 of that lemma.

Now suppose $Y$ is unmarked. If an input of one triple passed through $Y$, then in the original graph $Y$ has only this pass-through and marked controls among its ancestors since otherwise it could not pass through a primary in projection. Moreover, $Y$ itself precedes $M$ and hence is invariant under both free changes of each remaining triple. Take two of them with the third name of one originally unread. They satisfy the assumptions of the \ChapLink{lifting}{21}{triple lift} since the lost port of $Y$ is invariant. If instead no input of these triples passed through $Y$, choose from the two with unread third name one whose chains are not controlled by $M$. This is possible since $M$ has just one mark, which does not branch at equality. A meeting of two marks also leaves just one mark continuing, and passage leaves reads of one argument passed through, which could not belong to different triples. In this case all controls on the two paths from the original outputs to $K$ are independent of $Y$. An extra path via $Y$ from these signals could only come after $K$, so they still affect the answer only through $K$. Any other triple provides the change needed for the sensitivity check. Thus we obtain a conditional triple, a contradiction by the \ChapLink{ports}{17}{critical lift}.

\Section{branch-4}{4}{Consequences for first ANDs}{Consequences for first ANDs}

Thus P excludes branching auxiliary arguments of a first AND, and in R we have proved even parity of any branching auxiliary feeding an AND. A first AND in R with such an argument must have admitted direct tight blocking. In particular for a private second argument $Y$ its deletion costs one. It remains to exclude a primary $Y$.

A direct primary at an AND in R is always private and its partner branches by the \ChapLink{ports}{17}{port classification}. Then for a first AND we have $\max N(q,i)=4$ and $q$ is even, whence $r>1$. Indeed, for $r=1$ we have $q=x+y+z$ and it is odd. In §3 on absorbing $M$ we can both discard the port of the private primary $Y$ and delete its name. This gives a strict gain, completing the proof.
\Chapter{private}{29}{A private XOR of two primaries at a first AND gate}{V}{Inputs to the first AND gate}

We work under the assumptions of the \ChapLink{direct}{22}{main step of P or R} with the \ChapLink{degree}{24}{degree bounds}. Consider a first AND $M=DE$ with both arguments private output rows. In P we also allow a private primary $E$ and $M=DE$, with $l_E=p_E=1$ and necessarily $E$ on blocking by $s_E=-c$. For each private output row with $l$ leaves (including primaries and earlier auxiliaries) and $p$ private primaries assume $l+p\le3$ and that all other rows in the support are narrow (width three without private primaries). This is precisely the condition $N\le3$ in all rows of the support. There are no branching pairs of read primaries. No row may have two private primaries. For $l=2$ exactly one auxiliary leaf is impossible since its support must have a distinguished row. Thus for $l=2$ we have either two primaries or two auxiliaries. Let $D=x+y$ up to phase with $x,y$ primary.

\Section{private-1}{1}{A free flip}{A free flip}

On the side of opposite signs $s_x=-s_y$ we can vary the pair by a common bit with all other signs fixed. Indeed, the cost on coincidence is at least four since we have already removed one name and $D,M$. Thus the opposite side costs at most eight. If the flip is unavailable, dropping the zero group on the opposite side reduces this cost by six. Even if we allow one paid name for three for the pair by the \ChapLink{paid}{7}{payment lemma}, we have removed two signs and $D,M$, so any cost up to six is impossible here. For cost eight the side of coincidence costs four and $M$ must pass through $E$ there since blocking would also delete $E$ and the continuation of $M$. Thus opposite signs block, and on this side we have removed two names and at least four more units ($D,M$, the continuation and $E$ itself as a gate or name), against a payment of three and remaining cost two. This is a contradiction. These bounds apply before normalization, followed by fixing other zero groups. Sides costing at most six guarantee $Q'\ge16$. Dropping the group with payment at cost eight gives $Q'\ge20$. Thus $e_x=e_y$ and there must be at least one more port of $x,y$ outside $D$. Otherwise on the side of coincidence the answer would be independent of the common sign although the outside sum with $c$ is not identically zero (rank $f-2$, at most $m-2<2(f-2)$ remaining terms).

\Section{private-2}{2}{A shared leaf}{A shared leaf}

If $x$ is also a leaf of $E$, replace it in $E$ by the leaf $y$ with the required phase. This leaves $M$ unchanged since for $D=1$ each determines the other. Multiplicity three is impossible. If it newly arises in a critical problem use the \ChapLink{ports}{17}{analysis of three positions}, which does not require the exclusion of a branching pair. A repeated leaf would immediately simplify $E$. Thus both positions of $x$ and the only position of $y$ lie inside $D,E$. Write the remaining leaves of $E$ as $L$ (one or the sum of two). Move both comparisons to a common center $L$ using the two sums $x+L,y+L$. Choose the phases according to the required assignment of the two comparisons at $M$. This is possible since $(x+y,x+L)$ and $(x+L,y+L)$ determine each other. In case R the label of $E$ was unchanged in the first replacement and on changing the center even parity of both new comparisons would imply even parity of the original ones. With two leaves in the sum $L$ the old row of $E$ of cost two pays for the new shared XOR of these leaves. In each case $M$ remains an AND on two computed sums, existing ANDs on primaries acquire no new ports and no primary read directly at an AND increases in degree. Indeed, the affected primaries already had a read in the equations and in the absence of an obstruction could not feed an AND. Thus in case R the rewritten circuits still have neither LA nor an obstruction.

\Point{\textbullet}A single auxiliary leaf $L$ is already impossible for $E=x+L$ before changing the center since its support has no distinguished row.\par
\Point{\textbullet}If $L$ is a sum of two leaves, it now branches. With two primaries this is a forbidden pair. Otherwise all right-hand sides in its support including the new three-term defining row are narrow since $l_E=3$ allowed only twice-read primaries. This contradicts the existence of a distinguished row.\par
\Point{\textbullet}If $L$ is a primary, it has no other positions outside our fragment since the new graph reads it twice. We may now take any of the three primaries as center. Each pair has a free flip.\par

In the last case for fixed other signs $W$ all assignments of the three signs with some product $P$ depending on $W$ are admissible. Pairwise flips are possible and a simultaneous flip of all three would be a period. Thus the rank of $W$ is $f-2$. For each value of $P$ the comparisons take the four pairs of values exactly once each since agreement of both differences on two different assignments would mean flipping all three signs. On assignments where the two possible contributions of the triple are distinguishable, $M$ must single out the assignment of three equal signs. Such an assignment exists since otherwise $M$ would be unnecessary as $M$ takes both values on every set of four assignments. The two tests determine membership in a pair of opposite assignments, so this is equality of all three. Replacing $M$ by one gives $[c+\sum W=0]$ on choosing all three signs equal to $P$. The potential drops by six and we remove three names, $D,E,M$ and the next reader, a contradiction.

\Section{private-3}{3}{Disjoint leaves}{Disjoint leaves}

Now $x,y$ are not leaves of the private row $E$. Opposite signs cost at least six. For cost at most four we could set opposite constants and remove both names, $D,M$ and at least one outside position. Thus coincidence costs at most six.

If both costs are six, in the blocking phase $D=0$ we always remove at least one name of the pair besides four units ($D,M$, the continuation and $E$). If $x,y$ cancel there, remove both names and at least one external port, giving seven. If they survive, some other pair $u,v$ cancels. If $E$ is a primary, then $p=e_E$ and no collision involves $E$ since $x+y+u+v=0$ is an even relation. Without a free flip of the pair use a paid name to get a sufficient discount. After dropping the zero group to recover six and paying three, the first five deletions already suffice. Otherwise at least $u$ is read by the absence of a period on the pair. If it has an external read, fixing it gives a name and a mark. Only a port in the defining row of $E$ counts as internal. If both names are read, losing the two names alone suffices. Thus there remains $u$ private in $E$ and $v$ unread. Then $E$ is a comparison of $u,L$ with another primary $L$ (otherwise $l_E+p_E>3$ or there is exactly one auxiliary leaf). By the first section $e_L=e_u$, so the relation $x+y+u+v=0$ contains $L$. Agreement of $L$ with $x$ or $y$ is already excluded by the shared leaf case and for $L=v$ the gates $D,E$ agree up to phase.

Thus coincidence costs four and $M$ passes through $E$. There are no other collisions. Otherwise at cost four with one merge already surviving some pair would cancel. Without reads it would restore six, with both read we lose two names, and with one read further restriction gives a name and a position. Here $E$ has passed through to all continuations of $M$ and we have counted no positions outside $D,M$ yet. Together with $D,M$ and one name from $x,y$ we would have more than four. Opposite signs cost eight. In place of $D,E,M$ and the continuation $T$ there remains computation of the sum of the other signs $W$ with constant $c$ at rank $f-2$, with pairwise distinct nonconstant names. For $Q=22$ the exception $Q'=14$ could have five directions summing to zero. Here $f=6,m=7$ and there is only one relation. In the exception all five original directions of $W$ sum to zero or $x+y$. In either case the common direction $t$ on coincidence is free over the same five signs. In a critical problem this is impossible since flipping all signs would preserve opposition and change an odd number of terms in a zero relation. We discuss this case for a violation of P with nonzero constant in §6.

\Section{private-4}{4}{Outside positions of the pair}{Outside positions of the pair}

First we show that $x,y$ have no AND ports. In R we already know this. In P suppose $y$ feeds an AND $N$ and block $N$ by the sign $-c$. We have critical equality at $Q-4\ge18$. We lose a name, $D$, $N$ and a reader of $N$ acting as a pass-through, with no other losses. In particular the first AND $M$ and its private affine argument $E$ remain and $x$ is now directly at the other port. For primary $E$ in the circuit on the section $M$ singles out the pair $s_E=c$, $s_x=-c$ since $D$ enabled on coincidence. This is impossible by the \ChapLink{ports}{17}{classification at this critical equality} in which every direct AND of two primaries singles out two equal signs. Now let $E$ be an auxiliary. Before $M$ the only affected position in the equations was at $D$.

In this critical equality case fixing $x$ to block $M$ is tight. Indeed, with a private partner we remove a name, $M$, the private definition and at least one reader. A permits no extra loss. For original $Q=22$ this follows specifically from the small-case classification at eighteen where such a port gives a negative quadruple and then a projection with a direct triple. By the \ChapLink{ports}{17}{classification}, §§1–4, taking into account \ChapLink{base}{18}{small remainders}, §1, for original $Q=22,24$ the given circuit contains an explicit direct negative quadruple through $x$. Since $E$ is a private auxiliary, the only applicable form in the list is $M=bR$ with $b=x$ and a private row $R$ on two primaries $u,v$ testing whether they differ. Indeed, in the switch the signal $R$ branches and in the other forms the only other possible private partners were an ordinary AND or another primary. Thus even in the original circuit $E$ was a private row on $u,v$ since the remaining rows and their names have not changed (two read primaries in a row unaffected by $y$ are the original direct primaries). The phases of the signs $u,v$ on the section are the same. By the previous section with $D,E$ interchanged, such an $E$ must enable on coincidence. This is a contradiction.

Here it is important to apply the classification to the very graph obtained immediately after one pass-through. If eliminating $N$ produced a pure XOR row outside the matrix, we can leave it in the ordinary graph. It plays no role in supplying $E$.

\Section{private-5}{5}{Deletion on the side of opposite signs}{Deletion on the side of opposite signs}

For now assume the exception at $Q=22$ is unavailable. If for five directions summing to zero the constant term on the side of opposite signs does not give a unique accepting point, the usual lower bound also holds. Write $a=l_E+p_E-2\in\{0,1\}$, let $d=1,2$ count the outside positions of the pair and $h$ the readers of $M$. On the side of opposite signs set $M=0$. Deleting $D,E,M$ removes $5+a$ units including $x,y$. Subsequent marks from all reads of $M$ and from the $d$ outside positions on substituting the pair give
\[
                      h+d+a\le 3 .
\]
There is no debt in the system. After deleting the private rows all remaining auxiliaries have degree at least two and all widths are at least three. No other row contains both $x,y$ by the prohibition of a shared pair. For primary $E$ the quantity $5+a$ counts the loss of a name in place of its definition cost. All external reads of $x,y$ are at XORs. For $h+d+a=3$ there are no single blockings or branchings of marked constants.

The cases $h=2$ or $a=1$ are immediately impossible. Both have $d=1$. First substitute only $M=0$. Its readers are distinct and all act as pass-throughs. Indeed, a single blocking bonus is forbidden. If $t$ is the sole outside port of the pair, it is not at an AND and the only possible meeting with a mark from $M$ is $M\oplus t$. After full substitution such a constant cannot go to the second reader of $M$ at a blocking port without a shortening. Indeed, at equality it is private and the second reader is then an AND with direct $M$ and $M\oplus t$, which we can rewrite as a single table on $M,t$. Thus for $M=0$ alone all readers act as pass-throughs. After passage the inessential bit $t$ is still present. At an external port this follows from passage and for a port in a row the row has stayed the same. In particular deleting the private output row $E$ could not have dropped this port itself since there are no shared leaves. An external port may have multiplied. By the \ChapLink{free}{14}{free bit rule}, §1, we can now remove at least two units for $t$ besides the name. If it occurs in the system, a column exchange suffices even before normalization since the responding auxiliary has at least two positions. This gives a contradiction.

Thus $h=1,\ a=0$. If $E$ is a primary it is invariant under flipping $x,y$ together. Otherwise $E$ has two nonprivate leaves. If they are primaries, $E$ is invariant under flipping $x,y$ together. If both are auxiliaries and $E$ changes, then $I(E)$ contains exactly one outside position of the pair. The \ChapLink{cycle}{30}{cycle analysis} excludes this case. Application of that lemma here needs only §§1–3 of the present chapter, before the analysis of the number of outside ports. Thus henceforth $E$ is always invariant under the simultaneous flip.

In the phase of coincidence the $m-2$ remaining signs $W$ have rank $f-2$ and their directions are distinct and nonconstant. For $c+\sum W\ne0$ the answer is sensitive to the common sign. Such assignments exist on every hyperplane of $W$ since $m-2<2(f-3)$ by $k\ge5$. On this side $E$ is nonconstant since otherwise $M$ would simplify. Choose a sensitive assignment with $E=0$. On substituting $M=0$, the output part after deleting $D,E,M$ and receiving equal signs at the outside positions of $x,y$ must depend on their common bit $t$ on this assignment. With opposite signs, when $M=0$ always holds, it must be independent of $t$.

In particular this common bit is present in both circuits after identical contractions that do not use phase identities. The domains of admissible $W$ on the two sides may differ here. We need dependence only in the circuit on coincidence.

First suppose the reader $T$ of $M$ is blocked at $M=0$. Its second argument is neither $x$ nor $y$ by the exclusion of ANDs just proved. We have two of the three allowed positions for $T$ and its continuation. Thus $d=1$ by the marks. On both sides set $M=0$ and perform structural contractions identical up to phases by passing through or removing constants and dead positions without using specific functional identities. If the process gives another deletion then on the opposite side it suffices to remove at least one position due to $t$. If it does not, remove two by the free position method. Indeed, $t$ remains in the normal circuit since with equal signs the same contractions leave dependence on $t$. It is not itself the output on the opposite side. Both variants are impossible.

Suppose $T$ acts as a pass-through at $M=0$. If $T=M\oplus y$ up to phase and $d=1$, replace $M$ by $E$. For unequal $x,y$ at each assignment of $W$ in this phase both values of $T$ are already admissible and give the same answer. On coincidence $M=E$. This is a shortening.

Now after passage through $T$ we can remove at most two gates due to $t$ and normalization. As in the preceding case normalization up to phases leaves $t$ in the graph, so any savings from it contradict the two deletions for $t$. In particular we can contract all internal auxiliaries of degree two without simplifications. All remaining rows have width at least three. If $t$ now has at least three positions, the marks on substituting a constant suffice. If an AND port appeared, it arose from the pass-through $T=M\oplus y$ at $d=2$, with the second original port in an XOR or row. Thus explicit blocking gives a bonus beyond the two marks. One or two reads in rows and XORs remain.

Apply the argument of §1 \ChapLink{free}{14}{on a free bit}. We recall the check since here dependence in one phase on one assignment suffices. Move private matrix outputs with a port at an XOR outside as trees. If a position remains in the rows, a nonzero column for $t$ gives a responding $B$. Setting $B$ to a constant and exchanging its column for $t$ gives one unit for each position of $B$. With two positions the sole external port of $B$ leads to an AND and blocking gives the third deletion. The signal $B$ itself cannot be the answer on the opposite side where the common bit is free and does not affect the answer. If $t$ is absent from the equations, write $H=t\oplus L$ in the XOR block containing it with the earliest root. Two occurrences in one block are impossible by sensitivity on coincidence for $M=0$. Thus in the graph $L$ is independent of $t$. Choose $t$ to set $H$ to the required phase, removing the last XOR and at least two readers or one AND with a continuation. In all cases three deletions are impossible. This gives a contradiction.

\Section{private-6}{6}{Five signs in the exceptional projection}{Five signs in the exceptional projection}

There remains $Q=22$ with opposite signs costing eight and five directions of $W$ summing to zero in projection, with just one point accepted. In a critical problem this is impossible by parity. In a violation of P there is exactly one relation among seven signs, on all seven or on the five in $W$. We have $I=6,\ G=10$ or $I=7,\ G=9$. By §1 a primary is repeated since $x,y$ have an outside position. By $\beta\le5$ at most four extra reads belong to auxiliaries. By \ChapLink{prices}{3}{§4 on the linear part} we can compute them by an ordinary circuit. First use the count of positions in the system. When passing to small problems we may also switch to an ordinary circuit after assigning constants. Our assignments will leave ordinary circuits or systems with $\beta\le4$ after removing repeated pairs, normalizing and checking the necessary number of names.

\textbf{A relation on five.} Both signs $x,y$ are independent of the others and of each other. Each has an outside position. Otherwise $x$ feeds only $D$ and at $E=0$ the answer would be independent of $x$ although the sum of the other signs with the constant cannot vanish on a hyperplane since $m-1<2(f-2)$. Here $E$ is independent of $x$ and nonconstant. The same holds with $x,y$ interchanged.

In the exception $c$ equals the product of the five signs $W$. Set $s_x=s_y=c$ simultaneously. We remove four positions by marks. Each name is read twice and in the common row two assignments leave $D$ constant and give a mark at $M$. The remaining test is for zero sum of the five signs without constant term since $c+2c=0$. After common orientation this is weight four on an even five-tuple. With five names available we have at most five gates and with four names at most six. We need six and seven respectively by the \ChapLink{fivebits}{12}{bounds for five signs}, §1. The odd number of accepting points prevents reading fewer than four.

\textbf{A relation on seven.} Normalize the product of the seven signs to one. For opposite signs the product of the five is $-1$, so $c=-1$. Choose $x$ with an outside position. For $s_x=-1$ the constant term becomes one and the product of the remaining six is $-1$. We must single out a unique plus on an odd six-tuple. At least two gates have been removed. For $I=6$ only five of the six names are available and eight gates do not suffice by the corollary of §1 of the same bounds. For $I=7$ exactly seven gates must remain and all six names are read once. In both cases the read rank after the restriction is at least five since no simultaneous flip of a nonzero even number of signs is a period of the test for a unique plus. This also verifies the condition on $\beta$ when passing to ordinary circuits.

For $I=7$ already in the original system $\beta=3$, so we can immediately expand the rows as XOR trees preserving all primary multiplicities. Both readers of $x$ are XORs by §4. On $s_x=1$ after the same two pass-throughs we obtain on an even six-tuple the test for equality of all six signs. The graph with six private primaries is the same up to phases.

Neither graph can have a bottom XOR by the absence of a period on a pair. A bottom AND must distinguish $++$ from $--$ on its pair. For equality take the other four signs positive, and for a unique plus take one plus outside the pair. After passage through $D$ the gate $M$ receives $y$ directly. The partner $E$ must also be a direct primary since otherwise among its purely affine ancestors there would be a bottom XOR. If this port arose in the second pass-through, the original $E$ was an XOR of two primaries with shared leaf $x$, excluded by §2. Indeed, on expanding the pure rows, a single XOR with primaries at both inputs and an output to $M$ gives a three-term row directly. Thus the second argument was a primary from the beginning. On passing between the two graphs exactly the phase of $y$ at $M$ reverses. On one side it then fails to distinguish $++$ from $--$. This is a contradiction.
\Chapter{cycle}{30}{A cycle in the support of a linear input}{V}{Inputs to the first AND gate}

Retain the assumptions of the \ChapLink{direct}{22}{main step}, the \ChapLink{degree}{24}{degree bounds} and the conclusions on \ChapLink{branch}{28}{branching arguments}. Denote the first AND by $M=DE$, with blocking phase $D=0$. A private auxiliary output has one defining row of its own in the equations. Call its terms other than the output itself leaves. Let their number be $l$, including $p$ private primaries. For a private primary as a separate argument put $l=p=1$. A row is narrow if it has width three and no private primaries.

We exclude the following cases.

\Point{1.}Output $D$ is private, its row is $D=U+V$ with two auxiliaries and all other rows of $\mathcal I(D)$ are narrow. Argument $E$ is private, $l_E+p_E\le3$ and all rows of its support except its own are narrow. If $E$ is a primary we are in P. If $E$ is on two primaries, assume additionally that the shift flipping their pair changes $D$. The application to this pair uses only §§1–3 of the \ChapLink{private}{29}{analysis of a private pair}.\par
\Point{2.}The same conditions on $D$ hold, but in R for odd $D$ we drop the requirement that the other rows in the support of $E$ be narrow. We retain privacy of $E$, $l_E+p_E\le3$ and the condition on the change of $D$ if $E$ is on two primaries.\par
\Point{3.}In R the argument $D$ branches and is even, $\max N(D,i)=4$. Argument $E$ is odd, private and on two nonprivate leaves.\par

In R no first AND has direct primaries and any feed of a primary to a later AND must be private. When recomputing $E$ below while preserving its value only for active $D=1$ we will use available auxiliaries and primaries already read. Recompute it as a sum of two or more bits at the old position. If the sum is shorter, direct savings suffice. If the cost is the same, $M$ remains a first AND without direct primaries and there are no new obstructions. Indeed, an obstruction would require a direct pair of primaries at a first AND or a switch with direct primaries at first ANDs. For even $D$ the labels are unchanged since only a phase or the term $D$ changes. For odd $D$ the gate $M$ itself still rules out LA. Thus all restrictions for a minimal violation of R apply to the recomputed circuit. Minimality guarantees retention of the number of previously read names. Contracting auxiliaries of degree two removes no primary positions since a repetition would give a simplification.

\Section{cycle-1}{1}{Structure of the support}{Structure of the support}

Let $I=\mathcal I(D)$, $r=|I|$. In cases 1 and 2 the defining row $i_D$ contains two auxiliaries besides $D$. In case 3 by §3 on a branching argument we have $r>1$ and the row $i_D$ with $D$ contains at least two other auxiliaries. The remaining rows of $I$ have at least two auxiliaries by the exclusion of a branching pair. All primaries in $I$ are read twice.

There are at least three distinct primaries with odd multiplicity in $I$. For branching $D$ we already checked this. For private $D$ a constant or literal is impossible by minimality, and for two primaries we could redefine $D$ on them for one XOR, giving third positions to primaries already read twice. These primaries were outside the defining row of $D$ so replacing it only adds positions for them. This rewrite preserves all affine values at ports, so §6 \ChapLink{ports}{17}{on primary ports} also applies.

In the notation of \ChapLink{multi}{23}{simultaneous assignment of rows} we have $b+u\ge1$ by counting auxiliary positions. In cases 1 and 2 we have $s=r+1-2b-2u$ and in case 3 we have $s=r+2-2b-2u$, and in all cases
\[
                   F_{\mathrm{lin}}\ge -2+b+2u+Z .
\]
For $b+2u\ge2$ we obtain a contradiction, using also the variant with $b=2$ in the equality case. The same argument excludes strict slack or exact equality in the presence of excess degree of a member of $X$ other than $D$ or a repeated primary name. Thus $b=1,u=0$. We have exactly $r$ auxiliary names besides $D$, each occurring twice in $I$, with exactly two in each row. Form a graph with these names as vertices and rows as edges. It is a simple cycle since a repeated edge would give a repeated pair and the sum of the rows of a separate component without $D$ would give a zero row on the left of the matrix. Each edge except $i_D$ is labeled by its own twice-read primary. In cases 1 and 2 $i_D$ has no primary label and in case 3 it has such a label besides $D$. All auxiliaries of the cycle except possibly the single boundary auxiliary have degree three.

By §2 on simultaneous assignment, since the initial slack is $-1$, when fixing the primary labels of the cycle both phases cost four at all prefixes. By \ChapLink{network}{5}{§5 on a sequence of assignments} these labels are independent, $D$ can have only equal numbers of colliding pairs of the two phases and all such pairs lie outside the labels of the cycle.

\Section{cycle-2}{2}{Absence of collisions}{Absence of collisions}

In case 3 there are no collisions by §2 on a branching argument. In case 2 there are none by odd parity of $D$. For case 1 observe that a single auxiliary leaf of $E$ with any number of primary leaves is impossible since the support of such a leaf would consist only of narrow rows and its internal occurrence in $E$ makes it branch.

Suppose there are collisions in case 1. On the blocking side at least one of the pairs cancels. Delete any row in $I$ other than the defining row, together with the column of $D$, as in direct assignment with $N=3$. We also lose the defining row of $E$ (or its name for a primary) and the continuation of $M$, for a total of five or six. If $E$ is a primary, then $p_{\mathrm{rel}}=e_E$ by tight primary blocking, where $p_{\mathrm{rel}}$ denotes parity of relations. Thus $E$ belongs to no collision of $D$ since together with a pair of the other phase this would give an even relation through $E$.

If $E=x+y$ on primaries, we already know that flipping these two together changes $D$. Thus every collision of $D$ includes exactly one of these two names. At least one of them is among the cycle labels since these express $D$. Collisions avoid the labels, so pairs of both phases are impossible.

In the other cases if the canceling pair is unread, we can drop it to recover six since the originally read names span the space. If it has reads, finish fixing the pair to remove at least one additional name. This already suffices for $l_E=3$. If $E$ is on two auxiliaries or is itself a primary, we remove a name of the canceling pair and at least one position besides the previous five. Indeed, all deleted rows contain only primaries among the cycle labels and the canceling pair is disjoint from them. All widths are unchanged except for the defining row of $D$, which contains no primaries. On deleting rows for $D$ and $E$ some auxiliaries may acquire degree one. To check that this does not affect the count, for now fix just one name of the canceling pair and leave equal occurrences in the same row uncanceled. The widths are at least two. Delete dead rows without losses and then normalize as usual. We can finish assigning the other names and positions of the canceling pair by the usual rules. Thus we have a strict improvement at cost six. There are no collisions.

\Section{cycle-3}{3}{Giving up a port}{Giving up a port}

Require blocking of $D$ on the primary labels of the cycle. All other conditions for \ChapLink{multi}{23}{simultaneous assignment} with absorption hold and we need to gain one unit from the continuation of $M$. If $E$ has a leaf outside $I$ or a boundary leaf, give up this very port before processing the others. For a private primary we can immediately remove the name and obtain slack. An ordinary primary retains degree one, an auxiliary two and a boundary auxiliary also retains both temporary ports. If $E$ is an auxiliary output, keep its row outside the system. Its $l_E-1$ XORs can pay for all marks from the other leaves of $E$ and if another leaf is unmarked the gain is only greater. Joint assignment is now paid for with absorption of $M$. At equality all leaves except the discarded one are marked, hence invariant under shifts of the triples. By §§4–5 on simultaneous assignment only the discarded signal can interfere, and with at most one triple. This is impossible.

There remains the case where every leaf of $E$ is a primary label of the cycle or an auxiliary in $X$. Each such auxiliary has only two positions in the cycle and a port at $E$. This excludes a primary $E$ since it would be private. If both leaves of $E$ are primary labels, flipping them together preserves $D$, contrary to the condition in cases 1 and 2. In case 3 the sum of two primaries cannot be odd.

If all three leaves of $E$ are primaries, apply the \ChapLink{ternary}{27}{analysis of three primaries}, variant 2, with $D,E$ interchanged. We verify absence of collisions for $E$. In general for a private row with $l\ge3$ and $\max N\ge3$, such a representation by a pair with at least one member read saves one XOR while adding at most one new name, thus decreasing $(V,G)$. In R admissibility of this rewrite follows from §6 on ports since the outputs of the system have the same values and the new primary occurs only in a pure XOR. Both costs are at least four since otherwise a direct assignment for three suffices. If both members of the collision were unread, on the side of cancellation we reduce a cost of at most eight by six by erasing this pair. The projections of the read names determine its common direction by the original full rank. The same three deletions suffice, a contradiction. This checks the last assumption of the analysis of three primaries.

\Section{cycle-4}{4}{How many labels remain}{How many labels remain}

We need an auxiliary leaf $U_i$ in $E$ with distinct primary labels on both incident edges. These labels must be outside the leaves of $E$. We also show that $s\ge5$.

For two auxiliary leaves with no third leaf, each of the two arcs between these vertices contains at least three primary labels. Summing the equations along an arc gives the sum of its endpoint names equal up to phase to the sum of the labels since the internal names occur twice and $D=1$ is fixed. With at most two labels when $D=1$, we can replace the sum of the leaves by a sum of fewer than three primaries with a phase, using a constant, a literal or a pair of read names. In the last case this gives a third read of a twice-read label and in the first two an explicit simplification. With two auxiliaries and a third leaf that is a primary label $a$, add $a$ to each arc, canceling on repetition. Just as before at least three primaries remain on each arc after this operation. Their total number is $s$ since $a$ moves from one arc to the other. Thus $s\ge6$. We can choose $U_i$ not incident to the unlabeled edge $i_D$ since in this case the two leaves cannot both be endpoints of this edge. The edge $a$ is adjacent to neither leaf since otherwise we could immediately replace $U_i+a$ by the neighboring vertex with a phase and shorten $E$.

With three auxiliary leaves no two can be adjacent since otherwise their sum at active $D$ could be replaced by one available primary or a constant. Thus $r\ge6$, $s\ge5$. At least one of these leaves is not incident to $i_D$.

Suppose only one auxiliary leaf $U_i$ remains in $E$ along with one or two primary labels. This is variant 2 or 3. If any of these labels occurs on an edge at $U_i$, replace the sum of this leaf and the label by the other vertex of the edge on $D=1$, shortening the circuit. If one label occurs on the second edge from $U_i$ in either direction and the first edge also has a label, replace the sum of $U_i$ and the second label by the sum of the vertex two edges away and the first label. This gives a third read of the first label at the same cost.

In variant 3 all edges have labels and $s=r$ is even by parity of $D$. A label of $E$ can be neither first nor second along either path, so $r\ge5$ and even $s\ge6$. In variant 2 the number $s$ is odd. If $U_i$ is incident to the unlabeled edge, on $D=1$ replace it in $E$ by the other endpoint $V$ of this edge with the required phase. Now $V$ has at least four positions, two in external private rows $D,E$. Contracting at $U_i$ preserves both since the second row of $U_i$ could not have contained $V$ because of the already shared pair. This contradicts the \ChapLink{degree}{24}{degree bound for two outputs}. Odd parity of $D$ preserves the absence of LA here. Thus two edges with primary labels meet $U_i$. For $s=3,\ r=4$ any further label would be second along one of the two paths. Thus here too $s\ge5$ and we have chosen the required vertex.

\Section{cycle-5}{5}{Merging at the chosen vertex}{Merging at the chosen vertex}

Denote by $x,y$ the labels of the two edges at the chosen $U_i$. Both primaries are read twice and each has one position outside $I$. Use the pair rule \textbf{before} assigning the other primaries. Fixing both letters for six gives slack two compared with the usual cost of eight, retaining all ports. This gives $F\ge1,\ F\ge Z$ and fixes at least three primaries, already excluded.

For a merge at cost at most four the column of $U_i$ is absent outside $I$. In $I$ add the two corresponding rows and for now leave $U_i$ unrestored. The known sum $x+y$ now suffices for these rows. In the proof via the Schur complement in §1 on simultaneous assignment this is ordinary elimination of a column with two positions. Indeed, in the minor on $I,X$ add these rows and then expand the determinant along the resulting unit column of $U_i$. The second minor is completely unchanged. If $D$ is on one of these edges it remains in the new row and is still determined by the sum of the entire cycle. After assigning the boundary signal all members of $X$ except $U_i$ have constant values. Back substitution in one of the two rows expresses $U_i$ as $x$ with a constant phase.

Replacing two direct requests for primaries by their sum recovers one unit since the two positions of the pair in $I$ and one lost name give $2+1-4=-1$ in place of $-2$. This exactly covers the loss of the mark at the port of $U_i$. The other leaves of $E$ are marked. At whichever of the remaining $s-2\ge3$ primaries to be fixed determines the phase of $D$, require blocking. The sum $x+y$ alone does not determine the phase of $D$. With absorption we have $F\ge Z$ and when forced to take the other phase we have $F\ge Z$ and $F\ge1$. We specify how to restore the port in the latter case. We know that we need to retain all ports immediately after assigning the primaries, before normalizing the remainder. At once add one ordinary outgoing port to the merged name in place of $U_i$ in $E$. It is unmarked for now, accounting for the one lost mark. Then count this port like any read of a primary even if it is eventually set to a constant. Compute its phase correction after restoring all other columns of $X$. On absorbing $M$ we can simply discard this port since any value of $E$ works. This is precisely the case with an initial pair considered in \ChapLink{multi}{23}{§6 on simultaneous assignment}. The port of $U_i$ now depends only on constants and the common bit of the first pair. It is invariant under shifts of any triple of singleton groups. This gives a contradiction and completes the analysis of the cycle.
\Chapter{first}{31}{Choosing the first AND gate}{V}{Inputs to the first AND gate}

Assume the \ChapLink{direct}{22}{main step of P or R}. There is a nonlinear gate since otherwise every shift in some hyperplane would be a period of the answer, impossible by the lemma on periods. Choose an arbitrary first AND $M=DE$, including all pure XORs in the system. For a private auxiliary output retain the notation $l,p$ for the number of leaves in its defining row and the number of private primaries there. Its degree is two and
\[
          N=l+p\quad\text{for its own row},\qquad
          N=w_i+p_i\quad\text{for the other rows in the support}.
\]

\textbf{Conclusion for P.} Both arguments of every first AND are direct primaries.

\textbf{Conclusion for R.} Both arguments of every first AND are even auxiliaries. At least one admits a direct assignment of cost six with tight blocking of $M$, without collisions. The other argument then either branches and retains all other outputs or is private with deletion of its row and any private primaries in it paid for on blocking. We allow the two refinements of direct assignment from §2 \ChapLink{branch}{28}{on branching arguments}. If the blocking $D$ has another external port, then $d_D=3$. Gate $M$ has one reader. There are no additional blockings or branchings of marked constants.

\Section{first-1}{1}{Branching and direct primaries}{Branching and direct primaries}

By the \ChapLink{branch}{28}{analysis of a branching argument} we have already excluded branching of an auxiliary in P. In R such an argument is even and the indicated tight blocking exists. If the second argument also branches, it too is even. If it is private and odd, this is case 3 of the \ChapLink{cycle}{30}{cycle analysis}. Thus it suffices to consider first ANDs without branching auxiliaries. In R these have no direct primaries either.

In P suppose one argument is a primary $E$ and the other a private auxiliary $D$. The defining row of $D$ does not contain $E$. Otherwise we could permanently substitute the enabling value of $E$ in this row since $D$ is used only at $M$. This would shorten the computation by at least one XOR. Now $E$ is private too since otherwise blocking it would remove its name, two positions, the continuation of $M$ and separately the definition of $D$. Even if its second position is in the equations, the remaining rows have width at least two so we can delete unnecessary rows without loss. If $\max N(D,i)\ge4$, by the \ChapLink{collisions}{25}{collision analysis} $D$ has no collisions. Thus blocking it removes at least six including the name $E$ and the continuation of $M$. At equality this is a forbidden \ChapLink{block}{26}{tight blocking}.

Hence $\max N(D,i)\le3$. Blocking the primary $E$ lets us remove, besides this primary, $M$, its continuations and $l_D-1+p_D$ for the partner. Thus $l_D=2,\ p_D=0$. Exactly one auxiliary leaf of $D$ is impossible. Otherwise its support would consist entirely of narrow rows since the sum of the other rows in the support of $D$ would give just this leaf on the left of the matrix. The leaf itself branches by normalization, contradicting \ChapLink{degree}{24}{existence of a distinguished row}. With two primary leaves apply the \ChapLink{private}{29}{analysis of a private pair}. With two auxiliaries we have case 1 of the cycle analysis.

\Section{first-2}{2}{Merging at a private even argument in R}{Merging at a private even argument in R}

Suppose both arguments are private auxiliaries and $\max N(D,i)\ge4$. Consider the possibility left in R in \ChapLink{collisions}{25}{§3 on collisions}. Argument $D$ is even and has one collision $u,v$. On coincidence $D=1$ and $M$ passes through $E$. The cost is four, all bounds are tight and we get critical equality. In passing to it the only deletion in the external circuit is $M$. All other ANDs remain and structural contractions implement pure pass-throughs in the matrix. Choose one of the originally read names as representative of each read group.

We show that this graph has no obstruction. Consider any direct primary read at an AND. It could not have arisen by bypassing $M$ since then in the original circuit on the side $D=1$ a primary with the required phase would suffice in place of $E$ and on $D=0$ its value would be immaterial. This would save the private row of $E$. Other new feeds of a primary $a$ to an AND could have arisen from an affine signal $A$ in direction $a+D$. Indeed, agreement with $a$ itself in the original circuit would mean a direct wire. If $A$ branches, it is an odd auxiliary at an AND input, forbidden even with a nonlinear partner. If it is private, we can replace its row by the definition $A=a+D$ at the same cost. The columns of private $A,D$ have their unique positions in different rows, so the old row of $A$ did not contain $D$. Now $D$ branches with one collision and an outgoing port to an AND, contrary to \ChapLink{collisions}{25}{§1 on collisions}. Stability under this change follows from §6 \ChapLink{ports}{17}{on ports} since all affine values at ports stayed the same.

Thus every direct primary read at an AND was already direct up to the choice of representative of the merged pair. If both members of this pair were read, one name had already disappeared in the row dropped since otherwise the mandatory loss of a name on merging would give a fifth unit. All other reads belong to its second name alone. The original direct feeds into ANDs are private with no other positions of these primaries. An identification with an auxiliary creating extra positions of such a primary would require an occurrence in the system, which it lacks. Two direct feeds into one AND are also impossible. Thus neither feature of an obstruction occurs.

By R in smaller rank the remainder has LA. Restoring $D$ gives the old labels on all affine ports since $D$ is even. For even $E$ we restore the labeling throughout the circuit. For odd $E$ there is exactly one error at $M$, whose output has label one. By \ChapLink{ports}{17}{§7 on primary ports} we can bypass $M$, giving a contradiction in either case.

\Section{first-3}{3}{Two private outputs}{Two private outputs}

Consider either of the two private auxiliaries, say $D$, with $\max N(D,i)\ge4$. By \ChapLink{collisions}{25}{§§2–3 on collisions} and §2 above it has no collisions. Blocking $D=0$ gives at least
\[
                  \max N(D,i)+1+(l_E-1+p_E)\ge6 .
\]
We have removed $D$ by direct assignment, the continuation of $M$ and the private row of $E$ with its private primaries. The separate defining row of $E$ is outside the support of $D$ since both columns are private. Thus the substitution is valid and all remaining widths are at least two. The defining row of $D$ may acquire width two if a different row was dropped. Equality is necessary. In P we obtain a contradiction by the \ChapLink{block}{26}{lift on blocking}. In R argument $D$ is even by \ChapLink{branch}{28}{§1 on branching arguments}, where the conclusion for tight blocking of an odd argument applied to private arguments too.

We check parity of $E$ in R. We have $l_E=2,p_E=0$. If $\max N(E,i)\ge4$, parity follows by the same reasoning. Otherwise an odd $E$ has two auxiliary leaves. Two primaries would give an even $E$ and §1 forbids a single auxiliary. All other rows of its support are narrow and there is at least one, so $\max N(E,i)=3$. An odd $E$ has no collisions. Blocking $E$ would give $3+1+l_D-1+p_D$ and at six is again excluded by odd parity. Thus $l_D+p_D\le3$. There remains case 2 of the \ChapLink{cycle}{30}{cycle analysis} with letters interchanged. The argument $D$ cannot be on two primaries since then $\max N(D,i)=l_D+p_D\le3$.

Finally suppose both sides have $\max N\le3$. Then $l+p\le3$ and outside the defining rows all rows of the supports are narrow. If either argument is a private XOR of a pair of primaries apply the \ChapLink{private}{29}{analysis of such a pair}. If either has two leaves, both are therefore auxiliaries and case 1 of the cycle analysis applies. There remains $l_D=l_E=3$. By the end of §3 of the cycle analysis neither has collisions. Blocking either removes $3+1+2=6$. Again the \ChapLink{block}{26}{lift of one triple} applies in P and both arguments must be even in R. This proves the conclusions.
\clearpage\pdfbookmark[0]{VI. Completing the induction}{part-VI}
\Chapter{obstacle}{32}{Even blocking and the appearance of a negative quadruple}{VI}{Completing the induction}

Take the critical case R of the \ChapLink{all}{1}{main step}. The given network satisfies the port condition and has no LA labeling. By the \ChapLink{first}{31}{choice of a first AND}, all first ANDs have even arguments, no odd branching signal of the system feeds an AND and a branching auxiliary argument of a first AND has no collisions.

Block the first AND $M=qE$ by a tight direct assignment on $q=0$. There are no collisions. A possible second external port of $q$ then acts as a pass-through, $M$ itself is private and its reader $T$ passes through the second argument. Discard only the port of $E$ at $M$ and if necessary the private defining row of $E$. When giving up the port we may contract at $E$ before direct assignment. If we delete a private row with private names, we have paid for losing them. The two marks from $q,M$ have nowhere to meet. Indeed, before a meeting they would already have bypassed gates acting as pass-throughs where the mark dies, or produced a single new constant at the expense of an extra blocking. If the reader of $M$ were a gate on $q,M$, a single table could replace both gates. Besides $T$, one ordinary gate $U$ may act as a pass-through due to $q=0$.

\Section{obstacle-1}{1}{Structure of the pass-throughs}{Structure of the pass-throughs}

Suppose the exact projection has an obstruction. Among all ports of primaries directly feeding ANDs mark the changed ones, namely those that were indirect in the original circuit.

\Point{1.}An affine signal passing a primary $a$ through to an AND for $q=0$ without agreeing with a primary has direction $a+q$ and hence is odd. Such a signal is private by \ChapLink{branch}{28}{odd assignment} and we could replace its row by $A=a+q$ without adding a primary. Indeed, we obtained $a$ in projection by contractions without new names. Replacing a private row by an explicit XOR preserves all other values and does not increase cost. We can replace all such private outputs together since each has its own unique row and a column with a single position. By \ChapLink{ports}{17}{stability}, §6, the violation of R persists. Each such row gives a separate outgoing port of $q$ besides $M$. At least one position of $q$ must remain in other rows by invertibility. By the \ChapLink{degree}{24}{degree bound}, §2, with two outgoing ports the total degree is at most three. Thus only one such correction is allowed and it excludes $U$. This also applies to a correction at an input of $T$ if $T$ is an AND. If $T$ is an XOR, its affine input could have changed by $q$ through the contracted system even without such an explicit row. We allow this bit freely.\par
\Point{2.}If $U$ passes through to a primary position after contraction, it could not have been a first AND since its second input would have been odd. An affine XOR before $U$ is covered by item 1. Thus $U$ on this wire needs $T$ as an ancestor and can only further change a port carrying the same signal as $T$ passes through. The other possibility for $U$ of type AND without ancestor $T$ is passing through an even wire.\par
\Point{3.}Thus besides pass-throughs using $T$ there can be at most one correction of a primary argument of an AND. Positions using $T$ to pass through a primary carry the same name on $q=0$. If a primary read twice in the obstruction is read directly at an AND, this read must be corrected in the original circuit. Otherwise the only read at that same direct port could not have produced a second port. In particular such a primary could not enter the system either since the read was private.\par

A change in the signal at an input of an XOR retained after assigning $q$ does not itself count as a correction of a primary AND input.

If $T$ is an AND, its second input cannot be a direct primary. Indeed, its partner $M$ is private, which would give a \ChapLink{ports}{17}{tight blocking of a primary}. When $T$ passes through a primary up to phase and its second input is an affine output, an AND would require spending the correction of item 1 on this input. There is no other such correction or $U$ in this case. If $U$ precedes $T$ on the path of the primary passed through, item 2 already excludes $U$. Thus \emph{in the presence of a separate $U$ or a separate affine correction at a primary AND input, passage of a primary through $T$ is possible only for an XOR}.

\Subhead{A second reader}

Suppose a primary $b$ directly feeds an AND in the original circuit. Its partner $Z$ has at least two reads by the \ChapLink{ports}{17}{exclusion of tight blocking}, §7. The signal $Z$ itself is an AND or has an AND ancestor since otherwise we would have a first AND with an odd input. In particular $Z$ can be neither $q$ nor $E$ nor the private $M$.

Both reads of $Z$ survive. Indeed, among unmarked signals only the affine argument is lost on blocking at $M$. The other position losses in the system do not affect ordinary gates. External passage through $T$ or $U$ passes the second argument through to at least one position and no two paths from unmarked ports merge into one position. This also holds when $Z$ itself is one of $T,U$. In that case both reads pass to the transmitted signal. Thus in projection the partner of a direct $b$ has at least two reads. For this conclusion keep all external gates except explicit pass-throughs and $M$. We can leave newly pure XORs outside since R concerns the given circuit.

This excludes all forms \ChapLink{all}{1}{in R} except the switch.

\Point{\textbullet}For two pairs with four names read both arguments of each pair must be corrected since otherwise one of the single-use names in projection would have two reads. We cannot correct four distinct names.\par
\Point{\textbullet}In forms with a common AND on twice-read $x,a$ both these ports are corrected. We need $T$ and the sole affine correction. If $x,a$ also have a common OR, it would require a second read of the same private correction, which is impossible. If the selector is an XOR, then in $K=b(x\oplus a)$ the bit $b$ is direct since both possible corrections are used on other names. But its partner in projection has only one reader.\par

\Section{obstacle-2}{2}{What the other half requires}{What the other half requires}

In the switch on $q=0$ we have
\[
                 P=x\oplus a,\qquad J=x\neg P,\qquad K=bP .
\]
Orient the bits according to the circuit in projection. Here and below $P$ denotes the selector. The three read names $x,a,b$ with the fourth $h$ form a direct negative quadruple of the projection. Denote the other signs by $W$ and their sum by $S$. On $q=1$ the same three free changes remain at fixed $W$, each flipping one of $x,a,b$ together with $h$. On this half $S$ takes both nonzero values. Indeed, the rank of $W$ here is $f-4\ge2$ (potential $Q-16$) and the directions of these signs are all distinct and nonzero by the absence of collisions and constant primaries. The sum is not identically zero and simultaneous complementation preserves $q$ and reverses the sign of the sum.

The port of $x$ at $J$ is corrected by item 3 of §1. If the correction is affine, $J$ must have an AND ancestor, so $T$ participates in feeding $P$ to $J$ (there is no separate $U$). In the other cases the path of $x$ itself goes through $T$ by item 2. In both cases $T$ is inside the switch.

\textbf{Where information flows.} For fixed $W$ all information about $x,a,b$ reaches the continuation only through $J,K$. Indeed, after contractions for $q=0$ the switch lists all reads of these three names and $h$ is unread. Each unmarked output of the linear part except the port of $E$ at $M$ has passed through to at least one position. Its changes under the three specified shifts on $q=1$ are the same by affinity. Thus the outputs of the system have zero change outside the specified paths. The same argument applies to other ports of $E$ if present. Its only lost port before substitution leads through $M$ to $T$. The pass-throughs restoring the inputs of the switch have no other outputs since otherwise these extra reads would have survived. To distinguish the answers it suffices to require distinguishability on the wires $J,K$ before any changes in their continuation.

On $q=1$ each affine argument passed through for $q=0$ as a known linear form in $x,a,b$ with a phase differs from it by a constant. Indeed, the difference vanishes on $q=0$ and hence is zero or $q$. There is no such condition on the input $E$. Write
\[
                   E=\ell(x,a,b)\oplus e(W)
\]
on $q=1$, where $\ell$ is linear and $e$ is affine on the domain of $W$. Thus as $W$ varies there are only two possible tables of $(J,K)$ on arguments $x,a,b$ according to the bit $e(W)$.

\Point{\textbullet}If the product of the signs of the quadruple on $q=1$ is negative, then for $S\ne0$ we must distinguish majority values. The contribution is one sign determined by majority. Here the quadruple is already direct in the original list. Indeed, its product is constant on both halves and every relation through one name contains the entire quadruple by the three free changes. In particular $q$ is expressible through $W$.\par
\Point{\textbullet}For positive product the sum of the quadruple vanishes on mixed triples of bits and takes two opposite nonzero values on $000,111$. Thus for one nonzero $S$ we must separate $000$ from all other seven points and for the other we must separate $111$ from all other seven. For $S=0$ we must separate the pair of extreme points from all mixed points.\par

\textbf{One phase for both tests.} In the positive case for at least one value of $e(W)$ a single table $(J,K)$ distinguishes each extreme point from all other points. Otherwise each point requires exactly one phase of its own. In each phase we can separate one point while the other has the same code as a mixed point. Then $S=0$ is impossible and for all $W$ the sign $S$ equals $(-1)^{e(W)}$ up to phase. This contradicts independence of characters since $S$ has at least two distinct directions.

\Section{obstacle-3}{3}{Which port does $T$ pass through?}{Which port does T pass through?}

\textbf{Affine correction of $x$ at $J$.} The correction $x+q$ is private and there is no separate $U$. Then $T$ participates in feeding $P$ to $J$, so it could not have passed through $b$. Thus $b$ goes directly to $K$ and its partner has an AND ancestor or is itself an AND. By §1 both selector ports receive the same feed. Indeed, one read of the partner is at $K$ and the second must become the port of $P$ at $J$. We cannot additionally insert $T$ on the second branch since we already need it for the first to prevent $K$ from being a first AND. On $q=1$ write
\[
                       J=\neg x\,\neg P,\qquad K=bP .
\]
For $x=1,b=0$ both outputs are constant, ruling out majority. Singling out $111$ requires $P=xa$ at $b=1$. Indeed, at $111$ we need code $01$ since otherwise the code would be the same as for $110$. At the other points with $b=1$ the code $01$ occurs whenever $P=1$. Singling out $000$ requires $P=a$ at $x=b=0$.

If $T$ is an XOR, then $P$ is affine for fixed $W$, contradicting $P=xa$ on $b=1$. If $T$ is an AND, it cannot pass through a primary by §1 in view of the existing correction. Thus it passes through the selector itself from an affine input $x+a+d$ on $q=1$ where $d$ is constant. If blocking gives one, on $b=1$ there would be at least two ones in $P$. If it gives zero, the value at $111$ requires $d=1$, contrary to the requirement at $010$ when singling out $000$.

\textbf{Passage of $x$ through $T$ to $J$ without contributing to the computation of $P$.} Gate $K$ needs a nonlinear ancestor since otherwise the argument in place of $b$ is odd. Passage of $b$ through $T$ is impossible because the names differ, and passage through a separate $U$ without $T$ is impossible by item 2 of §1. Thus we need an AND $U$ on the wire of $P$. It excludes an affine correction to $b$. By §1 the partner of the direct $b$ at $K$ branches and also feeds $J$. This partner is $U$ since without $T$ the only way for the second input of $K$ to acquire a nonlinear ancestor was by passing through the selector itself. We cannot also insert $T$ into one of the two reads since it passes through $x$. On $q=1$ the selector is now constant. Only $b$ or only the signal from $T$ passes through and the latter is affine at each $W$ since $T$ is an XOR by §1. A single affine bit distinguishes neither majority nor a single point. Indeed, majority is nonaffine and no affine function can single out a point.

\Section{obstacle-4}{4}{Shared passage of $x$ through $T$}{Shared passage of x through T}

The remaining case feeds the output of $T$ to $J$ and to the gate computing the selector $P$. This XOR is ordinary since it has an ancestor $M$ and after contractions it is the only gate computing $P$. The two paths from $T$ and the two paths from this XOR to $J,K$ may contain one more gate $U$ acting as a pass-through. It can precede a branch or lie on one of its arms. There is no separate $U$ on the primaries $a,b$ by §1. We allow affine corrections to these bits.

\Subhead{When $U$ is an AND}

In the presence of $U$ the feed of $b$ is direct, $T$ is an XOR and its output is affine for fixed $W$. On $q=1$ the output of $U$ is constant.

\Point{\textbullet}If the feed to the XOR in place of $x$ became constant, the selector depends only on $a$ and in one phase of $a$ it blocks $J$. Here $K$ too is independent of $x$. But each $a$ requires dependence on $x$ for some $b,W$.\par
\Point{\textbullet}If the constant is at a separate port of $J$, then for $b=0$ we have only an affine bit or a constant. For majority and for singling out $000$ we must single out one of the four points on $x,a$.\par
\Point{\textbullet}If both ports of the selector became constant, only $b$ or the affine output of $T$ remains. If the constant is only at $K$, the direct $b$ would have a private partner $U$, excluded in §1.\par

\Subhead{Formulas for the other pass-throughs}

On $q=1$ denote by $X$ the bit on the distinguished feed of $x$ to $J$, taking it in the phase of the expression $J=x\neg P$ on $q=0$. If $T$ is an XOR, then $X=x\oplus E\oplus\mathrm{const}$. If $T$ is an AND, for one fixed phase of $x$ the bit $X$ is constant independently of $a,b,W$. Indeed, the second port of $T$ receives $x$ with a constant correction on this half.

Let the argument fed together with $X$ to $J$ be $\neg(X\oplus a\oplus d)$. At $K$ we have the same selector up to a correction $t$. All corrections are constant and
\[
          J=X(a\oplus d),\qquad K=(b\oplus v)(X\oplus a\oplus d\oplus t).
\]
Here $d$ also takes into account a possible difference between the feeds from $T$ to $J$ and to the XOR. For $t=1$ we need an XOR $U$ on one branch after computing $P$, so $v=0$ and $X$ is affine. For $v=1$ we need a private affine correction $b+q$, so $t=0$ and $X$ is again affine.

\Subhead{Positive product}

Take the common phase from §2. On $b=v$ the value of $K$ is zero and for $a=v$ we must distinguish both values of $x$. Thus $d=1-v$. If $t=0$, on $a=b=v$ we have code $(X,0)$ and on $a=b=1-v$ we have $(0,X)$. The zero code also occurs at mixed points $a=d,b=v$. Hence in each of the two cases with $a=b$ we need $X=1$ for $x=a$ and $X=0$ for $x\ne a$. Neither value of $x$ gives constancy, so $X$ is affine with coefficient one for $x$. But then on $a=v,b=1-v$ we get code $(X,1-X)$, which for one value of $x$ agrees with the code $01$ of the second extreme point. This is a contradiction.

For $t=1$ we have $v=0,d=1$ and
\[
                    J=X\neg a,\qquad K=b(X\oplus a).                          \tag{1}
\]
On $a=b=0$ the code is $(X,0)$ and on $a=b=1$ the code is $(0,1-X)$. The code $00$ occurs for $a=1,b=0$. In (1) with the common phase at $000$ we need $X=1$, at $100$ we need $X=0$ and at $111,011$ we need zero and one respectively. Thus $X=1-x$ on $a=b$. In the other phase of $e(W)$ the values of $X$ reverse and both extreme points give $00$, which fails for every $S$. Thus $X=1-x$ holds on $a=b$ for all $W$.

Consequently on $q=1$ the affine $E=X\oplus x\oplus\mathrm{const}$ is constant or equals $a+b$ up to phase. In the first case $M$ is redundant. In the second the direction of $E$ is $a+b$ or $x+h$ since the directions of the quadruple sum to $q$. We already excluded a branching $E$ with a collision at a first AND. Replace a private $E$ by the sum $a+b$ in the required phase. On $q=0$ the gate $M$ is blocked and on $q=1$ its value is preserved. Both names were read and now suffice for one row in place of the definition of $E$. At the same cost we obtain a second read of $b$, which had a direct AND port. Such a \ChapLink{ports}{17}{tight blocking} requires a direct negative quadruple through $b$. But every relation through $b$ must contain all four names by the three free changes and the four themselves do not form a relation.

\Subhead{Negative product}

On $b=v$ majority requires dependence on $x$ for $a=1-v$, whence $d=v$. In both phases of $q$ choose $a=b=0$, thus fixing the contribution of the quadruple. For $q=0$ we have $J=K=0$. For $q=1$ there are two cases.

\Point{\textbullet}If $d=v=0$ then again $J=K=0$.\par
\Point{\textbullet}If $d=v=1$ then $t=0$ and for $a=0,b=1$ we have $J=X,K=0$. The required majority gives coefficient one for $x$ in the affine $X$. Thus at $a=b=0$ for each $W$ we can choose $x$ with $X=1$. Then $J=1,K=0$.\par

In the first case feed zeros to the continuation on both wires, and in the second feed $J=q,K=0$. We may set all read names of the quadruple to constants from any admissible word of this direct quadruple. Indeed, by §2 for the given $W$ the bit $q$ itself does not change and all information about the quadruple reached the continuation only through $J,K$. The chosen codes for this $W$ were attainable with the required contribution of the quadruple. All former paths from $M,T$ and the selector XOR ended at $J,K$. If $U$ lies on these paths we remove it together with them, and if it lies outside them it remains in the continuation.

We have obtained a test of the sum of the remaining signs $W$ with a nonzero constant. The loss of $Q$ is ten, so ten deletions suffice for a contradiction by A and P in smaller rank. For $Q=22,24$ the remainder has potential twelve or fourteen and admits a flip of all signs, so the \ChapLink{small}{4}{small problems}, §§1,4, suffice. At fourteen the relation is even and hence has length four, and at twelve three independent signs remain. In both cases the cost $V_W$ is at least $Q_W-5$. We have removed at least three names $x,a,b$ and five gates, namely $M,T$, the selector XOR and $J,K$. With two constant wires we have two marks in the continuation even if they meet at one gate. For $J=q$ we have a mark from $K$ and also remove the private row for the affine correction $b+q$. We do not need it to compute $q$ itself since the name it defines is absent from the other rows. This gives ten units in both cases. The resulting contradiction excludes the last obstruction.
\Chapter{two}{33}{Completing R with labels from opposite sides}{VI}{Completing the induction}

In a critical violation of R without an obstruction all first ANDs have even arguments. Delete the first of them $M=qE$ by a tight direct assignment of even $q$ on the side $q=0$ as in the \ChapLink{first}{31}{analysis of the first AND}. We assume the cost is six and there are no collisions. The only lost outputs of the system are the port of $E$ at $M$ and possible positions of its private definition already paid for. Gate $M$ has a single reader $T$ passing through its second argument. By the \ChapLink{obstacle}{32}{exclusion of obstructions} and induction the resulting remainder has LA. As usual all surviving affine values have the same labels under simultaneous complementation.

The labeling lifts to all equations and gates except possibly two. To distinguish assertion R from a gate name we use the letter $R$ below only for the second AND on $q$. Write $T=M\oplus W$ or $T=(1\oplus M)W$ with phases. The label of $M$ is zero and the label of $T$ equals that of $W$. A violation is possible at $T$ of type AND for odd $W$. The second possibility arises if $q$ has another external read at an AND, $R=(1\oplus q)Z$ after choosing the output phase. Its label equals that of $Z$ and here too odd $Z$ may cause a violation. These labels are initially just formal labels obtained when restoring pass-throughs. Every read at an XOR already satisfies the rule since $q$ is even.

With a single violation apply the \ChapLink{ports}{17}{single-error argument}, §7. Indeed, cutting out the offending AND and treating its result as a formal input with label one gives the same answer on complemented primaries and the flipped formal input. On the blocking side of this AND, preserved by complementation, the same constant gives the correct answer on the given assignment and on its complement. Thus on the given assignment both constants give the correct answer. We can simply bypass the AND by a pass-through, which is impossible.

Consider two violations. Here $q$ has two external positions $M,R$, so $d_q=3$. There is only one position in the equations. The second input $W$ of $T$ has label one in the first labeling and $T$ itself is an AND. In this labeling $R$ and $Z$ also have label one.

\Section{two-1}{1}{Assigning $q=1$}{Assigning q=1}

We show that for $q=1$ there is a tight blocking of $R$ with $E$ passed through at $M$. Signal $Z$ can be neither a primary nor an auxiliary since otherwise $R$ would be a first AND with an odd input. Nor can it be $M$ itself by its label. Thus it is an ordinary gate with nonlinear ancestors. Put $N=\max_i N(q,i)$ for the original matrix. For $N\ge5$ the blocking is immediately paid for since the cost is six and we count a continuation of $R$. For $N=4$ we have $|\mathcal I(q)|>1$ by even parity of $q$. A private $Z$ gives another deletion. It cannot read $q$ since the two external ports are taken. If $Z$ branches, apply \ChapLink{branch}{28}{§3 on a branching argument} for such a partner with several rows. In that argument odd parity of $q$ served only to ensure absence of collisions for $q$, already known by the choice of the first blocking. In particular we have the same absence of slack for simultaneous assignment without absorption, at least three twice-read primaries in the support and the option of giving up one port of a branching external gate. Absorption uses the phase $q=1$, that is, zero on the input literal $1\oplus q$ of $R$. The triple lift would give a contradiction. Thus there is a tight blocking on the second side as well.

Hence $R$ has one reader $U$ passing through its second argument and $M$ passes through $E$. This allows the outputs of $R,M$ to meet at the same gate $U=T$ since on each side only one argument is marked for passage. Gate $R$ cannot receive $M$ directly as its second input or vice versa since two gates with a common input would simplify. The extra computation of $Z$, if deleted, had no other readers.

\Section{two-2}{2}{Why the second side also has LA}{Why the second side also has LA}

Suppose otherwise. By smaller rank the remainder contains an explicit obstruction. Every such obstruction has at least \textbf{two distinct} primaries directly feeding ANDs. Bypassing $U$ passes through only one and the same signal. Thus at least one of these inputs did not pass through $U$. Nor did it pass through with $E$ at $M$ since $E$ has label zero. Thus before substitution this port carried either the primary $x$ itself or an affine output in direction $x+q$. The latter is impossible. It would be odd and hence private by the \ChapLink{branch}{28}{exclusion of odd branching}. Redefining it through $x,q$ while preserving all signals would give $q$ three external ports, including one in a private row, and at least one defining position. Here $x$ was read since in the smaller circuit we use only names remaining after structural contractions. The row with $x,q$ survives contractions and both other ports of $q$ remain as well. Changing the linear part preserves the violation by §6 \ChapLink{ports}{17}{on ports} and now §2 \ChapLink{degree}{24}{on degrees} applies.

Finally the first labeling rules out a direct primary here unless the AND in question is $T$. Indeed, all ANDs except $M,R,T$ survive on the side $q=0$ and their inputs have label zero. At an AND $T$ a primary second argument would have a private partner $M$, giving a tight primary blocking already in the original circuit. Thus there is no obstruction and we have LA.

\Section{two-3}{3}{The difference of the two labelings}{The difference of the two labelings}

For $q=1$ lift LA with labels $0$ on $M,R$ (the first passes through even $E$, the second is blocked). Now both argument labels of $T$ are zero. If $T=U$, its inputs are $M,R$ and it too has label zero. Otherwise $U$ must be an XOR since in the first labeling it would receive an odd input from $R$. Thus it is restored by passage in the second labeling without a violation. If $Z$ was a deleted private gate, then for $Z=T$ all paths from $M$ go through $T$ to $R$, which is blocked for $q=1$, so we can replace $M$ by zero. In the other cases such a $Z$ could not have been an AND because of its label one in the first labeling, and we restore an XOR by addition. This preserves all other rules except the rule at $R$ itself, which we do not use.

Cut out $R,T$, making them formal inputs. All other rules hold in both labelings where $R,T,W$ had ones in the first and zeros in the second. For $W$ this follows from equality with the label of $T$ in the first labeling and the AND input condition in the second. Both output labels are zero. By the difference of the labelings, for any original inputs flipping $R,T$ together preserves the answer and changes $W$. The signal $W$ cannot have $T$ as an ancestor, so it changes on flipping $R$ alone. In particular the identity given by the difference of the labelings holds for arbitrary values of the two new formal bits, even those unattainable in the old circuit. If $R$ had no influence on $W$, we would already have a contradiction. Replace $R$ by zero everywhere. For $q=1$ this is the original value. For $q=0$ we have $M=0,T=W$ and changing $R$ induces the same change in $T$. The answer is preserved. This shortening excludes the last violation and completes the proof of the critical case of the main step. Thus a counterexample to the four induction statements must be noncritical.
\Chapter{five}{34}{Completing P from a two-primary AND to five signs}{VI}{Completing the induction}

Consider an alleged violation of P in the \ChapLink{all}{1}{main step}, $Q\ge22,\ k\ge5$. There are no triangles or \ChapLink{free}{14}{direct negative quadruples}. We have P and R in smaller ranks. By the \ChapLink{first}{31}{choice of a first AND} there is a first AND $M$ on primaries $x,y$.

With two ports of one and a single port of the other, blocking the first together with loss of the second name gives five units against four. Thus both are read twice or both are read once. Blocking either gives a tight assignment including the continuation of $M$. Consequently $c\ne0$, the blocking signs equal $-c$ and $e_x=e_y=p$ by the conclusion on \ChapLink{ports}{17}{tight restriction}. In bits $x=[s_x=c]$, $y=[s_y=c]$ take $M=xy$. It has a single reader $T=M\oplus L$ or $T=(1\oplus M)L$ with phases. The continuation passes through $L$ for $M=0$. With two ports of $x$ the second read can only be at an XOR (including a position in the system). On $x=0$ we have a critical optimum $B$ at $Q-4\ge18$ on the list $T_0$ of all names except $x$. Here $T_0$ has no triangles.

\Section{five-1}{1}{Two reads and LA on $B$}{Two reads and LA on B}

Suppose $B$ has LA and $x$ had two reads. Apply the \ChapLink{cubes}{13}{one-gate transfer}, §1. We check it in the system model.

On $x=1$ the graph is the same as in $B$ up to phases and restoration of $T$ with $y$ in place of $M$. We have bypassed the external XOR at the second port of $x$, and for a second occurrence in a row of the system we need only change the constant. Phases at ports do not affect LA. We can make the same contractions at width two and the same joins of linear equations. The two simplifications at $M$ and the second read of $x$ are distinct, and the second read cannot coincide with $T$ since we can replace two gates with a common argument and a private intermediate wire by a single table. On the side $x=1$ the cost is at most $V-3$ including loss of the name $x$.

Denote the other sign bits by $z$ and their complement by $\bar z$. This is admissible on each side since $p=e_x$. On $x=1$ we need
\[
                  F(z)=[-c+\textstyle\sum_{i\ne x}s_i=0],
               \qquad F(z) F(\bar z)=0 .
\]
Denote the answer with an independent value $v$ in place of $T$ by $\Phi(z,v)$. If the label of $L$ in $B$ is $e$, then
\[
        L(\bar z)=L(z)\oplus e,\qquad
        \Phi(\bar z,v\oplus e)=\Phi(z,v).
\]
Indeed, in $B$ it was $L$ that passed through in place of $T$, and substituting an independent bit with the same label preserves all other rules. Argument $y$ changes under complementation.

Here preservation of labels under phase changes concerns precisely the graph without $T$ in which its readers receive a separate input. If the second read of $x$ was at an XOR immediately following $T$, in this graph the input passed through in the required phase is already in place of that XOR.

Add a free primary $t$ and compute $F(z\oplus t\mathbf1)$. Only one extra gate is needed.

\Point{\textbullet}If $T=y\oplus L$, it suffices to add $t$ to it.\par
\Point{\textbullet}If $T=(1\oplus y)L$ and $e=0$, feed $y\oplus t$ to this port instead of $y$.\par
\Point{\textbullet}If $T=(1\oplus y)L$ and $e=1$, write $D=[y=L]$. It is invariant under complementation. On $D=0$ we have $T=L$ at both points, so $F(z)=F(\bar z)=0$. On $D=1$ at both points $T=0$. Thus it suffices to compute $D\land\Phi(z,t)$, for which we remove $T$ and add two gates.\par

After multiplying the sum by $(-1)^t$ we have computed the test with one new sign $-c(-1)^t$ and all remaining signs on $x=1$. Their directions are pairwise distinct, the rank is again $f$ and the potential is $Q$. But we have spent at most $V-3+2=Q-7$, which is impossible.

\Section{five-2}{2}{A private pair and LA on $B$}{A private pair and LA on B}

With single ports of $x,y$ the signal $y$ is unread in $B$. On the section $x=0$ the name $y$ is expressible through $W=T_0\setminus\{y\}$ by full read rank in this equality case. Otherwise in the original problem the signs $x,y$ would be free over $W$. On $x=0$ the existing $B$ would be insensitive to free $y$ although $\sum W$ is nonconstant by distinctness of directions. We can flip the two signs together at each $W$ since $e_x=e_y$. Thus $W$ has rank $f-1$ and the product $s_xs_y$ is a nonconstant sign $P$ on it, changing under complementation of $W$ by complementation on $T_0$.

After assigning $M=1$ and bypassing $T$ the function of $W$ is invariant under complementation for an XOR reader $T$ (only the phase has changed). On $P=1$ this is $[\sum W=0]$. If $T$ is an AND, on $M=1$ it is constant, zero in normalized notation. For label zero on $L$ we get the same invariance. Thus in these cases the test $[\sum W=0]$ is computed on all of $W$ although we have lost two names and at least two gates while the potential of $W$ is lower by only two. This contradicts the general bound. Label one on $L$ and an AND $T$ require a separate variant of the argument below.

In this circuit all first ANDs directly read two primaries each. There is no other first AND when $B$ has LA. Indeed, it would omit $x,y$ by their privacy and thus remain in $B$ on its old primaries, incompatible with LA. Thus the partner $L$ at $T=(1\oplus M)L$ is an affine signal. Any nonlinear ancestor would require a first AND other than $M$. This argument needs no symmetry on other tight sections.

Normalize $c=1$ by multiplying all signs by $c$. On $P=1$ the answer for $M=0$ is $[S=1]$ and for $M=1$ it is $[S=0]$, where $S=\sum W$. Thus $L=1$ on $P=1,\ S\ne-1$. If $L$ has label one, then $L=0$ on $P=-1,\ S\ne1$ by complementation. The bit value of $L$ agrees with $[P=1]$ except possibly when $S=-P$. If the affine bits differ, then on a whole hyperplane of $W$ we have $S+P=0$ identically. After restriction the nonconstant characters in this sum span a space of dimension $f-2$ and each must occur at least twice, which is impossible for $m-1<2(f-2)$. Thus $L=[P=1]$. It suffices to replace $M$ by the primary $x$. For $L=1$ we already have $x=y$ and for $L=0$ the value of $M$ is immaterial. This is a shortening.

\Section{five-3}{3}{The form of an obstruction in $B$}{The form of an obstruction in B}

Every direct negative quadruple in $T_0$ contains $y$. Indeed, relations on $T_0$ correspond bijectively to the original relations by deletion of $x$. A quadruple omitting $y$ would lift without $x$ since $e_x=e_y$ and the other relations disjoint from it would remain disjoint. With an obstruction in $B$ the original list is a direct sum of a five-tuple $x,y,u,v,w$ with the sole condition
\[
                     s_xs_ys_us_vs_w=c
\]
and a list $W$ of rank $f-4$ without triangles admitting simultaneous complementation. We need all eight assignments of the four signs with the prescribed product at fixed $x$ and each $W$. The other names outside the five-tuple are read just as in $B$.

\Section{five-4}{4}{A bound using binary replacement}{A bound using binary replacement}

Multiply all signs by $c$ so that a one bit in the five-tuple denotes a plus. The sum of the five-tuple together with the constant term takes three values. It is zero only at $11111$ and takes its other two values at two and four minuses. Any two values give different answers as functions of $W$. Indeed, the sum of $W$ is nonconstant and hence attains at least two residues. This suffices for the three residue tests to give three distinct functions.

In place of the entire five-tuple feed either $11111$ or another admissible assignment, choosing between them with a free bit. On $W$ and the new bit we obtain a test with a nonzero constant and no triangles. Indeed, the two values $0,\delta$ with $\delta\ne0$ have the representation of a nonzero constant term $-\delta$ plus a sign equal to $\delta$ or $-\delta$ in $\mathbb F_3$. The loss of $Q$ is ten. Thus we cannot remove ten units of $V$. For $Q\ge26$ this follows directly from smaller rank. For $Q=22$ we have $f=6,m=7$ and three independent signs after replacement. For $Q=24$ there remains $f=7,m=9$, the new list of rank four contains a free name and the single dependence on the others has length four. The strict cost for a nonzero constant follows from the \ChapLink{small}{4}{small problems}, §§1,4. For $Q'=14$ the unique relation of length four rules out $V'\le8$ regardless of the constant.

\Section{five-5}{5}{Substitution in the presence of an obstruction}{Substitution in the presence of an obstruction}

In the circuit $B$ call the known part on the negative quadruple the fragment. It has two outgoing wires $J,K$ or one in the last form of majority. Four names read give two gates and two wires. Three names read give three gates and two wires or four gates and one wire. Here and below count the XOR selector as one gate even when written as a three-term equation. The total number of names and gates is eight minus the number of wires. We count the outputs leaving the fragment regardless of multiplicities of later reads.

When changing the phase of $x$ in the case of two positions, bypass the second position as for $x=0$, changing only phases. Before restoring $T$ the entire fragment receives only bits of the quadruple and has the same graph up to phases. The position of $T$ bypassed for $M=0$ may be inside the fragment, on an input or internal wire, or outside. In the first case all its readers are inside since after the bypass this is a primary or an internal wire without external outputs. A wire with an external output and a further reader inside would require counting a separate branch. Our forms have no such wires. Transfer in the reversible linear part does not affect this argument since originally it contains neither the gate $T$ nor its descendants and after restriction we need not add new linear rows to the system. If the restriction made a formerly nonlinear signal affine before an AND, we can leave the local XOR in the obstruction outside the system. Immediately after substituting $x$ at most one row of width two could have appeared in the matrix. All signals passed through it change by constant shifts on restoring the opposite phase, so even on $x=1$ the inputs to the fragment are still the same names up to phase. In particular its values at fixed letters of the five-tuple are independent of $W$.

\textbf{Internal $T$.} Fix $x=1$. All three values of the sum are possible both with two reads of $x$ and with one. We have $11111$ and one point each with two and four minuses. At these three points we bypass the second position of $x$, if present, with the same phase. Up to phase the restored $T$ receives $y$ and either an internal signal of the fragment or a primary from the quadruple. Outside the fragment the computations on $W$ differ only in the values of its outgoing wires. Thus there are two wires and three distinct binary words occur. Of the two words besides the one for $11111$ at least one shares a coordinate with it. Use this word for binary replacement. If the fragment reads $r$ names, we lose $6-r$ gates of the fragment. Among the names of the five-tuple, accounting for the new name introduced in replacement, we lose $r$ in the twice-read case and $x,y$ for private $r+1$ since $B$ then omits $y$. In the twice-read case add $M,T$ and a position of $x$, and in the private case add $M,T$. This gives nine before propagation of marks. The mark on the shared coordinate gives another deletion. We have the forbidden ten.

\textbf{External $T$ for private $x,y$.} Then in $B$ the quadruple has only three read names $u,v,w$. Give all three a plus and leave $x=y$ as a common bit. We have chosen $11111$ and a point with two minuses. The common bit suffices in place of $M$. All outputs of the fragment are constants. We lose four names, $M$, and either three gates and at least two readers or four gates and at least one reader. The mark balance works even when two values meet at a single reader. This gives ten.

\textbf{External $T$ for twice-read $x,y$.} Take both points with $x=y=1$. This lets us remove $M$ and the second position of $x$ and mark a constant at $T$. With one outgoing wire we already have the required $7+3=10$ units. When counting constant marks from $M$ and from a shared coordinate count one unit each even if both marks meet at $T$ since then another mark goes on and the final answer is nonconstant. With two outgoing wires one coincidence of values suffices. For four names read keep both pluses in the pair containing $y$ and reverse the other two signs. The output on the first pair is fixed independently of phases.

For three names read there are two besides $y$, both free when $x=y=1$. On all three assignments other than the pair of pluses the result differs from the value at $11111$ as a function of $W$. We must show that at least one of these assignments gives one of the outputs the same value it has on the pair of pluses. Otherwise each output separately would single out the pair of pluses. In the expressions for the majority forms denote the repeated pair (in the first expression the pair for the switch) by $d,a$ and the third input by $b$.

In the first expression we have $J=d\neg R,\ K=bR$ with phases, where $R$ is an XOR on $d,a$. In the second we have $J=da,\ K=bR$ with $R$ an XOR or OR up to phases. If $y$ is one of $d,a$, then $J$ cannot see both free variables. If $y=b$ and $R$ is an XOR, then $K$ is a constant or the XOR of the two free variables up to phase.

Finally suppose $R$ is an OR. Then in $B$ both $d,a$ feed ANDs directly twice each, counting an OR as an AND with phases. In the original circuit no primary has two AND reads. Since $T$ is external, new direct reads at $J,R$ could have arisen only from the second occurrence of $x$. But passage through one XOR, including contraction of the only two-term row in the linear part, gives new primary ports only for one and the same name. Thus this form is impossible.

Thus one of the two coordinates agrees, providing the missing tenth unit. We have excluded all forms of obstruction. By R in smaller rank this exhausts the possibilities for $B$ and completes the induction step for P.

\Section{five-6}{6}{Returning to the residue test}{Returning to the residue test}

Together with the \ChapLink{two}{33}{critical case}, this proves that the counterexample of \ChapLink{all}{1}{§6} cannot exist. At each rank A has already been proved, as have Balance and Ports when there is a triangle. Without triangles the noncritical case just excluded proves Balance, and the critical case gives Symmetry whenever the port condition holds. The smaller cases were settled through \ChapLink{base}{18}{index four}. This completes the rank induction.

On $n\ge4$ independent bits A gives $G\ge4n-6-I\ge3n-6$. At equality $I=n$ and by P in the absence of triples we have $c=-(n+r)=0$ in $\mathbb F_3$. For other $r$ we need at least one more gate. Together with the construction and the case of three bits from \ChapLink{all}{1}{§1 of the first chapter} this gives
\[
            L(n,r)=3n-5-[n+r\equiv0\pmod3]
            \qquad(n\ge3,\ r\in\{0,1,2\}).
\]
\Bibliography
\end{document}